\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\usepackage{accents}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}

\newcommand{\E}{\ensuremath{\mathbb{E}}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\B}{\mathrm{B}}

\let\L\relax 
\newcommand{\L}{\mathrm{L}}

\newcommand{\scr}{\mathscr}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}}

\let\cal\relax
\newcommand{\cal}{\mathcal}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\T}{\ensuremath{\mathbb{T}}}

\let\S\relax 
\newcommand{\S}{\mathrm{S}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}

\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\newcommand{\otvn}{\ovl\ot}

\newcommand{\cb}{\mathrm{cb}}

\let\i\relax 
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\dom}{dom} 
 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\let\Im\relax 
\DeclareMathOperator{\Im}{Im} 
\DeclareMathOperator{\card}{card}

\DeclareMathOperator{\Sp}{Sp}

\newtheorem{thm}{Theorem}[section]
\newtheorem{defi}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{fact}[thm]{Fact}
\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} 
  }{\textheight} 
}{0.5ex}\\           
#1\\                 
\rule{-1ex}{0ex}
\end{array}
}

\newcommand{\OH}{\mathrm{OH}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\bd}{\boldsymbol{b}}

\newcommand{\ad}{\boldsymbol{a}}

\hypersetup{pdftitle={Quantum compression, injectivity and reduction to two states},pdfauthor={C\'edric Arhancet},pdfsubject={Quantum statistical experiments, compression, injective von Neumann algebras},pdfkeywords={quantum compression, statistical experiments, minimal sufficiency, injective von Neumann algebras, operator Hilbert space, binary experiments, quantum channels}}

\begin{document}


\selectlanguage{english}
\title{\bfseries Quantum compression, injectivity and reduction to two states}
\date{}
\author{\bfseries C\'edric Arhancet}
\maketitle
\begin{abstract}
We study the compression of finite families of quantum states into memories made of a classical record of arbitrary size and quantum registers of bounded dimension, with one encoder and one decoder for all the states and an error measured in trace norm. We show that a family can be compressed with vanishing error into finite memories if and only if its minimal sufficient algebra, in the sense of Kuramochi, is injective, and that for sequences of matrix families the limits along a free ultrafilter of the errors at a fixed memory size are the errors of a limiting family on a Groh--Raynaud ultraproduct. For the families of eight states attached to matrix models of the operator Hilbert plane, we deduce from an obstruction proved in a companion paper a lower bound which is uniform over all models, and the limiting minimal sufficient algebras are not injective and, by a result of the same companion paper, not semifinite. We give explicit families of five states whose minimal sufficient algebra is a free Araki--Woods factor of type $\mathrm{III}_1$. We then introduce a coding which replaces a family of $k$ states by two states on an amplified algebra: every channel which fixes the two coded states fixes the coded original states, that is the original states tensored with a fixed auxiliary density, so that the minimal sufficient algebra is preserved up to amplification. For fixed $k$, exact rigidity and a predual ultraproduct argument give continuity at zero uniformly over matrix sizes. This already yields a common positive lower bound for binary compression errors when the memory size is fixed before the matrix size tends to infinity. For each fixed $k$ we further prove that a channel which moves the two coded states by at most $t$ moves the coded original states by at most a constant depending only on $k$ times a power of $t$, with an exponent equal to one half for at most four states and of order $\tfrac{\log k}{k}$ in general. This estimate holds with the same constants for matrix algebras of any size and for arbitrary von Neumann algebras. For at least three states the exponent cannot be larger than one half. The power estimate gives a formula for a uniform lower bound for the compression errors of the binary families in terms of the constant for eight states. 
\end{abstract}
\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
{\small\tableofcontents}


\section{Introduction}
\label{sec:intro}

\subsection{Compression of finite families of states}

A finite family $\rho_1,\ldots,\rho_k$ of quantum states is prepared, and one of them is fed into an encoding channel whose output is stored in a memory. A decoding channel must then reproduce the state from the memory, up to a small error in trace norm, without being told which state was prepared. How much memory is needed? When the error is zero, the answer is governed by the structure of the channels which leave all the states invariant. For matrix algebras this structure is described by the Koashi--Imoto decomposition \cite[Theorem~3]{KI}, and for general von Neumann algebras by the minimal sufficient experiment of Kuramochi \cite{Kur}, built on the theory of sufficient subalgebras of Petz \cite{Pet86} and Jen\v{c}ov\'a and Petz \cite{JP}. When a small error is allowed, the problem changes nature. Kuroiwa and Leung \cite[Section~III.C and Section~IV]{KL23} discuss the instability of the exact decomposition under perturbations, Bluhm, Rauber and Wolf \cite{BRW} studied compression relative to a set of measurements, and Wolff, Christandl, Durhuus, Hirche and Winter \cite[Propositions~8 and 9 p.~11, Corollary~19 pp.~16--17 and the classical-reference variant on p.~17]{WCDHW} found families of states for which, at a fixed small error, no memory dimension independent of the input dimension suffices. Song and Zong \cite{SZ} gave such families with two states, for the loss of mutual information.

In this paper we count memory in a way which separates classical and quantum resources. A memory is a direct sum $\bigoplus_{\ell=1}^N\M_{d_\ell}$ of matrix algebras: the index $\ell$ is a classical record, which may take arbitrarily many values at no cost, and only the largest dimension $m$ of a quantum register $\M_{d_\ell}$ is charged. We denote by $e_m(\mathcal{E})$ the infimum of the errors, for the maximum over the labels of the trace norm errors, of the codes through such a memory for an experiment $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ formed by normal states on a von Neumann algebra $\cal{M}$, and by $f_d(\mathcal{E})$ the analogous quantity for a single quantum register $\M_d$ (Definition~\ref{def:errors}). We are interested in bounds which do not depend on the dimension of the input, and in what happens along sequences of matrix experiments of growing size when the memory size is kept fixed. The first observation is that a large classical register can always be absorbed into a quantum register of controlled size, at an arbitrarily small cost, uniformly in the input: $f_{d(k,m,\eta)} \leq e_m+\eta$ with $d(k,m,\eta) = m\lceil(1+\tfrac{4k}{\eta})^{km^2}\rceil$ (Lemma~\ref{lem:qmerge}). A grouping argument of this kind, for states given by a Koashi--Imoto decomposition and for the error averaged over a classical label, appears in the proof of \cite[Theorem~22 pp.~18--19]{WCDHW}, and the lemma is also used in \cite{ArhA}.

\subsection{Compression and injectivity}

Our first result identifies the experiments which can be compressed with vanishing error into finite memories. Recall that a von Neumann algebra acting on a Hilbert space $H$ is injective if it is the range of a projection of norm one defined on $\B(H)$.

\begin{thm}
\label{thm:intro-comp}
Let $\mathcal{E}$ be an experiment with finitely many labels on a von Neumann algebra. Then $\inf_me_m(\mathcal{E}) = \inf_df_d(\mathcal{E})$, and this number vanishes if and only if the minimal sufficient algebra of $\mathcal{E}$ is injective, if and only if $\mathcal{E}$ is a limit of experiments on matrix algebras for the Le Cam distance. For every sequence $(\mathcal{E}_j)_{j \geq 1}$ of matrix experiments with a fixed number of labels and every free ultrafilter $\mathcal{U}$,
\[
\lim_{m \to \infty}\lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j) = \lim_{d \to \infty}f_d(\mathcal{E}_{\mathcal{U}}) ,
\]
where $\mathcal{E}_{\mathcal{U}}$ is the limiting experiment on the Groh--Raynaud ultraproduct of the matrix algebras. The minimal sufficient algebra of any experiment with finitely many labels has separable predual.
\end{thm}

This is Theorem~\ref{thm:qcomp} together with Lemma~\ref{lem:qsep}. The proof combines the characterization of injectivity by factorizations through matrix algebras, due to Wassermann, Choi and Effros, Effros and Lance, in the form recalled by Haagerup \cite{Haa85}, with the rigidity property defining minimal sufficiency. On passing to a minimal sufficient experiment, the average state is faithful. Its faithfulness ensures that any pointwise ultraweak limit of compositions $A_rB_r$ of normal unital completely positive maps through matrix algebras for which the displacements $\|\omega_i \circ A_rB_r-\omega_i\|$ of the states $\omega_i$ of the experiment tend to zero is a normal unital completely positive map preserving them, hence the identity. For sequences of matrix experiments we prove that the errors at a fixed memory size pass to the limit along the ultrafilter, also with an unrestricted classical record (Proposition~\ref{prop:qfixed} and Corollary~\ref{cor:qhybrid}). Theorem~\ref{thm:intro-comp} gives no rate, and the iterated limit cannot be replaced in general by a limit in which the memory grows with the input size, even if the memory size is negligible compared with the input size (Proposition~\ref{prop:growing}).

\subsection{Matrix models of the operator Hilbert plane}

The companion paper \cite{ArhA} shows that the operator Hilbert plane $\OH_2$ of Pisier \cite{Pis} admits no complete isometry into the predual of an injective or semifinite von Neumann algebra, and proves an obstruction to the approximate recovery of matrix models of $\OH_2$ through memories with blocks of bounded size \cite[Theorem~14.5]{ArhA}. A sequence of pairs $\bd^{(j)} = (b_1^{(j)},b_2^{(j)})$ of matrices satisfies condition (G) if the linear maps $e_i \mapsto b_i^{(j)}$ from $\OH_2$ into the matrix preduals, with the trace pairing, preserve the matrix norms asymptotically at each fixed matrix level. Normalizing the positive and negative parts of the real and imaginary parts of $b_1^{(j)}$ and $b_2^{(j)}$, one obtains an experiment $\mathcal{E}(\bd^{(j)})$ with eight labels (Definition~\ref{def:eight}).

\begin{thm}
\label{thm:intro-eight}
There is a constant $\epsi_0 > 0$ such that, for every sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G),
\[
\inf_{m \geq 1}\liminf_{j \to \infty}e_m(\mathcal{E}(\bd^{(j)})) \geq \frac{\epsi_0}{4} .
\]
For every free ultrafilter, the minimal sufficient algebra of the limiting experiment of the $\mathcal{E}(\bd^{(j)})$ has separable predual, is neither injective nor semifinite, and its predual contains $\OH_2$ completely isometrically.
\end{thm}

This is Theorem~\ref{thm:qrate-em} and Corollary~\ref{cor:qoh}. The non-injectivity follows from the first assertion and Theorem~\ref{thm:intro-comp}, and also from \cite[Theorem~1.3]{ArhA}. The non-semifiniteness is deduced from \cite[Theorem~1.4]{ArhA}. The lower bound for the eight states is already observed in \cite[Remark~14.6(3)]{ArhA}. The constant $\epsi_0$ is the constant of \cite[Theorem~14.5]{ArhA}, and it is not explicit. The point is universality: no distributional assumption is made on the pairs beyond (G), in contrast with the random families of \cite{WCDHW}, which are not of this form (Remark~\ref{rem:incompressible}). We also relate the compression of the eight states to the block approximation number $\beta_m$ of \cite{ArhA} in both directions. On the one hand the recovery error of the two coefficients through blocks of size at most $m$ is at most $2\beta_m$ (Proposition~\ref{prop:beta-recovery}). On the other hand a code with error $e$ for the eight states gives $\beta_m \leq 4\varpi_8(e)$ asymptotically, where $\varpi_8$ is the stability modulus of simultaneous catalytic unitary approximation of the companion paper \cite{ArhC} (Corollary~\ref{cor:qbeta}). This leads to a second proof of the absence of complete isometries of $\OH_2$ into the preduals of injective von Neumann algebras (Proposition~\ref{prop:main-alt}).

\subsection{Explicit minimal experiments and reduction to two states}

The minimal sufficient algebras of Theorem~\ref{thm:intro-eight} are described through ultraproducts. Using the explicit copy of $\OH_m$ in the predual of the free Araki--Woods factor $\cal{P}_m$ of the translations of $\R$ of multiplicity $m$, given in \cite[Theorem~5.2]{ArhA}, we obtain explicit experiments whose minimal sufficient algebra is known exactly: for $a > 0$, the vacuum state $\varphi_m$ together with the $2m$ vector states of the unit vectors proportional to $\Omega \pm ag_j$, $1 \leq j \leq m$, form a minimal sufficient experiment on $\cal{P}_m$ (Proposition~\ref{prop:five-states}). For $m = 2$ this gives five states on a non-injective factor of type $\mathrm{III}_1$.

To reduce the number of states, we introduce a coding of an experiment $\mathcal{E} = (\cal{M},(\rho_j)_{j=1}^k)$ into an experiment $\mathcal{E}_{\mathrm{bin}} = (\M_k \ot \cal{M},(D,B))$ with two labels (Definition~\ref{def:binary-coding}). With $\varphi$ the average of the $\rho_j$ and the specific invertible density $\tau \in \M_k$ of Definition~\ref{def:binary-coding}, which has constant diagonal, $D = \tau \ot \varphi$, and $B$ is proportional to $\sum_{j=1}^k\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}} \ot (2kj\varphi+\rho_j)$. The coefficients $2kj$ separate the labels spectrally, while the modular group of $\tau$ mixes the diagonal blocks.

\begin{thm}
\label{thm:intro-binary}
Let $\rho_1,\ldots,\rho_k$ be normal states on a von Neumann algebra $\cal{M}$, $k \geq 2$, and put $\mathcal{E} \ov{\mathrm{def}}{=} (\cal{M},(\rho_j)_{j=1}^k)$. Every channel on the predual of $\M_k \ot \cal{M}$ which fixes $D$ and $B$ fixes each of the states $\tau \ot \rho_j$, $1 \leq j \leq k$. Consequently the minimal sufficient algebra of $\mathcal{E}_{\mathrm{bin}}$ is $\M_k \ot \cal{N}$, where $\cal{N}$ is that of $\mathcal{E}$, and there is a minimal sufficient experiment with two labels on the factor $\cal{P}_2$.
\end{thm}

This is Theorem~\ref{thm:rigidity}, Corollary~\ref{cor:binary-minimal} and Corollary~\ref{cor:binary-P2}. After restricting the original experiment to the support of its average state, we show that a conditional expectation preserving $D$ and $B$ contains in its range an element whose spectral projections for $k$ disjoint intervals are the projections $e_{jj} \ot 1$, and we then use Takesaki's theorem on the modular invariance of the range to recover all the matrix units. The Cesàro averages of a preserving channel allow us to pass from conditional expectations to arbitrary channels. Combined with Theorem~\ref{thm:intro-comp}, the coding gives binary experiments, built from matrix models of $\OH_2$, whose asymptotic compression errors are positive for every ultrafilter (Corollary~\ref{cor:binary-G}).

Theorem~\ref{thm:intro-binary} is exact. Its quantitative version concerns the function $\eta_k(t)$, the supremum, over all dimensions, all families of $k$ densities and all channels $R$ which move $D$ and $B$ by at most $t$ in trace norm, of the largest displacement $\|R(\tau \ot \rho_j)-\tau \ot \rho_j\|_1$. A bound on $\eta_k$ turns a code for the two coded states into a code for the $k$ original states through the same memory (Lemma~\ref{lem:binary-transfer}). The qualitative continuity lemma following Corollary~\ref{cor:binary-G} gives $\lim_{t \to 0^+}\eta_k(t) = 0$ at fixed $k$ by applying exact rigidity to the adjoint of a map on the ultraproduct predual. Combined with Theorem~\ref{thm:intro-eight} this gives a common lower bound for the binary families without a rate. For each fixed $k$ we also prove the power bound $\eta_k(t) \leq C_kt^{b_k}$ for $t \geq 0$, where $b_k = \tfrac{1}{2}$ for $2 \leq k \leq 4$ and $b_k \sim \tfrac{\log k}{k}$ as $k \to \infty$ (Theorem~\ref{thm:far}, with Proposition~\ref{prop:k4} for $k = 4$). The proof writes the channel through an isometric dilation, derives from a Sylvester equation weighted estimates for the commutators of the dilation with smoothed modular translates of $D^{-\frac{1}{2}}CD^{-\frac{1}{2}}$, and solves the resulting system of Fourier equations, in which the modular group of $\tau$ has only three frequencies, by an iteration whose contraction factor improves for labels which are far apart. It gives $e_m(\mathcal{E}) \leq C_ke_m(\mathcal{E}_{\mathrm{bin}})^{b_k}$ for every matrix experiment with $k$ labels (Proposition~\ref{prop:transfer}), and, combined with Theorem~\ref{thm:intro-eight}, a lower bound for the binary experiments $\mathcal{E}(\bd^{(j)})_{\mathrm{bin}}$ which is the same for all sequences satisfying (G) (Corollary~\ref{cor:binary-G-explicit}). The estimate on the displacements, with unchanged exponents and constants, holds for normal states on an arbitrary von Neumann algebra (Theorem~\ref{vn:thm-main}), and so does the estimate on the compression errors (Corollary~\ref{vn:cor-transfer}). In this generality the finite-dimensional dilation is replaced by the minimal Stinespring dilation, right multiplications by a representation of the commutant on the dilation space, and eigenbases by modular operators. For injective von Neumann algebras we also give a short proof by a finite approximation of input and output functionals, which transfers the function $\eta_k$ itself (Proposition~\ref{inj:prop:injective}). The results on classes of families which follow, with the exponent $\tfrac12$ or under a spectral gap condition, are stated for matrix algebras and are extended to arbitrary von Neumann algebras in Section~\ref{vn:sec} as well. The exponent $\tfrac{1}{2}$ holds for several classes of families and for a padded variant of the coding with an auxiliary space of dimension $k+1$ (Section~\ref{sec:half} and Corollary~\ref{cor:padding}), and an exponent independent of $k$ holds under a spectral gap condition on an extreme label (Corollary~\ref{cor:gap}). For $k \geq 3$ no exponent larger than $\tfrac12$ is possible (Proposition~\ref{prop:half-optimal}). Two natural strategies cannot give an exponent independent of $k$: an iteration with a common exponential base (Theorem~\ref{thm:iteration-obstruction}) and estimates of a single pair of labels in isolation (Theorem~\ref{thm:pair}). We summarize the main quantitative results.

\begin{thm}
\label{thm:intro-power}
Let $k \geq 2$ and let $b_k$ be the exponent of Definition~\ref{def:bk}, so that $b_k = \tfrac12$ for $k \leq 4$ and $b_k \sim \tfrac{\log k}{k}$ as $k \to \infty$. There is an explicit constant $C_k < \infty$ with the following property. Let $\rho_1,\ldots,\rho_k$ be normal states on an arbitrary von Neumann algebra $\cal{M}$, let $\tau$, $D$ and $B$ be given by Definition~\ref{def:binary-coding} and Remark~\ref{rem:binary-general}, and let $R$ be a channel on the predual of $\M_k \ot \cal{M}$. Then
\[
 \max_{1 \leq j \leq k}\|R(\tau \ot \rho_j)-\tau \ot \rho_j\| \leq C_k\max\big\{\|R(D)-D\|,\|R(B)-B\|\big\}^{b_k} .
\]
In particular $e_m(\mathcal{E}) \leq C_ke_m(\mathcal{E}_{\mathrm{bin}})^{b_k}$ for any $m \geq 1$ and any experiment $\mathcal{E}$ with $k$ labels on a von Neumann algebra. If $k \geq 3$, the first estimate does not hold with $b_k$ replaced by a number larger than $\tfrac12$, whatever the constant, even for $\cal{M} = \M_2$.
\end{thm}

This is Theorem~\ref{vn:thm-main}, Corollary~\ref{vn:cor-transfer} and Proposition~\ref{prop:half-optimal}. For matrix algebras the first estimate is Theorem~\ref{thm:far}, which we prove first by finite-dimensional arguments.

\subsection{Approach of the paper}

Three ingredients are used throughout. The first is the finite classical register lemma (Lemma~\ref{lem:qmerge}), which lets us pass between memories with a large classical record and a single quantum register without dependence on the input. The second is the transfer of codes of fixed size between a sequence of matrix experiments and its limit on the Groh--Raynaud ultraproduct (Subsections~\ref{subsec:limiting} and \ref{subsec:fixed-size}), which rests on the identification of the predual of the ultraproduct with the ultraproduct of the preduals, including all matrix amplifications (Lemma~\ref{lem:qdual}), and on two descriptions of completely positive maps into and out of a fixed matrix algebra (Lemma~\ref{lem:choi}). The third is the rigidity of minimal sufficient experiments, which we use in the form of Proposition~\ref{prop:minimal-criterion}: an experiment with faithful average state is minimal sufficient as soon as the only normal conditional expectation onto a von Neumann subalgebra which preserves its states is the identity. In Section~\ref{sec:binary} this criterion is checked through the orthogonal projection onto the closure of $\cal{N}\Omega$, where $\cal{N}$ denotes the range of the conditional expectation and $\Omega$ the cyclic vector of a faithful normal state which it preserves. This projection commutes with the modular conjugation and the modular operator by Takesaki's theorem (Lemma~\ref{lem:gns-projection}). The quantitative part of the paper works directly with the channel, without ultraproducts, first for matrix algebras and then for arbitrary von Neumann algebras.

\subsection{Structure of the paper}

Section~\ref{sec:prelim} fixes the conventions on channels, experiments, minimal sufficiency, injectivity and the operator Hilbert plane, and recalls the results of \cite{ArhA} and \cite{ArhC} which we use. Section~\ref{sec:compression} defines the compression errors and proves the classical register lemma and the transfer at a fixed memory size. Section~\ref{sec:injectivity} proves Theorem~\ref{thm:intro-comp} and the lower bound of Theorem~\ref{thm:intro-eight} for the eight states. Section~\ref{sec:oh} studies the limiting experiments of matrix models of $\OH_2$, the relation with block approximation and growing memories. Section~\ref{sec:binary} constructs the explicit minimal experiments on free Araki--Woods factors, introduces the binary coding and proves its rigidity. Sections~\ref{sec:fourier-equations}--\ref{sec:obstructions} prove, for matrix algebras, the power bounds for the binary coding, the classes with exponent one half and the obstructions, including the fact that no exponent larger than one half is possible for at least three labels. Section~\ref{vn:sec} extends the power bound and the results of Section~\ref{sec:half} to arbitrary von Neumann algebras. 


\section{Preliminaries}
\label{sec:prelim}

\subsection{Matrices, normal functionals and channels}
\label{subsec:channels}

Inner products are linear in the first variable and antilinear in the second one. For an integer $n \geq 1$ we denote by $\M_n$ the algebra of complex $n \times n$ matrices, by $(e_{ab})_{1 \leq a,b \leq n}$ its matrix units, by $\Tr$ its trace, which is not normalized, and by $c^{\mathsf T}$ the transpose of $c \in \M_n$. We write $\|a\|_1 \ov{\mathrm{def}}{=} \Tr|a|$ for the trace norm, $\|a\|_2 \ov{\mathrm{def}}{=} (\Tr a^*a)^{\frac{1}{2}}$ for the Hilbert--Schmidt norm and $\|a\|$ for the operator norm. On $\M_n$ we use the Hilbert--Schmidt inner product $\la a,b\ra \ov{\mathrm{def}}{=} \Tr(b^*a)$. A density is a positive matrix of trace one. A matrix $b \in \M_n$ represents the linear functional $z \mapsto \Tr(bz)$ on $\M_n$. This identifies the dual space of $\M_n$ with $\M_n$, the norm of the functional being $\|b\|_1$, the positive functionals with the positive matrices and the states with the densities. We never use the parallel pairing $(b,z) \mapsto \sum_{i,j=1}^nb_{ij}z_{ij} = \Tr(b^{\mathsf T}z)$, which would replace $b$ by its transpose. Linear maps are understood to be complex-linear unless otherwise specified.

Let $\cal{M}$ be a von Neumann algebra with unit $1$ and predual $\cal{M}_*$. A normal positive functional $\psi$ satisfies $\|\psi\| = \psi(1)$, and we denote by $s(\psi)$ its support, that is the smallest projection $p \in \cal{M}$ with $\psi(1-p) = 0$. Then $\psi(x) = \psi(pxp)$ for any $x \in \cal{M}$, by the Cauchy--Schwarz inequality for $\psi$. A normal functional $\psi$ is selfadjoint if $\psi(x^*) = \ovl{\psi(x)}$ for any $x \in \cal{M}$. By \cite[Theorem III.4.2 p.~140]{Tak1}, such a functional admits a decomposition $\psi = \psi_+-\psi_-$ into normal positive functionals with $\|\psi\| = \|\psi_+\|+\|\psi_-\|$. Any normal functional $\psi$ is the sum $\Re\psi+\i\Im\psi$ of the two selfadjoint normal functionals $\Re\psi(x) \ov{\mathrm{def}}{=} \tfrac{1}{2}(\psi(x)+\ovl{\psi(x^*)})$ and $\Im\psi(x) \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(\psi(x)-\ovl{\psi(x^*)})$, each of norm at most $\|\psi\|$. For a matrix $b$ these are represented by $\Re b \ov{\mathrm{def}}{=} \tfrac{1}{2}(b+b^*)$ and $\Im b \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(b-b^*)$.

A linear map $T \co \cal{N} \to \cal{M}$ between von Neumann algebras is normal if it is continuous for the ultraweak topologies. A unital completely positive map is abbreviated as ucp. By \cite[Lemma 5.1.1 p.~78]{ER}, a completely positive map $T$ between unital C$^*$-algebras satisfies $\|T\| = \|T(1)\|$, so that a ucp map is contractive.

\begin{defi}
\label{def:channel}
Let $\cal{M}$ and $\cal{N}$ be von Neumann algebras. A channel $\Phi \co \cal{M}_* \to \cal{N}_*$ is a map of the form $\Phi(\psi) = \psi \circ \Phi^\dagger$, $\psi \in \cal{M}_*$, where $\Phi^\dagger \co \cal{N} \to \cal{M}$ is a normal ucp map. The map $\Phi^\dagger$ is uniquely determined by $\Phi$, since $\cal{M}_*$ separates the points of $\cal{M}$, and we call it the Heisenberg map of $\Phi$.
\end{defi}

For matrix algebras a channel is a completely positive trace preserving map, with the trace pairing. More precisely, every channel $\Phi \co (\M_n)_* \to (\M_{n'})_*$ admits a Kraus representation
\begin{equation}
\label{eq:kraus}
\Phi(z) = \sum_{l=1}^LK_lzK_l^* ,\quad \Phi^\dagger(y) = \sum_{l=1}^LK_l^*yK_l ,\quad \sum_{l=1}^LK_l^*K_l = I_n ,
\end{equation}
with $K_l \in \M_{n',n}$ and $L \leq nn'$. Indeed, the matrix $Z \ov{\mathrm{def}}{=} [\Phi^\dagger(e_{ab})]_{a,b=1}^{n'} \in \M_{n'}(\M_n)$ is the image under the $n'$th amplification of $\Phi^\dagger$ of the positive matrix $[e_{ab}]_{a,b=1}^{n'}$, hence positive. Write $Z = \sum_{l=1}^L\zeta_l\zeta_l^*$ with vectors $\zeta_l = \sum_{a=1}^{n'}e_a \ot \zeta_{l,a} \in \Cbb^{n'} \ot \Cbb^n$, and put $K_l \ov{\mathrm{def}}{=} \sum_{a=1}^{n'}e_a\zeta_{l,a}^*$. Then $K_l^*e_{ab}K_l = \zeta_{l,a}\zeta_{l,b}^*$, so that $\Phi^\dagger(e_{ab}) = Z_{ab} = \sum_lK_l^*e_{ab}K_l$, and the formula for $\Phi^\dagger$ follows by linearity. Unitality gives $\sum_lK_l^*K_l = I_n$, and $\Tr(\Phi(z)y) = \Tr(z\Phi^\dagger(y)) = \Tr(\sum_lK_lzK_l^*y)$ for any $y$ gives the formula for $\Phi$. If $\Phi \co \cal{M}_* \to \cal{N}_*$ and $\Psi \co \cal{N}_* \to \cal{L}_*$ are channels, then $\Psi\Phi$ is a channel with $(\Psi\Phi)^\dagger = \Phi^\dagger\Psi^\dagger$. A convex combination of channels with the same domain and codomain is a channel. A channel maps a normal positive functional $\psi$ to a normal positive functional with the same norm, since $\Phi(\psi)(1) = \psi(\Phi^\dagger(1)) = \psi(1)$. It is contractive, since $|\Phi(\psi)(y)| = |\psi(\Phi^\dagger(y))| \leq \|\psi\|\|y\|$ for any $y \in \cal{N}$. In particular a channel maps normal states to normal states, and for normal states $\psi_1,\psi_2$ we have $\|\Phi(\psi_1)-\Phi(\psi_2)\| \leq \|\psi_1-\psi_2\| \leq 2$.

We shall use the following channels repeatedly. In each case the Heisenberg map is given in brackets. It is a normal ucp map, as is checked below for the last item, the other cases being similar. For the slice map of the third item below, write $h = \sum_{s=1}^a\lambda_su_su_s^*$ with an orthonormal basis $(u_s)_{s=1}^a$ of $\Cbb^a$ and numbers $\lambda_s \geq 0$ with $\sum_{s=1}^a\lambda_s = 1$. The entries of $h$ are $h_{dc} = \sum_{s=1}^a\lambda_s(u_s)_d\ovl{(u_s)_c}$, so that this map is $X \mapsto \sum_{s=1}^a\lambda_s(u_s \ot 1)^*X(u_s \ot 1)$, where $u_s \ot 1$ is regarded as a column with entries in $\cal{M}$. It is therefore completely positive, normal and unital.
\begin{enumerate}
\item Replacement. For a normal state $\nu$ on $\cal{N}$, the map $\psi \mapsto \psi(1)\nu$ from $\cal{M}_*$ to $\cal{N}_*$ [$y \mapsto \nu(y)1$].
\item Amplification. For a channel $\Phi \co \cal{M}_* \to \cal{N}_*$ and an integer $k \geq 1$, the map $\Id \ot \Phi$ from $(\M_k \ot \cal{M})_*$ to $(\M_k \ot \cal{N})_*$ determined by $(\Id \ot \Phi)(\psi) = \psi \circ (\Id_{\M_k} \ot \Phi^\dagger)$ [$\Id_{\M_k} \ot \Phi^\dagger$, which is ucp and normal since $\M_k$ is finite-dimensional].
\item Adjoining a state and partial trace. For a density $h \in \M_a$, the map $\psi \mapsto h \ot \psi$ from $\cal{M}_*$ to $(\M_a \ot \cal{M})_*$, where $(h \ot \psi)(y \ot x) \ov{\mathrm{def}}{=} \Tr(hy)\psi(x)$ [the slice map $\sum_{c,d}e_{cd} \ot x_{cd} \mapsto \sum_{c,d}h_{dc}x_{cd}$], and the partial trace $\Tr_1 \co (\M_a \ot \cal{M})_* \to \cal{M}_*$, $\Tr_1(\psi)(x) \ov{\mathrm{def}}{=} \psi(1 \ot x)$ [$x \mapsto 1 \ot x$]. We have $\Tr_1(h \ot \psi) = \psi$. The same applies with the two tensor factors interchanged.
\item Direct sums. Let $N \geq 1$ and $d_1,\ldots,d_N \geq 1$ be integers and put $\cal{B} \ov{\mathrm{def}}{=} \bigoplus_{\ell=1}^N\M_{d_\ell}$. Its predual is $\bigoplus_{\ell=1}^N(\M_{d_\ell})_*$ with the sum norm $\|(w_\ell)_\ell\| = \sum_{\ell=1}^N\|w_\ell\|_1$, the pairing being $\sum_{\ell=1}^N\Tr(w_\ell x_\ell)$. A normal state of $\cal{B}$ is a family $(w_\ell)_\ell$ of positive matrices with $\sum_\ell\Tr(w_\ell) = 1$. Put $d \ov{\mathrm{def}}{=} \sum_\ell d_\ell$ and let $p_1,\ldots,p_N$ be the diagonal projections of $\M_d$ of ranks $d_1,\ldots,d_N$, so that $\cal{B}$ is identified with the block diagonal subalgebra $\bigoplus_\ell p_\ell\M_dp_\ell$ of $\M_d$. The block inclusion $\iota_{\cal{B}} \co \cal{B}_* \to (\M_d)_*$, $(w_\ell)_\ell \mapsto \sum_\ell w_\ell$ [$x \mapsto (p_\ell xp_\ell)_\ell$], and the pinching $\pi_{\cal{B}} \co (\M_d)_* \to \cal{B}_*$, $z \mapsto (p_\ell zp_\ell)_\ell$ [the inclusion $\cal{B} \subset \M_d$], are channels with $\pi_{\cal{B}}\iota_{\cal{B}} = \Id_{\cal{B}_*}$. Moreover, for each $\ell$, the map $j_\ell \co (\M_{d_\ell})_* \to \cal{B}_*$ which puts $w$ in the $\ell$th summand [the $\ell$th coordinate projection $\cal{B} \to \M_{d_\ell}$, a unital $*$-homomorphism] is a channel.
\item Corners. Let $V \co \Cbb^d \to \Cbb^{d'}$ be an isometry and let $\sigma \in \M_d$ be a density. The maps $\iota_V(a) \ov{\mathrm{def}}{=} VaV^*$ from $(\M_d)_*$ to $(\M_{d'})_*$ [$x \mapsto V^*xV$] and $r_V(b) \ov{\mathrm{def}}{=} V^*bV+\Tr((1-VV^*)b)\sigma$ from $(\M_{d'})_*$ to $(\M_d)_*$ [$y \mapsto VyV^*+\Tr(\sigma y)(1-VV^*)$] are channels with $r_V\iota_V = \Id_{(\M_d)_*}$, since $V^*V = 1$.
\end{enumerate}
For instance, in the last item the identity $\Tr(r_V(b)y) = \Tr(b(VyV^*+\Tr(\sigma y)(1-VV^*)))$ for $b \in \M_{d'}$ and $y \in \M_d$ identifies the Heisenberg map, which is unital since $VV^*+(1-VV^*) = 1$ and completely positive as a sum of two completely positive maps.

\subsection{Finite experiments}
\label{subsec:experiments}

We follow Kuramochi \cite{Kur} with the terminology adapted to finite parameter sets.

\begin{defi}
\label{def:experiment}
Let $k \geq 1$ be an integer. An experiment with $k$ labels is a pair $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ formed by a von Neumann algebra $\cal{M}$ and a list of normal states $\omega_1,\ldots,\omega_k$ on $\cal{M}$. Its average state is $\omega_{\mathcal{E}} \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^k\omega_i$. A matrix experiment is an experiment on $\cal{M} = \M_n$, given by a list of densities $\rho_1,\ldots,\rho_k \in \M_n$. Let $\mathcal{F} = (\cal{N},(\nu_i)_{i=1}^k)$ be a second experiment with the same labels.
\begin{enumerate}
\item We say that $\mathcal{F}$ is obtained from $\mathcal{E}$ by a channel if there is a channel $\Phi \co \cal{M}_* \to \cal{N}_*$ with $\Phi(\omega_i) = \nu_i$ for $1 \leq i \leq k$. The experiments are CP equivalent if each of them is obtained from the other by a channel.
\item The experiments are isomorphic if there is a normal $*$-isomorphism $\pi \co \cal{N} \to \cal{M}$ with $\omega_i \circ \pi = \nu_i$ for $1 \leq i \leq k$.
\item The Le Cam deficiency of $\mathcal{E}$ with respect to $\mathcal{F}$ is $\mathfrak{d}(\mathcal{E},\mathcal{F}) \ov{\mathrm{def}}{=} \inf_\Phi\max_{1 \leq i \leq k}\|\Phi(\omega_i)-\nu_i\|$, the infimum running over all channels $\Phi \co \cal{M}_* \to \cal{N}_*$, and the Le Cam distance is $\Delta(\mathcal{E},\mathcal{F}) \ov{\mathrm{def}}{=} \max\{\mathfrak{d}(\mathcal{E},\mathcal{F}),\mathfrak{d}(\mathcal{F},\mathcal{E})\}$.
\end{enumerate}
\end{defi}

The relations of the first item correspond to the CP coarse-graining relation and to the CP equivalence of \cite[Definition 1 p.~062203-4]{Kur}, written in the predual. Composing channels and using contractivity gives the triangle inequality $\mathfrak{d}(\mathcal{E},\mathcal{G}) \leq \mathfrak{d}(\mathcal{E},\mathcal{F})+\mathfrak{d}(\mathcal{F},\mathcal{G})$. We use the full predual norm and allow nonfaithful states. Compare with the Le Cam distance of quantum experiments in Gu\c{t}\u{a} and Jen\v{c}ov\'a \cite[Definition~3.10]{GJ}.

\begin{lemma}
\label{lem:support}
Let $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ be an experiment and let $p$ be the support of $\omega_{\mathcal{E}}$. Then $p$ is the supremum of the supports $s(\omega_i)$, $1 \leq i \leq k$, and $\mathcal{E}$ is CP equivalent to the experiment $(p\cal{M}p,(\omega_i|_{p\cal{M}p})_{i=1}^k)$, whose average state is faithful.
\end{lemma}

\begin{proof}
Since $0 \leq \omega_i \leq k\omega_{\mathcal{E}}$, we have $\omega_i(1-p) = 0$, that is $s(\omega_i) \leq p$. Conversely, if $q$ is the supremum of the $s(\omega_i)$, then $\omega_{\mathcal{E}}(1-q) = 0$, hence $p \leq q$. The restriction of $\omega_{\mathcal{E}}$ to $p\cal{M}p$ is faithful by definition of the support. Indeed, let $x \in p\cal{M}p$ be positive with $\omega_{\mathcal{E}}(x) = 0$. For any $\epsi > 0$ the spectral projection $q_\epsi \ov{\mathrm{def}}{=} \one_{[\epsi,\infty)}(x)$ satisfies $q_\epsi \leq p$ and $\epsi\omega_{\mathcal{E}}(q_\epsi) \leq \omega_{\mathcal{E}}(x) = 0$, so that $\omega_{\mathcal{E}}(1-(p-q_\epsi)) = 0$. By minimality of $p$ we get $p \leq p-q_\epsi$, hence $q_\epsi = 0$. Since $\epsi$ is arbitrary, $x = 0$. Fix a normal state $\nu$ on $p\cal{M}p$. The map $x \mapsto pxp$ from $\cal{M}$ onto $p\cal{M}p$ and the map $y \mapsto y+\nu(y)(1-p)$ from $p\cal{M}p$ into $\cal{M}$ are normal ucp maps, the unit of $p\cal{M}p$ being $p$. The preadjoint of the first one sends $\omega_i|_{p\cal{M}p}$ to $x \mapsto \omega_i(pxp) = \omega_i(x)$. The preadjoint of the second one sends $\omega_i$ to $y \mapsto \omega_i(y)+\nu(y)\omega_i(1-p) = \omega_i(y)$, $y \in p\cal{M}p$. This is \cite[Lemma 2 p.~062203-4]{Kur}.
\end{proof}

\subsection{Conditional expectations and minimal sufficiency}
\label{subsec:minimal-prelim}

Let $\cal{N}$ be a von Neumann subalgebra of a von Neumann algebra $\cal{M}$, with the same unit. A conditional expectation $\E \co \cal{M} \to \cal{N}$ is a projection of norm one from $\cal{M}$ onto $\cal{N}$. By Tomiyama's theorem \cite[9.1 p.~99]{Str} (see also \cite[Theorem III.3.4 p.~131]{Tak1}), it is positive and $\cal{N}$-bimodular, that is $\E(axb) = a\E(x)b$ for $a,b \in \cal{N}$ and $x \in \cal{M}$, and by \cite[Proposition 9.3 p.~101]{Str} it is completely positive. Thus a normal conditional expectation is a normal ucp map.

Let $\varphi$ be a faithful normal state on $\cal{M}$ and let $(\L^2(\cal{M},\varphi),\Omega_\varphi)$ be its GNS construction, in which we regard $\cal{M}$ as acting. The vector $\Omega_\varphi$ is cyclic and separating. The closure $S_\varphi$ of the antilinear map $x\Omega_\varphi \mapsto x^*\Omega_\varphi$, $x \in \cal{M}$, has the polar decomposition $S_\varphi = J_\varphi\Delta_\varphi^{\frac{1}{2}}$, where $\Delta_\varphi$ is a positive nonsingular selfadjoint operator and $J_\varphi$ is an antiunitary involution with $J_\varphi\cal{M}J_\varphi = \cal{M}'$, and $\sigma_t^\varphi(x) \ov{\mathrm{def}}{=} \Delta_\varphi^{\i t}x\Delta_\varphi^{-\i t}$ defines a group of automorphisms of $\cal{M}$, the modular group, see \cite[Lemma VI.1.5 p.~4 and Theorem VI.1.19 p.~13]{Tak2} for the left Hilbert algebra $\cal{M}\Omega_\varphi$ with the product $(x\Omega_\varphi)(y\Omega_\varphi) \ov{\mathrm{def}}{=} xy\Omega_\varphi$ and the involution $x\Omega_\varphi \mapsto x^*\Omega_\varphi$. The following lemma is contained in Takesaki's theorem \cite[p.~309 and Section 5 pp.~316--318]{Tak72}, see also \cite[Theorem IX.4.2 pp.~211--212]{Tak2}. We give the short argument in the form used below.

\begin{lemma}
\label{lem:gns-projection}
Let $\varphi$ be a faithful normal state on a von Neumann algebra $\cal{M}$ and let $\E \co \cal{M} \to \cal{N}$ be a normal conditional expectation onto a von Neumann subalgebra with $\varphi \circ \E = \varphi$. Let $Q$ be the orthogonal projection of $\L^2(\cal{M},\varphi)$ onto the closure of $\cal{N}\Omega_\varphi$. Then:
\begin{enumerate}
\item $Qx\Omega_\varphi = \E(x)\Omega_\varphi$ for any $x \in \cal{M}$;
\item $Q$ commutes with $J_\varphi$ and with $\Delta_\varphi^{\i t}$ for any $t \in \R$, hence with every bounded Borel function of $\log\Delta_\varphi$;
\item $\sigma_t^\varphi(\cal{N}) = \cal{N}$ for any $t \in \R$;
\item if $x \in \cal{M}$ and $x\Omega_\varphi$ belongs to the range of $Q$, then $x \in \cal{N}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\Omega,S,J,\Delta$ instead of $\Omega_\varphi,S_\varphi,J_\varphi,\Delta_\varphi$.

1. For $x \in \cal{M}$ and $n \in \cal{N}$, the bimodularity of $\E$ gives
\[
\la x\Omega-\E(x)\Omega,n\Omega\ra = \varphi(n^*x)-\varphi(n^*\E(x)) = \varphi(n^*x)-\varphi(\E(n^*x)) = 0 .
\]
Hence $x\Omega-\E(x)\Omega$ is orthogonal to $\cal{N}\Omega$, while $\E(x)\Omega \in \cal{N}\Omega$. This proves the first assertion.

4. If $Qx\Omega = x\Omega$, then $\E(x)\Omega = x\Omega$ by the first part, and $\E(x) = x$ since $\Omega$ is separating. Hence $x \in \cal{N}$.

2. For $x \in \cal{M}$ the vector $Qx\Omega = \E(x)\Omega$ belongs to $\cal{M}\Omega$, which is contained in the domain of $S$, and
\[
SQx\Omega = \E(x)^*\Omega = \E(x^*)\Omega = Qx^*\Omega = QSx\Omega ,
\]
since $\E$ is positive, hence selfadjoint. Let $\xi$ belong to the domain of $S$. By definition of the closure there are $x_l \in \cal{M}$ with $x_l\Omega \to \xi$ and $x_l^*\Omega \to S\xi$. Then $Qx_l\Omega \to Q\xi$ and $SQx_l\Omega = Qx_l^*\Omega \to QS\xi$. Since $S$ is closed, $Q\xi$ belongs to the domain of $S$ and $SQ\xi = QS\xi$. Put $u \ov{\mathrm{def}}{=} 1-2Q$, a selfadjoint unitary. Since $Q$ maps the domain of $S$ into itself, so does $u$, and $u^2 = 1$ gives $u\dom S = \dom S$. For $\xi \in \dom S$, using $SQ\xi = QS\xi$ and $Q^2 = Q$, we obtain
\[
uSu\xi = S\xi-2QS\xi-2SQ\xi+4QSQ\xi = S\xi-2QS\xi-2QS\xi+4QS\xi = S\xi .
\]
Hence $S = uSu$ as closed antilinear operators. Taking adjoints, $S^* = uS^*u$, so that $\Delta = S^*S = uS^*uuSu = u\Delta u$. Consequently $u$ commutes with $\Delta$, hence with every bounded Borel function of $\Delta$, in particular with $\Delta^{\i t}$ and with the spectral projections of $\log\Delta$. Moreover $u\Delta^{\frac{1}{2}}u = \Delta^{\frac{1}{2}}$, and $S = uSu = (uJu)(u\Delta^{\frac{1}{2}}u) = (uJu)\Delta^{\frac{1}{2}}$, where $uJu$ is antiunitary. The uniqueness of the polar decomposition of the closed antilinear operator $S$ gives $uJu = J$. Since $Q = \tfrac{1}{2}(1-u)$, this proves the second assertion.

3. Let $n \in \cal{N}$ and $t \in \R$. Since $\Delta^{-\i t}\Omega = \Omega$, the second part gives $\sigma_t^\varphi(n)\Omega = \Delta^{\i t}n\Omega = \Delta^{\i t}Qn\Omega = Q\Delta^{\i t}n\Omega$. By the fourth part, $\sigma_t^\varphi(n) \in \cal{N}$. Applying this to $-t$ gives the equality $\sigma_t^\varphi(\cal{N}) = \cal{N}$.
\end{proof}

Recall that a unital $2$-positive map $T$ between unital C$^*$-algebras satisfies the Schwarz inequality $T(z^*z) \geq T(z)^*T(z)$. Indeed the matrix $\left[\begin{smallmatrix}1&z\\z^*&z^*z\end{smallmatrix}\right]$ is the product $R^*R$ for the row $R = (1,z)$, hence positive, so that its image $\left[\begin{smallmatrix}1&T(z)\\T(z)^*&T(z^*z)\end{smallmatrix}\right]$ is positive, and conjugating by $\left[\begin{smallmatrix}1&-T(z)\\0&1\end{smallmatrix}\right]$ gives $T(z^*z)-T(z)^*T(z) \geq 0$.

\begin{lemma}
\label{lem:multiplicative}
Let $T \co \cal{A} \to \cal{B}$ be a ucp map between unital C$^*$-algebras, $\cal{B}$ acting on a Hilbert space $H$, and let $x \in \cal{A}$ satisfy $T(x^*x) = T(x)^*T(x)$. Then $T(yx) = T(y)T(x)$ for any $y \in \cal{A}$.
\end{lemma}

\begin{proof}
For $a,b \in \cal{A}$ put $[a,b] \ov{\mathrm{def}}{=} T(a^*b)-T(a)^*T(b)$. This is sesquilinear in $(a,b)$, and $[a,a] \geq 0$ by the Schwarz inequality. For a vector $\xi \in H$, the form $(a,b) \mapsto \la[a,b]\xi,\xi\ra$ is therefore a positive semidefinite sesquilinear form, and the Cauchy--Schwarz inequality gives $|\la[a,x]\xi,\xi\ra|^2 \leq \la[a,a]\xi,\xi\ra\la[x,x]\xi,\xi\ra = 0$. An operator $Z$ on a complex Hilbert space with $\la Z\xi,\xi\ra = 0$ for any $\xi$ vanishes, by polarization. Hence $T(a^*x) = T(a)^*T(x)$ for any $a \in \cal{A}$. Taking $a \ov{\mathrm{def}}{=} y^*$ and using $T(y^*)^* = T(y)$, we obtain the claim.
\end{proof}

The following lemma is a special case of the mean ergodic theorem quoted in \cite[Lemma 1 p.~062203-4]{Kur}. We give the direct argument for a single map.

\begin{lemma}
\label{lem:ergodic}
Let $(\omega_i)_{i=1}^k$ be normal states on a von Neumann algebra $\cal{M}$ whose average $\omega \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^k\omega_i$ is faithful, and let $T \co \cal{M} \to \cal{M}$ be a normal ucp map with $\omega_i \circ T = \omega_i$ for $1 \leq i \leq k$. Then the fixed point set $\cal{F} \ov{\mathrm{def}}{=} \{x \in \cal{M} : T(x) = x\}$ is a von Neumann subalgebra of $\cal{M}$, and there is a normal conditional expectation $\E \co \cal{M} \to \cal{F}$ with $\E T = T\E = \E$ and $\omega_i \circ \E = \omega_i$ for $1 \leq i \leq k$.
\end{lemma}

\begin{proof}
\emph{Step 1: the fixed points.} The set $\cal{F}$ is an ultraweakly closed subspace containing $1$, since $T$ is normal and unital, and it is stable under the adjoint since $T$ is positive. Let $x \in \cal{F}$. The Schwarz inequality gives $T(x^*x)-x^*x = T(x^*x)-T(x)^*T(x) \geq 0$, and $\omega(T(x^*x)-x^*x) = 0$ by invariance of $\omega$. Since $\omega$ is faithful, $T(x^*x) = T(x)^*T(x)$. Lemma~\ref{lem:multiplicative} gives $T(yx) = T(y)x$ for any $y \in \cal{M}$. If also $y \in \cal{F}$, then $T(yx) = yx$. Hence $\cal{F}$ is a von Neumann subalgebra.

\emph{Step 2: an ergodic average.} For $r \geq 1$ put $S_r \ov{\mathrm{def}}{=} \tfrac{1}{r}\sum_{l=0}^{r-1}T^l$, a normal ucp map preserving each $\omega_i$. For each $x \in \cal{M}$ the elements $S_r(x)$ belong to the ball of radius $\|x\|$ of $\cal{M}$, which is ultraweakly compact. By Tychonoff's theorem the product of these balls over $x \in \cal{M}$ is compact, hence the sequence $(S_r)_{r \geq 1}$ has a subnet $(S_{r_\alpha})_\alpha$ with $r_\alpha \to \infty$ which converges pointwise ultraweakly to a map $\E \co \cal{M} \to \cal{M}$. The map $\E$ is linear and unital, and it is completely positive since the positive cone of each $\M_h(\cal{M})$ is ultraweakly closed and the convergence holds entrywise. Each $\omega_i$ is normal, hence $\omega_i(\E(x)) = \lim_\alpha\omega_i(S_{r_\alpha}(x)) = \omega_i(x)$.

\emph{Step 3: normality.} Let $(x_\beta)_\beta$ be a bounded increasing net of positive elements of $\cal{M}$ with supremum $x$. The net $(\E(x_\beta))_\beta$ is increasing and bounded above by $\E(x)$, hence converges strongly to its supremum $y \leq \E(x)$. Since $\omega$ is normal and preserved by $\E$,
\[
\omega(\E(x)-y) = \omega(x)-\sup_\beta\omega(\E(x_\beta)) = \omega(x)-\sup_\beta\omega(x_\beta) = 0 .
\]
Since $\omega$ is faithful, $y = \E(x)$. Thus $\E$ preserves the suprema of bounded increasing nets of positive elements. If $\psi$ is a normal positive functional on $\cal{M}$, the positive functional $\psi \circ \E$ also preserves these suprema, hence it is normal \cite[Corollary III.3.11 p.~136]{Tak1}. Since $\cal{M}_*$ is the linear span of its positive elements, $\psi \circ \E$ belongs to $\cal{M}_*$ for any $\psi \in \cal{M}_*$, that is, $\E$ is continuous for the ultraweak topologies. Hence $\E$ is normal.

\emph{Step 4: the range.} For $x \in \cal{M}$ we have $S_rT(x)-S_r(x) = \tfrac{1}{r}(T^r(x)-x)$, of norm at most $\tfrac{2\|x\|}{r}$. Taking limits along the subnet, $\E(T(x)) = \E(x)$. Since $T$ is normal, $T(\E(x)) = \lim_\alpha TS_{r_\alpha}(x) = \lim_\alpha S_{r_\alpha}(T(x)) = \E(T(x)) = \E(x)$. Thus $\E$ takes its values in $\cal{F}$, and $\E(x) = x$ for $x \in \cal{F}$ since then $S_r(x) = x$ for any $r$. Hence $\E$ is a normal ucp projection onto $\cal{F}$. It has norm one, so it is a conditional expectation.
\end{proof}

\begin{defi}
\label{def:minimal}
An experiment $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ is minimal sufficient if every normal ucp map $T \co \cal{M} \to \cal{M}$ with $\omega_i \circ T = \omega_i$ for $1 \leq i \leq k$ is the identity map.
\end{defi}

This is the CP minimal sufficiency of \cite[Definition 2 p.~062203-4]{Kur}, which coincides with Schwarz minimal sufficiency by \cite[Theorem 2 p.~062203-6]{Kur}.

\begin{fact}
\label{fact:kuramochi}
Let $\mathcal{E}$ be an experiment with $k$ labels.
\begin{enumerate}
\item \cite[Theorem 1 p.~062203-5]{Kur} There is a minimal sufficient experiment which is CP equivalent to $\mathcal{E}$. Two minimal sufficient experiments which are CP equivalent are isomorphic.
\item \cite[Theorem 2 p.~062203-6]{Kur} The states of a minimal sufficient experiment form a faithful family. Equivalently, its average state is faithful.
\end{enumerate}
\end{fact}

The equivalence in the second item follows from Lemma~\ref{lem:support}. The faithfulness can also be checked directly. Let $p$ be the support of the average state $\omega$ of a minimal sufficient experiment $(\cal{M},(\omega_i)_{i=1}^k)$. By Lemma~\ref{lem:support}, the normal ucp map $x \mapsto pxp+\omega(x)(1-p)$ on $\cal{M}$ preserves each $\omega_i$, since $\omega_i(pxp) = \omega_i(x)$ and $\omega_i(1-p) = 0$. Hence it is the identity map. Since it sends $1-p$ to $0$, we obtain $p = 1$. The algebra of a minimal sufficient experiment CP equivalent to $\mathcal{E}$ is called the minimal sufficient algebra of $\mathcal{E}$. It is defined up to normal $*$-isomorphism. In particular every property of von Neumann algebras invariant under $*$-isomorphisms, such as injectivity (Subsection~\ref{subsec:injective-prelim}) or separability of the predual, is a property of $\mathcal{E}$.

\begin{prop}
\label{prop:minimal-criterion}
Let $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ be an experiment whose average state is faithful. Then $\mathcal{E}$ is minimal sufficient if and only if the only von Neumann subalgebra $\cal{N} \subset \cal{M}$ admitting a normal conditional expectation $\E \co \cal{M} \to \cal{N}$ with $\omega_i \circ \E = \omega_i$ for $1 \leq i \leq k$ is $\cal{N} = \cal{M}$.
\end{prop}

\begin{proof}
A normal conditional expectation is a normal ucp map, and it is the identity map if and only if its range is $\cal{M}$. This gives the direct implication. Conversely, let $T$ be a normal ucp map preserving each $\omega_i$. Lemma~\ref{lem:ergodic} gives a normal conditional expectation onto the fixed point algebra of $T$ which preserves each $\omega_i$. By assumption this algebra is $\cal{M}$, that is $T = \Id_{\cal{M}}$.
\end{proof}

This is the equivalence (ii) $\Leftrightarrow$ (v) of \cite[Theorem 2 p.~062203-6]{Kur} for finite families.

\subsection{Injectivity}
\label{subsec:injective-prelim}

A von Neumann algebra $\cal{M}$ acting on a Hilbert space $H$ is injective if there is a projection of norm one from $\B(H)$ onto $\cal{M}$. We use the characterization of injectivity by the following condition, recalled by Haagerup \cite[Section 1, (S3), pp.~163--164]{Haa85}:

\medskip
\noindent (S3) There exist a directed set $\Lambda$, positive integers $(d_\alpha)_{\alpha \in \Lambda}$ and normal ucp maps $B_\alpha \co \cal{M} \to \M_{d_\alpha}$ and $A_\alpha \co \M_{d_\alpha} \to \cal{M}$ such that $A_\alpha B_\alpha(x) \to x$ ultraweakly for any $x \in \cal{M}$.
\medskip

Injectivity implies (S3): this is Wassermann's theorem \cite[Theorem 6 p.~45]{Was77}, which gives semidiscreteness, combined with the factorization of Choi and Effros \cite[pp.~75--76]{CE78}, in the normal unital form of \cite[Section 1 pp.~163--164]{Haa85}. Conversely, (S3) implies semidiscreteness in the sense of Effros and Lance, that is the approximation of the identity map by normal ucp maps of finite rank in the point-ultraweak topology, and semidiscreteness implies injectivity by \cite[Corollary 5.10 p.~27]{EL77}. Neither factoriality nor separability is required in these results. Since (S3) only involves the von Neumann algebra $\cal{M}$, injectivity does not depend on the faithful normal representation, and it is invariant under $*$-isomorphisms. We also recall that Takesaki \cite[Theorem XV.3.1, pp.~173--174]{Tak3} formulates the factorization with normal completely positive contractions through matrix algebras and pointwise $\sigma$-strong$^*$ convergence. This form also gives (S3). Indeed, let $R_\alpha \co \cal{M} \to \M_{d_\alpha}$ and $Q_\alpha \co \M_{d_\alpha} \to \cal{M}$ be normal completely positive contractions such that $Q_\alpha R_\alpha(x) \to x$ ultraweakly for any $x \in \cal{M}$. Fix a normal state $\phi$ on $\cal{M}$ and a state $\phi_\alpha$ on $\M_{d_\alpha}$ for each $\alpha$, and put
\[
B_\alpha(x) \ov{\mathrm{def}}{=} R_\alpha(x)+\phi(x)(1-R_\alpha(1)) ,\qquad
A_\alpha(y) \ov{\mathrm{def}}{=} Q_\alpha(y)+\phi_\alpha(y)(1-Q_\alpha(1)) .
\]
These maps are normal and ucp. Since $0 \leq Q_\alpha(1-R_\alpha(1)) \leq 1-Q_\alpha R_\alpha(1)$ and $0 \leq 1-Q_\alpha(1) \leq 1-Q_\alpha R_\alpha(1)$, we have for any $x \in \cal{M}$ and any normal state $\psi$ on $\cal{M}$
\[
\begin{aligned}
\big|\psi\big(A_\alpha B_\alpha(x)-Q_\alpha R_\alpha(x)\big)\big|
&= \big|\phi(x)\psi(Q_\alpha(1-R_\alpha(1)))+\phi_\alpha(B_\alpha(x))\psi(1-Q_\alpha(1))\big|\\
&\leq 2\|x\|\big(1-\psi(Q_\alpha R_\alpha(1))\big) ,
\end{aligned}
\]
and the right-hand side converges to zero. Hence $A_\alpha B_\alpha(x) \to x$ ultraweakly. Another unital correction is given in the fourth part of Remark~\ref{inj:rem:comments}.

\begin{lemma}
\label{lem:convex-code}
Let $\cal{M}$ be a von Neumann algebra satisfying (S3), let $k \geq 1$ be an integer, let $\psi_1,\ldots,\psi_k \in \cal{M}_*$ and let $\eta > 0$. The functionals $\psi_i$ are not assumed to be positive, and $k$ is not related here to the number of labels of an experiment. There exist an integer $d \geq 1$ and normal ucp maps $B \co \cal{M} \to \M_d$ and $A \co \M_d \to \cal{M}$ such that $\|\psi_i \circ AB-\psi_i\| < \eta$ for $1 \leq i \leq k$.
\end{lemma}

\begin{proof}
Consider the Banach space $X \ov{\mathrm{def}}{=} (\cal{M}_*)^k$ with the norm $\|(\chi_i)_i\| \ov{\mathrm{def}}{=} \max_i\|\chi_i\|$. Its dual space is $\cal{M}^k$, the pairing being $\sum_{i=1}^k\chi_i(y_i)$. Take a net as in (S3). For any $(y_i)_i \in \cal{M}^k$ we have $\sum_i\psi_i(A_\alpha B_\alpha(y_i)) \to \sum_i\psi_i(y_i)$, since each $\psi_i$ is normal. Hence the elements $(\psi_i \circ A_\alpha B_\alpha)_i$ of $X$ converge weakly to $(\psi_i)_i$. By the Hahn--Banach separation theorem, the weak closure of a convex set coincides with its norm closure. Hence $(\psi_i)_i$ belongs to the norm closure of the convex hull of these elements, and there are indices $\alpha_1,\ldots,\alpha_L$ and weights $t_1,\ldots,t_L \geq 0$ with $\sum_{l=1}^L t_l = 1$ such that
\[
\bigg\|\sum_{l=1}^L t_l\psi_i \circ A_{\alpha_l}B_{\alpha_l}-\psi_i\bigg\| < \eta ,\quad 1 \leq i \leq k .
\]
Put $d \ov{\mathrm{def}}{=} \sum_{l=1}^L d_{\alpha_l}$. Let $B(x) \in \M_d$ be the block diagonal matrix with diagonal blocks $B_{\alpha_1}(x),\ldots,B_{\alpha_L}(x)$, and let $A(z) \ov{\mathrm{def}}{=} \sum_{l=1}^L t_lA_{\alpha_l}(z_{ll})$, where $z_{ll} \in \M_{d_{\alpha_l}}$ is the $l$th diagonal block of $z \in \M_d$. The map $B$ is normal and ucp, as a direct sum of such maps followed by the block diagonal inclusion. The map $A$ is normal and ucp, as a convex combination of the compositions of the ucp compressions $z \mapsto z_{ll}$ with the maps $A_{\alpha_l}$. Both maps are exactly unital, since $B(1)$ is the block diagonal matrix with blocks $B_{\alpha_l}(1) = I_{d_{\alpha_l}}$ and $A(I_d) = \sum_{l=1}^L t_lA_{\alpha_l}(I_{d_{\alpha_l}}) = \sum_{l=1}^L t_l1 = 1$. Moreover $AB = \sum_{l=1}^L t_lA_{\alpha_l}B_{\alpha_l}$.
\end{proof}

\begin{lemma}
\label{lem:corner-injective}
Let $\cal{M}$ and $\cal{N}$ be von Neumann algebras, let $p \in \cal{M}$ be a nonzero projection and let $k \geq 1$ be an integer. If $\cal{M}$ is injective, then $p\cal{M}p$ is injective. The algebra $\M_k \ot \cal{N}$ is injective if and only if $\cal{N}$ is injective.
\end{lemma}

\begin{proof}
Let $\cal{M}$ act on $H$, let $P \co \B(H) \to \cal{M}$ be a projection of norm one and regard $p\cal{M}p$ as acting on $pH$. For $y \in \B(pH)$, extended by zero on $(1-p)H$, put $P_p(y) \ov{\mathrm{def}}{=} pP(y)p \in p\cal{M}p$. Then $\|P_p\| \leq 1$ and $P_p(y) = pyp = y$ for $y \in p\cal{M}p$. This proves the first assertion. Let $\cal{N}$ act on $H$, so that $\M_k \ot \cal{N}$ acts on $\Cbb^k \ot H$. If $\M_k \ot \cal{N}$ is injective, then its corner by $e_{11} \ot 1$, acting on $\Cbb e_1 \ot H$, is injective, and it is spatially isomorphic to $\cal{N}$ by $x \mapsto e_{11} \ot x$. Conversely, if $P \co \B(H) \to \cal{N}$ is a projection of norm one, then $P$ is completely positive and unital by Tomiyama's theorem, hence completely contractive, and $\Id_{\M_k} \ot P$ is a projection of norm one from $\M_k(\B(H)) = \B(\Cbb^k \ot H)$ onto $\M_k \ot \cal{N}$.
\end{proof}

\subsection{Operator spaces and the operator Hilbert plane}
\label{subsec:oh-prelim}

We refer to \cite{ER} and \cite{Pis} for operator spaces. The predual $\cal{M}_*$ of a von Neumann algebra carries the operator space structure induced by the inclusion $\cal{M}_* \subset \cal{M}^*$: for $[\psi_{ab}]_{a,b=1}^s \in \M_s(\cal{M}_*)$ the norm is the completely bounded norm of the map $\cal{M} \to \M_s$, $z \mapsto [\psi_{ab}(z)]$, see \cite[(3.2.2) p.~41]{ER}. By Smith's lemma \cite[Proposition 2.2.2 p.~24]{ER}, the completely bounded norm of a map $L \co \cal{M} \to \M_s$ equals the norm of its amplification $\Id_{\M_s} \ot L \co \M_s(\cal{M}) \to \M_s(\M_s)$. If $T \co \cal{N} \to \cal{M}$ is a normal ucp map, then the preadjoint $T_*$ is a complete contraction, since the map associated with $[\psi_{ab} \circ T]$ is the composition of the map associated with $[\psi_{ab}]$ with the complete contraction $T$. In particular every channel is a complete contraction. A complete contraction which admits a completely contractive left inverse is a complete isometry. For $\cal{M} = \M_n$ we use the trace pairing, so that $\M_s((\M_n)_*)$ is a space of $s \times s$ matrices of $n \times n$ matrices.

Let $(e_1,e_2)$ be the canonical basis of the operator Hilbert plane $\OH_2$ of Pisier \cite{Pis}. For $x = (x_1,x_2) \in \M_s(\OH_2)$, that is $x = x_1 \ot e_1+x_2 \ot e_2$ with $x_1,x_2 \in \M_s$, we have $\|x\|_{\M_s(\OH_2)} = \|x_1 \ot \ovl{x_1}+x_2 \ot \ovl{x_2}\|^{\frac{1}{2}}$ \cite[Theorem 1.1(iii) p.~12]{Pis}, where $\ovl{x_i}$ is the matrix with the conjugate entries. In particular $\|x_i\| \leq \|x\|_{\M_s(\OH_2)}$ for $i = 1,2$, since $\|x_i\| = \|x_i \ot \ovl{x_i}\|^{\frac{1}{2}}$ and since the number $\|x_1 \ot \ovl{x_1}+x_2 \ot \ovl{x_2}\|^{\frac{1}{2}}$ is monotone in the family $(x_1,x_2)$ and invariant under permutations \cite[Remark (ii) p.~13]{Pis}, see also \cite[(3.3) and (3.6)]{ArhA}. For a pair $\bd = (b_1,b_2)$ of $n \times n$ matrices and an integer $s \geq 1$, we put
\begin{equation}
\label{eq:eps-s}
\epsi_s(\bd) \ov{\mathrm{def}}{=} \sup\bigg\{\Big|\Big\|\sum_{i=1}^2x_i \ot b_i\Big\|_{\M_s((\M_n)_*)}-1\Big| : x \in \M_s(\OH_2),\ \|x\|_{\M_s(\OH_2)} = 1\bigg\} .
\end{equation}
A sequence $(\bd^{(j)})_{j \geq 1}$ of pairs of $n_j \times n_j$ matrices satisfies condition (G) of \cite[(1.2)]{ArhA} if $\lim_{j \to \infty}\epsi_s(\bd^{(j)}) = 0$ for any integer $s \geq 1$. In words, the linear maps $\OH_2 \to (\M_{n_j})_*$, $e_i \mapsto b_i^{(j)}$, preserve the matrix norms asymptotically at each fixed level. For $s = 1$ and $x = (1,0)$, condition (G) gives $\lim_j\|b_1^{(j)}\|_1 = 1$, and similarly $\lim_j\|b_2^{(j)}\|_1 = 1$.

Let $m \geq 1$ be an integer. A pair $\ad = (a_1,a_2)$ of $N \times N$ matrices is block diagonal with block sizes at most $m$ if there is a partition $\{1,\ldots,N\} = J_1 \sqcup \cdots \sqcup J_p$ with $|J_l| \leq m$ such that $a_1$ and $a_2$ map $\ell^2_{J_l}$ into itself for $1 \leq l \leq p$. For a pair $\bd$ of $n \times n$ matrices we put, as in \cite[(1.3)]{ArhA},
\begin{equation}
\label{eq:beta-D}
\beta_m(\bd) \ov{\mathrm{def}}{=} \inf_{h,U,\ad}\sum_{i=1}^2\big\|U(b_i \ot h)U^*-a_i\big\|_1 ,
\end{equation}
where $h \in \M_r$ is any density, $r \geq 1$, $U \in \M_n \ot \M_r = \M_{nr}$ is a unitary and $\ad$ is any pair of $nr \times nr$ matrices which is block diagonal with block sizes at most $m$. Here $\Cbb^n \ot \Cbb^r$ is identified with $\Cbb^{nr}$ by the lexicographic order of the product basis.

\subsection{Results from the companion papers}
\label{subsec:imported}

We use the following results of \cite{ArhA} and \cite{ArhC}. Their proofs do not use the present paper.

For $1 \leq m < \infty$, let $\cal{P}_m$ be the free Araki--Woods factor, in the sense of Shlyakhtenko \cite[Section 2]{Shl97}, of the orthogonal representation of $\R$ by translations on $\L^2(\R,\R^m)$, in the Fourier realization of \cite[Section~5]{ArhA}. We recall the facts needed in Section~\ref{sec:binary}.

\begin{fact}
\label{fact:fourier}
\cite[Subsection~2.4 and Lemma~5.1]{ArhA} Let $E_m$ be the complex Hilbert space with orthonormal basis $(\delta_j)_{j=1}^m$, put $H \ov{\mathrm{def}}{=} \L^2(\R,E_m)$ and
\[
K_m \ov{\mathrm{def}}{=} \big\{\xi \in H : \xi(u) = \e^{-\frac{u}{2}}\ovl{\xi(-u)} \text{ for almost every } u \in \R\big\} ,
\]
the conjugation of $E_m$ being taken in the basis $(\delta_j)$. Then $\cal{P}_m$ is the von Neumann algebra on the full Fock space $\F(H)$ generated by the fields $S(\xi) \ov{\mathrm{def}}{=} \ell(\xi)+\ell(\xi)^*$, $\xi \in K_m$. The vacuum vector $\Omega$ is cyclic and separating, and $S(\xi)\Omega = \xi$. Let $\varphi_m$ be the vacuum state, a faithful normal state. On the one-particle space $H$, the operator $\log\Delta_{\varphi_m}$ is the multiplication by the variable $u$, and $(J_{\varphi_m} f)(u) = \ovl{f(-u)}$. For any bounded Borel function $g \co \R \to \Cbb$ we have $J_{\varphi_m} g(\log\Delta_{\varphi_m})J_{\varphi_m} = \ovl{g}(-\log\Delta_{\varphi_m})$. Since the translations have no common nonzero eigenvector in $\L^2(\R,E_m)$, the algebra $\cal{P}_m$ is a factor of type $\mathrm{III}_1$ \cite[Theorem 6.10 p.~366]{Shl97}. Its predual is separable.
\end{fact}

\begin{fact}
\label{fact:explicit}
\cite[Theorem~5.2]{ArhA} For $1 \leq j \leq m$ put $g_j(u) \ov{\mathrm{def}}{=} \sqrt{\tfrac{3}{2}}\one_{(-\infty,0)}(u)\e^{\frac{u}{4}}\delta_j$, a vector of $H$ of norm $\sqrt{3}$, and $\rho_j(a) \ov{\mathrm{def}}{=} \la a\Omega,g_j\ra+\la ag_j,\Omega\ra$ for $a \in \cal{P}_m$. With the constant $c_* > 0$ of \cite[(4.1)]{ArhA}, the linear map $e_j \mapsto \tfrac{2}{c_*}\rho_j$, $1 \leq j \leq m$, is a complete isometry from $\OH_m$ into $(\cal{P}_m)_*$.
\end{fact}

\begin{fact}
\label{fact:main}
\cite[Theorems~1.3 and 1.4]{ArhA} If $\cal{M}$ is an injective or a semifinite von Neumann algebra, there is no linear complete isometry from $\OH_2$ into $\cal{M}_*$.
\end{fact}

\begin{fact}
\label{fact:G-exists}
\cite[Corollary~8.4]{ArhA} There exist sequences of pairs of square matrices satisfying condition (G).
\end{fact}

\begin{fact}
\label{fact:uniform}
\cite[Theorem~1.6]{ArhA} There is an absolute constant $\delta_* > 0$ such that, for any sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G) and any integer $m \geq 1$, we have $\liminf_{j \to \infty}\beta_m(\bd^{(j)}) \geq \delta_*$.
\end{fact}

For a pair $\bd = (b_1,b_2)$ of $n \times n$ matrices and an integer $m \geq 1$, we put
\begin{equation}
\label{eq:varrho}
\varrho_m(\bd) \ov{\mathrm{def}}{=} \inf_{\Gamma,\Psi}\sum_{i=1}^2\|\Psi\Gamma(b_i)-b_i\|_1 ,
\end{equation}
the infimum running over all integers $N \geq 1$, $1 \leq d_1,\ldots,d_N \leq m$ and all channels $\Gamma \co (\M_n)_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to (\M_n)_*$, where $\cal{B} \ov{\mathrm{def}}{=} \bigoplus_{\ell=1}^N\M_{d_\ell}$. The number $N$ of blocks, which records a classical outcome, is not bounded. In \cite{ArhA} this quantity is denoted $\varrho^{\mathrm{hyb}}_m(\bd)$ \cite[(14.3)]{ArhA}, and $\varrho_m$ denotes there the same infimum with a single block $\M_m$ \cite[(14.2)]{ArhA}. In the present paper only the quantity \eqref{eq:varrho} occurs.

\begin{fact}
\label{fact:qrate}
\cite[Theorem~14.5]{ArhA} There is a constant $\epsi_0 > 0$ such that, for any sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G) and any integer $m \geq 1$, we have $\liminf_{j \to \infty}\varrho_m(\bd^{(j)}) \geq \epsi_0$.
\end{fact}

The constant $\epsi_0$ is not explicit. We turn to the catalytic unitary distance of \cite{ArhC}. For two $k$-tuples $X = (X_1,\ldots,X_k)$ and $Y = (Y_1,\ldots,Y_k)$ of densities of sizes $n$ and $n'$, extended by zero to the size $n_0 \ov{\mathrm{def}}{=} \max(n,n')$, the number $d_{\mathrm{u}}(X,Y)$ is the infimum of $\max_{1 \leq i \leq k}\|U(X_i \ot h)U^*-Y_i \ot h\|_1$ over all integers $a \geq 1$, all densities $h \in \M_a$ and all unitaries $U \in \M_{n_0} \ot \M_a$ \cite[Definition~2.4]{ArhC}. For a $k$-tuple $X$ of densities of size $n$ and a channel $\Phi \co (\M_n)_* \to (\M_{n'})_*$, put $\Phi(X) \ov{\mathrm{def}}{=} (\Phi(X_1),\ldots,\Phi(X_k))$ and let $r(X,\Phi)$ be the infimum of $\max_i\|\Psi(\Phi(X_i))-X_i\|_1$ over the channels $\Psi \co (\M_{n'})_* \to (\M_n)_*$.

\begin{fact}
\label{fact:stability}
\cite[Definition~2.9 and Theorem~6.5]{ArhC} For $k \geq 1$ and $t \geq 0$, let $\varpi_k(t)$ be the supremum of $d_{\mathrm{u}}(X,\Phi(X))$ over all integers $n,n' \geq 1$, all $k$-tuples $X$ of densities of size $n$ and all channels $\Phi \co (\M_n)_* \to (\M_{n'})_*$ with $r(X,\Phi) \leq t$. The function $\varpi_k$ is nondecreasing with values in $[0,2]$. There is an absolute constant $C > 0$ such that $\varpi_k(t) \leq \tfrac{C(1+\log k)}{1+\log(1/t)}$ for $0 < t \leq \tfrac{1}{2}$ and $k \geq 2$. In particular $\lim_{t \to 0^+}\varpi_k(t) = 0$.
\end{fact}

The monotonicity holds since the set over which the supremum is taken increases with $t$. For $k = 1$ we have $\varpi_1 = 0$ \cite[after Definition~2.9]{ArhC}.


\section{Compression with classical and quantum memory}
\label{sec:compression}

In this section we define the compression errors of a finite experiment and prove the two structural facts on which the rest of the paper relies: a classical register of arbitrary size can be absorbed into a quantum memory of controlled dimension (Lemma~\ref{lem:qmerge}), and for sequences of matrix experiments the errors at a fixed memory size pass to the limit along an ultrafilter (Proposition~\ref{prop:qfixed} and Corollary~\ref{cor:qhybrid}).

\subsection{Operational definitions}
\label{subsec:definitions}

A memory algebra is a von Neumann algebra of the form $\cal{B} = \bigoplus_{\ell=1}^N\M_{d_\ell}$ with integers $N \geq 1$ and $d_1,\ldots,d_N \geq 1$. The index $\ell$ is a classical record and the summand $\M_{d_\ell}$ is the quantum register used when the record takes the value $\ell$.

\begin{defi}
\label{def:errors}
Let $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ be an experiment and let $\cal{B}$ be a memory algebra. A code through $\cal{B}$ is a pair $(\Gamma,\Psi)$ of channels $\Gamma \co \cal{M}_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to \cal{M}_*$, called the encoder and the decoder. Its error on $\mathcal{E}$ is $\max_{1 \leq i \leq k}\|\Psi\Gamma(\omega_i)-\omega_i\|$, and we put
\[
e(\mathcal{E},\cal{B}) \ov{\mathrm{def}}{=} \inf_{\Gamma,\Psi}\max_{1 \leq i \leq k}\|\Psi\Gamma(\omega_i)-\omega_i\| ,
\]
the infimum running over all codes through $\cal{B}$. For integers $d,m \geq 1$ we put
\begin{equation}
\label{eq:qerrors}
f_d(\mathcal{E}) \ov{\mathrm{def}}{=} e(\mathcal{E},\M_d) ,
\quad
e_m(\mathcal{E}) \ov{\mathrm{def}}{=} \inf\bigg\{e\Big(\mathcal{E},\bigoplus_{\ell=1}^N\M_{d_\ell}\Big) : N \geq 1,\ 1 \leq d_1,\ldots,d_N \leq m\bigg\} .
\end{equation}
\end{defi}

In $f_d$ the whole memory is a quantum register of Hilbert space dimension $d$. In $e_m$ the classical record may take arbitrarily many values at no cost, and only the largest register dimension $m$ is charged. The same encoder and the same decoder are used for all labels: neither side information about the label nor an additional shared state is allowed. The quantity $e_1(\mathcal{E})$ concerns purely classical memories, that is measure-and-prepare procedures. Here $\|\cdot\|$ is the full norm of the predual, that is the trace norm for matrix algebras, without the factor $\tfrac{1}{2}$ which is often included in the trace distance. All these numbers belong to $[0,2]$, since the outputs and the inputs are normal states.

Four numbers attached to a code through $\bigoplus_{\ell=1}^N\M_{d_\ell}$ must be distinguished, namely the size $\max_\ell d_\ell$ of the largest quantum register, the number $N$ of values of the classical record, the total dimension $\sum_\ell d_\ell$ and the error. Only the first one is bounded in the definition of $e_m$, whereas the total dimension is $d$ in the definition of $f_d$. The difference is already visible on the experiment $\mathcal{E}$ on $\M_k$, $k \geq 2$, formed by the $k$ densities $e_{11},\ldots,e_{kk}$. The measurement in the canonical basis, followed by the preparation of the state $e_{ii}$ when the outcome is $i$, gives $e_1(\mathcal{E}) = 0$. On the other hand $f_d(\mathcal{E}) \geq 2(1-\tfrac{d}{k})$ for $1 \leq d \leq k$. Indeed, let $(\Gamma,\Psi)$ be a code through $\M_d$ and put $R \ov{\mathrm{def}}{=} \Psi\Gamma$. Since the densities $\Gamma(e_{ii})$ satisfy $\Gamma(e_{ii}) \leq 1$, we have
\[
\sum_{i=1}^k\Tr(e_{ii}R(e_{ii})) = \sum_{i=1}^k\Tr(\Psi^\dagger(e_{ii})\Gamma(e_{ii})) \leq \sum_{i=1}^k\Tr(\Psi^\dagger(e_{ii})) = \Tr(\Psi^\dagger(1)) = d .
\]
Hence $\Tr(e_{ii}R(e_{ii})) \leq \tfrac{d}{k}$ for some $i$, and testing $R(e_{ii})-e_{ii}$ against the selfadjoint unitary $1-2e_{ii}$ gives $\|R(e_{ii})-e_{ii}\|_1 \geq 2-2\Tr(e_{ii}R(e_{ii})) \geq 2(1-\tfrac{d}{k})$.

The quantity $\varrho_m$ of \eqref{eq:varrho} is the analogue of $e_m$ for the two coefficients of a pair, with the sum of the two trace norm errors in place of the maximum. When we pass from one to the other, we always state the comparison explicitly.

\begin{lemma}
\label{lem:retract}
Let $\cal{B}$ and $\cal{B}'$ be memory algebras and let $\alpha \co \cal{B}_* \to \cal{B}'_*$ and $\beta \co \cal{B}'_* \to \cal{B}_*$ be channels with $\beta\alpha = \Id_{\cal{B}_*}$. Then, for any code $(\Gamma,\Psi)$ through $\cal{B}$, the pair $(\alpha\Gamma,\Psi\beta)$ is a code through $\cal{B}'$ with $\Psi\beta\alpha\Gamma = \Psi\Gamma$. In particular $e(\mathcal{E},\cal{B}') \leq e(\mathcal{E},\cal{B})$ for any experiment $\mathcal{E}$. Such channels exist in the following cases:
\begin{enumerate}
\item $\cal{B} = \M_d$ and $\cal{B}' = \M_{d'}$ with $d \leq d'$;
\item $\cal{B} = \bigoplus_{\ell=1}^N\M_{d_\ell}$ and $\cal{B}' = \bigoplus_{\ell=1}^N\M_{d'_\ell}$ with $d_\ell \leq d'_\ell$ for each $\ell$;
\item $\cal{B}' = \cal{B} \oplus \cal{B}''$ for a memory algebra $\cal{B}''$;
\item $\cal{B} = \bigoplus_{\ell=1}^N\M_{d_\ell}$ and $\cal{B}' = \M_d$ with $d \geq \sum_\ell d_\ell$.
\end{enumerate}
Consequently, $d \mapsto f_d(\mathcal{E})$ and $m \mapsto e_m(\mathcal{E})$ are nonincreasing, and $e_m(\mathcal{E}) \leq f_m(\mathcal{E})$.
\end{lemma}

\begin{proof}
The first assertion follows from $\beta\alpha = \Id$. 1. Take the corner channels $\iota_V$ and $r_V$ of Subsection~\ref{subsec:channels} for the isometry $V \co \Cbb^d \to \Cbb^{d'}$ onto the first coordinates. 2. Take direct sums of the channels of the first case, which are channels for the direct sums of the Heisenberg maps. 3. Fix a normal state $\nu$ on $\cal{B}$. Put $\alpha(w) \ov{\mathrm{def}}{=} (w,0)$, whose Heisenberg map is the coordinate projection $(x,x'') \mapsto x$, a unital $*$-homomorphism, and $\beta(w,w'') \ov{\mathrm{def}}{=} w+w''(1)\nu$, whose Heisenberg map is $x \mapsto (x,\nu(x)1)$, a normal ucp map. 4. Compose the block inclusion $\iota_{\cal{B}}$ into $\M_{d_0}$, $d_0 \ov{\mathrm{def}}{=} \sum_\ell d_\ell$, and the corner channel $\iota_V$ into $\M_d$, and in the reverse order $r_V$ and the pinching $\pi_{\cal{B}}$.

For the last assertion, $f_d \geq f_{d'}$ for $d \leq d'$ follows from the first case. If $m \leq m'$, every memory algebra with blocks of size at most $m$ has blocks of size at most $m'$, so that $e_{m'} \leq e_m$. Finally $\M_m$ is a memory algebra with one block of size $m$.
\end{proof}

\begin{lemma}
\label{lem:cp-invariance}
Let $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ and $\mathcal{F} = (\cal{N},(\nu_i)_{i=1}^k)$ be experiments. If $\mathcal{E}$ is obtained from $\mathcal{F}$ by a channel $\Lambda' \co \cal{N}_* \to \cal{M}_*$ and $\mathcal{F}$ is obtained from $\mathcal{E}$ by a channel $\Lambda \co \cal{M}_* \to \cal{N}_*$, then $e(\mathcal{E},\cal{B}) \leq e(\mathcal{F},\cal{B})$ for any memory algebra $\cal{B}$. In particular CP equivalent experiments have the same errors $e(\cdot,\cal{B})$, $f_d$ and $e_m$. This applies to an experiment and its minimal sufficient experiment, and to an experiment and its restriction to the support of its average state.
\end{lemma}

\begin{proof}
Let $(\Gamma,\Psi)$ be a code for $\mathcal{F}$ through $\cal{B}$. Then $(\Gamma\Lambda,\Lambda'\Psi)$ is a code for $\mathcal{E}$ through $\cal{B}$, and since $\Lambda(\omega_i) = \nu_i$ and $\Lambda'(\nu_i) = \omega_i$,
\[
\|\Lambda'\Psi\Gamma\Lambda(\omega_i)-\omega_i\| = \|\Lambda'(\Psi\Gamma(\nu_i)-\nu_i)\| \leq \|\Psi\Gamma(\nu_i)-\nu_i\| .
\]
Taking the maximum over $i$ and the infimum over codes proves the inequality. Exchanging the roles gives the equality for CP equivalent experiments. The last assertion follows from Fact~\ref{fact:kuramochi} and Lemma~\ref{lem:support}.
\end{proof}

The following proposition shows that $f_d$ is, up to a factor two, the Le Cam distance to the experiments on $\M_d$. For an experiment $\mathcal{E}$ with $k$ labels and $d \geq 1$, let $\Delta_d(\mathcal{E})$ be the infimum of $\Delta(\mathcal{E},\mathcal{F})$ over all experiments $\mathcal{F}$ on $\M_d$ with $k$ labels.

\begin{prop}
\label{prop:lecam}
For any experiment $\mathcal{E}$ and any integer $d \geq 1$ we have $\Delta_d(\mathcal{E}) \leq f_d(\mathcal{E}) \leq 2\Delta_d(\mathcal{E})$.
\end{prop}

\begin{proof}
Let $(\Gamma,\Psi)$ be a code through $\M_d$ with error $e$ and let $\mathcal{F}$ be the experiment on $\M_d$ with the states $\Gamma(\omega_i)$. Then $\mathfrak{d}(\mathcal{E},\mathcal{F}) = 0$, by means of $\Gamma$, and $\mathfrak{d}(\mathcal{F},\mathcal{E}) \leq e$, by means of $\Psi$. Hence $\Delta_d(\mathcal{E}) \leq e$, and the first inequality follows. Conversely let $\mathcal{F} = (\M_d,(\nu_i)_i)$ satisfy $\Delta(\mathcal{E},\mathcal{F}) < t$, and choose channels $\Phi \co \cal{M}_* \to (\M_d)_*$ and $\Phi' \co (\M_d)_* \to \cal{M}_*$ with $\|\Phi(\omega_i)-\nu_i\|_1 < t$ and $\|\Phi'(\nu_i)-\omega_i\| < t$ for each $i$. By contractivity of $\Phi'$,
\[
\|\Phi'\Phi(\omega_i)-\omega_i\| \leq \|\Phi'(\Phi(\omega_i)-\nu_i)\|+\|\Phi'(\nu_i)-\omega_i\| < 2t .
\]
Hence $f_d(\mathcal{E}) < 2t$, which gives the second inequality.
\end{proof}

Here the approximation by matrix experiments concerns one given finite list of states. It does not address whether weak convergence of experiments implies convergence for $\Delta$ in the setting of \cite[Open problem~2]{GJ}.

Bluhm, Rauber and Wolf \cite[Definitions 4.1 and 9.1]{BRW} study exact compression with a classical register, both for observables and for states, and \cite[Lemma~5.2]{BRW} bounds the number of classical outcomes needed for the exact realization of the composite channel when the quantum memory dimension does not exceed the input dimension. For exact recovery of a finite matrix family see \cite[Theorem~9.2]{BRW}, and by \cite[Theorem~5.1]{BRW} the minimal compression dimension for a fixed compact set of measurements cannot be decreased by allowing sufficiently small errors. Here we allow a trace norm error on a fixed list and we look for bounds independent of the input dimension. Wolff, Christandl, Durhuus, Hirche and Winter \cite[Theorem~1]{WCDHW} and Song and Zong \cite[Theorem~1]{SZ} give lower bounds for the loss of mutual information under compression of the total output dimension. Arbitrary finite classical outputs are treated in \cite[Theorem~10 and Corollary~19]{WCDHW}.

\paragraph{Attainment of the infima.}
The following observations make the quantifiers in Definition~\ref{def:errors} precise. They are not used in the sequel.

1. For any experiment $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ and any memory algebra $\cal{B}$, the infimum defining $e(\mathcal{E},\cal{B})$ is attained. Indeed, let $(\Gamma_r,\Psi_r)_{r \geq 1}$ be codes through $\cal{B}$ whose errors tend to $e(\mathcal{E},\cal{B})$ as $r \to \infty$, and put $S_r \ov{\mathrm{def}}{=} \Gamma_r^\dagger \co \cal{B} \to \cal{M}$ and $T_r \ov{\mathrm{def}}{=} \Psi_r^\dagger \co \cal{M} \to \cal{B}$, so that $\Psi_r\Gamma_r(\omega_i) = \omega_i \circ S_rT_r$. By Tychonoff's theorem, as in Step 2 of the proof of Lemma~\ref{lem:ergodic}, there is a subnet along which $(S_r)$ and $(T_r)$ converge pointwise ultraweakly to ucp maps $S \co \cal{B} \to \cal{M}$ and $T \co \cal{M} \to \cal{B}$. The map $S$ is normal, since $\cal{B}$ is finite-dimensional, but $T$ need not be normal. Along this subnet the functionals $\omega_i \circ S_r$ converge to $\omega_i \circ S$ pointwise on the finite-dimensional space $\cal{B}$, hence in norm, so that $\omega_i \circ S_rT_r$ converges to $\omega_i \circ ST$ pointwise on $\cal{M}$. Consequently $\|\omega_i \circ ST-\omega_i\| \leq e(\mathcal{E},\cal{B})$ in the dual space $\cal{M}^*$ for $1 \leq i \leq k$. By \cite[Theorem III.2.14 p.~127]{Tak1}, any $\psi \in \cal{M}^*$ is in a unique way the sum of a normal functional $\psi_{\mathrm{n}}$ and of a singular functional $\psi_{\mathrm{s}}$, and $\|\psi\| = \|\psi_{\mathrm{n}}\|+\|\psi_{\mathrm{s}}\|$. These two parts are obtained by multiplication by a central projection $z$ of the bidual $\cal{M}^{**}$ and by $1-z$. Applying this to the entries of $T$, that is putting $T_{\mathrm{n}}(x) \ov{\mathrm{def}}{=} T^{**}(zx)$ and $T_{\mathrm{s}}(x) \ov{\mathrm{def}}{=} T^{**}((1-z)x)$ with the normal ucp extension $T^{**} \co \cal{M}^{**} \to \cal{B}$ of $T$, we obtain $T = T_{\mathrm{n}}+T_{\mathrm{s}}$ with completely positive maps $T_{\mathrm{n}}$ and $T_{\mathrm{s}}$ such that $T_{\mathrm{n}}$ is normal and $\chi \circ T_{\mathrm{s}}$ is singular for any $\chi \in \cal{B}_*$. Fix a normal state $\nu$ on $\cal{M}$ and put $T'(x) \ov{\mathrm{def}}{=} T_{\mathrm{n}}(x)+\nu(x)T_{\mathrm{s}}(1)$ for $x \in \cal{M}$. This is a normal completely positive map with $T'(1) = T(1) = 1$. Since $\omega_i \circ S$ is positive, $\|\omega_i \circ ST_{\mathrm{s}}\| = \omega_i(S(T_{\mathrm{s}}(1)))$, and
\[
\begin{aligned}
\|\omega_i \circ ST'-\omega_i\|
&\leq \|\omega_i \circ ST_{\mathrm{n}}-\omega_i\|+\omega_i(S(T_{\mathrm{s}}(1)))\\
&= \|\omega_i \circ ST_{\mathrm{n}}-\omega_i\|+\|\omega_i \circ ST_{\mathrm{s}}\| = \|\omega_i \circ ST-\omega_i\| \leq e(\mathcal{E},\cal{B}) ,
\end{aligned}
\]
since $\omega_i \circ ST_{\mathrm{n}}-\omega_i$ and $\omega_i \circ ST_{\mathrm{s}}$ are the normal and the singular part of $\omega_i \circ ST-\omega_i$.
Hence the code $(S_*,T'_*)$ attains the infimum.

2. The infimum defining $e_m(\mathcal{E})$ need not be attained, since the number of blocks is not bounded. Consider on $\cal{M} \ov{\mathrm{def}}{=} \L^\infty([0,1])$ the states $\omega_1$ and $\omega_2$ with the densities $1$ and $g(u) \ov{\mathrm{def}}{=} 2u$ with respect to the Lebesgue measure. For $N \geq 1$, the conditional expectation onto the functions which are constant on each interval $(\tfrac{l-1}{N},\tfrac{l}{N})$, $1 \leq l \leq N$, factorizes through $\Cbb^N$. It preserves $\omega_1$ and displaces $\omega_2$ by $N\int_{-\frac{1}{2N}}^{\frac{1}{2N}}|2u|\d u = \tfrac{1}{2N}$. Hence $e_m(\mathcal{E}) = e_1(\mathcal{E}) = 0$ for any $m \geq 1$. Suppose that a code $(\Gamma,\Psi)$ through a memory algebra has error zero. Then $T \ov{\mathrm{def}}{=} \Gamma^\dagger\Psi^\dagger$ is a normal ucp map of finite rank on $\cal{M}$ preserving $\omega_1$ and $\omega_2$. The state $\omega_1$ is faithful, hence so is the average of $\omega_1$ and $\omega_2$. Let $\E$ be the normal conditional expectation onto the fixed point algebra $\cal{F}$ of $T$ given by Lemma~\ref{lem:ergodic}, which preserves $\omega_1$ and $\omega_2$. For any $f \in \cal{M}$ the invariance of $\omega_1$ and $\omega_2$ and the bimodularity of $\E$ give
\[
\omega_1(gf) = \omega_2(f) = \omega_2(\E(f)) = \omega_1(g\E(f)) = \omega_1(\E(g)\E(f)) = \omega_1(\E(g)f) .
\]
Hence $g = \E(g)$ belongs to $\cal{F}$. Since $g$ generates the von Neumann algebra $\cal{M}$, we get $\cal{F} = \cal{M}$ and $T = \Id_{\cal{M}}$, which is impossible for a map of finite rank.

3. For a matrix experiment $\mathcal{E}$ on $\M_n$ the infimum defining $e_m(\mathcal{E})$ is attained. If $m \geq n$, the identity code gives $e_m(\mathcal{E}) = 0$. Suppose that $m < n$. Let $(\Gamma,\Psi)$ be a code through a memory algebra with blocks of size at most $m$. By Lemma~\ref{lem:retract} we may suppose that this algebra is $\bigoplus_{\ell=1}^N\M_m$. The channel $S \ov{\mathrm{def}}{=} \Psi\Gamma$ on $(\M_n)_*$ is the sum over $\ell$ of compositions of completely positive maps $(\M_n)_* \to (\M_m)_* \to (\M_n)_*$, so that $S$ has a decomposition $S(x) = \sum_qK_qxK_q^*$ into finitely many terms in which each matrix $K_q \in \M_n$ has rank at most $m$. The maps $x \mapsto KxK^*$, where $K \in \M_n$ has rank at most $m$, generate a convex cone in the real vector space of the linear maps on $\M_n$ which preserve selfadjointness. This space has dimension $n^4$. By Carath\'eodory's theorem for convex cones, we may suppose that $1 \leq q \leq n^4$, since nonnegative coefficients can be absorbed into the matrices $K_q$. For each $q$ let $A_q \co \Cbb^m \to \Cbb^n$ be an isometry whose range contains the range of $K_q$, and put $B_q \ov{\mathrm{def}}{=} A_q^*K_q$. Then $K_q = A_qB_q$ and
\[
 \sum_{q=1}^{n^4}B_q^*B_q = \sum_{q=1}^{n^4}K_q^*A_qA_q^*K_q = \sum_{q=1}^{n^4}K_q^*K_q = I_n .
\]
Hence $x \mapsto (B_qxB_q^*)_{1 \leq q \leq n^4}$ and $(w_q)_{1 \leq q \leq n^4} \mapsto \sum_{q=1}^{n^4}A_qw_qA_q^*$ are channels, which form a code through $\bigoplus_{q=1}^{n^4}\M_m$ with composition $S$. Consequently $e_m(\mathcal{E}) = e(\mathcal{E},\bigoplus_{q=1}^{n^4}\M_m)$, and the first observation applies. The same bound on the number of blocks is given in \cite[Lemma~5.2]{BRW}.

\subsection{The classical register}
\label{subsec:register}

A grouping argument of the following kind appears in the proof of \cite[Theorem~22 pp.~18--19]{WCDHW} for states given by a Koashi--Imoto decomposition and for the averaged error with a classical label, the error being there half of the trace norm. We give the direct variant for the maximum of the label errors, and we keep track of the intermediate direct sums, which are needed in Corollary~\ref{cor:qhybrid}.

\begin{lemma}
\label{lem:qmerge}
Let $k,m \geq 1$ be integers and let $\eta > 0$. Put
\begin{equation}
\label{eq:qnet}
L(k,m,\eta) \ov{\mathrm{def}}{=} \bigg\lceil\Big(1+\frac{4k}{\eta}\Big)^{km^2}\bigg\rceil ,
\quad d(k,m,\eta) \ov{\mathrm{def}}{=} mL(k,m,\eta) ,
\quad \cal{B}_{k,m,\eta} \ov{\mathrm{def}}{=} \bigoplus_{q=1}^{L(k,m,\eta)}\M_m .
\end{equation}
Let $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$ be an experiment, let $\cal{B} = \bigoplus_{\ell=1}^N\M_{d_\ell}$ be a memory algebra with $d_\ell \leq m$ for any $\ell$, and let $(\Gamma,\Psi)$ be a code through $\cal{B}$.
\begin{enumerate}
\item There is a code $(\Gamma',\Psi')$ through $\cal{B}_{k,m,\eta}$ such that
\begin{equation}
\label{eq:qnet-outputs}
\|\Psi'\Gamma'(\omega_i)-\Psi\Gamma(\omega_i)\| \leq \eta ,\quad 1 \leq i \leq k .
\end{equation}
\item There is a code $(\Gamma'',\Psi'')$ through $\M_{d(k,m,\eta)}$ satisfying \eqref{eq:qnet-outputs} with $\Gamma'',\Psi''$ in place of $\Gamma',\Psi'$.
\item Consequently,
\begin{equation}
\label{eq:qmerge-ineq}
e_m(\mathcal{E}) \leq e(\mathcal{E},\cal{B}_{k,m,\eta}) \leq e_m(\mathcal{E})+\eta ,
\quad e_m(\mathcal{E}) \leq f_m(\mathcal{E}) ,
\quad f_{d(k,m,\eta)}(\mathcal{E}) \leq e_m(\mathcal{E})+\eta .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 0: equal block sizes.} By the second case of Lemma~\ref{lem:retract}, applied with $d'_\ell \ov{\mathrm{def}}{=} m$, we may replace $(\Gamma,\Psi)$ by a code through $\bigoplus_{\ell=1}^N\M_m$ with the same composite $\Psi\Gamma$. Thus we assume $d_\ell = m$ for any $\ell$.

\emph{Step 1: the normalized outputs.} The state $\Gamma(\omega_i)$ is a family $(\sigma_{i,\ell})_{\ell=1}^N$ of positive matrices of size $m$ with $\sum_{\ell=1}^N\Tr(\sigma_{i,\ell}) = 1$. For $1 \leq \ell \leq N$ let $\Psi_\ell \ov{\mathrm{def}}{=} \Psi j_\ell \co (\M_m)_* \to \cal{M}_*$ be the restriction of $\Psi$ to the $\ell$th summand, a channel, so that $\Psi((w_\ell)_\ell) = \sum_\ell\Psi_\ell(w_\ell)$. Put
\[
w_\ell \ov{\mathrm{def}}{=} \frac{1}{k}\sum_{i=1}^k\Tr(\sigma_{i,\ell}) \geq 0 ,\quad \text{so that } \sum_{\ell=1}^Nw_\ell = 1 .
\]
If $w_\ell = 0$, then $\sigma_{i,\ell} = 0$ for every $i$, since these matrices are positive with vanishing traces. If $w_\ell > 0$, put $a_{i,\ell} \ov{\mathrm{def}}{=} w_\ell^{-1}\sigma_{i,\ell}$ and $A_\ell \ov{\mathrm{def}}{=} (a_{i,\ell})_{i=1}^k$. Let $V$ be the real vector space of $k$-tuples of selfadjoint $m \times m$ matrices, of real dimension $km^2$, with the norm $\|(a_i)_i\|_V \ov{\mathrm{def}}{=} \max_i\|a_i\|_1$. Since $\Tr(\sigma_{i,\ell}) \leq kw_\ell$, each $A_\ell$ belongs to the closed ball of radius $k$ of $V$.

\emph{Step 2: a net.} Let $F \ov{\mathrm{def}}{=} \{A_\ell : w_\ell > 0\}$, a finite subset of this ball, and let $R \subset F$ be a maximal subset whose points have pairwise distances strictly larger than $\tfrac{\eta}{2}$. The open balls of radius $\tfrac{\eta}{4}$ centred at the points of $R$ are pairwise disjoint and contained in the ball of radius $k+\tfrac{\eta}{4}$. Since the Lebesgue measure of a ball of radius $s$ in $V \simeq \R^{km^2}$ is $s^{km^2}$ times that of the unit ball, we obtain $|R|(\tfrac{\eta}{4})^{km^2} \leq (k+\tfrac{\eta}{4})^{km^2}$, that is $|R| \leq (1+\tfrac{4k}{\eta})^{km^2} \leq L(k,m,\eta)$. By maximality, every point of $F$ is at distance at most $\tfrac{\eta}{2}$ from $R$. Enumerate $R = \{r_1,\ldots,r_p\}$ and, for each $\ell$ with $w_\ell > 0$, let $q(\ell)$ be the smallest index $q$ with $\|A_\ell-r_q\|_V \leq \tfrac{\eta}{2}$. For $\ell$ with $w_\ell = 0$ put $q(\ell) \ov{\mathrm{def}}{=} 1$. The classes $C_q \ov{\mathrm{def}}{=} \{\ell : q(\ell) = q\}$, $1 \leq q \leq p$, partition $\{1,\ldots,N\}$, each class contains an index $\ell$ with $w_\ell > 0$, namely an index with $A_\ell = r_q$, and $\|A_\ell-A_{\ell'}\|_V \leq \eta$ whenever $\ell,\ell' \in C_q$ have positive weights.

\emph{Step 3: the grouped code.} Put $w_{C_q} \ov{\mathrm{def}}{=} \sum_{\ell \in C_q}w_\ell > 0$ and $\cal{B}' \ov{\mathrm{def}}{=} \bigoplus_{q=1}^p\M_m$. Let $\Sigma \co \cal{B}_* \to \cal{B}'_*$ be the map $(v_\ell)_\ell \mapsto (\sum_{\ell \in C_q}v_\ell)_q$. It is a channel, with Heisenberg map $(y_q)_q \mapsto (y_{q(\ell)})_\ell$, a unital $*$-homomorphism. Let $\Psi^\flat \co \cal{B}'_* \to \cal{M}_*$ be defined by
\[
\Psi^\flat((v_q)_q) \ov{\mathrm{def}}{=} \sum_{q=1}^p\sum_{\ell \in C_q}\frac{w_\ell}{w_{C_q}}\Psi_\ell(v_q) .
\]
On the $q$th summand it is a convex combination of channels, hence a channel, and $\Psi^\flat$ is a channel with Heisenberg map $x \mapsto (\sum_{\ell \in C_q}\tfrac{w_\ell}{w_{C_q}}\Psi_\ell^\dagger(x))_q$. Put $\bar a_{i,q} \ov{\mathrm{def}}{=} w_{C_q}^{-1}\sum_{\ell \in C_q}\sigma_{i,\ell} = \sum_{\ell \in C_q,\ w_\ell > 0}\tfrac{w_\ell}{w_{C_q}}a_{i,\ell}$, a convex combination. Since $\Sigma\Gamma(\omega_i) = (w_{C_q}\bar a_{i,q})_q$, we have
\[
\Psi^\flat\Sigma\Gamma(\omega_i) = \sum_{q=1}^p\sum_{\ell \in C_q}w_\ell\Psi_\ell(\bar a_{i,q}) ,
\quad
\Psi\Gamma(\omega_i) = \sum_{q=1}^p\sum_{\ell \in C_q,\ w_\ell > 0}w_\ell\Psi_\ell(a_{i,\ell}) .
\]
The terms with $w_\ell = 0$ vanish in both sums. For $\ell \in C_q$ with $w_\ell > 0$, convexity gives $\|\bar a_{i,q}-a_{i,\ell}\|_1 \leq \sum_{\ell'}\tfrac{w_{\ell'}}{w_{C_q}}\|a_{i,\ell'}-a_{i,\ell}\|_1 \leq \eta$, the sum running over $\ell' \in C_q$ with $w_{\ell'} > 0$. Since the channels $\Psi_\ell$ are contractive,
\[
\|\Psi^\flat\Sigma\Gamma(\omega_i)-\Psi\Gamma(\omega_i)\| \leq \sum_{q=1}^p\sum_{\ell \in C_q,\ w_\ell > 0}w_\ell\|\bar a_{i,q}-a_{i,\ell}\|_1 \leq \eta\sum_{\ell=1}^Nw_\ell = \eta .
\]
No lower bound on the weights is used. Since $p \leq L(k,m,\eta)$, the third case of Lemma~\ref{lem:retract} (or the identity maps in case of equality) gives channels $\alpha,\beta$ between $\cal{B}'_*$ and $(\cal{B}_{k,m,\eta})_*$ with $\beta\alpha = \Id$, and the code $(\Gamma',\Psi')$ with $\Gamma' \ov{\mathrm{def}}{=} \alpha\Sigma\Gamma$ and $\Psi' \ov{\mathrm{def}}{=} \Psi^\flat\beta$ satisfies the first assertion, its composite being $\Psi^\flat\Sigma\Gamma$.

\emph{Step 4: one matrix algebra.} Apply the fourth case of Lemma~\ref{lem:retract} to $\cal{B}_{k,m,\eta}$ and $\M_{d(k,m,\eta)}$. The composite is unchanged, which proves the second assertion. On decoding, this discards the off-diagonal blocks. There is no unused corner, since $d(k,m,\eta) = mL(k,m,\eta)$ is the sum of the block sizes of $\cal{B}_{k,m,\eta}$, and the mass on the $L(k,m,\eta)-p$ blocks which are not used by the encoder, if any, is sent to a fixed state by the channel $\beta$ of Step 3.

\emph{Step 5: the inequalities.} The memory algebra $\cal{B}_{k,m,\eta}$ has blocks of size $m$, hence $e_m(\mathcal{E}) \leq e(\mathcal{E},\cal{B}_{k,m,\eta})$, and $e_m \leq f_m$ by Lemma~\ref{lem:retract}. By the triangle inequality, the first assertion gives $e(\mathcal{E},\cal{B}_{k,m,\eta}) \leq \max_i\|\Psi\Gamma(\omega_i)-\omega_i\|+\eta$ for every code $(\Gamma,\Psi)$ through a memory algebra with blocks of size at most $m$. Taking the infimum over these codes gives the second inequality of \eqref{eq:qmerge-ineq}. The second assertion gives the last one in the same way.
\end{proof}

The second part is also proved in \cite[Lemma~14.1]{ArhA}, where it is used for the obstruction recalled in Fact~\ref{fact:qrate}. The bound $L(k,m,\eta)$ does not depend on the number $N$ of values of the classical record, nor on the algebra $\cal{M}$. This is what makes $e_m$ and $f_d$ comparable uniformly in the input dimension. The finiteness of $N$ is not needed either. Suppose that $\cal{B}$ is replaced by the $\ell^\infty$-direct sum of a sequence of matrix algebras $\M_{d_\ell}$, $\ell \geq 1$, with $d_\ell \leq m$ for any $\ell$. By the volume estimate of Step 2, the subsets of $F$ whose points have pairwise distances strictly larger than $\tfrac{\eta}{2}$ have at most $L(k,m,\eta)$ elements, so that a maximal one exists, and all the sums over $\ell$ in Step 3 converge in norm. Hence the number $e_m(\mathcal{E})$ does not change if countable classical records are allowed.

\subsection{The limiting experiment}
\label{subsec:limiting}

Throughout this subsection $\mathcal{U}$ is a free ultrafilter on the set of positive integers, and $(n_j)_{j \geq 1}$ is a sequence of positive integers. For a bounded sequence $(t_j)_j$ of complex numbers, $\lim_{j \to \mathcal{U}}t_j$ denotes its limit along $\mathcal{U}$, which exists. The same applies to bounded sequences in a finite-dimensional normed space, the limit being taken in norm.

Let $H_j$ be the Hilbert space $\M_{n_j}$ with the Hilbert--Schmidt inner product, on which $\M_{n_j}$ acts by left multiplication. This representation is faithful and isometric, since $\|x\xi\|_2 \leq \|x\|\|\xi\|_2$ with equality for a suitable rank one $\xi$. Let $H$ be the Hilbert space ultraproduct of the $H_j$: its elements are the classes $[\xi_j]$ of the bounded sequences $(\xi_j)_j$, $\xi_j \in H_j$, modulo the sequences with $\lim_{j \to \mathcal{U}}\|\xi_j\|_2 = 0$, and $\la[\xi_j],[\zeta_j]\ra \ov{\mathrm{def}}{=} \lim_{j \to \mathcal{U}}\la\xi_j,\zeta_j\ra$. For a sequence $(x_j)_j$ with $x_j \in \M_{n_j}$ and $\sup_j\|x_j\| < \infty$, the formula $[x_j][\xi_j] \ov{\mathrm{def}}{=} [x_j\xi_j]$ defines a bounded operator on $H$ with
\begin{equation}
\label{eq:ultra-norm}
\|[x_j]\| = \lim_{j \to \mathcal{U}}\|x_j\| .
\end{equation}
Indeed $\|[x_j][\xi_j]\| \leq \lim_{j \to \mathcal{U}}\|x_j\|\|\xi_j\|_2$, and choosing unit vectors $\xi_j$ with $\|x_j\xi_j\|_2 \geq \|x_j\|-\tfrac{1}{j}$ gives the reverse inequality. The map $(x_j)_j \mapsto [x_j]$ is a unital $*$-homomorphism, since $\la[x_j][\xi_j],[\zeta_j]\ra = \lim_{j \to \mathcal{U}}\la\xi_j,x_j^*\zeta_j\ra$. Let $\mathcal{A}$ be its range, which is a C$^*$-algebra by \eqref{eq:ultra-norm}, and let $\cal{M}$ be the strong closure of $\mathcal{A}$, a von Neumann algebra on $H$ by the bicommutant theorem. This is the Groh--Raynaud ultraproduct of the algebras $\M_{n_j}$ \cite[Definition~3.5 pp.~6853--6854]{AH}, each $\M_{n_j}$ being in its standard representation. For the identification of its predual see \cite[Theorem~3.24 and Corollary~3.25 p.~6867]{AH} and \cite[Theorem~1.1 p.~44 and Proposition~1.6 p.~46]{Ray}, including the convention on varying families on p.~42 of the latter. The standing assumption (R) of \cite[p.~44]{Ray}, which requires that every positive normal functional be a vector functional, is satisfied here, since $\Tr(bx) = \la xb^{\frac{1}{2}},b^{\frac{1}{2}}\ra$ for $x \in \M_{n_j}$ and $b \in \M_{n_j}$ positive. For a single von Neumann algebra, Groh identifies the ultrapower of the predual with the predual of a central summand of the bidual of the C$^*$-algebra ultrapower \cite[Proposition~2.2(b) p.~397]{Gro84}. We include a proof, in order to fix the pairing and to cover the amplifications. Recall that the Banach space ultraproduct of the spaces $(\M_{n_j})_*$ is the quotient of the space of the sequences $(b_j)_j$ with $b_j \in (\M_{n_j})_*$ and $\sup_j\|b_j\|_1 < \infty$ by the subspace of the sequences with $\lim_{j \to \mathcal{U}}\|b_j\|_1 = 0$. The norm of the class of $(b_j)_j$ is $\lim_{j \to \mathcal{U}}\|b_j\|_1$, and this space is complete.

Let $h \geq 1$ be an integer. The space $\Cbb^h \ot H_j$ is the space of $hn_j \times n_j$ matrices with the Hilbert--Schmidt inner product, on which $\M_h \ot \M_{n_j} = \M_{hn_j}$ acts by left multiplication, and the ultraproduct of the spaces $\Cbb^h \ot H_j$ identifies with $\Cbb^h \ot H$ coordinatewise. A bounded sequence of matrices $X_j = [x_{uv,j}]_{u,v=1}^h \in \M_h \ot \M_{n_j}$ induces the operator $[X_j] = [[x_{uv,j}]]_{u,v=1}^h \in \M_h \ot \mathcal{A}$ on $\Cbb^h \ot H$, and \eqref{eq:ultra-norm} holds for these operators by the same argument. Thus $\M_h \ot \mathcal{A}$ is a C$^*$-algebra whose strong closure is $\M_h \ot \cal{M}$.

\begin{lemma}
\label{lem:qdual}
\begin{enumerate}
\item Let $(b_j)_j$ be a sequence with $b_j \in \M_{n_j}$ and $\sup_j\|b_j\|_1 < \infty$. There is a unique normal functional $[b_j]$ on $\cal{M}$ such that
\begin{equation}
\label{eq:qdual}
[b_j]([x_j]) = \lim_{j \to \mathcal{U}}\Tr(b_jx_j)
\end{equation}
for any bounded sequence $(x_j)_j$. The map $(b_j)_j \mapsto [b_j]$ induces an isometric linear bijection from the Banach space ultraproduct of the spaces $(\M_{n_j})_*$ onto $\cal{M}_*$, that is $\|[b_j]\| = \lim_{j \to \mathcal{U}}\|b_j\|_1$. If $b_j \geq 0$ for any $j$, then $[b_j] \geq 0$. Conversely, every positive normal functional on $\cal{M}$ is of the form $[b_j]$ with $b_j \geq 0$ for any $j$.
\item The same assertions hold for the algebras $\M_h \ot \M_{n_j}$ and $\M_h \ot \cal{M}$, for any fixed integer $h \geq 1$.
\item Let $\cal{M}^{(h)}$ be the Groh--Raynaud ultraproduct of the algebras $\M_{hn_j}$, constructed as above from the sequence $(hn_j)_j$. There is a normal $*$-isomorphism $\theta \co \M_h \ot \cal{M} \to \cal{M}^{(h)}$ which sends the operator $[X_j]$ on $\Cbb^h \ot H$ to the operator $[X_j]$ on the ultraproduct of the Hilbert--Schmidt spaces $\M_{hn_j}$, for any bounded sequence $X_j \in \M_h \ot \M_{n_j} = \M_{hn_j}$. Moreover $[B_j] \circ \theta = [B_j]$ for any bounded sequence of $B_j \in \M_{hn_j}$ in trace norm, where the classes are taken in the respective preduals.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $b_j = v_j|b_j|$ be the polar decomposition, $v_j$ being a partial isometry with $v_j^*v_j|b_j| = |b_j|$. The vectors $\alpha_j \ov{\mathrm{def}}{=} v_j|b_j|^{\frac{1}{2}}$ and $\gamma_j \ov{\mathrm{def}}{=} |b_j|^{\frac{1}{2}}$ of $H_j$ satisfy $\|\alpha_j\|_2^2 = \|\gamma_j\|_2^2 = \Tr|b_j| = \|b_j\|_1$ and, for any $x \in \M_{n_j}$,
\[
\la x\alpha_j,\gamma_j\ra = \Tr(|b_j|^{\frac{1}{2}}xv_j|b_j|^{\frac{1}{2}}) = \Tr(xv_j|b_j|) = \Tr(b_jx) .
\]
Put $\alpha \ov{\mathrm{def}}{=} [\alpha_j]$ and $\gamma \ov{\mathrm{def}}{=} [\gamma_j]$ in $H$. The vector functional $y \mapsto \la y\alpha,\gamma\ra$ is normal on $\cal{M}$, of norm at most $\|\alpha\|\|\gamma\| = \lim_{j \to \mathcal{U}}\|b_j\|_1$, and its value at $[x_j]$ is $\lim_{j \to \mathcal{U}}\Tr(b_jx_j)$. This proves existence. Uniqueness holds since $\mathcal{A}$ is ultraweakly dense in $\cal{M}$ by the bicommutant theorem. If $\lim_{j \to \mathcal{U}}\|b_j\|_1 = 0$, the functional vanishes. The right-hand side of \eqref{eq:qdual} is linear in $(b_j)_j$, hence so is $(b_j)_j \mapsto [b_j]$ by uniqueness. The operator $[v_j^*]$ has norm at most one by \eqref{eq:ultra-norm}, and $\Tr(b_jv_j^*) = \Tr(v_j|b_j|v_j^*) = \Tr(|b_j|v_j^*v_j) = \|b_j\|_1$. Hence $\|[b_j]\| \geq \lim_{j \to \mathcal{U}}\|b_j\|_1$, and the map is isometric on the Banach space ultraproduct.

Its range is complete, hence closed in $\cal{M}_*$. It contains every vector functional $y \mapsto \la y\xi,\zeta\ra$ with $\xi = [\xi_j]$ and $\zeta = [\zeta_j]$ in $H$. Indeed, put $b_j \ov{\mathrm{def}}{=} \xi_j\zeta_j^* \in \M_{n_j}$. Then $\|b_j\|_1 \leq \|\xi_j\|_2\|\zeta_j\|_2$ by H\"older's inequality, and $\Tr(b_jx) = \Tr(\zeta_j^*x\xi_j) = \la x\xi_j,\zeta_j\ra$, so that $[b_j]$ and this vector functional coincide on $\mathcal{A}$, hence on $\cal{M}$. If the range were a proper closed subspace of $\cal{M}_*$, the Hahn--Banach theorem would give a nonzero $y \in \cal{M} = (\cal{M}_*)^*$ vanishing on the range, hence with $\la y\xi,\zeta\ra = 0$ for any $\xi,\zeta \in H$, which is impossible. This proves surjectivity.

If $b_j \geq 0$, then $v_j$ is the support projection of $b_j$, $\alpha_j = \gamma_j$, and $[b_j]$ is the positive vector functional of $\alpha$. Conversely let $\psi = [b_j]$ be a positive normal functional. Since $\psi$ is selfadjoint, for any bounded $(x_j)_j$,
\[
[b_j^*]([x_j]) = \lim_{j \to \mathcal{U}}\ovl{\Tr(b_jx_j^*)} = \ovl{\psi([x_j]^*)} = \psi([x_j]) ,
\]
so that $\psi = [s_j]$ with $s_j \ov{\mathrm{def}}{=} \Re b_j$ selfadjoint. Write $s_j = s_j^+-s_j^-$ with $s_j^\pm \geq 0$ and $s_j^+s_j^- = 0$, so that $\|s_j\|_1 = \Tr s_j^++\Tr s_j^-$. Since $\psi$ is positive, $\|\psi\| = \psi(1)$, that is $\lim_{j \to \mathcal{U}}\|s_j\|_1 = \lim_{j \to \mathcal{U}}\Tr(s_j)$. Hence $\lim_{j \to \mathcal{U}}2\Tr(s_j^-) = \lim_{j \to \mathcal{U}}(\|s_j\|_1-\Tr s_j) = 0$, and $\psi = [s_j^+]$ with positive representatives.

2. Let $B_j \in \M_{hn_j}$ with $\sup_j\|B_j\|_1 < \infty$ and let $B_j = V_j|B_j|$ be the polar decomposition. Split the square matrices $V_j|B_j|^{\frac{1}{2}}$ and $|B_j|^{\frac{1}{2}}$ into $h$ blocks of $n_j$ consecutive columns, $\alpha_j^{(w)}$ and $\gamma_j^{(w)}$ for $1 \leq w \leq h$. These are vectors of $\Cbb^h \ot H_j$, and for $X \in \M_{hn_j}$,
\[
\Tr(B_jX) = \Tr(|B_j|^{\frac{1}{2}}XV_j|B_j|^{\frac{1}{2}}) = \sum_{w=1}^h\Tr\big((\gamma_j^{(w)})^*X\alpha_j^{(w)}\big) = \sum_{w=1}^h\la X\alpha_j^{(w)},\gamma_j^{(w)}\ra ,
\]
since the trace of a product $Z^*XY$ of square matrices is the sum over $w$ of the traces of the diagonal blocks $(Z^{(w)})^*XY^{(w)}$. By the Cauchy--Schwarz inequality, $\sum_w\|\alpha_j^{(w)}\|_2\|\gamma_j^{(w)}\|_2 \leq \|V_j|B_j|^{\frac{1}{2}}\|_2\||B_j|^{\frac{1}{2}}\|_2 = \|B_j\|_1$. Hence the sum of the $h$ vector functionals of the classes $[\alpha_j^{(w)}]$ and $[\gamma_j^{(w)}]$ is a normal functional on $\M_h \ot \cal{M}$ of norm at most $\lim_{j \to \mathcal{U}}\|B_j\|_1$ satisfying \eqref{eq:qdual} on $\M_h \ot \mathcal{A}$. The lower bound uses $[V_j^*] \in \M_h \ot \mathcal{A}$, and surjectivity uses the vector functionals of $\Cbb^h \ot H$, represented by $\xi_j\zeta_j^* \in \M_{hn_j}$ for $hn_j \times n_j$ matrices $\xi_j,\zeta_j$. For $B_j \geq 0$ we have $\alpha_j^{(w)} = \gamma_j^{(w)}$ for every $w$, so the resulting functional is positive. Conversely, for a positive class, replacing $B_j$ by $\Re B_j$ does not change the class, and the trace norm of the negative part tends to zero along $\mathcal{U}$ by the same calculation as in the first part.

3. By the first part applied to $(hn_j)_j$ and by the second part, the formula $\Theta([B_j]) \ov{\mathrm{def}}{=} [B_j]$ defines an isometric linear bijection $\Theta$ from the predual of $\cal{M}^{(h)}$ onto that of $\M_h \ot \cal{M}$, both being identified with the Banach space ultraproduct of the spaces $(\M_{hn_j})_*$. Its adjoint $\theta \ov{\mathrm{def}}{=} \Theta^* \co \M_h \ot \cal{M} \to \cal{M}^{(h)}$ is an isometric linear bijection which is continuous for the ultraweak topologies, as is its inverse $(\Theta^{-1})^*$. For a bounded sequence $X_j$ and any class $[B_j]$,
\[
[B_j](\theta([X_j])) = \Theta([B_j])([X_j]) = \lim_{j \to \mathcal{U}}\Tr(B_jX_j) = [B_j]([X_j]) ,
\]
where $[X_j]$ is computed on the respective spaces. Hence $\theta$ sends $[X_j]$ to $[X_j]$. On the ultraweakly dense $*$-subalgebra $\M_h \ot \mathcal{A}$ it is therefore a $*$-homomorphism, the two class maps being $*$-homomorphisms defined on the same algebra of bounded sequences. Multiplication is separately ultraweakly continuous and the adjoint is ultraweakly continuous. Fixing $X \in \M_h \ot \mathcal{A}$, the two maps $Y \mapsto \theta(XY)$ and $Y \mapsto \theta(X)\theta(Y)$ are ultraweakly continuous and agree on $\M_h \ot \mathcal{A}$, hence on $\M_h \ot \cal{M}$. Fixing then $Y \in \M_h \ot \cal{M}$ and letting $X$ vary gives multiplicativity on $\M_h \ot \cal{M}$. The adjoint is treated in the same way. Thus $\theta$ is a normal $*$-isomorphism, and $[B_j] \circ \theta = \Theta([B_j]) = [B_j]$ by construction. Concretely, $\theta$ is an amplification. Splitting the matrices of $\M_{hn_j}$ into $h$ blocks of $n_j$ consecutive columns identifies the Hilbert--Schmidt space $\M_{hn_j}$ with $\Cbb^h \ot (\Cbb^h \ot H_j)$, where the first factor records the column block, and the left multiplication by $X_j$ with $1 \ot X_j$. Passing to the ultraproducts, we obtain a unitary $U$ from the Hilbert space of $\cal{M}^{(h)}$ onto $\Cbb^h \ot (\Cbb^h \ot H)$ such that $\theta(y) = U^*(1 \ot y)U$ for any $y \in \M_h \ot \mathcal{A}$, hence for any $y \in \M_h \ot \cal{M}$ since both sides are normal in $y$.
\end{proof}

\begin{defi}
\label{def:limiting}
For $j \geq 1$ let $\mathcal{E}_j = (\M_{n_j},(\rho_i^{(j)})_{i=1}^k)$ be a matrix experiment with $k$ labels. The limiting experiment along $\mathcal{U}$ is the experiment $\mathcal{E}_{\mathcal{U}} \ov{\mathrm{def}}{=} (\cal{M},(\omega_i)_{i=1}^k)$, where $\cal{M}$ is the Groh--Raynaud ultraproduct of the $\M_{n_j}$ and $\omega_i \ov{\mathrm{def}}{=} [\rho_i^{(j)}]$, a normal state by Lemma~\ref{lem:qdual}.
\end{defi}

By the third part of Lemma~\ref{lem:qdual}, if each $\mathcal{E}_j$ is an experiment on $\M_h \ot \M_{n_j}$ for a fixed $h$, we may and do regard its limiting experiment as an experiment on $\M_h \ot \cal{M}$, with the states $[B_i^{(j)}]$ computed in $(\M_h \ot \cal{M})_*$.

The Groh--Raynaud ultraproduct must be distinguished from the Ocneanu ultraproduct, which depends on the choice of faithful normal states. Suppose that the average densities $\varphi^{(j)} \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^k\rho_i^{(j)}$ are invertible, and let $p \in \cal{M}$ be the support of the average state $[\varphi^{(j)}]$ of $\mathcal{E}_{\mathcal{U}}$. By \cite[Theorem~3.7 and Proposition~3.15]{AH}, the Ocneanu ultraproduct of the algebras $\M_{n_j}$ with respect to the states $\varphi^{(j)}$ is $*$-isomorphic to the corner $p\cal{M}p$. By Lemma~\ref{lem:support}, $\mathcal{E}_{\mathcal{U}}$ is CP equivalent to its restriction to this corner, so that both algebras give the same compression errors and the same minimal sufficient algebra. However, the identification of Lemma~\ref{lem:qdual} fails for the corner in general. For instance, let $n_j \to \infty$ and let all the densities $\rho_i^{(j)}$ be equal to $\tfrac{1}{n_j}I_{n_j}$. Then the sequence of the matrix units $x_j \ov{\mathrm{def}}{=} e_{11} \in \M_{n_j}$ satisfies $\varphi^{(j)}(x_j^*x_j) = \varphi^{(j)}(x_jx_j^*) = \tfrac{1}{n_j} \to 0$, so that its class in the Ocneanu ultraproduct vanishes, whereas the densities $b_j \ov{\mathrm{def}}{=} e_{11}$ satisfy $[b_j]([x_j]) = 1$. The outputs of the decoders in Lemma~\ref{lem:qchannels} below can be of this type. This is why we work with $\cal{M}$ and not with the corner.

\subsection{Transfer at a fixed memory size}
\label{subsec:fixed-size}

We first describe completely positive maps into and out of a fixed matrix algebra.

\begin{lemma}
\label{lem:choi}
Let $\cal{M}$ be a von Neumann algebra and $d \geq 1$ an integer.
\begin{enumerate}
\item Let $S \co \M_d \to \cal{M}$ be a completely positive map. There are $w_{ra} \in \cal{M}$, $1 \leq r,a \leq d$, with $S(e_{ab}) = \sum_{r=1}^dw_{ra}^*w_{rb}$ for $1 \leq a,b \leq d$, and $S$ is unital if and only if $\sum_{r,a=1}^dw_{ra}^*w_{ra} = 1$. Conversely, for any $w_{ra} \in \cal{M}$ with $\sum_{r,a}w_{ra}^*w_{ra} \leq 1$, the formula
\begin{equation}
\label{eq:Sprime}
S'(e_{ab}) \ov{\mathrm{def}}{=} \sum_{r=1}^dw_{ra}^*w_{rb}+\frac{\delta_{ab}}{d}\Big(1-\sum_{r,c=1}^dw_{rc}^*w_{rc}\Big)
\end{equation}
defines a ucp map $S' \co \M_d \to \cal{M}$.
\item For a linear map $T \co \cal{M} \to \M_d$, define a linear functional on $\M_d \ot \cal{M}$ by
\[
F_T([x_{ab}]_{a,b=1}^d) \ov{\mathrm{def}}{=} \frac{1}{d}\sum_{a,b=1}^dT(x_{ab})_{ab} .
\]
The map $T \mapsto F_T$ is a linear bijection onto the linear functionals on $\M_d \ot \cal{M}$, with inverse given by $T(x)_{ab} = dF(e_{ab} \ot x)$. The map $T$ is normal if and only if $F_T$ is normal, completely positive if and only if $F_T$ is positive, and unital if and only if $F_T(e_{ab} \ot 1) = \tfrac{\delta_{ab}}{d}$ for $1 \leq a,b \leq d$. Finally, $\Tr(cT(x)) = dF_T(c^{\mathsf T} \ot x)$ for any $c \in \M_d$ and $x \in \cal{M}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The matrix $[e_{ab}]_{a,b=1}^d \in \M_d(\M_d)$ is $d$ times the projection onto the unit vector $d^{-\frac{1}{2}}\sum_ae_a \ot e_a$, hence positive. Its image $Z \ov{\mathrm{def}}{=} [S(e_{ab})] \in \M_d(\cal{M})$ is therefore positive. Write $Z = W^*W$ with $W \ov{\mathrm{def}}{=} Z^{\frac{1}{2}} = [w_{ra}]_{r,a=1}^d$. Then $S(e_{ab}) = Z_{ab} = \sum_rw_{ra}^*w_{rb}$, and $S(1) = \sum_aS(e_{aa}) = \sum_{r,a}w_{ra}^*w_{ra}$. For the converse, let $W_r \in \M_{d,1}(\cal{M})$ be the column $(w_{ra})_{a=1}^d$ and identify $x \in \M_d$ with $x \ot 1 \in \M_d(\cal{M})$. Then $S'(x) = \sum_rW_r^*(x \ot 1)W_r+\tfrac{1}{d}\Tr(x)(1-\sum_{r,c}w_{rc}^*w_{rc})$. The first sum is completely positive, as a sum of compressions of the unital $*$-homomorphism $x \mapsto x \ot 1$. The second term is completely positive, since $\Tr$ is a positive functional, hence completely positive, and the operator in parentheses is positive. Finally $S'(1) = \sum_{r,a}w_{ra}^*w_{ra}+1-\sum_{r,c}w_{rc}^*w_{rc} = 1$.

2. The formula for the inverse follows from $F_T(e_{ab} \ot x) = \tfrac{1}{d}T(x)_{ab}$. Since $X \mapsto x_{ab}$ is a normal map from $\M_d \ot \cal{M}$ to $\cal{M}$, normality of $T$ implies that of $F_T$, and conversely each entry $x \mapsto T(x)_{ab} = dF_T(e_{ab} \ot x)$ is normal if $F_T$ is. Let $\xi \ov{\mathrm{def}}{=} d^{-\frac{1}{2}}\sum_{a=1}^de_a \ot e_a \in \Cbb^d \ot \Cbb^d$. For $X = [x_{ab}]$ we have
\[
\la[T(x_{ab})]_{a,b}\xi,\xi\ra = \frac{1}{d}\sum_{a,b=1}^d\la T(x_{ab})e_b,e_a\ra = F_T(X) ,
\]
so that $F_T \geq 0$ if $T$ is $d$-positive. Conversely suppose $F_T \geq 0$, let $h \geq 1$, let $X = [x_{uv}]_{u,v=1}^h \in \M_h(\cal{M})$ be positive and let $z = (z_{ua}) \in \Cbb^h \ot \Cbb^d$. Regard $z$ as an $h \times d$ scalar matrix $Z$, so that $Z^*XZ \in \M_d(\cal{M})$ has the entries $(Z^*XZ)_{ab} = \sum_{u,v}\ovl{z_{ua}}x_{uv}z_{vb}$ and is positive. Then
\[
\la[T(x_{uv})]_{u,v}z,z\ra = \sum_{u,v=1}^h\sum_{a,b=1}^d\ovl{z_{ua}}T(x_{uv})_{ab}z_{vb} = dF_T(Z^*XZ) \geq 0 .
\]
Hence $T$ is completely positive. Since $T(1)_{ab} = dF_T(e_{ab} \ot 1)$, unitality is equivalent to the stated identity. Finally $\Tr(cT(x)) = \sum_{a,b}c_{ba}T(x)_{ab} = d\sum_{a,b}c_{ba}F_T(e_{ab} \ot x) = dF_T(c^{\mathsf T} \ot x)$.
\end{proof}

In the rest of this subsection we use the notation of Definition~\ref{def:limiting}. We also recall that for a completely positive map $\theta$ between unital C$^*$-algebras, $\|\theta\| = \|\theta(1)\|$ \cite[Lemma 5.1.1 p.~78]{ER}, so that the preadjoint of a normal completely positive map $\theta$ has norm at most $\|\theta(1)\|$.

\begin{lemma}
\label{lem:qchannels}
Let $d \geq 1$ be an integer.
\begin{enumerate}
\item For any sequence of ucp maps $S_j \co \M_d \to \M_{n_j}$, the formula $S(y) \ov{\mathrm{def}}{=} [S_j(y)]$ defines a normal ucp map $S \co \M_d \to \cal{M}$, and for any bounded sequence $(b_j)_j$ in trace norm,
\begin{equation}
\label{eq:qencode-limit}
S_*([b_j]) = \lim_{j \to \mathcal{U}}(S_j)_*(b_j) \quad \text{in } (\M_d)_* .
\end{equation}
Conversely, let $S \co \M_d \to \cal{M}$ be a normal ucp map, let $\psi_1,\ldots,\psi_k \in \cal{M}_*$ with $\psi_i = [b_j^{(i)}]$, and let $\eta > 0$. There are ucp maps $S_j \co \M_d \to \M_{n_j}$, $j \geq 1$, such that
\begin{equation}
\label{eq:qencode}
\max_{1 \leq i \leq k}\Big\|S_*(\psi_i)-\lim_{j \to \mathcal{U}}(S_j)_*(b_j^{(i)})\Big\|_1 < \eta .
\end{equation}
\item For any sequence of ucp maps $T_j \co \M_{n_j} \to \M_d$, there is a normal ucp map $T \co \cal{M} \to \M_d$ such that
\begin{equation}
\label{eq:qdecode}
T_*(c) = [(T_j)_*(c)] \quad (c \in (\M_d)_*) .
\end{equation}
Conversely, for any normal ucp map $T \co \cal{M} \to \M_d$ there are ucp maps $T_j \co \M_{n_j} \to \M_d$ satisfying \eqref{eq:qdecode}.
\end{enumerate}
\end{lemma}

In \eqref{eq:qdecode}, $(T_j)_*(c) \in \M_{n_j}$ is the matrix representing $x \mapsto \Tr(cT_j(x))$, of trace norm at most $\|c\|_1$, so that the class is defined.

\begin{proof}
1. The map $S$ is linear and unital, and the bound $\|S_j(y)\| \leq \|y\|$ shows that the classes are defined. For any $h \geq 1$, the amplification $\Id_{\M_h} \ot S$ sends $Y \in \M_h(\M_d)$ to the class of the bounded sequence $(\Id_{\M_h} \ot S_j)(Y)$ in $\M_h \ot \mathcal{A}$. If $Y \geq 0$, these matrices are positive, of the form $Z_j^*Z_j$ with $Z_j$ bounded, and the class $[Z_j]^*[Z_j]$ is positive. Hence $S$ is completely positive. It is normal since $\M_d$ is finite-dimensional. For $y \in \M_d$,
\[
S_*([b_j])(y) = [b_j]([S_j(y)]) \ov{\eqref{eq:qdual}}{=} \lim_{j \to \mathcal{U}}\Tr(b_jS_j(y)) = \lim_{j \to \mathcal{U}}\big((S_j)_*(b_j)\big)(y) .
\]
The matrices $(S_j)_*(b_j)$ have trace norms at most $\sup_j\|b_j\|_1$, so that their limit along $\mathcal{U}$ exists in the finite-dimensional space $(\M_d)_*$, and pointwise convergence on $\M_d$ is norm convergence. This proves \eqref{eq:qencode-limit}.

For the converse, write $S(e_{ab}) = \sum_rw_{ra}^*w_{rb}$ as in Lemma~\ref{lem:choi} with $\sum_{r,a}w_{ra}^*w_{ra} = 1$. Thus the column $\mathbf{w} \ov{\mathrm{def}}{=} (w_{ra})_{(r,a)}$ of height $d^2$ is an isometry from $H$ to $\Cbb^{d^2} \ot H$. The operator $T_0 \ov{\mathrm{def}}{=} \left[\begin{smallmatrix}0&\mathbf{w}^*\\\mathbf{w}&0\end{smallmatrix}\right]$ is a selfadjoint element of norm one of $\M_{1+d^2} \ot \cal{M}$. By the Kaplansky density theorem \cite[Theorem II.4.8 p.~82]{Tak1}, applied to the $*$-algebra $\M_{1+d^2} \ot \mathcal{A}$ whose strong closure is $\M_{1+d^2} \ot \cal{M}$, there is a net of contractions $T_\gamma$ in $\M_{1+d^2} \ot \mathcal{A}$ converging to $T_0$ in the strong$^*$ topology. Extracting the lower left corners gives contractive columns $\mathbf{w}_\gamma = (w_{ra}^\gamma)_{(r,a)}$ with entries in $\mathcal{A}$ such that $w_{ra}^\gamma \to w_{ra}$ and $(w_{ra}^\gamma)^* \to w_{ra}^*$ strongly. For bounded nets, $A_\gamma \to A$ and $B_\gamma \to B$ strongly with $A_\gamma^* \to A^*$ strongly imply $A_\gamma^*B_\gamma \to A^*B$ strongly. In particular the positive contractions $1-\sum_{r,a}(w_{ra}^\gamma)^*w_{ra}^\gamma$ converge strongly to $1-\sum_{r,a}w_{ra}^*w_{ra} = 0$. Hence the ucp maps $S'_\gamma$ defined by \eqref{eq:Sprime} for the families $(w_{ra}^\gamma)$ satisfy $S'_\gamma(e_{ab}) \to S(e_{ab})$ strongly, hence ultraweakly since the net is bounded. Each $\psi_i$ is normal, so that $(S'_\gamma)_*(\psi_i) \to S_*(\psi_i)$ entrywise, hence in trace norm, in the finite-dimensional space $(\M_d)_*$. Fix $\gamma$ with $\max_i\|(S'_\gamma)_*(\psi_i)-S_*(\psi_i)\|_1 < \eta$ and write $S' \ov{\mathrm{def}}{=} S'_\gamma$.

It is the entries of the approximating column $\mathbf{w}_\gamma$ in $\mathcal{A}$ for this one fixed $\gamma$ that we now lift. Choose bounded representatives $w_{ra}^\gamma = [w_{ra,j}]$ and let $\mathbf{w}_j$ be the column with entries $w_{ra,j}$. Since $\mathbf{w}_j^*\mathbf{w}_j = \sum_{r,a}w_{ra,j}^*w_{ra,j}$ represents $\mathbf{w}_\gamma^*\mathbf{w}_\gamma$, \eqref{eq:ultra-norm} gives $\lim_{j \to \mathcal{U}}\|\mathbf{w}_j\|^2 = \|\mathbf{w}_\gamma\|^2 \leq 1$. Replacing $w_{ra,j}$ by $\max(1,\|\mathbf{w}_j\|)^{-1}w_{ra,j}$ changes each representative by a sequence tending to zero in norm along $\mathcal{U}$, hence does not change the classes, and makes each column $\mathbf{w}_j$ contractive. Let $S_j \co \M_d \to \M_{n_j}$ be the ucp map defined by \eqref{eq:Sprime} for $(w_{ra,j})_{r,a}$. Since $(x_j)_j \mapsto [x_j]$ is a $*$-homomorphism, $[S_j(y)] = S'(y)$ for any $y \in \M_d$. By the direct part, $\lim_{j \to \mathcal{U}}(S_j)_*(b_j^{(i)}) = S'_*(\psi_i)$, which proves \eqref{eq:qencode}.

2. The functionals $F_{T_j}$ of Lemma~\ref{lem:choi} are states on $\M_d \ot \M_{n_j}$. Represent them by densities $G_j \in \M_d \ot \M_{n_j}$. By the second part of Lemma~\ref{lem:qdual} at size $d$, $F \ov{\mathrm{def}}{=} [G_j]$ is a normal state on $\M_d \ot \cal{M}$, and $F(e_{ab} \ot 1) = \lim_{j \to \mathcal{U}}F_{T_j}(e_{ab} \ot 1) = \tfrac{\delta_{ab}}{d}$. By Lemma~\ref{lem:choi}, $F = F_T$ for a normal ucp map $T \co \cal{M} \to \M_d$. For a bounded sequence $(x_j)_j$ and $c \in \M_d$,
\[
\Tr(cT([x_j])) = dF(c^{\mathsf T} \ot [x_j]) \ov{\eqref{eq:qdual}}{=} \lim_{j \to \mathcal{U}}dF_{T_j}(c^{\mathsf T} \ot x_j) = \lim_{j \to \mathcal{U}}\Tr(cT_j(x_j)) ,
\]
since $c^{\mathsf T} \ot [x_j]$ is the class of $(c^{\mathsf T} \ot x_j)_j$. Thus the normal functionals $T_*(c)$ and $[(T_j)_*(c)]$ agree on $\mathcal{A}$, hence on $\cal{M}$. This proves \eqref{eq:qdecode}.

Conversely, let $T \co \cal{M} \to \M_d$ be normal and ucp. By Lemma~\ref{lem:qdual} at size $d$, the normal state $F_T$ is of the form $[G_j]$ with $G_j \geq 0$ bounded in trace norm. Let $\theta_j \co \M_{n_j} \to \M_d$ be the completely positive map whose functional $F_{\theta_j}$ is represented by $G_j$, and put $g_j \ov{\mathrm{def}}{=} \theta_j(1) \geq 0$. For every $j$ we have $\|(\theta_j)_*\| \leq \|g_j\| \leq \Tr(g_j) = dF_{\theta_j}(1) = d\Tr(G_j)$. Thus the preadjoints are uniformly bounded, including at the indices where $g_j$ may be singular. Moreover $(g_j)_{ab} = dF_{\theta_j}(e_{ab} \ot 1) \to dF_T(e_{ab} \ot 1) = \delta_{ab}$ along $\mathcal{U}$, so that $\lim_{j \to \mathcal{U}}\|g_j-1\| = 0$, the dimension being fixed. Let $J_0$ be the set of $j$ with $\|g_j-1\| < \tfrac{1}{2}$, which belongs to $\mathcal{U}$. For $j \in J_0$, $g_j$ is invertible and we put $T_j(x) \ov{\mathrm{def}}{=} g_j^{-\frac{1}{2}}\theta_j(x)g_j^{-\frac{1}{2}}$. For $j \notin J_0$ we put $T_j(x) \ov{\mathrm{def}}{=} \tfrac{1}{n_j}\Tr(x)1$. Both choices are ucp. For $j \in J_0$, with $u_j \ov{\mathrm{def}}{=} g_j^{-\frac{1}{2}}$, we have $(T_j)_*(c) = (\theta_j)_*(u_jcu_j)$ and
\[
\|(T_j)_*(c)-(\theta_j)_*(c)\|_1 \leq \|g_j\|\|u_jcu_j-c\|_1 \leq \|g_j\|(\|u_j\|+1)\|u_j-1\|\|c\|_1 ,
\]
where we used $\|(\theta_j)_*\| \leq \|\theta_j(1)\|$ and $u_jcu_j-c = u_jc(u_j-1)+(u_j-1)c$. On $J_0$ the spectrum of $g_j$ lies in $[\tfrac{1}{2},\tfrac{3}{2}]$, and hence $\|u_j-1\| \leq \sqrt{2}\|g_j-1\|$ by the mean value theorem. The right-hand side of the estimate tends to zero along $\mathcal{U}$, uniformly for $\|c\|_1 \leq 1$, so that $[(T_j)_*(c)] = [(\theta_j)_*(c)]$. The computation of the direct part, with $\theta_j$ in place of $T_j$ and $F_T = [G_j]$, shows that $[(\theta_j)_*(c)] = T_*(c)$.
\end{proof}

For a channel $P$ on $(\M_d)_*$ and an experiment $\mathcal{E} = (\cal{M},(\omega_i)_{i=1}^k)$, put
\[
f_d^P(\mathcal{E}) \ov{\mathrm{def}}{=} \inf_{\Gamma,\Psi}\max_{1 \leq i \leq k}\|\Psi P\Gamma(\omega_i)-\omega_i\| ,
\]
the infimum running over all codes through $\M_d$. Thus $f_d^{\Id} = f_d$.

\begin{prop}
\label{prop:qfixed}
Let $(\mathcal{E}_j)_{j \geq 1}$ be matrix experiments with $k$ labels and let $\mathcal{E}_{\mathcal{U}}$ be their limiting experiment. For every integer $d \geq 1$ and every channel $P$ on $(\M_d)_*$,
\begin{equation}
\label{eq:qfixed}
f_d^P(\mathcal{E}_{\mathcal{U}}) = \lim_{j \to \mathcal{U}}f_d^P(\mathcal{E}_j) .
\end{equation}
In particular $f_d(\mathcal{E}_{\mathcal{U}}) = \lim_{j \to \mathcal{U}}f_d(\mathcal{E}_j)$.
\end{prop}

\begin{proof}
We first prove the inequality $\leq$. For each $j$ choose a code $(\Gamma_j,\Psi_j)$ through $\M_d$ with $\max_i\|\Psi_jP\Gamma_j(\rho_i^{(j)})-\rho_i^{(j)}\|_1 \leq f_d^P(\mathcal{E}_j)+\tfrac{1}{j}$, and write $\Gamma_j = (S_j)_*$ and $\Psi_j = (T_j)_*$ with ucp maps $S_j \co \M_d \to \M_{n_j}$ and $T_j \co \M_{n_j} \to \M_d$. Let $S$ and $T$ be the normal ucp maps given by Lemma~\ref{lem:qchannels}, and put $\Gamma \ov{\mathrm{def}}{=} S_*$, $\Psi \ov{\mathrm{def}}{=} T_*$. Fix $i$ and put $c_i \ov{\mathrm{def}}{=} \Gamma(\omega_i) = \lim_{j \to \mathcal{U}}\Gamma_j(\rho_i^{(j)})$, by \eqref{eq:qencode-limit}. Since $P$ is a linear map on a finite-dimensional space, $Pc_i = \lim_{j \to \mathcal{U}}P\Gamma_j(\rho_i^{(j)})$. By \eqref{eq:qdecode}, $\Psi(Pc_i) = [\Psi_j(Pc_i)]$, and the contractivity of $\Psi_j$ gives $\|\Psi_j(Pc_i)-\Psi_jP\Gamma_j(\rho_i^{(j)})\|_1 \leq \|Pc_i-P\Gamma_j(\rho_i^{(j)})\|_1$, which tends to zero along $\mathcal{U}$. Hence $\Psi P\Gamma(\omega_i) = [\Psi_jP\Gamma_j(\rho_i^{(j)})]$ and, by Lemma~\ref{lem:qdual},
\[
\|\Psi P\Gamma(\omega_i)-\omega_i\| = \lim_{j \to \mathcal{U}}\|\Psi_jP\Gamma_j(\rho_i^{(j)})-\rho_i^{(j)}\|_1 \leq \lim_{j \to \mathcal{U}}f_d^P(\mathcal{E}_j) .
\]
Taking the maximum over the finitely many labels gives $f_d^P(\mathcal{E}_{\mathcal{U}}) \leq \lim_{j \to \mathcal{U}}f_d^P(\mathcal{E}_j)$.

Conversely, let $(\Gamma,\Psi) = (S_*,T_*)$ be any code for $\mathcal{E}_{\mathcal{U}}$ through $\M_d$ and let $\eta > 0$. The converse assertions of Lemma~\ref{lem:qchannels} give ucp maps $S_j$ satisfying \eqref{eq:qencode} for the states $\omega_i = [\rho_i^{(j)}]$, and ucp maps $T_j$ satisfying \eqref{eq:qdecode}. The same $S_j$ work for all $k$ states because the approximation in \eqref{eq:qencode} is simultaneous. The $T_j$ work for every $c \in (\M_d)_*$ because they were constructed from one representative sequence of $F_T$. Put $\Gamma_j \ov{\mathrm{def}}{=} (S_j)_*$, $\Psi_j \ov{\mathrm{def}}{=} (T_j)_*$ and $c_i \ov{\mathrm{def}}{=} \Gamma(\omega_i)$. By contractivity of $\Psi_jP$ and by Lemma~\ref{lem:qdual},
\[
\begin{aligned}
\lim_{j \to \mathcal{U}}\|\Psi_jP\Gamma_j(\rho_i^{(j)})-\rho_i^{(j)}\|_1
&\leq \lim_{j \to \mathcal{U}}\|\Gamma_j(\rho_i^{(j)})-c_i\|_1+\lim_{j \to \mathcal{U}}\|\Psi_j(Pc_i)-\rho_i^{(j)}\|_1\\
&\ov{\eqref{eq:qdecode}}{=} \Big\|\lim_{j \to \mathcal{U}}\Gamma_j(\rho_i^{(j)})-c_i\Big\|_1+\|\Psi(Pc_i)-\omega_i\| < \eta+\|\Psi P\Gamma(\omega_i)-\omega_i\| ,
\end{aligned}
\]
where we used \eqref{eq:qencode} in the last step. In the second line we used Lemma~\ref{lem:qdual}: the norm of a class is the limit along $\mathcal{U}$ of the trace norms of any of its representatives, here those of $(\Psi_j(Pc_i)-\rho_i^{(j)})_j$. Since $f_d^P(\mathcal{E}_j) \leq \max_i\|\Psi_jP\Gamma_j(\rho_i^{(j)})-\rho_i^{(j)}\|_1$ for any $j$, and since the limit along $\mathcal{U}$ of a maximum of finitely many bounded sequences is the maximum of their limits, we obtain $\lim_{j \to \mathcal{U}}f_d^P(\mathcal{E}_j) < \eta+\max_i\|\Psi P\Gamma(\omega_i)-\omega_i\|$. Taking the infimum over the codes and letting $\eta \to 0$ proves \eqref{eq:qfixed}.
\end{proof}

\begin{cor}
\label{cor:qhybrid}
For each fixed $m \geq 1$, even with unrestricted classical memory,
\[
e_m(\mathcal{E}_{\mathcal{U}}) = \lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j) .
\]
\end{cor}

\begin{proof}
Let $L \geq 1$, put $\cal{B}_L \ov{\mathrm{def}}{=} \bigoplus_{l=1}^L\M_m \subset \M_{Lm}$ and let $P_L \ov{\mathrm{def}}{=} \iota_{\cal{B}_L}\pi_{\cal{B}_L}$ be the channel on $(\M_{Lm})_*$ which deletes the off-diagonal blocks of size $m$. We claim that $e(\mathcal{E},\cal{B}_L) = f_{Lm}^{P_L}(\mathcal{E})$ for any experiment $\mathcal{E}$. Indeed, if $(\Gamma,\Psi)$ is a code through $\cal{B}_L$, then $(\iota_{\cal{B}_L}\Gamma,\Psi\pi_{\cal{B}_L})$ is a code through $\M_{Lm}$ with $\Psi\pi_{\cal{B}_L}P_L\iota_{\cal{B}_L}\Gamma = \Psi\Gamma$, since $\pi_{\cal{B}_L}\iota_{\cal{B}_L} = \Id$. Conversely, if $(\Gamma',\Psi')$ is a code through $\M_{Lm}$, then $(\pi_{\cal{B}_L}\Gamma',\Psi'\iota_{\cal{B}_L})$ is a code through $\cal{B}_L$ whose composite is $\Psi'P_L\Gamma'$. By Proposition~\ref{prop:qfixed}, $e(\mathcal{E}_{\mathcal{U}},\cal{B}_L) = \lim_{j \to \mathcal{U}}e(\mathcal{E}_j,\cal{B}_L)$.

Let $\eta > 0$ and take $L \ov{\mathrm{def}}{=} L(k,m,\eta)$ as in \eqref{eq:qnet}, so that $\cal{B}_L = \cal{B}_{k,m,\eta}$. By \eqref{eq:qmerge-ineq}, applied to every experiment with $k$ labels, both $e_m(\mathcal{E}_{\mathcal{U}})$ and $\lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j)$ belong to the interval $[e(\mathcal{E}_{\mathcal{U}},\cal{B}_L)-\eta,e(\mathcal{E}_{\mathcal{U}},\cal{B}_L)]$. Indeed, for the second number we take limits along $\mathcal{U}$ in the inequalities $e(\mathcal{E}_j,\cal{B}_L)-\eta \leq e_m(\mathcal{E}_j) \leq e(\mathcal{E}_j,\cal{B}_L)$. Hence the two numbers differ by at most $\eta$. Let $\eta \to 0$.
\end{proof}

\subsection{Order of limits and growing memory}
\label{subsec:order}

For a matrix experiment $\mathcal{E}$ on $\M_n$ we have $f_n(\mathcal{E}) = 0$, by the identity code. Hence, for a sequence of matrix experiments of sizes $n_j$, a memory size which is allowed to grow with $j$ makes the question trivial as soon as it reaches $n_j$. The relevant quantities keep the memory size fixed while the input size grows, as in the iterated limits
\[
\lim_{m \to \infty}\liminf_{j \to \infty}e_m(\mathcal{E}_j)
\quad \text{and} \quad
\lim_{m \to \infty}\lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j) ,
\]
which exist by the monotonicity of Lemma~\ref{lem:retract}. By Corollary~\ref{cor:qhybrid}, the second one equals $\lim_{m \to \infty}e_m(\mathcal{E}_{\mathcal{U}})$, and Theorem~\ref{thm:qcomp} below identifies its vanishing with the injectivity of a von Neumann algebra attached to $\mathcal{E}_{\mathcal{U}}$. Since $\liminf_j t_j \leq \lim_{j \to \mathcal{U}}t_j$ for any bounded real sequence, a lower bound for the first iterated limit implies the same lower bound for the second one along every free ultrafilter. A memory size $m_j$ which is small compared with $n_j$ is not enough to make the problem nontrivial: Proposition~\ref{prop:growing} below gives sequences satisfying condition (G) for which exact recovery through $\M_{m_j}$ is possible with $\tfrac{m_j}{n_j} \to 0$.


\section{Minimal sufficiency, injectivity and recovery}
\label{sec:injectivity}

In this section we identify the experiments which can be compressed with vanishing error into finite memories: they are those whose minimal sufficient algebra is injective (Theorem~\ref{thm:qcomp}). We then compare the recovery of the two coefficients of a pair with the recovery of eight states built from them, and we deduce the uniform lower bound of Theorem~\ref{thm:qrate-em} from the obstruction of \cite{ArhA} recalled in Fact~\ref{fact:qrate}.

\subsection{Separability of the minimal sufficient algebra}
\label{subsec:separable}

\begin{lemma}
\label{lem:qsep}
The minimal sufficient algebra of any experiment with finitely many labels has separable predual.
\end{lemma}

\begin{proof}
Let $(\cal{N},(\nu_i)_{i=1}^k)$ be a minimal sufficient experiment. By Fact~\ref{fact:kuramochi}, its average state $\nu$ is faithful. Put $\nu'_i \ov{\mathrm{def}}{=} \tfrac{1}{2}(\nu_i+\nu)$, a faithful normal state. A normal ucp map $T \co \cal{N} \to \cal{N}$ preserves each $\nu'_i$ if and only if it preserves each $\nu_i$, since the average of the $\nu'_i$ is $\nu$ and $\nu_i = 2\nu'_i-\nu$. Hence $(\cal{N},(\nu'_i)_i)$ is minimal sufficient as well. Since $\nu = \tfrac{1}{k}\sum_{i=1}^k\nu'_i$ is a convex combination of the $\nu'_i$ and is faithful, the family $(\nu'_i)_i$ is dominated by the faithful normal state $\nu$ in the sense of \cite[p.~264]{JP}.

For $1 \leq i \leq k$ let $(u_{i,t})_{t \in \R}$ be the Connes cocycle $[D\nu'_i:D\nu]_t$. By the cocycle derivative theorem \cite[Theorem VIII.3.3 p.~111]{Tak2}, it is a $\sigma$-strongly continuous family of unitaries of $\cal{N}$. Let $\cal{N}_0$ be the von Neumann subalgebra of $\cal{N}$ generated by all the $u_{i,t}$. By the equivalence of conditions (iv) and (v) in \cite[Theorem 1 p.~265]{JP}, the generalized conditional expectation $E_\nu \co \cal{N} \to \cal{N}_0$ of Accardi and Cecchini leaves each $\nu'_i$ invariant. A detailed proof for general von Neumann algebras is not given in \cite{JP}. For faithful states, which is our situation, this implication is the implication (i) $\Rightarrow$ (v) of the corollary on p.~105 of \cite{Pet88}, which follows from \cite[Theorem 3 p.~102]{Pet88}, applied to the pairs $(\nu'_i,\nu)$, since $\cal{N}_0$ contains $[D\nu'_i:D\nu]_t$ for every $t$. Indeed both states are faithful and normal, as required by the convention of \cite[p.~98]{Pet88}, and the inclusion $\cal{N}_0 \subset \cal{N}$ is a faithful normal unital $*$-homomorphism, hence a channel in the sense of \cite[p.~99]{Pet88}. By \cite[Theorem 3.5 p.~255]{AC82}, $E_\nu$ is normal, unital and completely positive. Composed with the inclusion $\cal{N}_0 \subset \cal{N}$, it gives a normal ucp map $T \co \cal{N} \to \cal{N}$ preserving each $\nu'_i$. By minimal sufficiency $T = \Id_{\cal{N}}$, hence $\cal{N} = T(\cal{N}) \subset \cal{N}_0$, that is $\cal{N}_0 = \cal{N}$.

We also give a direct proof of the equality $\cal{N}_0 = \cal{N}$, which uses neither \cite{JP} nor \cite{Pet88} nor \cite{AC82}. For $s,t \in \R$, the cocycle identity $u_{i,s+t} = u_{i,s}\sigma_s^\nu(u_{i,t})$ gives $\sigma_s^\nu(u_{i,t}) = u_{i,s}^*u_{i,s+t} \in \cal{N}_0$. Hence $\sigma_s^\nu(\cal{N}_0) \subset \cal{N}_0$ for any $s \in \R$, with equality by applying this to $-s$. By Takesaki's theorem \cite[Theorem IX.4.2 pp.~211--212]{Tak2} there is a normal conditional expectation $\E \co \cal{N} \to \cal{N}_0$ with $\nu \circ \E = \nu$. We show that $\nu'_i \circ \E = \nu'_i$ for each $i$. Let $x \in \cal{N}$ and put $x_0 \ov{\mathrm{def}}{=} x-\E(x)$, so that $\E(x_0) = 0$. By the characterization of the cocycle derivative in \cite[Theorem VIII.3.3 p.~111]{Tak2}, there is a bounded continuous function $F$ on the strip $\{z \in \Cbb : 0 \leq \Im z \leq 1\}$, holomorphic in its interior, such that
\[
F(t) = \nu'_i(u_{i,t}x_0)
\quad \text{and} \quad
F(t+\i) = \nu(x_0u_{i,t}) ,\quad t \in \R .
\]
For instance, if $\cal{N} = \M_n$ and if $\nu'_i$ and $\nu$ are given by the invertible densities $b$ and $a$, then $u_{i,t} = b^{\i t}a^{-\i t}$ and $F(z) = \Tr(b^{1+\i z}a^{-\i z}x_0)$. Since $u_{i,t} \in \cal{N}_0$, the bimodularity of $\E$ gives
\[
F(t+\i) = \nu(x_0u_{i,t}) = \nu\big(\E(x_0u_{i,t})\big) = \nu\big(\E(x_0)u_{i,t}\big) = 0 ,\quad t \in \R .
\]
A bounded holomorphic function on the strip which extends continuously by zero to one of the two boundary lines vanishes identically, by the reflection principle and the identity theorem. Hence $F = 0$, and $t = 0$ gives $\nu'_i(x_0) = 0$, that is $\nu'_i(\E(x)) = \nu'_i(x)$. Thus $\E$, regarded as a map from $\cal{N}$ to $\cal{N}$, is a normal ucp map preserving each $\nu'_i$. By minimal sufficiency it is the identity map, and we obtain again $\cal{N}_0 = \cal{N}$.

By $\sigma$-strong continuity, each $u_{i,t}$ with $t \in \R$ is a $\sigma$-strong limit of elements $u_{i,t'}$ with rational $t'$. Hence $\cal{N}$ is generated by the countable family $\{u_{i,t} : 1 \leq i \leq k,\ t \in \mathbb{Q}\}$. Let $\cal{C}$ be the countable set of noncommutative polynomials with coefficients in $\mathbb{Q}+\i\mathbb{Q}$ in these elements and their adjoints. Its complex span is a unital $*$-algebra, which is strongly dense in $\cal{N}$ by the bicommutant theorem. Consider $\cal{N}$ in the GNS representation of $\nu$, with cyclic vector $\Omega_\nu$. For any $x \in \cal{N}$ there is a net $x_\gamma$ in this span with $x_\gamma\Omega_\nu \to x\Omega_\nu$, and each $x_\gamma\Omega_\nu$ is a limit of vectors $c\Omega_\nu$ with $c \in \cal{C}$. Hence the countable set $\cal{C}\Omega_\nu$ is dense in $\L^2(\cal{N},\nu)$, which is therefore separable. Let $D$ be a countable dense subset of $\L^2(\cal{N},\nu)$. The vector functionals $\omega_{\xi,\zeta}(x) \ov{\mathrm{def}}{=} \la x\xi,\zeta\ra$ satisfy $\|\omega_{\xi,\zeta}-\omega_{\xi',\zeta'}\| \leq \|\xi-\xi'\|\|\zeta\|+\|\xi'\|\|\zeta-\zeta'\|$, so that the rational span of $\{\omega_{\xi,\zeta}|_{\cal{N}} : \xi,\zeta \in D\}$ is dense in the span of all vector functionals. The latter is dense in $\cal{N}_*$: otherwise the Hahn--Banach theorem would give a nonzero $x \in \cal{N}$ with $\la x\xi,\zeta\ra = 0$ for all vectors $\xi,\zeta$. Hence $\cal{N}_*$ is separable.
\end{proof}

\subsection{Compression and injectivity}
\label{subsec:qcomp}

\begin{thm}
\label{thm:qcomp}
Let $\mathcal{E}$ be an experiment with finitely many labels.
\begin{enumerate}
\item We have $\inf_{m \geq 1}e_m(\mathcal{E}) = \inf_{d \geq 1}f_d(\mathcal{E}) = \lim_{d \to \infty}f_d(\mathcal{E})$.
\item This common value is zero if and only if the minimal sufficient algebra of $\mathcal{E}$ is injective, if and only if $\inf_{d \geq 1}\Delta_d(\mathcal{E}) = 0$, that is if and only if $\mathcal{E}$ is a limit for the Le Cam distance of experiments on matrix algebras.
\item For every sequence $(\mathcal{E}_j)_{j \geq 1}$ of matrix experiments with a fixed number of labels and every free ultrafilter $\mathcal{U}$,
\begin{equation}
\label{eq:qcriterion}
\lim_{m \to \infty}\lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j) = \lim_{d \to \infty}f_d(\mathcal{E}_{\mathcal{U}}) .
\end{equation}
In particular the left-hand side vanishes if and only if the minimal sufficient algebra of $\mathcal{E}_{\mathcal{U}}$ is injective.
\end{enumerate}
\end{thm}

\begin{proof}
1. The functions $m \mapsto e_m(\mathcal{E})$ and $d \mapsto f_d(\mathcal{E})$ are nonincreasing by Lemma~\ref{lem:retract}, so that their infima are limits. Since $e_m \leq f_m$, we have $\inf_me_m \leq \inf_df_d$. Conversely, \eqref{eq:qmerge-ineq} gives $\inf_df_d \leq f_{d(k,m,\eta)} \leq e_m+\eta$ for any $m$ and $\eta > 0$, where $k$ is the number of labels. Letting $\eta \to 0$ and taking the infimum over $m$ proves the first assertion.

3. For each $m$, Corollary~\ref{cor:qhybrid} gives $\lim_{j \to \mathcal{U}}e_m(\mathcal{E}_j) = e_m(\mathcal{E}_{\mathcal{U}})$. Taking the limit in $m$ and using the first assertion for $\mathcal{E}_{\mathcal{U}}$ gives \eqref{eq:qcriterion}. The last assertion follows from the second one applied to $\mathcal{E}_{\mathcal{U}}$.

2. The equivalence with the Le Cam condition follows from Proposition~\ref{prop:lecam}, which gives $\inf_d\Delta_d \leq \inf_df_d \leq 2\inf_d\Delta_d$. By Fact~\ref{fact:kuramochi} and Lemma~\ref{lem:cp-invariance}, $\mathcal{E}$ has the same errors as a minimal sufficient experiment $(\cal{N},(\nu_i)_{i=1}^k)$, whose average state $\nu$ is faithful. It remains to show that $\inf_df_d$ vanishes on this experiment if and only if $\cal{N}$ is injective.

\emph{Step 1: from compression to injectivity.} Suppose that $\inf_df_d = 0$ on $(\cal{N},(\nu_i)_i)$. For each integer $r \geq 1$ choose an integer $d_r \geq 1$ and a code $(\Gamma_r,\Psi_r)$ through $\M_{d_r}$ with $\max_i\|\Psi_r\Gamma_r(\nu_i)-\nu_i\| < \tfrac{1}{r}$. The Heisenberg maps $A_r \ov{\mathrm{def}}{=} \Gamma_r^\dagger \co \M_{d_r} \to \cal{N}$ and $B_r \ov{\mathrm{def}}{=} \Psi_r^\dagger \co \cal{N} \to \M_{d_r}$ are normal and ucp, and $T_r \ov{\mathrm{def}}{=} A_rB_r$ satisfies $\nu_i \circ T_r = \Psi_r\Gamma_r(\nu_i)$. As in Step 2 of the proof of Lemma~\ref{lem:ergodic}, Tychonoff's theorem gives a subnet $(T_{r_\alpha})_\alpha$ with $r_\alpha \to \infty$ converging pointwise ultraweakly to a ucp map $T \co \cal{N} \to \cal{N}$. For $x \in \cal{N}$ we have $|\nu_i(T_{r_\alpha}(x))-\nu_i(x)| \leq \tfrac{\|x\|}{r_\alpha}$, so that $\nu_i \circ T = \nu_i$ for each $i$, by normality of $\nu_i$. As in Step 3 of the proof of Lemma~\ref{lem:ergodic}, faithfulness of $\nu$ shows that $T$ is normal. Indeed, if $0 \leq x_\gamma \uparrow x$, then $y \ov{\mathrm{def}}{=} \sup_\gamma T(x_\gamma) \leq T(x)$ and $\nu(y) = \sup_\gamma\nu(x_\gamma) = \nu(x) = \nu(T(x))$, hence $y = T(x)$. By minimal sufficiency $T = \Id_{\cal{N}}$. Hence the net $(A_{r_\alpha},B_{r_\alpha})_\alpha$ satisfies (S3), and $\cal{N}$ is injective by Subsection~\ref{subsec:injective-prelim}. The last implication can also be checked directly. Let $\cal{N}$ act on a Hilbert space $H$. By Lemma~\ref{lem:choi}, the functional $F_{B_{r_\alpha}}$ is a state on $\M_{d_{r_\alpha}} \ot \cal{N}$. We extend it to a state $\widetilde F_\alpha$ on the C$^*$-algebra $\M_{d_{r_\alpha}} \ot \B(H)$, which has the same unit. Since $\widetilde F_\alpha(e_{ab} \ot 1) = F_{B_{r_\alpha}}(e_{ab} \ot 1) = \tfrac{\delta_{ab}}{d_{r_\alpha}}$, Lemma~\ref{lem:choi} applied to $\B(H)$ gives a ucp map $\widetilde B_\alpha \co \B(H) \to \M_{d_{r_\alpha}}$ which extends $B_{r_\alpha}$. By compactness, a subnet of the ucp maps $A_{r_\alpha}\widetilde B_\alpha \co \B(H) \to \cal{N}$ converges pointwise ultraweakly to a ucp map $P \co \B(H) \to \cal{N}$. For $x \in \cal{N}$, the element $P(x)$ is the limit of $A_{r_\alpha}B_{r_\alpha}(x)$, that is $P(x) = x$. Hence $P$ is a projection of norm one from $\B(H)$ onto $\cal{N}$.

\emph{Step 2: from injectivity to compression.} Suppose that $\cal{N}$ is injective, hence satisfies (S3), and let $\eta > 0$. Lemma~\ref{lem:convex-code}, applied to $\psi_i \ov{\mathrm{def}}{=} \nu_i$, gives normal ucp maps $B \co \cal{N} \to \M_d$ and $A \co \M_d \to \cal{N}$ with $\|\nu_i \circ AB-\nu_i\| < \eta$. The channels $\Gamma \ov{\mathrm{def}}{=} A_* \co \cal{N}_* \to (\M_d)_*$ and $\Psi \ov{\mathrm{def}}{=} B_* \co (\M_d)_* \to \cal{N}_*$ satisfy $\Psi\Gamma(\nu_i) = \nu_i \circ AB$. Hence $f_d < \eta$ on $(\cal{N},(\nu_i)_i)$, and $\inf_df_d = 0$.
\end{proof}

\begin{remark}
\label{rem:qcomp}
\normalfont
1. If the algebra $\cal{M}$ of an experiment $\mathcal{E}$ is itself injective, Lemma~\ref{lem:convex-code} applied to the states of $\mathcal{E}$ gives $\inf_df_d(\mathcal{E}) = 0$ directly. The converse fails, since an experiment whose states coincide has a one-dimensional minimal sufficient algebra, whatever $\cal{M}$ is. Theorem~\ref{thm:qcomp} shows that the relevant algebra is the minimal sufficient one, which only depends on the CP equivalence class of the experiment. Injectivity passes from the algebra of an experiment to its minimal sufficient algebra. Indeed, let $\Lambda \co \cal{M}_* \to \cal{N}_*$ and $\Lambda' \co \cal{N}_* \to \cal{M}_*$ be channels which exchange, label by label, the states of $\mathcal{E}$ and those of a minimal sufficient experiment on $\cal{N}$. The channel $\Lambda\Lambda'$ fixes the states of this minimal sufficient experiment, hence $\Lambda'^\dagger\Lambda^\dagger = (\Lambda\Lambda')^\dagger = \Id_{\cal{N}}$. If the maps $B_\alpha$ and $A_\alpha$ satisfy (S3) for $\cal{M}$, then the normal ucp maps $B_\alpha\Lambda^\dagger \co \cal{N} \to \M_{d_\alpha}$ and $\Lambda'^\dagger A_\alpha \co \M_{d_\alpha} \to \cal{N}$ satisfy (S3) for $\cal{N}$, since $\Lambda'^\dagger$ is ultraweakly continuous.

2. Theorem~\ref{thm:qcomp} does not give a rate. For a single experiment with $\inf_df_d(\mathcal{E}) = 0$, the dimension $d$ needed to reach a prescribed error is not controlled by the proof, which uses the net of (S3) and a compactness argument. For a sequence of matrix experiments, \eqref{eq:qcriterion} only concerns the iterated limit, first along $\mathcal{U}$ and then in $m$.

3. In the second step, the convex combination provided by Lemma~\ref{lem:convex-code} is realized by a direct sum of the intermediate matrix algebras, with the weights on the encoding side. Indeed, in the notation of that lemma, $A_*(\psi) = \bigoplus_{l=1}^L t_l(A_{\alpha_l})_*(\psi)$ and $B_*(\bigoplus_{l=1}^L z_l) = \sum_{l=1}^L(B_{\alpha_l})_*(z_l)$. Thus the encoder chooses the block $l$ with probability $t_l$ and the decoder applies the corresponding channel to that block. No classical randomness shared between the encoder and the decoder is needed.
\end{remark}

\subsection{Coefficients and states}
\label{subsec:coefficients}

The obstruction of Fact~\ref{fact:qrate} concerns the two coefficients of a pair. We attach to a pair an experiment with eight labels.

\begin{defi}
\label{def:eight}
Let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices. Put $a_1 \ov{\mathrm{def}}{=} \Re b_1$, $a_2 \ov{\mathrm{def}}{=} \Im b_1$, $a_3 \ov{\mathrm{def}}{=} \Re b_2$ and $a_4 \ov{\mathrm{def}}{=} \Im b_2$. For $1 \leq r \leq 4$ write $a_r = a_{r,+}-a_{r,-}$ with $a_{r,\pm} \geq 0$ and $a_{r,+}a_{r,-} = 0$, and put $t_{r,\pm} \ov{\mathrm{def}}{=} \Tr(a_{r,\pm})$. Let $\rho_{r,\pm} \ov{\mathrm{def}}{=} t_{r,\pm}^{-1}a_{r,\pm}$ if $t_{r,\pm} > 0$ and $\rho_{r,\pm} \ov{\mathrm{def}}{=} \tfrac{1}{n}I_n$ otherwise. The experiment $\mathcal{E}(\bd)$ is the matrix experiment on $\M_n$ with the eight densities $\rho_{r,\sigma}$, $1 \leq r \leq 4$, $\sigma \in \{+,-\}$.
\end{defi}

By construction,
\begin{equation}
\label{eq:eight}
b_1 = \sum_{\sigma = \pm}\sigma\big(t_{1,\sigma}\rho_{1,\sigma}+\i t_{2,\sigma}\rho_{2,\sigma}\big) ,
\quad
b_2 = \sum_{\sigma = \pm}\sigma\big(t_{3,\sigma}\rho_{3,\sigma}+\i t_{4,\sigma}\rho_{4,\sigma}\big) ,
\end{equation}
where $\sigma$ is read as $\pm 1$, and a zero mass $t_{r,\sigma} = 0$ has a zero coefficient. Moreover $t_{r,+}+t_{r,-} = \|a_r\|_1$ and $\|\Re b\|_1,\|\Im b\|_1 \leq \|b\|_1$, so that
\begin{equation}
\label{eq:eight-mass}
\sum_{r=1}^4\sum_{\sigma = \pm}t_{r,\sigma} \leq 2(\|b_1\|_1+\|b_2\|_1) .
\end{equation}

\begin{lemma}
\label{lem:labels-coefficients}
Let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices, let $X_1,\ldots,X_p$ be densities of size $n$ and let $\kappa_{ic} \in \Cbb$ satisfy $b_i = \sum_{c=1}^p\kappa_{ic}X_c$ for $i = 1,2$. For any channel $R$ on $(\M_n)_*$ with $\max_c\|R(X_c)-X_c\|_1 \leq e$, we have $\sum_{i=1}^2\|R(b_i)-b_i\|_1 \leq e\sum_{i,c}|\kappa_{ic}|$. For the eight densities of $\mathcal{E}(\bd)$ this gives $\sum_{i=1}^2\|R(b_i)-b_i\|_1 \leq 2e(\|b_1\|_1+\|b_2\|_1)$.
\end{lemma}

\begin{proof}
By linearity, $\|R(b_i)-b_i\|_1 \leq \sum_c|\kappa_{ic}|\|R(X_c)-X_c\|_1 \leq e\sum_c|\kappa_{ic}|$. For $\mathcal{E}(\bd)$ the coefficients are given by \eqref{eq:eight}, their moduli are the masses $t_{r,\sigma}$, and \eqref{eq:eight-mass} applies.
\end{proof}

\begin{prop}
\label{prop:beta-recovery}
For any pair $\bd$ of square matrices and any integer $m \geq 1$, we have $\varrho_m(\bd) \leq 2\beta_m(\bd)$. Consequently, for any sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G) and any $m \geq 1$,
\[
\liminf_{j \to \infty}\beta_m(\bd^{(j)}) \geq \frac{\epsi_0}{2} ,
\]
with the constant $\epsi_0$ of Fact~\ref{fact:qrate}.
\end{prop}

Thus the obstruction of Fact~\ref{fact:qrate} implies the conclusion of Fact~\ref{fact:uniform} with the constant $\tfrac{\epsi_0}{2}$.

\begin{proof}
Let $\bd = (b_1,b_2)$ be of size $n$. Let $h \in \M_r$ be a density, $U \in \M_{nr}$ a unitary and $\ad = (a_1,a_2)$ a pair which is block diagonal for a partition $\{1,\ldots,nr\} = J_1 \sqcup \cdots \sqcup J_p$ with $|J_q| \leq m$, and put $\beta \ov{\mathrm{def}}{=} \sum_{i=1}^2\|U(b_i \ot h)U^*-a_i\|_1$. Let $P_q$ be the coordinate projection onto $\ell^2_{J_q}$. The algebra $\cal{B}$ of the matrices of $\M_{nr}$ commuting with all $P_q$ is a memory algebra isomorphic to $\bigoplus_{q=1}^p\M_{|J_q|}$, with blocks of size at most $m$. As in Subsection~\ref{subsec:channels}, the pinching $\pi \co (\M_{nr})_* \to \cal{B}_*$, $z \mapsto (P_qzP_q)_q$, and the block inclusion $\iota \co \cal{B}_* \to (\M_{nr})_*$ are channels, and $\iota\pi(z) = \sum_qP_qzP_q$. Define the encoder and the decoder by
\[
\Gamma(z) \ov{\mathrm{def}}{=} \pi\big(U(z \ot h)U^*\big) ,
\quad
\Psi(w) \ov{\mathrm{def}}{=} \Tr_2\big(U^*\iota(w)U\big) ,
\]
where $\Tr_2 \co (\M_n \ot \M_r)_* \to (\M_n)_*$ is the partial trace over the second factor. Both are compositions of channels of Subsection~\ref{subsec:channels} with unitary conjugations, hence channels. Put $Z_i \ov{\mathrm{def}}{=} U(b_i \ot h)U^*$. Since $\Tr(h) = 1$, we have $b_i = \Tr_2(b_i \ot h) = \Tr_2(U^*Z_iU)$, hence
\[
\|\Psi\Gamma(b_i)-b_i\|_1 = \big\|\Tr_2\big(U^*(\iota\pi(Z_i)-Z_i)U\big)\big\|_1 \leq \|\iota\pi(Z_i)-Z_i\|_1 ,
\]
by contractivity of the channel $z \mapsto \Tr_2(U^*zU)$. Since $a_i$ is block diagonal, $\iota\pi(a_i) = a_i$, and the contractivity of $\iota\pi$ gives
\[
\|\iota\pi(Z_i)-Z_i\|_1 \leq \|\iota\pi(Z_i-a_i)\|_1+\|a_i-Z_i\|_1 \leq 2\|Z_i-a_i\|_1 .
\]
Summing over $i$, $\varrho_m(\bd) \leq \sum_i\|\Psi\Gamma(b_i)-b_i\|_1 \leq 2\beta$. Taking the infimum over $(h,U,\ad)$ proves $\varrho_m(\bd) \leq 2\beta_m(\bd)$. The last assertion follows from Fact~\ref{fact:qrate}.
\end{proof}

\subsection{A uniform lower bound for eight states}
\label{subsec:eight-states}

\begin{thm}
\label{thm:qrate-em}
For any pair $\bd$ of square matrices with $\|b_1\|_1+\|b_2\|_1 > 0$ and any integer $m \geq 1$,
\begin{equation}
\label{eq:em-varrho}
e_m(\mathcal{E}(\bd)) \geq \frac{\varrho_m(\bd)}{2(\|b_1\|_1+\|b_2\|_1)} .
\end{equation}
Consequently, with the constant $\epsi_0$ of Fact~\ref{fact:qrate}, for every sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G),
\begin{equation}
\label{eq:qrate-em}
\inf_{m \geq 1}\liminf_{j \to \infty}e_m(\mathcal{E}(\bd^{(j)})) \geq \frac{\epsi_0}{4} .
\end{equation}
The same bound holds if the normalized identity used for a zero mass in Definition~\ref{def:eight} is replaced by arbitrary densities.
\end{thm}

\begin{proof}
Let $(\Gamma,\Psi)$ be a code for $\mathcal{E}(\bd)$ through a memory algebra with blocks of size at most $m$, with error $e$. By Lemma~\ref{lem:labels-coefficients} applied to $R \ov{\mathrm{def}}{=} \Psi\Gamma$, we have $\varrho_m(\bd) \leq \sum_i\|\Psi\Gamma(b_i)-b_i\|_1 \leq 2e(\|b_1\|_1+\|b_2\|_1)$. Taking the infimum over the codes gives \eqref{eq:em-varrho}. Let $(\bd^{(j)})_j$ satisfy (G). Then $\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1 \to 2$, by Subsection~\ref{subsec:oh-prelim}. In particular the denominator in \eqref{eq:em-varrho} is positive for all sufficiently large $j$ and tends to $4$. Hence, for any fixed $m$,
\[
\liminf_{j \to \infty}e_m(\mathcal{E}(\bd^{(j)})) \geq \frac{1}{4}\liminf_{j \to \infty}\varrho_m(\bd^{(j)}) \geq \frac{\epsi_0}{4} ,
\]
by Fact~\ref{fact:qrate}. The densities used for a zero mass have a zero coefficient in \eqref{eq:eight}, so that the argument does not depend on them.
\end{proof}

The constant $\epsi_0$ is not explicit, and neither is the bound \eqref{eq:qrate-em}. The denominator $4$ is the product of two factors two. The first one comes from the inequality $\|\Re b\|_1+\|\Im b\|_1 \leq 2\|b\|_1$, which is an equality for $b = e_{12} \in \M_2$, and the second one is the limit of $\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1$. The second assertion is not a consequence of the injectivity criterion of Theorem~\ref{thm:qcomp} alone: once non-injectivity is known, that criterion gives, for every free ultrafilter, a positive limit which may depend on the sequence and on the ultrafilter (Corollary~\ref{cor:qoh} below), whereas \eqref{eq:qrate-em} is a single bound for all sequences, all ultrafilters and all block sizes.

\begin{remark}
\label{rem:qrate-universal}
\normalfont
We record how the different forms of uniformity in \eqref{eq:qrate-em} are related.

1. A single constant for all sequences is equivalent to a positive constant for each sequence, uniform over the block size. Indeed, suppose that for each sequence $\bd = (\bd^{(j)})_{j \geq 1}$ satisfying (G) the number $c(\bd) \ov{\mathrm{def}}{=} \inf_m\liminf_je_m(\mathcal{E}(\bd^{(j)}))$ is positive, but that $\inf_{\bd}c(\bd) = 0$. For each integer $r \geq 1$ choose a sequence $\bd_r = (\bd_r^{(j)})_j$ satisfying (G) with $c(\bd_r) < \tfrac{1}{r}$, and then an integer $m_r$ with $\liminf_je_{m_r}(\mathcal{E}(\bd_r^{(j)})) < \tfrac{1}{r}$. At stage $N \geq 1$ choose, for each $r \leq N$, an index $j(r,N)$ with $e_{m_r}(\mathcal{E}(\bd_r^{(j(r,N))})) < \tfrac{1}{r}$ and $\epsi_s(\bd_r^{(j(r,N))}) < \tfrac{1}{N}$ for $1 \leq s \leq N$. This is possible since the first condition holds for infinitely many $j$ and the second one for all large $j$. Concatenating the finite lists $(\bd_r^{(j(r,N))})_{r \leq N}$ for $N = 1,2,\ldots$ gives a sequence satisfying (G): for a fixed level $s$, all terms of the stages $N \geq s$ have discrepancy less than $\tfrac{1}{N}$ at that level. For each $r$, the terms with index $(r,N)$, $N \geq r$, occur infinitely often and have errors less than $\tfrac{1}{r}$ at the size $m_r$. Hence the infimum over $m$ of the lower limits for this sequence is zero, a contradiction.

2. For a prescribed number $\theta$, the inequality $\inf_m\liminf_je_m(\mathcal{E}(\bd^{(j)})) \geq \theta$ is equivalent to $\lim_{j \to \mathcal{U}}e_m(\mathcal{E}(\bd^{(j)})) \geq \theta$ for every $m$ and every free ultrafilter $\mathcal{U}$. Indeed $\lim_{j \to \mathcal{U}}t_j \geq \liminf_jt_j$ for any bounded real sequence, and conversely a bounded real sequence has a free ultrafilter along which its limit is its lower limit, namely any ultrafilter containing the cofinite sets and the sets $\{j : t_j < \liminf_lt_l+\tfrac{1}{p}\}$, $p \geq 1$. Such an ultrafilter exists, since these sets are infinite and the family has the finite intersection property, and it is free. The ultrafilter may depend on $m$.
\end{remark}

The next proposition is a finite form of \eqref{eq:qrate-em}. It gives no rate.

\begin{prop}
\label{prop:qrate-finite}
Let $m \geq 1$ be an integer and let $0 < \theta < \tfrac{\epsi_0}{4}$. There is an integer $N \geq 1$ such that every pair $\bd$ of square matrices of any size with $\epsi_s(\bd) < \tfrac{1}{N}$ for $1 \leq s \leq N$ satisfies $e_m(\mathcal{E}(\bd)) \geq \theta$.
\end{prop}

\begin{proof}
Otherwise, for each $N \geq 1$ there is a pair $\bd^{(N)}$ with $\epsi_s(\bd^{(N)}) < \tfrac{1}{N}$ for $1 \leq s \leq N$ and $e_m(\mathcal{E}(\bd^{(N)})) < \theta$. For a fixed $s$ we have $\epsi_s(\bd^{(N)}) < \tfrac{1}{N}$ for $N \geq s$, so that the sequence $(\bd^{(N)})_N$ satisfies (G). Its lower limit at the size $m$ is at most $\theta < \tfrac{\epsi_0}{4}$, which contradicts Theorem~\ref{thm:qrate-em}.
\end{proof}

The number $N$ depends on $m$ and $\theta$ through a compactness argument, and the proof gives no bound on $N$. Neither does it give a lower bound for codes whose block size is proportional to the input size. Proposition~\ref{prop:growing} below shows that no such bound can hold in general.


\section{Experiments from the operator Hilbert plane}
\label{sec:oh}

In this section we apply the preceding results to the eight states attached to matrix models of $\OH_2$. We show that the limiting experiments carry a copy of $\OH_2$ in the predual of their minimal sufficient algebra (Corollary~\ref{cor:qoh}), we relate compression to the block approximation number $\beta_m$ through the stability modulus of \cite{ArhC} (Corollary~\ref{cor:qbeta}), which gives a second proof of the obstruction for injective algebras (Proposition~\ref{prop:main-alt}), and we show that growing quantum memories can be small compared with the input dimension and still suffice (Proposition~\ref{prop:growing}).

\subsection{Matrix norms in the limiting experiment}
\label{subsec:levels}

We use the notation of Subsection~\ref{subsec:limiting}. The next lemma passes the matrix norms of normal functionals through the ultraproduct. For the complete isometry at $p = 1$ compare the ultrapower result of \cite[Proposition~5.2 p.~67]{Ray}. We give the argument in the trace pairing.

\begin{lemma}
\label{lem:qlevels}
Let $s \geq 1$ and, for each $j$, let $[b_{ab}^{(j)}]_{a,b=1}^s \in \M_s((\M_{n_j})_*)$, with $\sup_j\max_{a,b}\|b_{ab}^{(j)}\|_1 < \infty$. Let $b_{ab} \ov{\mathrm{def}}{=} [b_{ab}^{(j)}] \in \cal{M}_*$ be the classes given by Lemma~\ref{lem:qdual}. Then
\[
\big\|[b_{ab}]\big\|_{\M_s(\cal{M}_*)} = \lim_{j \to \mathcal{U}}\big\|[b_{ab}^{(j)}]\big\|_{\M_s((\M_{n_j})_*)} .
\]
\end{lemma}

\begin{proof}
Let $L \co \cal{M} \to \M_s$, $z \mapsto [b_{ab}(z)]$, and $L_j \co \M_{n_j} \to \M_s$, $x \mapsto [\Tr(b_{ab}^{(j)}x)]$. By Subsection~\ref{subsec:oh-prelim}, the two norms of the statement are $\|L\|_\cb$ and $\|L_j\|_\cb$, and by Smith's lemma they are the norms of the amplifications $\Id_{\M_s} \ot L$ and $\Id_{\M_s} \ot L_j$. The numbers $\|L_j\|_\cb \leq \sum_{a,b}\|b_{ab}^{(j)}\|_1$ are bounded. Let $X_j = [x_{uv,j}]_{u,v=1}^s \in \M_s(\M_{n_j})$ be bounded and put $X \ov{\mathrm{def}}{=} [X_j] \in \M_s \ot \mathcal{A}$. Then $(\Id_{\M_s} \ot L)(X)$ is the $s^2 \times s^2$ matrix with entries $b_{ab}([x_{uv,j}]) = \lim_{j \to \mathcal{U}}\Tr(b_{ab}^{(j)}x_{uv,j})$, by \eqref{eq:qdual}. Hence
\begin{equation}
\label{eq:levels-limit}
(\Id_{\M_s} \ot L)(X) = \lim_{j \to \mathcal{U}}(\Id_{\M_s} \ot L_j)(X_j) \quad \text{in } \M_s(\M_s) .
\end{equation}
Choose contractions $X_j$ with $\|(\Id_{\M_s} \ot L_j)(X_j)\| \geq \|L_j\|_\cb-\tfrac{1}{j}$. Then $\|X\| = \lim_{j \to \mathcal{U}}\|X_j\| \leq 1$ by \eqref{eq:ultra-norm}, and \eqref{eq:levels-limit} gives $\|L\|_\cb \geq \lim_{j \to \mathcal{U}}\|L_j\|_\cb$. Conversely, let $X$ be a contraction of $\M_s \ot \mathcal{A}$ with bounded representatives $X_j$. Replacing $X_j$ by $\max(1,\|X_j\|)^{-1}X_j$ does not change the class, since $\lim_{j \to \mathcal{U}}\|X_j\| = \|X\| \leq 1$, and makes each $X_j$ contractive. Then \eqref{eq:levels-limit} gives $\|(\Id_{\M_s} \ot L)(X)\| \leq \lim_{j \to \mathcal{U}}\|L_j\|_\cb$. By the Kaplansky density theorem \cite[Theorem II.4.8 p.~82]{Tak1}, every contraction of $\M_s \ot \cal{M}$ is the strong$^*$ limit of a net of contractions of the $*$-algebra $\M_s \ot \mathcal{A}$. The map $\Id_{\M_s} \ot L$ is ultraweakly continuous, since its entries are normal functionals, and it has finite-dimensional range. Since bounded strongly convergent nets converge ultraweakly, the bound extends to the unit ball of $\M_s \ot \cal{M}$. This proves the reverse inequality.
\end{proof}

\subsection{The limiting experiments of the eight states}
\label{subsec:qoh}

\begin{cor}
\label{cor:qoh}
Let $(\bd^{(j)})_{j \geq 1}$ be a sequence of pairs of $n_j \times n_j$ matrices satisfying (G), let $\mathcal{U}$ be a free ultrafilter, let $\mathcal{E}_{\mathcal{U}}$ be the limiting experiment of the experiments $\mathcal{E}(\bd^{(j)})$ of Definition~\ref{def:eight}, and let $\cal{N}$ be its minimal sufficient algebra.
\begin{enumerate}
\item The linear map $e_l \mapsto [b_l^{(j)}]$, $l = 1,2$, is a complete isometry from $\OH_2$ into $\cal{M}_*$ with range in the linear span of the eight states of $\mathcal{E}_{\mathcal{U}}$, and $\cal{N}_*$ contains $\OH_2$ completely isometrically.
\item The algebra $\cal{N}$ has separable predual, and it is neither injective nor semifinite.
\item We have
\begin{equation}
\label{eq:qgap}
\lim_{d \to \infty}f_d(\mathcal{E}_{\mathcal{U}}) = \inf_{m \geq 1}\lim_{j \to \mathcal{U}}e_m(\mathcal{E}(\bd^{(j)})) \geq \frac{\epsi_0}{4} .
\end{equation}
\item There is a sequence satisfying (G) for which, for every $m \geq 1$, the ordinary limit $\lim_{j \to \infty}e_m(\mathcal{E}(\bd^{(j)}))$ exists, and the infimum over $m$ of these limits is at least $\tfrac{\epsi_0}{4}$.
\end{enumerate}
\end{cor}

\begin{proof}
1. Write $t_{r,\sigma}^{(j)}$, $\rho_{r,\sigma}^{(j)}$ and $a_r^{(j)}$ for the objects of Definition~\ref{def:eight} attached to $\bd^{(j)}$. By condition (G), $\|b_l^{(j)}\|_1 \to 1$ for $l = 1,2$. Hence the masses $t_{r,\sigma}^{(j)} \leq \|a_r^{(j)}\|_1 \leq \max_l\|b_l^{(j)}\|_1$ are bounded, and we put $t_{r,\sigma} \ov{\mathrm{def}}{=} \lim_{j \to \mathcal{U}}t_{r,\sigma}^{(j)}$ and $\omega_{r,\sigma} \ov{\mathrm{def}}{=} [\rho_{r,\sigma}^{(j)}]$, the states of $\mathcal{E}_{\mathcal{U}}$. Since $\|t_{r,\sigma}^{(j)}\rho_{r,\sigma}^{(j)}-t_{r,\sigma}\rho_{r,\sigma}^{(j)}\|_1 = |t_{r,\sigma}^{(j)}-t_{r,\sigma}|$ tends to zero along $\mathcal{U}$, \eqref{eq:eight} gives
\[
[a_r^{(j)}] = t_{r,+}\omega_{r,+}-t_{r,-}\omega_{r,-} ,
\quad
[b_l^{(j)}] = [a_{2l-1}^{(j)}]+\i[a_{2l}^{(j)}] \quad (l = 1,2) .
\]
In particular the choice made at zero mass has no effect on these identities. This choice may change the algebra $\cal{N}$, since the corresponding densities remain labels of the experiments, but the assertions of the corollary hold for any choice. For the first two assertions this holds since their proofs use these densities only through the identities above, and for the last two it follows from the last assertion of Theorem~\ref{thm:qrate-em}. Let $s \geq 1$ and $x = x_1 \ot e_1+x_2 \ot e_2 \in \M_s(\OH_2)$. Lemma~\ref{lem:qlevels}, applied to the entries of the matrices $\sum_lx_l \ot b_l^{(j)} \in \M_s((\M_{n_j})_*)$, whose classes are the entries of $\sum_lx_l \ot [b_l^{(j)}]$, gives
\[
\Big\|\sum_{l=1}^2x_l \ot [b_l^{(j)}]\Big\|_{\M_s(\cal{M}_*)} = \lim_{j \to \mathcal{U}}\Big\|\sum_{l=1}^2x_l \ot b_l^{(j)}\Big\|_{\M_s((\M_{n_j})_*)} = \|x\|_{\M_s(\OH_2)} ,
\]
since the difference between the norm at index $j$ and $\|x\|_{\M_s(\OH_2)}$ is at most $\epsi_s(\bd^{(j)})\|x\|_{\M_s(\OH_2)}$. This proves the first assertion for $\cal{M}_*$. Let $V \subset \cal{M}_*$ be the linear span of the eight states. By Fact~\ref{fact:kuramochi}, there are channels $\Lambda \co \cal{M}_* \to \cal{N}_*$ and $\Lambda' \co \cal{N}_* \to \cal{M}_*$ with $\Lambda'\Lambda(\omega_{r,\sigma}) = \omega_{r,\sigma}$ for all labels. By linearity $\Lambda'\Lambda$ is the identity on $V$. Since channels are complete contractions, for $y \in \M_s(V)$ we have
\[
\|y\| = \|(\Id_{\M_s} \ot \Lambda'\Lambda)(y)\| \leq \|(\Id_{\M_s} \ot \Lambda)(y)\| \leq \|y\| .
\]
Hence $\Lambda$ is completely isometric on $V$, and $e_l \mapsto \Lambda([b_l^{(j)}])$ is a complete isometry from $\OH_2$ into $\cal{N}_*$.

2. The predual of $\cal{N}$ is separable by Lemma~\ref{lem:qsep}. By the first part and Fact~\ref{fact:main}, $\cal{N}$ is neither injective nor semifinite. The last property means that $\cal{N}$ has a nonzero direct summand of type $\mathrm{III}$. We do not claim that $\cal{N}$ is a factor, nor that it has no semifinite direct summand.

3. The equality is \eqref{eq:qcriterion} together with the monotonicity in $m$. Since $\lim_{j \to \mathcal{U}}t_j \geq \liminf_jt_j$ for bounded real sequences, Theorem~\ref{thm:qrate-em} gives the lower bound. In particular Theorems~\ref{thm:qcomp} and \ref{thm:qrate-em} show directly that $\cal{N}$ is not injective, without invoking Fact~\ref{fact:main}. This argument rests on Fact~\ref{fact:qrate}, which is also the input of the proof of \cite[Theorem~1.3]{ArhA}.

4. Start with any sequence $(\bd^{(j)})_j$ given by Fact~\ref{fact:G-exists}, fix a free ultrafilter $\mathcal{U}$ and put $\lambda_m \ov{\mathrm{def}}{=} \lim_{j \to \mathcal{U}}e_m(\mathcal{E}(\bd^{(j)}))$. Put $j_0 \ov{\mathrm{def}}{=} 0$ and, for $r \geq 1$, choose $j_r > j_{r-1}$ with $|e_m(\mathcal{E}(\bd^{(j_r)}))-\lambda_m| < \tfrac{1}{r}$ for $1 \leq m \leq r$. This is possible, since each of these $r$ conditions holds on a member of $\mathcal{U}$, and so does the cofinite set $\{j : j > j_{r-1}\}$. The subsequence $(\bd^{(j_r)})_r$ satisfies (G), and for each fixed $m$ its errors converge to $\lambda_m \geq \tfrac{\epsi_0}{4}$, by the third part.
\end{proof}

\begin{remark}
\label{rem:incompressible}
\normalfont
Incompressible families of states were found by Wolff, Christandl, Durhuus, Hirche and Winter \cite{WCDHW}. We compare their families with the eight states of Definition~\ref{def:eight}, since the resource counted here is the largest block and not the total dimension. For two independent Haar unitaries $U_1,U_2$ of size $n$, let $X$ run over their real and imaginary parts, and consider, as in \cite[Proposition~8]{WCDHW} with $S = 2$, the eight densities $\tfrac{I_n \pm X}{\Tr(I_n \pm X)}$, with the probabilities $\tfrac{\Tr(I_n \pm X)}{8n}$. For a classical label, the trace norm error of the joint state of the label and the system is the weighted average of the label errors, with the weights of the labels, hence at most their maximum. By \cite[Proposition~8]{WCDHW} with $S = 2$, for $0 < \alpha < 1-\tfrac{\sqrt{3}}{2}$, with probability tending to one as $n \to \infty$, this joint error is at least $\tfrac{1}{2}(1-\tfrac{\sqrt{3}}{2}-\alpha)(1-\tfrac{d}{n})$ for all codes through $\M_d$ with $d \leq n$ simultaneously. Choose a sequence $\alpha_p \downarrow 0$ and, for each $p$, an integer $n(\alpha_p)$ such that the event of \cite[Proposition~8]{WCDHW} for the parameter $\alpha_p$ has positive probability for all $n \geq n(\alpha_p)$, with $n(\alpha_p)$ strictly increasing in $p$. For $n(\alpha_p) \leq n < n(\alpha_{p+1})$ choose a realization in this event for $\alpha_p$. For fixed $m$ and $\eta > 0$, Lemma~\ref{lem:qmerge} replaces any code with blocks of size at most $m$ by a code through $\M_{d(8,m,\eta)}$, at the cost $\eta$. Writing $\mathcal{F}_n$ for these experiments and $d \ov{\mathrm{def}}{=} d(8,m,\eta)$, we get, as soon as $n \geq d$ and $n(\alpha_p) \leq n < n(\alpha_{p+1})$,
\[
e_m(\mathcal{F}_n)+\eta \geq f_d(\mathcal{F}_n) \geq \frac{1}{2}\Big(1-\frac{\sqrt{3}}{2}-\alpha_p\Big)\Big(1-\frac{d}{n}\Big) .
\]
Letting $n \to \infty$ and then $\eta \to 0$, we obtain the lower bound $\tfrac{2-\sqrt{3}}{4}$ for $\liminf_ne_m$ for this family, for every $m$. The same argument applied to \cite[Proposition~9]{WCDHW} with three labels, built from the Hermitian logarithms of two independent Haar unitaries, gives the lower bound $\tfrac{2-\sqrt{3}}{7\pi^2}$. Indeed, for $L = 1$ the prefactor in \cite[Proposition~9]{WCDHW} is $\tfrac{2}{7\pi^2}(1-\tfrac{\sqrt{3}}{2}-\alpha_p)$ and we now use $d(3,m,\eta)$. There the three labels need not have equal weights, but the joint error is again a weighted average of the label errors, hence at most their maximum.

For $n \geq 2$, these random families are almost surely not of the form $\mathcal{E}(\bd)$ of Definition~\ref{def:eight}, whatever the labelling. Indeed, in $\mathcal{E}(\bd)$, for each $r$, either both masses $t_{r,\pm}$ are positive and then $\rho_{r,+}\rho_{r,-} = 0$, since $a_{r,+}a_{r,-} = 0$, or one of the two densities equals $\tfrac{1}{n}I_n$. On the other hand, almost surely no eigenvalue of $U_1$ or $U_2$ belongs to $\{1,-1,\i,-\i\}$, and neither the real nor the imaginary part of $U_1$ or $U_2$ is a scalar matrix, since the eigenvalues of a Haar unitary have a joint distribution with a density. Then the eight densities above are invertible and none of them equals $\tfrac{1}{n}I_n$, so that the product of any two of them is invertible, hence nonzero. Moreover, no sequence of trace normalized pairs $(\tfrac{1}{n}U_1,\tfrac{1}{n}U_2)$ satisfies the first level of (G): diagonalizing the unitary $U_1^*U_2$ with eigenvalues $\e^{\i\theta_q}$, we get
\[
\frac{1}{2\pi}\int_0^{2\pi}\frac{1}{n}\big\|U_1+\e^{\i t}U_2\big\|_1\d t = \frac{1}{n}\sum_{q=1}^n\frac{1}{2\pi}\int_0^{2\pi}|1+\e^{\i(t+\theta_q)}|\d t = \frac{1}{2\pi}\int_0^{2\pi}2\Big|\cos\frac{t}{2}\Big|\d t = \frac{4}{\pi} ,
\]
whereas condition (G) at the level one would give the limit $\|(1,\e^{\i t})\|_{\OH_2} = \sqrt{2}$ uniformly in $t$, and $\tfrac{4}{\pi} \neq \sqrt{2}$. In fact, testing the unit vectors $2^{-\frac{1}{2}}(1,\e^{\i t})$ and averaging yields $\epsi_1((\tfrac{1}{n}U_1,\tfrac{1}{n}U_2)) \geq 1-\tfrac{2\sqrt{2}}{\pi}$ for every $n$. In Theorem~\ref{thm:qrate-em} no distributional assumption is made on the pairs beyond (G), and the spectral input is the limiting spectral gap of \cite{ArhA} instead of the gap of random unitary channels proved by Hastings \cite{Has07}. Two-state families with a lower bound on the loss of mutual information for a fixed fractional reduction of the dimension are given by Song and Zong \cite[Theorem~1]{SZ}.
\end{remark}

\subsection{Compression and block approximation}
\label{subsec:qbeta}

Recall the catalytic unitary distance $d_{\mathrm{u}}$ and the modulus $\varpi_k$ of Fact~\ref{fact:stability}.

\begin{cor}
\label{cor:qbeta}
Let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices, let $X_1,\ldots,X_8$ be densities of size $n$ and let $\kappa_{ic} \in \Cbb$ satisfy $b_i = \sum_{c=1}^8\kappa_{ic}X_c$ for $i = 1,2$. For every code for the experiment $(\M_n,(X_c)_{c=1}^8)$ through a memory algebra with blocks of size at most $m$, with error $e$, we have
\begin{equation}
\label{eq:qbeta}
\beta_m(\bd) \leq \varpi_8(e)\sum_{i=1}^2\sum_{c=1}^8|\kappa_{ic}| .
\end{equation}
In particular, for every code for $\mathcal{E}(\bd)$ through a memory algebra with blocks of size at most $m$, with error $e$, we have $\beta_m(\bd) \leq 2\varpi_8(e)(\|b_1\|_1+\|b_2\|_1)$.
\end{cor}

\begin{proof}
Let $(\Gamma,\Psi)$ be the code, through $\cal{B} = \bigoplus_{\ell=1}^N\M_{d_\ell}$ with $d_\ell \leq m$. Put $d \ov{\mathrm{def}}{=} \sum_\ell d_\ell$ and consider the channels $\Phi \ov{\mathrm{def}}{=} \iota_{\cal{B}}\Gamma \co (\M_n)_* \to (\M_d)_*$ and $\Psi' \ov{\mathrm{def}}{=} \Psi\pi_{\cal{B}} \co (\M_d)_* \to (\M_n)_*$ of Subsection~\ref{subsec:channels}. Then $\Psi'\Phi = \Psi\Gamma$, so that $r(X,\Phi) \leq e$, where $X \ov{\mathrm{def}}{=} (X_1,\ldots,X_8)$. By Fact~\ref{fact:stability}, $d_{\mathrm{u}}(X,\Phi(X)) \leq \varpi_8(e)$. Put $Y_c \ov{\mathrm{def}}{=} \Phi(X_c)$. These densities are block diagonal for the partition of $\{1,\ldots,d\}$ into the consecutive intervals $I_\ell$ of lengths $d_\ell$.

Let $\epsi > 0$. By definition of $d_{\mathrm{u}}$ there are an integer $a \geq 1$, a density $h \in \M_a$ and a unitary $U$ on $\Cbb^{n_0} \ot \Cbb^a$, where $n_0 \ov{\mathrm{def}}{=} \max(n,d)$, such that
\begin{equation}
\label{eq:qbeta-comparison}
\big\|U(\tilde X_c \ot h)U^*-\tilde Y_c \ot h\big\|_1 \leq \varpi_8(e)+\epsi ,\quad 1 \leq c \leq 8 ,
\end{equation}
where $\tilde X_c$ and $\tilde Y_c$ denote the extensions by zero to the size $n_0$. Let $h = V\diag(h_1,\ldots,h_a)V^*$ with $V$ unitary. Replacing $U$ by $(1 \ot V^*)U(1 \ot V)$ and $h$ by $\diag(h_1,\ldots,h_a)$ does not change the left-hand side of \eqref{eq:qbeta-comparison}, since conjugation by the unitary $1 \ot V^*$ preserves the trace norm. Thus we may assume that $h$ is diagonal. The restriction of $\tilde Y_c \ot h$ to $\Cbb^{n_0} \ot \Cbb e_v$ is $h_v\tilde Y_c$ under the identification $\xi \ot e_v \mapsto \xi$. Thus we obtain $\bigoplus_{v=1}^ah_v\tilde Y_c$ after ordering the product basis by its second index first. Equivalently, $\tilde Y_c \ot h$ is block diagonal, in the product basis $(e_u \ot e_v)$ of $\Cbb^{n_0} \ot \Cbb^a$, for the partition $\cal{J}$ formed by the sets $I_\ell \times \{v\}$ and the singletons $\{(u,v)\}$ with $d < u \leq n_0$, whose sizes are at most $m$. The same holds for $A_i \ov{\mathrm{def}}{=} \sum_c\kappa_{ic}\tilde Y_c \ot h$. Since $\tilde b_i \ov{\mathrm{def}}{=} b_i \oplus 0_{n_0-n} = \sum_c\kappa_{ic}\tilde X_c$, we obtain
\begin{equation}
\label{eq:qbeta-sum}
\sum_{i=1}^2\big\|U(\tilde b_i \ot h)U^*-A_i\big\|_1 \leq \sum_{i=1}^2\sum_{c=1}^8|\kappa_{ic}|\big\|U(\tilde X_c \ot h)U^*-\tilde Y_c \ot h\big\|_1 \leq (\varpi_8(e)+\epsi)\sum_{i,c}|\kappa_{ic}| .
\end{equation}
It remains to bring this to the form of \eqref{eq:beta-D}, in which the pair $\bd$ itself is amplified. Put $r \ov{\mathrm{def}}{=} \lceil\tfrac{n_0a}{n}\rceil \geq a$ and let $h' \in \M_r$ be the density $\diag(h_1,\ldots,h_a,0,\ldots,0)$. Let $K \ov{\mathrm{def}}{=} (\Cbb^{n_0} \ot \Cbb^a) \oplus \Cbb^{nr-n_0a}$, a space of dimension $nr$ with the basis formed by the product basis followed by the canonical basis of the second summand. The map $W_0 \co \Cbb^n \ot \mathrm{span}(e_1,\ldots,e_a) \to \Cbb^{n_0} \ot \Cbb^a$, $\xi \ot e_v \mapsto (\xi \oplus 0) \ot e_v$, is an isometry into $K$. The orthogonal complement of its domain in $\Cbb^n \ot \Cbb^r$ and that of its range in $K$ have the same dimension $nr-na$. Hence $W_0$ extends to a unitary $W \co \Cbb^n \ot \Cbb^r \to K$. Since $b_i \ot h'$ is supported in $\Cbb^n \ot \mathrm{span}(e_1,\ldots,e_a)$ and coincides there with $b_i \ot h$,
\[
W(b_i \ot h')W^* = (\tilde b_i \ot h) \oplus 0 .
\]
Let $\tilde U \ov{\mathrm{def}}{=} U \oplus 1$ on $K$, put $U' \ov{\mathrm{def}}{=} \tilde UW$, regarded as a unitary $nr \times nr$ matrix by means of the bases above, and $a_i \ov{\mathrm{def}}{=} A_i \oplus 0$. Then $U'(b_i \ot h')U'^* = U(\tilde b_i \ot h)U^* \oplus 0$, so that
\[
\sum_{i=1}^2\|U'(b_i \ot h')U'^*-a_i\|_1 = \sum_{i=1}^2\big\|U(\tilde b_i \ot h)U^*-A_i\big\|_1 .
\]
The pair $(a_1,a_2)$ is block diagonal in the chosen basis of $K$ for the partition $\cal{J}$ completed by singletons, whose blocks have size at most $m$. Thus $(h',U',(a_1,a_2))$ is admissible in \eqref{eq:beta-D}, and \eqref{eq:qbeta-sum} gives $\beta_m(\bd) \leq (\varpi_8(e)+\epsi)\sum_{i,c}|\kappa_{ic}|$. Let $\epsi \to 0$. For $\mathcal{E}(\bd)$ the coefficients are given by \eqref{eq:eight}, and \eqref{eq:eight-mass} bounds the sum of their moduli by $2(\|b_1\|_1+\|b_2\|_1)$.
\end{proof}

By Fact~\ref{fact:stability}, $\varpi_8(e) \leq \tfrac{C(1+\log 8)}{1+\log(1/e)}$ for $0 < e \leq \tfrac{1}{2}$. Combined with Fact~\ref{fact:uniform}, Corollary~\ref{cor:qbeta} gives another proof of a universal positive lower bound for the eight states, as follows. Choose $0 < e \leq \tfrac{1}{2}$ with $4\varpi_8(e) < \delta_*$. Fix a sequence satisfying (G) and an integer $m \geq 1$. If for infinitely many $j$ there were a code with blocks of size at most $m$ and error at most $e$ on $\mathcal{E}(\bd^{(j)})$, then, since $\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1 \to 2$, we would have $\delta_* \leq \liminf_j\beta_m(\bd^{(j)}) \leq 4\varpi_8(e)$. Indeed, Corollary~\ref{cor:qbeta} gives $\beta_m(\bd^{(j)}) \leq 2\varpi_8(e)(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1)$ for these infinitely many indices $j$, and the right-hand side tends to $4\varpi_8(e)$ along them. This contradiction gives $\liminf_j e_m(\mathcal{E}(\bd^{(j)})) \geq e$. The bound obtained in this way is not explicit either, since $\delta_*$ is not.

\begin{prop}
\label{prop:main-alt}
Fact~\ref{fact:main} for injective algebras follows from Fact~\ref{fact:uniform}, Fact~\ref{fact:stability} and Corollary~\ref{cor:qbeta}. More precisely, if $\cal{M}$ is a von Neumann algebra satisfying (S3), there is no linear complete isometry $u \co \OH_2 \to \cal{M}_*$.
\end{prop}

\begin{proof}
Suppose that $u$ is such a complete isometry and put $\theta_i \ov{\mathrm{def}}{=} u(e_i)$, so that $\|\theta_i\| = 1$ for $i = 1,2$. Write $\theta_1 = \Re\theta_1+\i\Im\theta_1$ and $\theta_2 = \Re\theta_2+\i\Im\theta_2$, and decompose each of these four selfadjoint normal functionals as $\psi = \psi_+-\psi_-$ as in Subsection~\ref{subsec:channels}. Normalizing the eight positive parts, and replacing a part of norm zero by an arbitrary normal state with coefficient zero, we obtain normal states $\nu_1,\ldots,\nu_8$ and coefficients $\kappa_{ic}$ with $\theta_i = \sum_{c=1}^8\kappa_{ic}\nu_c$ and
\[
\sum_{c=1}^8|\kappa_{ic}| = \|\Re\theta_i\|+\|\Im\theta_i\| \leq 2\|\theta_i\| = 2 ,\quad i = 1,2 .
\]
Let $\delta_*$ be the constant of Fact~\ref{fact:uniform}. By Fact~\ref{fact:stability} there is $0 < \eta \leq \tfrac{1}{4}$ with $4\varpi_8(2\eta) < \delta_*$.

\emph{Step 1: a sequence satisfying (G).} For each $j \geq 1$, Lemma~\ref{lem:convex-code} gives an integer $D_j$ and normal ucp maps $B_j \co \cal{M} \to \M_{D_j}$ and $A_j \co \M_{D_j} \to \cal{M}$ with $\|\nu_c \circ A_jB_j-\nu_c\| < \tfrac{1}{j}$ for $1 \leq c \leq 8$. Let $X_c^{(j)} \in \M_{D_j}$ be the density representing the normal state $\nu_c \circ A_j$, and let $b_i^{(j)} \ov{\mathrm{def}}{=} \sum_c\kappa_{ic}X_c^{(j)}$, which represents $\theta_i \circ A_j$. Then $\|\theta_i \circ A_jB_j-\theta_i\| \leq \sum_c|\kappa_{ic}|\|\nu_c \circ A_jB_j-\nu_c\| < \tfrac{2}{j}$. Let $s \geq 1$ and $x = (x_1,x_2) \in \M_s(\OH_2)$. Since $(A_j)_*$ is a complete contraction and $u$ a complete isometry,
\[
\Big\|\sum_ix_i \ot b_i^{(j)}\Big\|_{\M_s((\M_{D_j})_*)} \leq \Big\|\sum_ix_i \ot \theta_i\Big\|_{\M_s(\cal{M}_*)} = \|x\|_{\M_s(\OH_2)} .
\]
For $y \in \M_s$ and $\psi \in \cal{M}_*$ we have $\|y \ot \psi\|_{\M_s(\cal{M}_*)} \leq \|y\|\|\psi\|$. Indeed, the $s$th amplification of the map $z \mapsto \psi(z)y$ sends $Z \in \M_s(\cal{M})$ to the Kronecker product of $(\Id_{\M_s} \ot \psi)(Z)$ with $y$, and $\|\Id_{\M_s} \ot \psi\| = \|\psi\|$ by Smith's lemma at the level one. Since $(B_j)_*$ is a complete contraction sending $\theta_i \circ A_j$ to $\theta_i \circ A_jB_j$, and since $\|x_i\| \leq \|x\|_{\M_s(\OH_2)}$,
\[
\|x\|_{\M_s(\OH_2)} \leq \Big\|\sum_ix_i \ot (\theta_i \circ A_jB_j)\Big\|+\sum_i\|x_i\|\|\theta_i \circ A_jB_j-\theta_i\| \leq \Big\|\sum_ix_i \ot b_i^{(j)}\Big\|+\frac{4}{j}\|x\|_{\M_s(\OH_2)} .
\]
Hence $\epsi_s(\bd^{(j)}) \leq \tfrac{4}{j}$ for any $s$, and the sequence $(\bd^{(j)})_j$ satisfies (G).

\emph{Step 2: a code of fixed size.} Lemma~\ref{lem:convex-code} gives an integer $D$ and normal ucp maps $B \co \cal{M} \to \M_D$ and $A \co \M_D \to \cal{M}$ with $\|\nu_c \circ AB-\nu_c\| < \eta$ for each $c$. The maps $B_jA \co \M_D \to \M_{D_j}$ and $BA_j \co \M_{D_j} \to \M_D$ are normal and ucp. Hence $\Gamma_j \ov{\mathrm{def}}{=} (B_jA)_* \co (\M_{D_j})_* \to (\M_D)_*$ and $\Psi_j \ov{\mathrm{def}}{=} (BA_j)_* \co (\M_D)_* \to (\M_{D_j})_*$ are channels, and $\Psi_j\Gamma_j(X_c^{(j)})$ represents the state $\nu_c \circ A_jB_jABA_j$. Since precomposition with the unital positive map $A_j$ is contractive on $\cal{M}_*$,
\[
\|\Psi_j\Gamma_j(X_c^{(j)})-X_c^{(j)}\|_1 \leq \|\nu_c \circ A_jB_jAB-\nu_c\| \leq \|(\nu_c \circ A_jB_j-\nu_c) \circ AB\|+\|\nu_c \circ AB-\nu_c\| < \frac{1}{j}+\eta ,
\]
where we used that precomposition with $AB$ is contractive as well. By Corollary~\ref{cor:qbeta} with $m \ov{\mathrm{def}}{=} D$, the monotonicity of $\varpi_8$ and the bound on the coefficients, for $j \geq \tfrac{1}{\eta}$ we get $\beta_D(\bd^{(j)}) \leq 4\varpi_8(\tfrac{1}{j}+\eta) \leq 4\varpi_8(2\eta) < \delta_*$. This contradicts Fact~\ref{fact:uniform} for the size $D$.
\end{proof}

The proof of Fact~\ref{fact:main} in \cite{ArhA} uses Fact~\ref{fact:qrate} instead, and does not need the stability modulus of \cite{ArhC}. Each of the two arguments uses a matrix model of $\OH_2$ produced by the injectivity of $\cal{M}$ together with an obstruction which holds uniformly over all such models.

\subsection{Growing quantum memory}
\label{subsec:growing}

\begin{prop}
\label{prop:growing}
Let $(m_j)_{j \geq 1}$ be any sequence of positive integers tending to infinity. There is a sequence of pairs $\bd^{(j)}$ satisfying (G), of sizes $n_j$ with $\tfrac{m_j}{n_j} \to 0$ as $j \to \infty$, for which both coefficients and all eight states of $\mathcal{E}(\bd^{(j)})$ are recovered exactly by a code through $\M_{m_j}$, for all sufficiently large $j$. In particular $f_{m_j}(\mathcal{E}(\bd^{(j)})) = e_{m_j}(\mathcal{E}(\bd^{(j)})) = \varrho_{m_j}(\bd^{(j)}) = 0$ for these $j$.
\end{prop}

\begin{proof}
Take a sequence $(\ad^{(l)})_{l \geq 1}$ satisfying (G), given by Fact~\ref{fact:G-exists}, and write $r_l$ for the size of $\ad^{(l)}$. Let $j_0$ be such that $m_j \geq r_1$ for $j \geq j_0$. For $j \geq j_0$ let $l_j$ be the largest integer $l \leq j$ with $r_l \leq m_j$. Then $l_j \to \infty$: for a fixed $L$, as soon as $j \geq L$ and $m_j \geq \max(r_1,\ldots,r_L)$, we have $l_j \geq L$. For $j \geq j_0$ put $p_j \ov{\mathrm{def}}{=} jm_j$, $n_j \ov{\mathrm{def}}{=} r_{l_j}p_j$ and
\[
b_i^{(j)} \ov{\mathrm{def}}{=} a_i^{(l_j)} \ot \frac{1}{p_j}I_{p_j} \quad (i = 1,2) .
\]
For $j < j_0$ we use the pair $(0,0)$ of $1 \times 1$ matrices, which does not affect condition (G). For $j \geq j_0$ we have $\tfrac{m_j}{n_j} = \tfrac{1}{jr_{l_j}} \leq \tfrac{1}{j}$.

For integers $r,p \geq 1$, the channel $A_p \co (\M_r)_* \to (\M_r \ot \M_p)_*$, $z \mapsto z \ot \tfrac{1}{p}I_p$, and the partial trace $\Tr_2 \co (\M_r \ot \M_p)_* \to (\M_r)_*$ satisfy $\Tr_2A_p = \Id$. Both are complete contractions, so that $A_p$ is a complete isometry. Hence the matrix norms of $\sum_ix_i \ot b_i^{(j)}$ and of $\sum_ix_i \ot a_i^{(l_j)}$ coincide, that is $\epsi_s(\bd^{(j)}) = \epsi_s(\ad^{(l_j)})$ for any $s$. Since $l_j \to \infty$, the sequence $(\bd^{(j)})_j$ satisfies (G).

For a selfadjoint matrix $a$ and $p \geq 1$, the positive and negative parts of $a \ot \tfrac{1}{p}I_p$ are $a_\pm \ot \tfrac{1}{p}I_p$, as one sees by diagonalizing $a$, and their traces are $\Tr(a_\pm)$. Moreover $\tfrac{1}{r_lp}I_{r_lp} = \tfrac{1}{r_l}I_{r_l} \ot \tfrac{1}{p}I_p$. Taking real and imaginary parts, which commute with $z \mapsto z \ot \tfrac{1}{p}I_p$, we see that each density of $\mathcal{E}(\bd^{(j)})$ is of the form $Z \ot \tfrac{1}{p_j}I_{p_j}$, where $Z$ is the corresponding density of $\mathcal{E}(\ad^{(l_j)})$. Hence the code $(\Tr_2,A_{p_j})$ through $\M_{r_{l_j}}$ recovers exactly every density of $\mathcal{E}(\bd^{(j)})$ and both coefficients $b_i^{(j)}$. Since $r_{l_j} \leq m_j$, the first case of Lemma~\ref{lem:retract} gives a code through $\M_{m_j}$ with the same composite. The last assertion follows from $e_{m_j} \leq f_{m_j}$ and from the definition of $\varrho_{m_j}$.
\end{proof}

Proposition~\ref{prop:growing} shows that comparison with the ambient size alone cannot yield a lower bound under condition (G): the obstructions of Fact~\ref{fact:qrate} and Theorem~\ref{thm:qrate-em} concern a fixed block size, as explained in Subsection~\ref{subsec:order}. In the proof, the integers $p_j = jm_j$ may be replaced by any larger integers, so that $\tfrac{m_j}{n_j}$ can tend to zero as fast as desired. On the other hand, for each fixed sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G), the obstruction persists for memories which grow slowly enough, at a speed depending on the sequence. Indeed, by Theorem~\ref{thm:qrate-em} there are integers $1 \leq J_1 < J_2 < \cdots$ such that $e_m(\mathcal{E}(\bd^{(j)})) \geq \tfrac{\epsi_0}{4}-\tfrac{1}{m}$ for any $m \geq 1$ and any $j \geq J_m$. For $j \geq J_1$ let $m_j$ be the largest integer $m \geq 1$ with $J_m \leq j$, which exists since $J_m \geq m$. Then $m_j \to \infty$ and $e_{m_j}(\mathcal{E}(\bd^{(j)})) \geq \tfrac{\epsi_0}{4}-\tfrac{1}{m_j}$, hence $\liminf_{j \to \infty}e_{m_j}(\mathcal{E}(\bd^{(j)})) \geq \tfrac{\epsi_0}{4}$. By the monotonicity in Lemma~\ref{lem:retract}, the same lower bound holds for any sequence $(m'_j)_{j \geq 1}$ of positive integers with $m'_j \leq m_j$ for all sufficiently large $j$.


\section{Minimal experiments and the binary coding}
\label{sec:binary}

The experiments of Section~\ref{sec:oh} have eight labels and their minimal sufficient algebras are only described through an ultraproduct. In this section we give an explicit experiment with $2m+1$ labels whose minimal sufficient algebra is the free Araki--Woods factor $\cal{P}_m$ itself (Proposition~\ref{prop:five-states}), and we introduce a coding which turns any experiment with $k$ labels into an experiment with two labels on $\M_k \ot \cal{M}$ without changing its minimal sufficient algebra, up to the amplification by $\M_k$ (Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:binary-minimal}). The quantitative form of the rigidity of this coding is the subject of the next sections.

\subsection{A minimal sufficient experiment on a free Araki--Woods factor}
\label{subsec:five}

We use the notation of Facts~\ref{fact:fourier} and \ref{fact:explicit}. Recall that $\Omega$ belongs to the zeroth chaos and $g_j$ to the one-particle space $H$, so that $\la\Omega,g_j\ra = 0$ and $\|g_j\|^2 = 3$. We write $D_{\varphi_m} \ov{\mathrm{def}}{=} \log\Delta_{\varphi_m}$.

\begin{prop}
\label{prop:five-states}
Let $1 \leq m < \infty$ and $a > 0$. For $1 \leq j \leq m$ put
\[
v_{j,\pm} \ov{\mathrm{def}}{=} \frac{\Omega \pm ag_j}{\sqrt{1+3a^2}} ,
\]
which are unit vectors, and let $\omega_{j,\pm}(x) \ov{\mathrm{def}}{=} \la xv_{j,\pm},v_{j,\pm}\ra$ be the corresponding vector states on $\cal{P}_m$. Let $\mathcal{E}_{m,a}$ be the experiment on $\cal{P}_m$ with the $2m+1$ states $\varphi_m,\omega_{1,+},\omega_{1,-},\ldots,\omega_{m,+},\omega_{m,-}$.
\begin{enumerate}
\item For $1 \leq j \leq m$ we have $\omega_{j,+}-\omega_{j,-} = \tfrac{2a}{1+3a^2}\rho_j$. Consequently the linear span of the states of $\mathcal{E}_{m,a}$ contains a completely isometric copy of $\OH_m$.
\item The experiment $\mathcal{E}_{m,a}$ is minimal sufficient. In particular its minimal sufficient algebra is $\cal{P}_m$.
\item If $m \geq 2$, then $\inf_{m' \geq 1}e_{m'}(\mathcal{E}_{m,a}) = \inf_{d \geq 1}f_d(\mathcal{E}_{m,a}) > 0$.
\item For fixed $m$, $\lim_{a \to 0^+}e_1(\mathcal{E}_{m,a}) = 0$.
\end{enumerate}
\end{prop}

For $m = 2$ we obtain five states on $\cal{P}_2$.

\begin{proof}
1. Expanding the inner products and using $\|\Omega\|^2 = 1$, $\|g_j\|^2 = 3$ and $\la\Omega,g_j\ra = 0$, we get $\|\Omega \pm ag_j\|^2 = 1+3a^2$ and
\[
(1+3a^2)\big(\omega_{j,+}(x)-\omega_{j,-}(x)\big) = 2a\la x\Omega,g_j\ra+2a\la xg_j,\Omega\ra = 2a\rho_j(x) .
\]
By Fact~\ref{fact:explicit}, $e_j \mapsto \tfrac{2}{c_*}\rho_j = \tfrac{1+3a^2}{ac_*}(\omega_{j,+}-\omega_{j,-})$ is a complete isometry from $\OH_m$ into $(\cal{P}_m)_*$.

2. The vacuum state $\varphi_m$ is faithful and is one of the states, so that the average state of $\mathcal{E}_{m,a}$, which dominates $\tfrac{1}{2m+1}\varphi_m$, is faithful. By Proposition~\ref{prop:minimal-criterion} it suffices to show that a normal conditional expectation $\E \co \cal{P}_m \to \cal{N}$ onto a von Neumann subalgebra, preserving all the states of $\mathcal{E}_{m,a}$, satisfies $\cal{N} = \cal{P}_m$. Let $Q$ be the projection onto the closure of $\cal{N}\Omega$, as in Lemma~\ref{lem:gns-projection} for $\varphi_m$, which $\E$ preserves. By the first part, $\rho_j \circ \E = \rho_j$ for each $j$.

\emph{Step 1: $Qg_j = g_j$.} For a selfadjoint $x \in \cal{P}_m$ we have $\rho_j(x) = \la x\Omega,g_j\ra+\la g_j,x\Omega\ra = 2\Re\la x\Omega,g_j\ra$. Since $\E(x)$ is selfadjoint and $\E(x)\Omega = Qx\Omega$,
\[
2\Re\la x\Omega,g_j\ra = \rho_j(\E(x)) = 2\Re\la Qx\Omega,g_j\ra = 2\Re\la x\Omega,Qg_j\ra .
\]
Hence $\Re\la x\Omega,h\ra = 0$ for any selfadjoint $x$, where $h \ov{\mathrm{def}}{=} (1-Q)g_j$. Since $g_j(u) = 0$ for $u \geq 0$, the vector $g_j$ belongs to the range of the spectral projection $\one_{(-\infty,0)}(D_{\varphi_m})$, which commutes with $Q$ by Lemma~\ref{lem:gns-projection}. Hence $h = \one_{(-\infty,0)}(D_{\varphi_m})h$. Here the spectral projection acts on the whole Fock space. We do not assume that $Q$ preserves the one-particle space. Let $b > 0$ and put $z \ov{\mathrm{def}}{=} \one_{[-b,0)}(D_{\varphi_m})h$ and $z' \ov{\mathrm{def}}{=} \e^{\frac{D_{\varphi_m}}{2}}z$, which belongs to the range of $\one_{[-b,0)}(D_{\varphi_m})$. By Fact~\ref{fact:fourier}, $J_{\varphi_m}\one_{[-b,0)}(D_{\varphi_m})J_{\varphi_m} = \one_{(0,b]}(D_{\varphi_m})$, so that $J_{\varphi_m} z'$ belongs to the range of $\one_{(0,b]}(D_{\varphi_m})$. Applying Fact~\ref{fact:fourier} to the bounded function $u \mapsto \e^{\frac{u}{2}}\one_{[-b,b]}(u)$, we get
\[
\Delta_{\varphi_m}^{\frac{1}{2}}J_{\varphi_m} z' = \e^{\frac{D_{\varphi_m}}{2}}\one_{[-b,b]}(D_{\varphi_m})J_{\varphi_m} z' = J_{\varphi_m}\e^{-\frac{D_{\varphi_m}}{2}}\one_{[-b,b]}(D_{\varphi_m})z' = J_{\varphi_m} z .
\]
Thus $\xi \ov{\mathrm{def}}{=} z+J_{\varphi_m} z'$ belongs to the domain of $\Delta_{\varphi_m}^{\frac{1}{2}}$, which is the domain of $S_{\varphi_m}$, and $S_{\varphi_m}\xi = J_{\varphi_m}\Delta_{\varphi_m}^{\frac{1}{2}}\xi = J_{\varphi_m} z'+z = \xi$. Since $S_{\varphi_m}$ is the closure of $x\Omega \mapsto x^*\Omega$, there are $x_l \in \cal{P}_m$ with $x_l\Omega \to \xi$ and $x_l^*\Omega \to \xi$, and the selfadjoint elements $y_l \ov{\mathrm{def}}{=} \tfrac{1}{2}(x_l+x_l^*)$ satisfy $y_l\Omega \to \xi$. Consequently $\Re\la\xi,h\ra = 0$. Now $\la J_{\varphi_m} z',h\ra = 0$, since $J_{\varphi_m} z'$ and $h$ lie in the ranges of the orthogonal projections $\one_{(0,b]}(D_{\varphi_m})$ and $\one_{(-\infty,0)}(D_{\varphi_m})$, and $\la z,h\ra = \|z\|^2$. Hence $\one_{[-b,0)}(D_{\varphi_m})h = 0$ for any $b > 0$. Letting $b \to \infty$ gives $h = \one_{(-\infty,0)}(D_{\varphi_m})h = 0$, that is $Qg_j = g_j$.

\emph{Step 2: the one-particle space is contained in the range of $Q$.} By Lemma~\ref{lem:gns-projection}, $Q$ commutes with $\Delta_{\varphi_m}^{\i t} = \e^{\i tD_{\varphi_m}}$, which acts on $H$ as the multiplication by $\e^{\i tu}$. Hence the functions $u \mapsto \e^{\i tu}g_j(u)$, $t \in \R$, belong to the range of $Q$, and so does their closed linear span. This span is contained in $\L^2((-\infty,0))\delta_j$, and it is equal to it. Indeed, if $f \in \L^2((-\infty,0))$ satisfies
\[
0 = \la f\delta_j,\e^{\i tu}g_j\ra = \sqrt{\frac{3}{2}}\int_{-\infty}^0f(u)\e^{\frac{u}{4}}\e^{-\i tu}\d u \quad (t \in \R) ,
\]
then the function $u \mapsto f(u)\e^{\frac{u}{4}}\one_{(-\infty,0)}(u)$, which is integrable by the Cauchy--Schwarz inequality, has a vanishing Fourier transform, hence vanishes almost everywhere, and $f = 0$. By Lemma~\ref{lem:gns-projection}, $Q$ commutes with $J_{\varphi_m}$, and $J_{\varphi_m}(f\delta_j)(u) = \ovl{f(-u)}\delta_j$ by Fact~\ref{fact:fourier}. Hence $\L^2((0,\infty))\delta_j$ lies in the range of $Q$ too. Since $\{0\}$ is negligible and $j$ is arbitrary, $H$ is contained in the range of $Q$.

\emph{Step 3: conclusion.} For $\xi \in K_m$ the vector $S(\xi)\Omega = \xi$ belongs to the range of $Q$. By the fourth part of Lemma~\ref{lem:gns-projection}, $S(\xi) \in \cal{N}$. By Fact~\ref{fact:fourier}, these fields generate $\cal{P}_m$, hence $\cal{N} = \cal{P}_m$.

3. For $m \geq 2$, the first part and Fact~\ref{fact:main} show that $\cal{P}_m$ is not injective, since $\OH_2 \subset \OH_m$ completely isometrically. By the second part and Theorem~\ref{thm:qcomp}, the common value of the two infima is positive.

4. For a unit vector $v$ the vector state $\omega_v$ satisfies $\|\omega_v-\varphi_m\| \leq \|v-\Omega\|(\|v\|+\|\Omega\|) = 2\|v-\Omega\|$, and, since $\la v_{j,\pm},\Omega\ra = \tfrac{1}{\sqrt{1+3a^2}}$ and $(1+x)^{-\frac{1}{2}} \geq 1-\tfrac{x}{2}$ for $x \geq 0$, we have $\|v_{j,\pm}-\Omega\|^2 = 2-\tfrac{2}{\sqrt{1+3a^2}} \leq 3a^2$. The replacement channel $\psi \mapsto \psi(1)\varphi_m$ is a code through $\M_1$, whose error is at most $2\sqrt{3}a$. This error tends to zero as $a \to 0^+$.
\end{proof}

\begin{remark}
\label{rem:five-states}
\normalfont
1. The lower bound of the third part depends on $a$, and the fourth part shows that it cannot be uniform as $a \to 0^+$. The experiment $\mathcal{E}_{m,a}$ is given by explicit normal states, and its minimal sufficient algebra is known exactly, without ultraproduct.

2. All the states can be made faithful without changing the conclusions. For $0 < s < 1$, replace each $\omega_{j,\pm}$ by $(1-s)\omega_{j,\pm}+s\varphi_m$ and keep $\varphi_m$. A normal ucp map preserves the new list if and only if it preserves the old one, so that minimal sufficiency is unchanged, and the new states dominate $s\varphi_m$, hence are faithful. The differences of the new states are $(1-s)\tfrac{2a}{1+3a^2}\rho_j$.
\end{remark}

\subsection{The binary coding}
\label{subsec:binary-coding}

\begin{defi}
\label{def:binary-coding}
Let $k \geq 2$ and $n \geq 1$ be integers and let $\rho_1,\ldots,\rho_k \in \M_n$ be densities. Put
\[
\varphi \ov{\mathrm{def}}{=} \frac{1}{k}\sum_{j=1}^k\rho_j ,
\quad
P \ov{\mathrm{def}}{=} \frac{1}{k}\sum_{a,b=1}^ke_{ab} ,
\quad
\lambda \ov{\mathrm{def}}{=} \e^k+k-1 ,
\quad
\tau \ov{\mathrm{def}}{=} \lambda^{-1}\exp(kP) ,
\quad
c \ov{\mathrm{def}}{=} k(k+1)+1 ,
\]
where $(e_{ab})$ are the matrix units of $\M_k$, and define the following matrices of $\M_k \ot \M_n$:
\begin{equation}
\label{eq:binary-coding}
D \ov{\mathrm{def}}{=} \tau \ot \varphi ,
\quad
C \ov{\mathrm{def}}{=} \sum_{j=1}^k\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}} \ot (2kj\varphi+\rho_j) ,
\quad
B \ov{\mathrm{def}}{=} \frac{C}{c} ,
\quad
\sigma_j \ov{\mathrm{def}}{=} \tau \ot \rho_j \quad (1 \leq j \leq k) .
\end{equation}
The binary coding of the experiment $\mathcal{E} = (\M_n,(\rho_j)_{j=1}^k)$ is the experiment $\mathcal{E}_{\mathrm{bin}} \ov{\mathrm{def}}{=} (\M_k \ot \M_n,(D,B))$ with two labels. For a channel $R$ on $(\M_k \ot \M_n)_*$ we put
\[
\delta \ov{\mathrm{def}}{=} \max_{x \in \{D,B\}}\|R(x)-x\|_1 ,
\quad
E \ov{\mathrm{def}}{=} \max_{1 \leq j \leq k}\|R(\sigma_j)-\sigma_j\|_1 ,
\]
and, for $t \geq 0$, we denote by $\eta_k(t)$ the supremum of $E$ over all integers $n \geq 1$, all densities $\rho_1,\ldots,\rho_k \in \M_n$ and all channels $R$ on $(\M_k \ot \M_n)_*$ with $\delta \leq t$.
\end{defi}

Here the integer $j$ in $2kj$ is the label itself. Thus the coding depends on the enumeration of the labels. For the experiments $\mathcal{E}(\bd)$ of Definition~\ref{def:eight} we always enumerate the eight labels $(r,\sigma)$ in the order $(1,+),(1,-),(2,+),(2,-),(3,+),(3,-),(4,+),(4,-)$. The results below hold for any other fixed enumeration, with the same proofs. We collect the elementary properties of these objects. The matrix $P$ is the projection onto the unit vector $k^{-\frac{1}{2}}(1,\ldots,1)$, so that
\[
\exp(kP) = I_k+(\e^k-1)P ,
\quad \Tr\exp(kP) = k+\e^k-1 = \lambda ,
\quad \log\tau = kP-(\log\lambda)I_k .
\]
Thus $\tau$ is a density with the eigenvalue $\tfrac{\e^k}{\lambda}$ on the range of $P$ and $\tfrac{1}{\lambda}$ on its orthogonal complement, hence invertible, its diagonal entries are $\tau_{jj} = \lambda^{-1}(1+\tfrac{\e^k-1}{k}) = \tfrac{1}{k}$, and the off-diagonal entries of $\log\tau$ are
\begin{equation}
\label{eq:logtau}
(\log\tau)_{ab} = kP_{ab} = 1 \quad (a \neq b) .
\end{equation}
Since $\Tr(\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}}) = \tau_{jj} = \tfrac{1}{k}$, we get $\Tr C = \tfrac{1}{k}\sum_{j=1}^k(2kj+1) = k(k+1)+1 = c$, so that $D$, $B$ and the $\sigma_j$ are densities. Moreover $D = \tfrac{1}{k}\sum_{j=1}^k\sigma_j$, and, since $\rho_j \leq k\varphi$ and $\sum_j\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}} = \tau$,
\begin{equation}
\label{eq:binary-domination}
\sigma_j \leq kD ,\quad C \leq (2k^2+k)D ,\quad B \leq \frac{2k^2+k}{c}D .
\end{equation}
The function $\eta_k$ is nondecreasing with values in $[0,2]$. Theorem~\ref{thm:rigidity} below shows that $\eta_k(0) = 0$. Estimates of $\eta_k(t)$ for $t > 0$ are the subject of the following sections.

\begin{remark}
\label{rem:binary-general}
\normalfont
The same formulas make sense for normal states $\rho_1,\ldots,\rho_k$ on an arbitrary von Neumann algebra $\cal{M}$. Identify a matrix $\alpha \in \M_k$ with the functional $y \mapsto \Tr(\alpha y)$ and, for a normal functional $\psi$ on $\cal{M}$, let $\alpha \ot \psi$ be the normal functional on $\M_k \ot \cal{M}$ with $(\alpha \ot \psi)(y \ot x) = \Tr(\alpha y)\psi(x)$. Then \eqref{eq:binary-coding} defines normal states $D$, $B$ and $\sigma_j$ on $\M_k \ot \cal{M}$, and $\mathcal{E}_{\mathrm{bin}} \ov{\mathrm{def}}{=} (\M_k \ot \cal{M},(D,B))$ is the binary coding of $\mathcal{E} = (\cal{M},(\rho_j)_j)$. For $\cal{M} = \M_n$ this is Definition~\ref{def:binary-coding}, via the trace pairing on $\M_k \ot \M_n$. The relations $D = \tfrac{1}{k}\sum_j\sigma_j$ and \eqref{eq:binary-domination} hold in this generality, the inequalities being between positive functionals: if $0 \leq \alpha$ and $\psi \leq \psi'$, then $\alpha \ot \psi \leq \alpha \ot \psi'$, since $\alpha \ot (\psi'-\psi)$ is a tensor product of positive functionals. We also note that $\|\alpha \ot \psi\| \leq \Tr(\alpha)\|\psi\|$ for $\alpha \geq 0$: writing $\alpha = \sum_s\lambda_su_su_s^*$ with $\lambda_s \geq 0$ and unit vectors $u_s$, we have $(\alpha \ot \psi)(Z) = \sum_s\lambda_s\psi((u_s^* \ot 1)Z(u_s \ot 1))$ for $Z \in \M_k \ot \cal{M}$, where $u_s^* \ot 1$ is regarded as a row with entries in $\cal{M}$.
\end{remark}

\subsection{The coding in standard form}
\label{subsec:standard}

In this subsection $\cal{M}$ is a von Neumann algebra, $\rho_1,\ldots,\rho_k$ are normal states on $\cal{M}$ whose average $\varphi$ is faithful, and $D,B,C,\sigma_j$ are as in Remark~\ref{rem:binary-general}. We regard $\cal{M}$ as acting on $\L^2(\cal{M},\varphi)$ with the cyclic and separating vector $\Omega_\varphi$.

\begin{lemma}
\label{lem:binary-standard}
\begin{enumerate}
\item For $1 \leq j \leq k$ there is a unique $X_j \in \cal{M}$ with $0 \leq X_j \leq k$ and $\rho_j(x) = \la xJ_\varphi X_jJ_\varphi\Omega_\varphi,\Omega_\varphi\ra$ for $x \in \cal{M}$. If $\cal{M} = \M_n$ and $\varphi$ is invertible, then $X_j = \varphi^{-\frac{1}{2}}\rho_j\varphi^{-\frac{1}{2}}$.
\item Let $\cal{K}$ be the space $\M_k$ with the Hilbert--Schmidt inner product, on which $\M_k$ acts by left multiplication, and let $\M_k \ot \cal{M}$ act on $\cal{K} \ot \L^2(\cal{M},\varphi)$. The state $D$ is faithful, the vector $\Omega_D \ov{\mathrm{def}}{=} \tau^{\frac{1}{2}} \ot \Omega_\varphi$ is cyclic and separating and induces $D$, and the modular objects of $D$ are $J_D = J_\tau \ot J_\varphi$ and $\Delta_D^{\i t} = \Delta_\tau^{\i t} \ot \Delta_\varphi^{\i t}$, where $J_\tau(a) \ov{\mathrm{def}}{=} a^*$ and $\Delta_\tau^{\i t}(a) \ov{\mathrm{def}}{=} \tau^{\i t}a\tau^{-\i t}$ for $a \in \cal{K}$. In particular $\sigma_t^D(y \ot 1) = \tau^{\i t}y\tau^{-\i t} \ot 1$ for $y \in \M_k$ and $t \in \R$.
\item Put
\begin{equation}
\label{eq:Y-standard}
Y \ov{\mathrm{def}}{=} \sum_{j=1}^ke_{jj} \ot (2kj+X_j) \in \M_k \ot \cal{M} .
\end{equation}
Then $C(Z) = \la ZJ_DYJ_D\Omega_D,\Omega_D\ra = \la Z\Omega_D,J_DY\Omega_D\ra$ for any $Z \in \M_k \ot \cal{M}$.
\end{enumerate}
\end{lemma}

In the matrix case with $\varphi$ invertible, $Y = D^{-\frac{1}{2}}CD^{-\frac{1}{2}} = \sum_je_{jj} \ot (2kjI_n+X_j)$ and $\|Y\| \leq 2k^2+k$.

\begin{proof}
1. We write $\Omega \ov{\mathrm{def}}{=} \Omega_\varphi$ and $J \ov{\mathrm{def}}{=} J_\varphi$. Since $\rho_j \leq k\varphi$, the Cauchy--Schwarz inequality for $\rho_j$ gives $|\rho_j(y^*x)|^2 \leq \rho_j(x^*x)\rho_j(y^*y) \leq k^2\|x\Omega\|^2\|y\Omega\|^2$ for $x,y \in \cal{M}$. Hence the sesquilinear form $(x\Omega,y\Omega) \mapsto \rho_j(y^*x)$ is well defined and bounded on the dense subspace $\cal{M}\Omega$, and there is a bounded operator $h_j$ with $\la h_jx\Omega,y\Omega\ra = \rho_j(y^*x)$. We have $0 \leq h_j \leq k$, since $\la h_jx\Omega,x\Omega\ra = \rho_j(x^*x) \in [0,k\|x\Omega\|^2]$. For $z \in \cal{M}$, $\la h_jzx\Omega,y\Omega\ra = \rho_j((z^*y)^*x) = \la h_jx\Omega,z^*y\Omega\ra = \la zh_jx\Omega,y\Omega\ra$, so that $h_j \in \cal{M}'$. Hence $\rho_j(x) = \la h_jx\Omega,\Omega\ra = \la xh_j\Omega,\Omega\ra$. Put $X_j \ov{\mathrm{def}}{=} Jh_jJ$, which belongs to $\cal{M}$ since $J\cal{M}'J = \cal{M}$, and satisfies $0 \leq X_j \leq k$. Uniqueness follows from the uniqueness of $h_j$, since $\Omega$ is cyclic for $\cal{M}$ and separating for $\cal{M}'$. For $\cal{M} = \M_n$, we may realize $\L^2(\M_n,\varphi)$ as $\M_n$ with the Hilbert--Schmidt inner product, $\Omega = \varphi^{\frac{1}{2}}$ and $J(a) = a^*$, as in the second part below. For any $X \in \M_n$ we have $JXJ(a) = (Xa^*)^* = aX^*$. Thus for selfadjoint $X$ the operator $JXJ$ is right multiplication by $X$, and $\la xJXJ\Omega,\Omega\ra = \Tr(\varphi^{\frac{1}{2}}x\varphi^{\frac{1}{2}}X) = \Tr(x\varphi^{\frac{1}{2}}X\varphi^{\frac{1}{2}})$, which equals $\Tr(\rho_jx)$ for $X = \varphi^{-\frac{1}{2}}\rho_j\varphi^{-\frac{1}{2}}$.

2. The vector state of $\Omega_D$ is $D$, since $\la y\tau^{\frac{1}{2}},\tau^{\frac{1}{2}}\ra = \Tr(\tau^{\frac{1}{2}}y\tau^{\frac{1}{2}}) = \Tr(\tau y)$. The state $D$ is faithful: writing $Z = \sum_{a,b}e_{ab} \ot z_{ab}$ and denoting by $\mu > 0$ the smallest eigenvalue of $\tau$, we have $D(Z^*Z) \geq \mu(\Tr \ot \varphi)(Z^*Z) = \mu\sum_{a,b}\varphi(z_{ab}^*z_{ab})$, which vanishes only if $Z = 0$. Since $\tau$ is invertible, $\M_k\tau^{\frac{1}{2}} = \cal{K}$, so that $(\M_k \ot \cal{M})\Omega_D$ is the algebraic tensor product $\cal{K} \odot \cal{M}\Omega$, which is dense. Hence $\Omega_D$ is cyclic, and it is separating since $D$ is faithful. We may therefore use this representation as the GNS representation of $D$.

Let $S_\tau(a) \ov{\mathrm{def}}{=} J_\tau\Delta_\tau^{\frac{1}{2}}(a) = (\tau^{\frac{1}{2}}a\tau^{-\frac{1}{2}})^*$ on $\cal{K}$. The operator $\Delta_\tau^{\frac{1}{2}}(a) = \tau^{\frac{1}{2}}a\tau^{-\frac{1}{2}}$ is positive and invertible, since $\la\Delta_\tau^{\frac{1}{2}}a,a\ra = \|\tau^{\frac{1}{4}}a\tau^{-\frac{1}{4}}\|_2^2$, and $J_\tau$ is an antiunitary involution. Moreover $S_\tau(y\tau^{\frac{1}{2}}) = (\tau^{\frac{1}{2}}y)^* = y^*\tau^{\frac{1}{2}}$. Consider the closed antilinear operator $T \ov{\mathrm{def}}{=} (J_\tau \ot J_\varphi)(\Delta_\tau^{\frac{1}{2}} \ot \Delta_\varphi^{\frac{1}{2}})$, where $\Delta_\tau^{\frac{1}{2}} \ot \Delta_\varphi^{\frac{1}{2}}$ is defined as follows: if $(f_r)_r$ is an orthonormal basis of $\cal{K}$ with $\Delta_\tau^{\frac{1}{2}}f_r = \mu_rf_r$, it acts on $\bigoplus_rf_r \ot \L^2(\cal{M},\varphi)$ as $\bigoplus_r\mu_r\Delta_\varphi^{\frac{1}{2}}$, with domain $\bigoplus_rf_r \ot \dom\Delta_\varphi^{\frac{1}{2}}$. This is a positive selfadjoint operator, and $T$ is closed. For $y \in \M_k$ and $x \in \cal{M}$, $T((y \ot x)\Omega_D) = y^*\tau^{\frac{1}{2}} \ot x^*\Omega = (y \ot x)^*\Omega_D$. Hence $T$ extends the operator $Z\Omega_D \mapsto Z^*\Omega_D$, whose closure is $S_D$, so that $S_D \subset T$. Conversely, $\cal{M}\Omega$ is a core for $\Delta_\varphi^{\frac{1}{2}}$, since it is a core for $S_\varphi = J_\varphi\Delta_\varphi^{\frac{1}{2}}$ and $\|S_\varphi\xi\| = \|\Delta_\varphi^{\frac{1}{2}}\xi\|$. Hence the span of the vectors $f_r \ot x\Omega$ is a core for $T$, and these vectors belong to $(\M_k \ot \cal{M})\Omega_D$ since $f_r \in \M_k\tau^{\frac{1}{2}}$. Therefore $S_D = T$. By uniqueness of the polar decomposition, $J_D = J_\tau \ot J_\varphi$ and $\Delta_D^{\frac{1}{2}} = \Delta_\tau^{\frac{1}{2}} \ot \Delta_\varphi^{\frac{1}{2}}$. The functional calculus on each summand $f_r \ot \L^2(\cal{M},\varphi)$ gives $\Delta_D^{\i t} = \Delta_\tau^{\i t} \ot \Delta_\varphi^{\i t}$. For $y \in \M_k$ and $a \in \cal{K}$ we have $\Delta_\tau^{\i t}y\Delta_\tau^{-\i t}a = \tau^{\i t}y\tau^{-\i t}a$, which gives the last formula.

3. For $e \in \M_k$ selfadjoint, $J_\tau eJ_\tau$ is the right multiplication by $e$, since $J_\tau eJ_\tau a = (ea^*)^* = ae$. Hence
\[
J_DYJ_D = \sum_{j=1}^kR_{e_{jj}} \ot (2kj+J_\varphi X_jJ_\varphi) ,
\]
where $R_e$ denotes the right multiplication by $e$. For $y \in \M_k$ and $x \in \cal{M}$,
\[
\la(y \ot x)J_DYJ_D\Omega_D,\Omega_D\ra = \sum_{j=1}^k\la y\tau^{\frac{1}{2}}e_{jj},\tau^{\frac{1}{2}}\ra\big(2kj\varphi(x)+\rho_j(x)\big) = \sum_{j=1}^k\Tr(\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}}y)\big(2kj\varphi+\rho_j\big)(x) ,
\]
by the first part and cyclicity of the trace. This is $C(y \ot x)$. Both sides are linear in $Z$, and $\M_k \ot \cal{M}$ is spanned by the elementary tensors, which proves the first formula. Since $J_DYJ_D \in (\M_k \ot \cal{M})'$, $Y$ is selfadjoint and $J_D\Omega_D = \Omega_D$, we get $\la ZJ_DYJ_D\Omega_D,\Omega_D\ra = \la J_DYJ_DZ\Omega_D,\Omega_D\ra = \la Z\Omega_D,J_DY\Omega_D\ra$.
\end{proof}

\subsection{Rigidity of the binary coding}
\label{subsec:rigidity}

\begin{lemma}
\label{lem:binary-expectation}
In the setting of Subsection~\ref{subsec:standard}, let $\E \co \M_k \ot \cal{M} \to \cal{N}$ be a normal conditional expectation onto a von Neumann subalgebra with $D \circ \E = D$ and $B \circ \E = B$. Then $\M_k \ot 1 \subset \cal{N}$, and there is a normal ucp map $F \co \cal{M} \to \cal{M}$ with $\E = \Id_{\M_k} \ot F$, $\varphi \circ F = \varphi$ and $\rho_j \circ F = \rho_j$ for $1 \leq j \leq k$. In particular $\sigma_j \circ \E = \sigma_j$ for $1 \leq j \leq k$.
\end{lemma}

\begin{proof}
Let $Q$ be the projection onto the closure of $\cal{N}\Omega_D$, as in Lemma~\ref{lem:gns-projection} for the faithful state $D$.

\emph{Step 1: $Y \in \cal{N}$.} Put $\xi \ov{\mathrm{def}}{=} J_DY\Omega_D$. By the third part of Lemma~\ref{lem:binary-standard} and the first part of Lemma~\ref{lem:gns-projection}, for any $Z \in \M_k \ot \cal{M}$,
\[
\la Z\Omega_D,\xi\ra = C(Z) = C(\E(Z)) = \la\E(Z)\Omega_D,\xi\ra = \la QZ\Omega_D,\xi\ra = \la Z\Omega_D,Q\xi\ra .
\]
Since $\Omega_D$ is cyclic, $Q\xi = \xi$. Since $Q$ commutes with $J_D$, we get $QY\Omega_D = J_DQ\xi = J_D\xi = Y\Omega_D$, and the fourth part of Lemma~\ref{lem:gns-projection} gives $Y \in \cal{N}$.

\emph{Step 2: the diagonal projections.} Put $p_j \ov{\mathrm{def}}{=} e_{jj} \ot 1$ and $I_j \ov{\mathrm{def}}{=} [2kj,2kj+k]$. The operator $Y$ is the sum of the operators $e_{jj} \ot (2kj+X_j)$, which act on the mutually orthogonal ranges of the $p_j$, and the spectrum of the $j$th one in $p_j(\M_k \ot \cal{M})p_j$ is contained in $I_j$, since $0 \leq X_j \leq k$. The intervals $I_j$ are pairwise disjoint, since $2k(j+1)-(2kj+k) = k > 0$. Hence the spectral projection $\one_{I_j}(Y)$ is $p_j$. Since $\cal{N}$ is a von Neumann algebra containing $Y$, it contains $p_j$ for $1 \leq j \leq k$.

\emph{Step 3: $\M_k \ot 1 \subset \cal{N}$.} By the third part of Lemma~\ref{lem:gns-projection} and the second part of Lemma~\ref{lem:binary-standard}, $\sigma_t^D(p_j) = \tau^{\i t}e_{jj}\tau^{-\i t} \ot 1$ belongs to $\cal{N}$ for any $t \in \R$. The map $t \mapsto \tau^{\i t}e_{jj}\tau^{-\i t} = \e^{\i t\log\tau}e_{jj}\e^{-\i t\log\tau}$ is differentiable in norm, with derivative $\i((\log\tau)e_{jj}-e_{jj}\log\tau)$ at $t = 0$. The difference quotients $\tfrac{1}{t}(\sigma_t^D(p_j)-p_j)$ belong to $\cal{N}$, which is norm closed, hence $\i[\log\tau,e_{jj}] \ot 1 \in \cal{N}$. For $l \neq j$, multiplying on the left by $p_l$ and on the right by $p_j$ gives
\[
p_l\big(\i[\log\tau,e_{jj}] \ot 1\big)p_j = \i\big(e_{ll}(\log\tau)e_{jj}-e_{ll}e_{jj}(\log\tau)e_{jj}\big) \ot 1 = \i(\log\tau)_{lj}e_{lj} \ot 1 \ov{\eqref{eq:logtau}}{=} \i e_{lj} \ot 1 .
\]
Hence all the matrix units $e_{lj} \ot 1$ belong to $\cal{N}$, that is $\M_k \ot 1 \subset \cal{N}$.

\emph{Step 4: the form of $\E$.} For $x \in \cal{M}$ and $y \in \M_k$, the bimodularity of $\E$ gives $(y \ot 1)\E(1 \ot x) = \E(y \ot x) = \E(1 \ot x)(y \ot 1)$. An element $W = \sum_{a,b}e_{ab} \ot w_{ab}$ commuting with all $e_{cd} \ot 1$ satisfies $w_{ab} = \delta_{ab}w_{11}$, as one sees by comparing the entries of $(e_{cd} \ot 1)W$ and $W(e_{cd} \ot 1)$. Hence $\E(1 \ot x) = 1 \ot F(x)$ for a unique $F(x) \in \cal{M}$, namely the $(1,1)$ entry of $\E(1 \ot x)$. The map $F$ is linear, unital, normal and completely positive, as the composition of $x \mapsto 1 \ot x$, of $\E$ and of the compression to the $(1,1)$ entry. Moreover $\E(e_{ab} \ot x) = (e_{ab} \ot 1)\E(1 \ot x) = e_{ab} \ot F(x)$, so that $\E = \Id_{\M_k} \ot F$.

\emph{Step 5: invariance.} Taking $y = 1$ in $D(\E(y \ot x)) = D(y \ot x)$ gives $\varphi(F(x)) = \varphi(x)$. For $1 \leq j \leq k$ put $y_j \ov{\mathrm{def}}{=} \tau^{-\frac{1}{2}}e_{jj}\tau^{-\frac{1}{2}}$. Then $\Tr(\tau^{\frac{1}{2}}e_{ll}\tau^{\frac{1}{2}}y_j) = \Tr(e_{ll}e_{jj}) = \delta_{lj}$, so that $C(y_j \ot x) = 2kj\varphi(x)+\rho_j(x)$. The invariance of $B$, hence of $C$, under $\E$ gives $2kj\varphi(F(x))+\rho_j(F(x)) = 2kj\varphi(x)+\rho_j(x)$, hence $\rho_j \circ F = \rho_j$. Finally $\sigma_j(\E(y \ot x)) = \Tr(\tau y)\rho_j(F(x)) = \sigma_j(y \ot x)$, and linearity gives $\sigma_j \circ \E = \sigma_j$.
\end{proof}

\begin{thm}
\label{thm:rigidity}
Let $\cal{M}$ be a von Neumann algebra, let $k \geq 2$ and let $\rho_1,\ldots,\rho_k$ be normal states on $\cal{M}$, not necessarily with faithful average. Let $D$, $B$ and $\sigma_j$ be as in Remark~\ref{rem:binary-general}. If $T \co \M_k \ot \cal{M} \to \M_k \ot \cal{M}$ is a normal ucp map with $D \circ T = D$ and $B \circ T = B$, then $\sigma_j \circ T = \sigma_j$ for $1 \leq j \leq k$. Equivalently, every channel $R$ on $(\M_k \ot \cal{M})_*$ with $R(D) = D$ and $R(B) = B$ satisfies $R(\sigma_j) = \sigma_j$ for $1 \leq j \leq k$. In particular $\eta_k(0) = 0$.
\end{thm}

\begin{proof}
\emph{Step 1: faithful average.} Suppose that $\varphi$ is faithful. Then $D$ is faithful by Lemma~\ref{lem:binary-standard}, hence so is the average of $D$ and $B$. Lemma~\ref{lem:ergodic}, applied to the two states $D,B$ and to $T$, gives a normal conditional expectation $\E$ onto the fixed point algebra of $T$ with $\E T = \E$, $D \circ \E = D$ and $B \circ \E = B$. By Lemma~\ref{lem:binary-expectation}, $\sigma_j \circ \E = \sigma_j$. Hence $\sigma_j(T(Z)) = \sigma_j(\E(T(Z))) = \sigma_j(\E(Z)) = \sigma_j(Z)$ for any $Z$.

\emph{Step 2: reduction to the support.} In general let $p \ov{\mathrm{def}}{=} s(\varphi)$, $q \ov{\mathrm{def}}{=} 1 \ot p$, $\cal{L} \ov{\mathrm{def}}{=} \M_k \ot \cal{M}$ and $\cal{L}_q \ov{\mathrm{def}}{=} q\cal{L}q = \M_k \ot p\cal{M}p$. Let $V_q$ be the closed subspace of the $\psi \in \cal{L}_*$ with $\psi(Z) = \psi(qZq)$ for any $Z$. Restriction identifies $V_q$ isometrically with $(\cal{L}_q)_*$, the inverse being $\psi \mapsto \psi(q \cdot q)$. A positive normal functional $\nu$ with $\nu \leq \kappa D$ for some $\kappa \geq 0$ belongs to $V_q$, since $\nu(1-q) \leq \kappa\varphi(1-p) = 0$ and the Cauchy--Schwarz inequality gives $\nu((1-q)Z) = \nu(Z(1-q)) = 0$ for every $Z \in \cal{L}$. By \eqref{eq:binary-domination}, $D$, $B$ and the $\sigma_j$ belong to $V_q$. The restriction of $D$ to $\cal{L}_q$ is $\tau \ot \varphi|_{p\cal{M}p}$, which is faithful.

Let $R \ov{\mathrm{def}}{=} T_*$. We claim that $R(V_q) \subset V_q$. If $0 \leq \nu \leq \kappa D$, then $R(\nu) \geq 0$ and $R(\kappa D-\nu) \geq 0$, so that $R(\nu) \leq \kappa R(D) = \kappa D$ and $R(\nu) \in V_q$. These functionals span a dense subspace of $V_q$. Indeed, identify $V_q$ with $(\cal{L}_q)_*$ and represent $\cal{L}_q$ in the GNS representation of the faithful state $D|_{\cal{L}_q}$, with cyclic and separating vector $\Omega'$. The span of the vector functionals is dense in $(\cal{L}_q)_*$, by the Hahn--Banach argument of the proof of Lemma~\ref{lem:qsep}. Since $\Omega'$ is separating for $\cal{L}_q$, it is cyclic for $\cal{L}_q'$, so that every vector is a limit of vectors $a'\Omega'$ with $a' \in \cal{L}_q'$, and the estimate $\|\omega_{\xi,\zeta}-\omega_{\xi',\zeta'}\| \leq \|\xi-\xi'\|\|\zeta\|+\|\xi'\|\|\zeta-\zeta'\|$ reduces us to the functionals $\omega_{a'\Omega',b'\Omega'}$ with $a',b' \in \cal{L}_q'$. By polarization these are linear combinations of the functionals $\omega_{d'\Omega'}$ with $d' \in \cal{L}_q'$, and $\omega_{d'\Omega'}(Z^*Z) = \|d'Z\Omega'\|^2 \leq \|d'\|^2D(Z^*Z)$ for $Z \in \cal{L}_q$. The extension of $\omega_{d'\Omega'}$ to $\cal{L}$ by $W \mapsto \omega_{d'\Omega'}(qWq)$ satisfies, for $W \geq 0$ in $\cal{L}$, $\omega_{d'\Omega'}(qWq) \leq \|d'\|^2D(qWq) = \|d'\|^2D(W)$, since $D \in V_q$. Hence it is dominated by $\|d'\|^2D$ on $\cal{L}$. This proves the density, and the claim follows since $R$ is continuous and $V_q$ is closed.

Define $T_q \co \cal{L}_q \to \cal{L}_q$ by $T_q(Z) \ov{\mathrm{def}}{=} qT(Z)q$. It is normal and completely positive, and for $\psi \in V_q$ and $Z \in \cal{L}_q$ we have $\psi(T_q(Z)) = \psi(T(Z)) = R(\psi)(Z)$. In particular $\psi(T_q(q)) = R(\psi)(q) = R(\psi)(1) = \psi(1) = \psi(q)$, since $R(\psi) \in V_q$ and $T$ is unital. Since $V_q$ separates the points of $\cal{L}_q$, $T_q(q) = q$, that is $T_q$ is a normal ucp map on $\cal{L}_q$. This argument only gives $qT(q)q = q$. For example, if $q \neq 1$, the normal ucp map $Z \mapsto qZq+D(Z)(1-q)$ preserves $D$ and $B$ and sends $q$ to $1$. Its fixed point set is $\{a+D(a)(1-q) : a \in \cal{L}_q\}$, which is not an algebra. Indeed, let $a \in \cal{L}_q$ be selfadjoint and not a multiple of $q$, which exists since $k \geq 2$. The square of the fixed point $a+D(a)(1-q)$ is $a^2+D(a)^2(1-q)$, and it is not fixed, since $D(a^2)-D(a)^2 = D\big((a-D(a)q)^2\big) > 0$ by the faithfulness of $D$ on $\cal{L}_q$. Thus the conclusion of Lemma~\ref{lem:ergodic} may fail for $T$ itself, and this is why we pass to $\cal{L}_q$. The map $T_q$ preserves the restrictions of $D$ and $B$ to $\cal{L}_q$, which are the states of the binary coding of the experiment $(p\cal{M}p,(\rho_j|_{p\cal{M}p})_j)$, whose average state is faithful. By Step 1, $T_q$ preserves the restrictions of the $\sigma_j$. For $Z \in \cal{L}$, using $\sigma_j \in V_q$ and $R(\sigma_j) \in V_q$, we obtain
\[
\sigma_j(T(Z)) = R(\sigma_j)(qZq) = \sigma_j(T(qZq)) = \sigma_j(qT(qZq)q) = \sigma_j(T_q(qZq)) = \sigma_j(qZq) = \sigma_j(Z) .
\]
The equivalent formulation follows from Definition~\ref{def:channel}. For $\cal{M} = \M_n$ it gives $E = 0$ whenever $\delta = 0$, that is $\eta_k(0) = 0$.
\end{proof}

The proof uses only two properties of $\tau$: it is invertible, and the off-diagonal entries of $\log\tau$ do not vanish. For a general such density the normalization is $c(\tau) = \sum_{j=1}^k(2kj+1)\tau_{jj}$, which equals $c$ when $\tau_{jj} = \tfrac{1}{k}$. However, one cannot obtain a modulus tending to zero uniformly over all such densities. Indeed, take $\tau_s = (1-s)P+s\tfrac{1}{k}I_k$ for $0 < s < 1$. Its diagonal is constant and each off-diagonal entry of $\log\tau_s$ is $\tfrac{1}{k}\log\big(\tfrac{k(1-s)+s}{s}\big) > 0$. If $\tau$ is replaced by $\tau_s$ and $s \to 0^+$, then $\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}}$ converges to $Pe_{jj}P = \tfrac{1}{k}P$, so that $C$ converges to $\sum_j\tfrac{1}{k}P \ot (2kj\varphi+\rho_j) = cP \ot \varphi$, and both $D$ and $B$ converge to $P \ot \varphi$. The replacement channel onto $P \ot \varphi$ then has an arbitrarily small binary defect, whereas it moves each coded state $\tau \ot \rho_j$ by a distance tending to $\|\rho_j-\varphi\|_1$, since $\|P \ot (\rho_j-\varphi)\|_1 = \|\rho_j-\varphi\|_1$. For any fixed family of matrices with at least two distinct states, this limit is positive for some $j$. This is why the density $\tau$ is fixed once and for all for each $k$ in Definition~\ref{def:binary-coding}.

\subsection{Consequences}
\label{subsec:binary-consequences}

\begin{cor}
\label{cor:binary-minimal}
Let $\mathcal{E} = (\cal{M},(\rho_j)_{j=1}^k)$ be an experiment with $k \geq 2$ labels and let $\cal{N}$ be its minimal sufficient algebra.
\begin{enumerate}
\item If $\mathcal{E}$ is minimal sufficient, then $\mathcal{E}_{\mathrm{bin}}$ is minimal sufficient.
\item The experiment $\mathcal{E}_{\mathrm{bin}}$ is CP equivalent to the binary coding of a minimal sufficient experiment which is CP equivalent to $\mathcal{E}$. Consequently, the minimal sufficient algebra of $\mathcal{E}_{\mathrm{bin}}$ is $\M_k \ot \cal{N}$, up to normal $*$-isomorphism.
\item The minimal sufficient algebra of $\mathcal{E}_{\mathrm{bin}}$ is injective if and only if $\cal{N}$ is injective. Equivalently, $\inf_me_m(\mathcal{E}_{\mathrm{bin}}) = 0$ if and only if $\inf_me_m(\mathcal{E}) = 0$.
\end{enumerate}
\end{cor}

\begin{proof}
1. By Fact~\ref{fact:kuramochi}, the average state $\varphi$ of $\mathcal{E}$ is faithful. Let $T$ be a normal ucp map on $\M_k \ot \cal{M}$ preserving $D$ and $B$. Lemma~\ref{lem:ergodic} gives a normal conditional expectation $\E$ onto the fixed point algebra of $T$ preserving $D$ and $B$, and Lemma~\ref{lem:binary-expectation} gives $\E = \Id_{\M_k} \ot F$ with a normal ucp map $F$ preserving each $\rho_j$. By minimal sufficiency of $\mathcal{E}$, $F = \Id_{\cal{M}}$, hence $\E$ is the identity map, the fixed point algebra of $T$ is $\M_k \ot \cal{M}$ and $T = \Id$.

2. Let $(\cal{N},(\nu_j)_j)$ be minimal sufficient and CP equivalent to $\mathcal{E}$, with channels $\Lambda \co \cal{M}_* \to \cal{N}_*$ and $\Lambda' \co \cal{N}_* \to \cal{M}_*$ such that $\Lambda(\rho_j) = \nu_j$ and $\Lambda'(\nu_j) = \rho_j$. The amplified channel $\Id \ot \Lambda$ satisfies $(\Id \ot \Lambda)(\alpha \ot \psi) = \alpha \ot \Lambda(\psi)$, since $(\alpha \ot \psi)(y \ot \Lambda^\dagger(x)) = \Tr(\alpha y)\Lambda(\psi)(x)$. Since the formulas \eqref{eq:binary-coding} are linear in $(\varphi,\rho_1,\ldots,\rho_k)$ and $\Lambda(\varphi) = \tfrac{1}{k}\sum_j\nu_j$, the channel $\Id \ot \Lambda$ maps the two states of $\mathcal{E}_{\mathrm{bin}}$ to those of the binary coding of $(\cal{N},(\nu_j)_j)$, and $\Id \ot \Lambda'$ maps them back. By the first part, the latter coding is minimal sufficient, and Fact~\ref{fact:kuramochi} gives the second assertion.

3. The first equivalence follows from the second part and Lemma~\ref{lem:corner-injective}, and the second one from Theorem~\ref{thm:qcomp}.
\end{proof}

The third part is a qualitative statement. It does not compare the memory sizes needed for $\mathcal{E}$ and for $\mathcal{E}_{\mathrm{bin}}$ at a given error. The two directions of such a comparison are of different nature. One of them is elementary.

\begin{lemma}
\label{lem:binary-reverse}
Let $\mathcal{E}$ be an experiment with $k \geq 2$ labels and let $(\Gamma,\Psi)$ be a code for $\mathcal{E}$ through $\cal{B} = \bigoplus_\ell\M_{d_\ell}$ with error $e$. Then $(\Id \ot \Gamma,\Id \ot \Psi)$ is a code for $\mathcal{E}_{\mathrm{bin}}$ through $\M_k \ot \cal{B} = \bigoplus_\ell\M_{kd_\ell}$ with error at most $e$. In particular $e_{km}(\mathcal{E}_{\mathrm{bin}}) \leq e_m(\mathcal{E})$ and $f_{kd}(\mathcal{E}_{\mathrm{bin}}) \leq f_d(\mathcal{E})$ for all $m,d \geq 1$.
\end{lemma}

\begin{proof}
Put $R \ov{\mathrm{def}}{=} \Psi\Gamma$, so that the composite of the amplified code is $\Id \ot R$. By Remark~\ref{rem:binary-general}, $\|(\Id \ot R)(D)-D\| = \|\tau \ot (R(\varphi)-\varphi)\| \leq \|R(\varphi)-\varphi\| \leq \tfrac{1}{k}\sum_j\|R(\rho_j)-\rho_j\| \leq e$ and
\[
\|(\Id \ot R)(C)-C\| \leq \sum_{j=1}^k\Tr(\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}})\big\|2kj(R(\varphi)-\varphi)+R(\rho_j)-\rho_j\big\| \leq \sum_{j=1}^k\frac{2kj+1}{k}e = ce .
\]
Dividing by $c$ gives $\|(\Id \ot R)(B)-B\| \leq e$.
\end{proof}

The other direction asks to recover the $k$ original states from a code for the two coded states. The following lemma reduces it to the function $\eta_k$ of Definition~\ref{def:binary-coding}.

\begin{lemma}
\label{lem:binary-transfer}
Let $\mathcal{E} = (\cal{M},(\rho_j)_{j=1}^k)$ be an experiment with $k \geq 2$ labels, let $\cal{B}$ be a memory algebra and let $(\Gamma,\Psi)$ be a code for $\mathcal{E}_{\mathrm{bin}}$ through $\cal{B}$. Let $A_\tau \co \cal{M}_* \to (\M_k \ot \cal{M})_*$, $\psi \mapsto \tau \ot \psi$, be the channel adjoining $\tau$, and let $\Tr_1$ be the partial trace. Then $(\Gamma A_\tau,\Tr_1\Psi)$ is a code for $\mathcal{E}$ through $\cal{B}$ with error at most $\max_j\|R(\sigma_j)-\sigma_j\|$, where $R \ov{\mathrm{def}}{=} \Psi\Gamma$. Consequently, for a matrix experiment,
\[
e(\mathcal{E},\cal{B}) \leq \inf\big\{\eta_k(t) : t > e(\mathcal{E}_{\mathrm{bin}},\cal{B})\big\} ,
\]
and the same inequality holds with $e_m$ or $f_d$ in place of $e(\cdot,\cal{B})$ on both sides.
\end{lemma}

\begin{proof}
Since $\Tr_1(\sigma_j) = \rho_j$, we have $\Tr_1\Psi\Gamma A_\tau(\rho_j)-\rho_j = \Tr_1(R(\sigma_j)-\sigma_j)$, whose norm is at most $\|R(\sigma_j)-\sigma_j\|$ by contractivity of $\Tr_1$. For $t > e(\mathcal{E}_{\mathrm{bin}},\cal{B})$ there is a code for $\mathcal{E}_{\mathrm{bin}}$ through $\cal{B}$ whose binary defect $\delta$ is at most $t$, and its error $E$ on the $\sigma_j$ is at most $\eta_k(t)$. For $e_m$ take any $t > e_m(\mathcal{E}_{\mathrm{bin}})$ and choose a memory algebra $\cal{B}$ with blocks of size at most $m$ and $e(\mathcal{E}_{\mathrm{bin}},\cal{B}) < t$. The preceding argument gives $e_m(\mathcal{E}) \leq e(\mathcal{E},\cal{B}) \leq \eta_k(t)$. Taking the infimum over these $t$ proves the assertion without any continuity assumption on $\eta_k$. For $f_d$ take $\cal{B} = \M_d$.
\end{proof}

In this transfer the auxiliary density $\tau$, of dimension $k$, is prepared by the encoder and discarded by the decoder, so that the memory is unchanged. In the converse direction of Lemma~\ref{lem:binary-reverse} the block sizes are multiplied by $k$. The two directions therefore compare different memory sizes. A power bound $\eta_k(t) \leq C_kt^{b}$ turns Lemma~\ref{lem:binary-transfer} into $e_m(\mathcal{E}) \leq C_ke_m(\mathcal{E}_{\mathrm{bin}})^{b}$. Such bounds, for each fixed $k$, are proved in Theorem~\ref{thm:far}, and the resulting transfer is Proposition~\ref{prop:transfer}.

\begin{cor}
\label{cor:binary-P2}
There is an experiment with two labels on the free Araki--Woods factor $\cal{P}_2$ which is minimal sufficient. For such an experiment $\mathcal{F}$, $\inf_me_m(\mathcal{F}) = \inf_df_d(\mathcal{F}) > 0$.
\end{cor}

\begin{proof}
Fix $a > 0$. By Proposition~\ref{prop:five-states} and Corollary~\ref{cor:binary-minimal}, the binary coding of $\mathcal{E}_{2,a}$, with $k = 5$, is a minimal sufficient experiment on $\M_5 \ot \cal{P}_2$. By Fact~\ref{fact:fourier}, the factor $\cal{P}_2$ is of type $\mathrm{III}$ with separable predual. It is $\sigma$-finite since it admits the faithful normal state $\varphi_2$. By \cite[Proposition V.1.36 p.~303]{Tak1}, applied successively in $\cal{P}_2$ and in its corners, which are again properly infinite factors with separable predual, there are nonzero mutually orthogonal projections $p_1,\ldots,p_5$ with sum $1$. Each of them is infinite, since a factor of type $\mathrm{III}$ has no nonzero finite projection, hence equivalent to $1$ by \cite[Proposition V.1.39 p.~304]{Tak1}. Choose isometries $s_1,\ldots,s_5 \in \cal{P}_2$ with $s_is_i^* = p_i$. Then $s_i^*s_l = \delta_{il}1$, and $\Theta(\sum_{i,l}e_{il} \ot x_{il}) \ov{\mathrm{def}}{=} \sum_{i,l}s_ix_{il}s_l^*$ is a $*$-isomorphism from $\M_5 \ot \cal{P}_2$ onto $\cal{P}_2$, with inverse $x \mapsto \sum_{i,l}e_{il} \ot s_i^*xs_l$. It is normal, as a $*$-isomorphism between von Neumann algebras \cite[Corollary III.3.10 p.~135]{Tak1}. Transporting the two states by $\Theta^{-1}$ gives an isomorphic experiment on $\cal{P}_2$, which is minimal sufficient. For the last assertion, $\cal{P}_2$ is not injective by Facts~\ref{fact:explicit} and \ref{fact:main}, and Theorem~\ref{thm:qcomp} applies.
\end{proof}

The isomorphism $\Theta$ depends on the choice of the isometries, whereas the formulas of the coding are canonical on $\M_5 \ot \cal{P}_2$.

\begin{cor}
\label{cor:binary-G}
Let $(\bd^{(l)})_{l \geq 1}$ be a sequence of pairs of $n_l \times n_l$ matrices satisfying (G), let $\mathcal{U}$ be a free ultrafilter and let $\cal{N}$ be the minimal sufficient algebra of the limiting experiment $\mathcal{E}_{\mathcal{U}}$ of the experiments $\mathcal{E}(\bd^{(l)})$. Let $\mathcal{B}_l \ov{\mathrm{def}}{=} \mathcal{E}(\bd^{(l)})_{\mathrm{bin}}$, a matrix experiment with two labels on $\M_8 \ot \M_{n_l}$. Then the limiting experiment of the $\mathcal{B}_l$ along $\mathcal{U}$ is the binary coding of $\mathcal{E}_{\mathcal{U}}$, its minimal sufficient algebra is $\M_8 \ot \cal{N}$, whose predual contains $\OH_2$ completely isometrically, and
\[
\lim_{m \to \infty}\lim_{l \to \mathcal{U}}e_m(\mathcal{B}_l) = \lim_{d \to \infty}f_d\big((\mathcal{E}_{\mathcal{U}})_{\mathrm{bin}}\big) > 0 .
\]
\end{cor}

\begin{proof}
By the third part of Lemma~\ref{lem:qdual} and the convention following Definition~\ref{def:limiting}, the limiting experiment of the $\mathcal{B}_l$ is an experiment on $\M_8 \ot \cal{M}$, where $\cal{M}$ is the Groh--Raynaud ultraproduct of the algebras $\M_{n_l}$. As in Subsection~\ref{subsec:limiting}, $\mathcal{A} \subset \cal{M}$ denotes the C$^*$-algebra of the classes $[x_l]$ of bounded sequences. Let $\varphi^{(l)}$ and $C^{(l)}$ be the average density and the matrix $C$ of $\mathcal{E}(\bd^{(l)})$, and let $\varphi_{\mathcal{U}}$ be the average state of $\mathcal{E}_{\mathcal{U}}$, so that $\varphi_{\mathcal{U}} = [\varphi^{(l)}]$. For $y \in \M_8$ and a bounded sequence $(x_l)_l$,
\[
[\tau \ot \varphi^{(l)}](y \ot [x_l]) = \lim_{l \to \mathcal{U}}\Tr(\tau y)\Tr(\varphi^{(l)}x_l) = (\tau \ot \varphi_{\mathcal{U}})(y \ot [x_l]) ,
\]
so that $[\tau \ot \varphi^{(l)}] = \tau \ot \varphi_{\mathcal{U}}$, both functionals being normal and the elements $y \ot [x_l]$ spanning the ultraweakly dense subalgebra $\M_8 \ot \mathcal{A}$. In the same way, let $\rho_1^{(l)},\ldots,\rho_8^{(l)}$ be the states of $\mathcal{E}(\bd^{(l)})$, in the order fixed after Definition~\ref{def:binary-coding}, and let $\omega_j \ov{\mathrm{def}}{=} [\rho_j^{(l)}]$, $1 \leq j \leq 8$, be those of $\mathcal{E}_{\mathcal{U}}$. With $k = 8$ we have
\[
\begin{aligned}
[C^{(l)}](y \ot [x_l])
&= \sum_{j=1}^k\Tr(\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}}y)\lim_{l \to \mathcal{U}}\Tr\big((2kj\varphi^{(l)}+\rho_j^{(l)})x_l\big)\\
&= \sum_{j=1}^k\Tr(\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}}y)\big(2kj\varphi_{\mathcal{U}}+\omega_j\big)([x_l]) ,
\end{aligned}
\]
and $[\tau \ot \rho_j^{(l)}] = \tau \ot \omega_j$ by the first calculation with $\rho_j^{(l)}$ in place of $\varphi^{(l)}$. Hence $[C^{(l)}]$ is the functional $C$ of the coding of $\mathcal{E}_{\mathcal{U}}$, the constants $\tau$ and $c$ depending only on $k = 8$. This proves the first assertion. The second follows from Corollary~\ref{cor:binary-minimal}. By Corollary~\ref{cor:qoh}, $\cal{N}_*$ contains $\OH_2$ completely isometrically, and so does $(\M_8 \ot \cal{N})_*$, since the channel $\psi \mapsto \tfrac{1}{8}I_8 \ot \psi$ from $\cal{N}_*$ into $(\M_8 \ot \cal{N})_*$ has the partial trace as a completely contractive left inverse, hence is a complete isometry. By Fact~\ref{fact:main}, $\M_8 \ot \cal{N}$ is not injective, and Theorem~\ref{thm:qcomp} gives the displayed formula and the positivity.
\end{proof}

The argument of Corollary~\ref{cor:binary-G} gives a positive number for each sequence and each ultrafilter. This description alone establishes neither variation of that number nor a common lower bound. We now obtain the latter directly from exact rigidity.

\paragraph{Qualitative continuity lemma.}
For each fixed $k \geq 2$, $\lim_{t \to 0^+}\eta_k(t) = 0$. This limit is uniform in the matrix dimension and involves the displacement by the given channel.

\emph{Demonstration.} Since $\eta_k$ is nondecreasing and nonnegative, the limit $L_0 \ov{\mathrm{def}}{=} \lim_{t \to 0^+}\eta_k(t) = \inf_{t > 0}\eta_k(t)$ exists. Suppose that $L_0 > 0$, and put $\alpha \ov{\mathrm{def}}{=} \tfrac{L_0}{2}$ and $t_l \ov{\mathrm{def}}{=} \tfrac{1}{l}$ for $l \geq 1$. Since $\eta_k(t_l) \geq L_0 > \alpha$, the definition of $\eta_k(t_l)$ as a supremum gives, for each $l \geq 1$, an integer $n_l \geq 1$, densities $\rho_{1,l},\ldots,\rho_{k,l} \in \M_{n_l}$ and a channel $R_l$ on $(\M_k \ot \M_{n_l})_*$ such that, if $D_l$, $B_l$ and $\sigma_{j,l}$ are the coded densities \eqref{eq:binary-coding} of $\rho_{1,l},\ldots,\rho_{k,l}$,
\[
 \delta_l \ov{\mathrm{def}}{=} \max_{X \in \{D_l,B_l\}}\|R_l(X)-X\|_1 \leq t_l ,\quad E_l \ov{\mathrm{def}}{=} \max_{1 \leq j \leq k}\|R_l(\sigma_{j,l})-\sigma_{j,l}\|_1 > \alpha .
\]
Among the $k$ possible maximizing indices one occurs infinitely often. Restrict to that subsequence and renumber it, so that for a single $j_0$ and all $l$,
\[
 \|R_l(\sigma_{j_0,l})-\sigma_{j_0,l}\|_1 > \alpha .
\]
No bound is imposed on the integers $n_l$. Choose a free ultrafilter $\mathcal{U}$ and form the Groh--Raynaud ultraproduct $\cal{M}$ of the $\M_{n_l}$. Put $\cal{L} \ov{\mathrm{def}}{=} \M_k \ot \cal{M}$. On the whole of $\cal{L}_*$ define
\[
 R([\nu_l]) \ov{\mathrm{def}}{=} [R_l(\nu_l)] .
\]
By Lemma~\ref{lem:qdual} at size $k$ every normal functional has such a representative. Contractivity gives
$\lim_{l \to \mathcal{U}}\|R_l(\nu_l-\nu'_l)\|_1 \leq \lim_{l \to \mathcal{U}}\|\nu_l-\nu'_l\|_1$,
which proves both independence of representatives and contractivity. The map $R$ is linear, since the class map and the maps $R_l$ are linear. Moreover
\[
 R([\nu_l])(1) = \lim_{l \to \mathcal{U}}\Tr R_l(\nu_l)
 = \lim_{l \to \mathcal{U}}\Tr\nu_l = [\nu_l](1).
\]
Thus $T \ov{\mathrm{def}}{=} R^* \co \cal{L} \to \cal{L}$ is unital, since $\psi(T(1)) = R(\psi)(1) = \psi(1)$ for any $\psi \in \cal{L}_*$, and normal by construction as the adjoint of a map on the predual. By definition $\psi \circ T = R(\psi)$ for any $\psi \in \cal{L}_*$. Hence $R$ is a channel with Heisenberg map $T$ as soon as $T$ is completely positive.

To verify complete positivity fix an arbitrary integer $s \geq 1$. For $\omega \in (\M_s \ot \cal{L})_*^+$ use Lemma~\ref{lem:qdual} at the fixed size $sk$ to write $\omega = [W_l]$ with $W_l \geq 0$ and bounded trace norms. Write $W_l = [W_{ab,l}]_{a,b=1}^s$ in blocks of size $kn_l$. For a matrix unit $e_{ab}$ of $\M_s$, the functional $x \mapsto \omega(e_{ab} \ot x)$ on $\cal{L}$ is $[W_{ba,l}]$. Indeed, for $x \in \M_k \ot \M_{n_l}$ the trace pairing gives $\Tr(W_l(e_{ab} \ot x)) = \sum_{c,d=1}^s\Tr(e_{cd}e_{ab})\Tr(W_{cd,l}x) = \Tr(W_{ba,l}x)$. This proves the equality on represented elements, and it extends to $\cal{L}$ by normality. Consequently
\[
 \omega(e_{ab} \ot T(x)) = [R_l(W_{ba,l})](x)
 = \big[(\mathrm{id}_{\M_s} \ot R_l)(W_l)\big](e_{ab} \ot x).
\]
Here the last amplification acts on trace class blocks, that is, the block of index $(b,a)$ of $(\mathrm{id}_{\M_s} \ot R_l)(W_l)$ is $R_l(W_{ba,l})$. Its output is positive and has trace $\Tr W_l$ since each $R_l$ is a channel. By linearity this proves that $\omega \circ (\mathrm{id}_{\M_s} \ot T)$ is positive. Positive normal functionals separate the positive cone, so $T$ is completely positive at every size. In particular no extension of a map from the represented algebra to its weak closure is required.

Set $\rho_j \ov{\mathrm{def}}{=} [\rho_{j,l}]$ for $1 \leq j \leq k$. Their average is represented by the averages. Since the coding uses only finite sums and tensoring by fixed matrices, the computation in Corollary~\ref{cor:binary-G}, with $k$ in place of $8$, gives $D = [D_l]$, $B = [B_l]$ and $\sigma_j = [\sigma_{j,l}]$. We have used no assertion about convergence of supports. For $X = D,B$,
$\|R(X)-X\| \leq \lim_{l \to \mathcal{U}}t_l = 0$.
Theorem~\ref{thm:rigidity} now yields $R(\sigma_j) = \sigma_j$ for every $j$, contradicting
\[
 \|R(\sigma_{j_0})-\sigma_{j_0}\|
 = \lim_{l \to \mathcal{U}}\|R_l(\sigma_{j_0,l})-\sigma_{j_0,l}\|_1 \geq \alpha .
\]
This proves the lemma.

\paragraph{A common lower bound.}
By the qualitative continuity lemma with $k = 8$ there is $t_0 > 0$ with $\eta_8(t_0) < \tfrac{\epsi_0}{4}$. The number $t_0$ depends only on the function $\eta_8$ and on the constant $\epsi_0$. It depends neither on the sequence nor on the memory size. For every sequence satisfying (G) and every fixed integer $m \geq 1$, Theorem~\ref{thm:qrate-em} gives
$\liminf_{l \to \infty} e_m(\mathcal{E}(\bd^{(l)})) \geq \tfrac{\epsi_0}{4}$.
Hence eventually $e_m(\mathcal{E}(\bd^{(l)})) > \eta_8(t_0)$. If $e_m(\mathcal{B}_l) < t_0$ for such an index $l$, then $t = t_0$ is admissible in the infimum of Lemma~\ref{lem:binary-transfer}, which gives the reverse weak inequality $e_m(\mathcal{E}(\bd^{(l)})) \leq \eta_8(t_0)$, a contradiction. The memory size $m$ is the same on both sides of that lemma. Hence $e_m(\mathcal{B}_l) \geq t_0$ for all sufficiently large $l$. Thus
\[
 \inf_{m \geq 1}\liminf_{l \to \infty} e_m(\mathcal{B}_l) \geq t_0 .
\]
The starting index may depend on $m$ and the sequence. In fact $\liminf_{l \to \infty}\inf_{m \geq 1}e_m(\mathcal{B}_l) = 0$, since the identity code is available for $m = 8n_l$. Every free ultralimit at fixed $m$ dominates the lower limit, hence the same $t_0$ bounds the number in Corollary~\ref{cor:binary-G} from below. Theorem~\ref{thm:far} adds a power rate and gives the formula of Corollary~\ref{cor:binary-G-explicit}.

\begin{remark}
\label{rem:binary-distinctions}
\normalfont
We emphasize four distinctions.

1. Original and coded states. Theorem~\ref{thm:rigidity} concerns the coded states $\sigma_j = \tau \ot \rho_j$, and not the original states $\rho_j$. The original states are recovered from the coded ones by the partial trace, at the price of the auxiliary density $\tau$ (Lemma~\ref{lem:binary-transfer}).

2. The given channel and another channel. Theorem~\ref{thm:rigidity} controls the given channel $R$: if $R$ preserves $D$ and $B$, then the same $R$ preserves each $\sigma_j$. This is stronger than the existence of some channel recovering the $\sigma_j$ from the outputs, which is the notion of sufficiency.

3. Uniformity in the dimension and in the number of states. The function $\eta_k$ is a supremum over all dimensions $n$, and $\eta_k(0) = 0$ by Theorem~\ref{thm:rigidity}. For each fixed $k$, Theorem~\ref{thm:far} gives $\eta_k(t) \leq C_kt^{b_k}$, hence $\eta_k(t) \to 0$ as $t \to 0^+$ with a power rate, but the exponent satisfies $b_k \sim \tfrac{\log k}{k}$ as $k \to \infty$. The bound $C_kt^{b_k}$ also holds when matrix algebras are replaced by arbitrary von Neumann algebras (Theorem~\ref{vn:thm-main}).

4. The imposed coding and its variants. The results of this section concern the coding of Definition~\ref{def:binary-coding}, with the fixed density $\tau$. Codings which adjoin further states, such as the coding of Corollary~\ref{cor:padding} which uses the average state as an additional label and an auxiliary density of size $k+1$, are covered by different quantitative estimates, and results on them do not answer questions on the imposed coding.
\end{remark}


\section{Fourier equations for the binary coding}
\label{sec:fourier-equations}

Theorem~\ref{thm:rigidity} states that a channel which fixes the two states $D$ and $B$ of Definition~\ref{def:binary-coding} fixes each coded state $\sigma_j = \tau \ot \rho_j$. In this section and in Sections~\ref{sec:power}--\ref{sec:obstructions} we study the quantitative form of this rigidity for matrix experiments: if the same channel $R$ moves $D$ and $B$ by at most $\delta$ in trace norm, how far can it move the states $\sigma_j$? The answer must be uniform in the dimension $n$ of the experiment, and it must concern the given channel $R$ itself, not a recovery channel composed with it. The present section sets up the equations used in the quantitative bounds for the binary coding. The main estimate is stated in Subsection~\ref{subsec:main-statement} and proved in Section~\ref{sec:power}. It is extended to normal states on arbitrary von Neumann algebras in Section~\ref{vn:sec}.

\subsection{Standing notation and the main estimate}
\label{subsec:main-statement}

Throughout Sections~\ref{sec:fourier-equations}--\ref{sec:obstructions} we fix an integer $k \geq 2$ and use the notation of Definition~\ref{def:binary-coding}: $n \geq 1$, densities $\rho_1,\ldots,\rho_k \in \M_n$, their mean $\varphi$, the projection $P$, the numbers $\lambda = \e^k+k-1$ and $c = k(k+1)+1$, the density $\tau = \lambda^{-1}\exp(kP)$, the operators $D$, $C$, $B = \tfrac{C}{c}$ and $\sigma_j = \tau \ot \rho_j$, and, for a channel $R$ on $(\M_k \ot \M_n)_*$, the two numbers
\[
 \delta = \max_{x \in \{D,B\}}\|R(x)-x\|_1 ,\qquad
 E = \max_{1 \leq j \leq k}\|R(\sigma_j)-\sigma_j\|_1 .
\]
The function $\eta_k \co [0,\infty) \to [0,2]$ is the supremum of $E$ over all data with $\delta \leq t$: all $n \geq 1$, all densities $\rho_1,\ldots,\rho_k \in \M_n$ and all channels $R$. Since $R$ is a channel and the $\sigma_j$ are densities, $E \leq 2$.

We denote by $e_1,\ldots,e_k$ the canonical basis of $\Cbb^k$, so that $e_{ab} = e_ae_b^*$, and we put
\[
 \mathbf{p} \ov{\mathrm{def}}{=} \frac{1}{\sqrt k}\sum_{l=1}^k e_l ,\qquad
 P = \mathbf{p}\mathbf{p}^* ,\qquad
 Q \ov{\mathrm{def}}{=} I_k-P .
\]
Since $P$ is a projection, $\exp(kP) = Q+\e^kP$, hence
\begin{equation}
\label{eq:tau-explicit}
 \tau = \frac{1}{\lambda}\big(Q+\e^kP\big),\qquad
 \frac{1}{\lambda}I_k \leq \tau \leq \frac{\e^k}{\lambda}I_k \leq I_k ,\qquad
 \|\tau^{-1}\| = \lambda ,\qquad
 \tau_{jj} = \frac{1}{k} .
\end{equation}
Indeed $\tau_{jj} = \tfrac{1}{\lambda}(1-\tfrac{1}{k}+\tfrac{\e^k}{k}) = \tfrac{1}{k}$. In particular $D = \tau \ot \varphi$ satisfies
\begin{equation}
\label{eq:D-bounds}
 \frac{1}{\lambda}I_k \ot \varphi \leq D \leq I_k \ot \varphi .
\end{equation}
When $\varphi$ is invertible we use, as in Lemma~\ref{lem:binary-standard}, part 1, the relative densities $X_j = \varphi^{-\frac12}\rho_j\varphi^{-\frac12}$. Since $\rho_j \leq k\varphi$ we have $0 \leq X_j \leq kI_n$, and $\sum_{j=1}^kX_j = kI_n$. Moreover
\begin{equation}
\label{eq:Y}
 Y = D^{-\frac12}CD^{-\frac12} = \sum_{j=1}^k e_{jj} \ot (2kjI_n+X_j),\qquad
 0 \leq Y \leq MI ,\qquad
 C = D^{\frac12}YD^{\frac12} \leq MD ,
\end{equation}
where
\begin{equation}
\label{eq:M}
 M \ov{\mathrm{def}}{=} 2k^2+k .
\end{equation}
Indeed $D^{-\frac12}(\tau^{\frac12}e_{jj}\tau^{\frac12} \ot (2kj\varphi+\rho_j))D^{-\frac12} = e_{jj} \ot (2kjI_n+X_j)$, and the diagonal block $2kjI_n+X_j$ lies between $0$ and $(2kj+k)I_n \leq (2k^2+k)I_n$. Note also $c \leq M$.

We use the following constants, which depend only on $k$:
\begin{equation}
\label{eq:constants-qsry}
 q \ov{\mathrm{def}}{=} \frac{1+\sqrt3}{4} ,\quad
 s \ov{\mathrm{def}}{=} \e^{\frac18} ,\quad
 y \ov{\mathrm{def}}{=} \e^{\frac{k}{2}} ,\quad
 r_k \ov{\mathrm{def}}{=} \frac{(1+s)\cosh(\frac{k}{2})}{4} ,\quad
 H \ov{\mathrm{def}}{=} \Big\lceil\frac{k}{2}\Big\rceil .
\end{equation}
We have $q \approx 0.6830 < 1$ and $s < \tfrac{8}{7}$, since $\e^x < \tfrac{1}{1-x}$ for $0 < x < 1$ by comparison of the power series.

\begin{lemma}
\label{lem:rk}
We have $r_2 < 1$ and $r_3 < 2$, and $r_k > H$ for every $k \geq 4$.
\end{lemma}

\begin{proof}
For $0 < x \leq 1$, the successive ratios in the tail starting at degree ten are at most $x/11$. Hence
\[
  \sum_{j=0}^9\frac{x^j}{j!} < \e^x \leq \sum_{j=0}^9\frac{x^j}{j!}+\frac{x^{10}}{10!(1-x/11)} .
\]
At $x = 1$ and $x = \tfrac12$ this gives $2.718 < \e < 2.7183$ and $\e^{\frac12} < 1.6488$. Since $\e < 2.7183$ and $\e^{\frac12} < 1.6488$, and since $\cosh(x) \leq \tfrac{\e^x+1}{2}$ for $x \geq 0$, we get $\cosh(1) < \tfrac{3.7183}{2} < 1.8592$. Moreover $\e^{\frac32} = \e \cdot \e^{\frac12} < 2.7183 \cdot 1.6488 < 4.4820$, so that $\cosh(\tfrac32) < \tfrac{5.4820}{2} < 2.7412$. With $s < \tfrac87$ this gives $r_2 < \tfrac{15}{28} \cdot 1.8592 < 1$ and $r_3 < \tfrac{15}{28} \cdot 2.7412 < 2$. For $k = 4$ we use the lower bounds given by the first terms of the power series, $s \geq 1+\tfrac18+\tfrac{1}{128} = \tfrac{145}{128}$ and $\cosh(2) \geq 1+2+\tfrac23+\tfrac{4}{45} = \tfrac{169}{45}$. They give $(1+s)\cosh(2) \geq \tfrac{273}{128} \cdot \tfrac{169}{45} = \tfrac{15379}{1920} > 8$, that is $r_4 > 2 = H$. For $k = 5$, $\cosh(\tfrac52) \geq 1+\tfrac{25}{8}+\tfrac{625}{384}+\tfrac{15625}{46080} > 6.09$, so that $r_5 > \tfrac{273}{128} \cdot \tfrac{6.09}{4} > 3 = H$. Finally $\cosh(\tfrac{k+2}{2}) = \cosh(\tfrac{k}{2})\cosh(1)+\sinh(\tfrac{k}{2})\sinh(1) \geq \tfrac32\cosh(\tfrac{k}{2})$, since $\cosh(1) \geq 1+\tfrac12+\tfrac1{24} > \tfrac32$. Hence $r_{k+2} \geq \tfrac32 r_k$. If $r_k > H_k$ with $H_k = \lceil\tfrac k2\rceil \geq 2$, then $r_{k+2} > \tfrac32H_k \geq H_k+1 = \lceil\tfrac{k+2}{2}\rceil$. Induction from $k = 4$ and $k = 5$ proves the last assertion.
\end{proof}

The exact rational inequalities used in this proof are recomputed in the script described in Subsection~\ref{subsec:constants}.

\begin{defi}
\label{def:bk}
For $k \geq 2$ we put
\[
 b_k \ov{\mathrm{def}}{=}
 \begin{cases}
 \dfrac12 & \text{if } 2 \leq k \leq 4,\\[2mm]
 \dfrac{\log(H/q)}{2\log(r_k/q)} & \text{if } k \geq 5.
 \end{cases}
\]
\end{defi}

For $k \geq 5$ we have $r_k > H$ by Lemma~\ref{lem:rk}, hence $\log(r_k/q) > \log(H/q) > 0$ and $0 < b_k < \tfrac12$. For $k \in \{2,3\}$ the formula $\min\{\tfrac12,\tfrac{\log(H/q)}{2\log(r_k/q)}\}$ also equals $\tfrac12$, since then $q < r_k < H$: indeed $r_k < H$ by Lemma~\ref{lem:rk}, and $r_k \geq \tfrac{2\cosh(1)}{4} = \tfrac{\cosh(1)}{2} > 0.77 > q$ for every $k \geq 2$, because $s > 1$. For $k = 4$ this formula gives $0.49853\ldots$, and the value $\tfrac12$ is obtained in Proposition~\ref{prop:k4} by a second choice of the smoothing kernel. Since $\tfrac{k}{2} \leq H \leq \tfrac{k+1}{2}$ and $\tfrac12\e^{\frac k2} \leq \cosh(\tfrac k2) \leq \e^{\frac k2}$, we have $\log H = \log k+O(1)$ and $\log r_k = \tfrac{k}{2}+O(1)$ as $k \to \infty$. Hence $b_k = \tfrac{\log k+O(1)}{k+O(1)}$ and
\begin{equation}
\label{eq:bk-asymptotics}
 b_k \sim \frac{\log k}{k} \quad (k \to \infty).
\end{equation}

\begin{thm}
\label{thm:far}
For each integer $k \geq 2$ there exists a constant $C_k < \infty$, depending only on $k$, such that for every integer $n \geq 1$, all densities $\rho_1,\ldots,\rho_k \in \M_n$ and every channel $R$ on $(\M_k \ot \M_n)_*$, we have
\[
 E \leq C_k\delta^{b_k} .
\]
Equivalently, $\eta_k(t) \leq C_kt^{b_k}$ for every $t \geq 0$. An admissible value of $C_k$ is given in \eqref{eq:Ck} for $k \neq 4$ and in Proposition~\ref{prop:k4} for $k = 4$.
\end{thm}

The following table gives rounded values of $b_k$. The column $a_k$ gives the exponent obtained by the cruder iteration over all pairs of labels described in Remark~\ref{rem:adjacent}. Inequalities must always be applied with the exact formulas.

\begin{center}
\begin{tabular}{c|ccccccccc}
$k$ & $2$ & $3$ & $4$ & $5$ & $8$ & $9$ & $16$ & $32$ & $64$\\ \hline
$b_k$ & $0.5$ & $0.5$ & $0.5$ & $0.47246$ & $0.28884$ & $0.27963$ & $0.17428$ & $0.10471$ & $0.06193$\\
$a_k$ & $0.5$ & $0.31353$ & $0.17690$ & $0.12172$ & $0.06230$ & $0.05355$ & $0.02700$ & $0.01266$ & $0.00614$
\end{tabular}
\end{center}

\begin{remark}
\label{rem:scope-far}
\normalfont
We comment on the scope of Theorem~\ref{thm:far}.
\begin{enumerate}
\item The estimate concerns the given channel $R$. It is not a statement about the existence of another channel recovering the states $\sigma_j$ after $R$. For example, Jen\v{c}ov\'a \cite[Theorem~5 p.~10]{Jen24} assumes that a channel $\Phi$ decreases $\|\rho-t\sigma\|_1$ by at most $\varepsilon$ for every $t \geq 0$. The conclusion provides a channel $\Psi$ such that $\Psi\Phi(\sigma) = \sigma$, with a bound on $\|\Psi\Phi(\rho)-\rho\|_1$ involving the Hilbert projective distance between $\rho$ and $\sigma$.
\item The trace norm is the full trace norm $\|x\|_1 = \Tr|x|$ on $\M_k \ot \M_n$, and $C_k$ does not depend on $n$. The mean $\varphi$ may be singular.
\item The estimate concerns the coded states $\sigma_j = \tau \ot \rho_j$. Since $\Tr_1(\sigma_j) = \rho_j$, contractivity gives $\|\Tr_1 R(\sigma_j)-\rho_j\|_1 \leq E$ for the partial trace over $\M_k$. This is the estimate used in Lemma~\ref{lem:binary-transfer} and Proposition~\ref{prop:transfer}.
\item The exponent $b_k$ tends to zero as $k \to \infty$. Section~\ref{sec:half} gives classes of families with exponent $\tfrac12$, and a variant of the coding (Corollary~\ref{cor:padding}), with an auxiliary space of dimension $k+1$, for which the exponent $\tfrac12$ holds for every family. The variant does not answer the question for the coding of Definition~\ref{def:binary-coding}. Section~\ref{sec:obstructions} shows that two natural strategies cannot give an exponent independent of $k$, and that no exponent larger than $\tfrac12$ is possible for $k \geq 3$ (Proposition~\ref{prop:half-optimal}).
\item Theorem~\ref{vn:thm-main} extends the estimate to normal states on arbitrary von Neumann algebras, with the same $b_k$ and $C_k$.
\end{enumerate}
\end{remark}

\paragraph{Strategy.} The channel has an isometric dilation $V$. Control of $D$ and $B$ gives, through a Sylvester equation, a weighted estimate for commutators of $V$ with smoothed modular translates of $Y$ (Subsection~\ref{subsec:sylvester}). The modular group of $\tau$ rotates the auxiliary factor by the unitaries $\Cbb^k \ni \xi \mapsto (Q+\e^{\i ku}P)\xi$, with frequencies $0$ and $k$. Conjugation of the dilation by these unitaries introduces the differences of these frequencies, so each block of the rotated dilation is a trigonometric polynomial with frequencies in $\{-k,0,k\}$. Taking Fourier coefficients against a smoothing density $h$ chosen so that the characters $\e^{\i lku}$ are orthonormal, we obtain an exact system of equations for these coefficients (Proposition~\ref{prop:fourier}). In Section~\ref{sec:power} we solve the equations for pairs of labels which are far apart, by an iteration whose contraction factor is divided by the distance between the labels, and we return from the coefficients to the channel.

\subsection{Isometric dilation and a Sylvester equation}
\label{subsec:sylvester}

Put $m_0 \ov{\mathrm{def}}{=} kn$ and identify $\M_k \ot \M_n$ with $\M_{m_0}$. By the Kraus representation recalled in Section~\ref{sec:prelim}, there are matrices $K_1,\ldots,K_L \in \M_{m_0}$ with $R(x) = \sum_{l=1}^LK_lxK_l^*$ and $\sum_{l=1}^LK_l^*K_l = I$. Let $\cal{K} \ov{\mathrm{def}}{=} \Cbb^L$ with canonical basis $(\epsi_l)$ and define $V \co \Cbb^{m_0} \to \Cbb^{m_0} \ot \cal{K}$ by $V\xi \ov{\mathrm{def}}{=} \sum_{l=1}^LK_l\xi \ot \epsi_l$. Then $V^*V = \sum_lK_l^*K_l = I$, so $V$ is an isometry, and
\begin{equation}
\label{eq:dilation}
 R(x) = \Tr_{\cal{K}}(VxV^*) ,\qquad
 R^\dagger(A) = V^*(A \ot I_{\cal{K}})V
 \qquad (x,A \in \M_{m_0}),
\end{equation}
where $\Tr_{\cal{K}}$ is the partial trace and $R^\dagger$ is the adjoint of $R$ for the trace pairing, $\Tr(R(x)A) = \Tr(xR^\dagger(A))$. We fix such an isometry $V$ for the rest of this section. Every result below holds for every isometry satisfying \eqref{eq:dilation} with a finite-dimensional $\cal{K}$, and the constants below depend neither on $n$ nor on the dimension of $\cal{K}$. We call $V$ a dilation of $R$.

For $A \in \M_{m_0}$ we define the defect
\[
 \partial A \ov{\mathrm{def}}{=} (A \ot I_{\cal{K}})V-VA \co \Cbb^{m_0} \to \Cbb^{m_0} \ot \cal{K} ,
\]
which is linear in $A$. For any linear map $T$ from $\Cbb^{m_0}$ into a finite-dimensional Hilbert space we put $\|T\|_D \ov{\mathrm{def}}{=} \|TD^{\frac12}\|_2$. This defines a seminorm, which is a norm if $D$ is invertible.

\begin{lemma}
\label{lem:defect-energy}
For $A \in \M_{m_0}$ and $\mu > 0$ we have
\[
 \|\partial(A^*)\|_D^2+\mu\|\partial A\|_D^2
 = \Tr\big((R(D)+D)(AA^*+\mu A^*A)\big)
 -2\Re\Tr\big((DA+\mu AD)^*R^\dagger(A)\big) .
\]
\end{lemma}

\begin{proof}
For the Hilbert--Schmidt inner product $\la X,Y\ra = \Tr(Y^*X)$ we expand
\[
 \|\partial A\|_D^2 = \|(A \ot I_{\cal{K}})VD^{\frac12}\|_2^2+\|VAD^{\frac12}\|_2^2
 -2\Re\la (A \ot I_{\cal{K}})VD^{\frac12},VAD^{\frac12}\ra .
\]
The first term is $\Tr(VDV^*(A^*A \ot I_{\cal{K}})) = \Tr(R(D)A^*A)$ by \eqref{eq:dilation}. The second term is $\Tr(D^{\frac12}A^*V^*VAD^{\frac12}) = \Tr(DA^*A)$ since $V^*V = I$. The inner product equals $\Tr(D^{\frac12}A^*V^*(A \ot I_{\cal{K}})VD^{\frac12}) = \Tr(DA^*R^\dagger(A)) = \Tr((AD)^*R^\dagger(A))$. Applying this to $A^*$ and using $R^\dagger(A^*) = R^\dagger(A)^*$ we obtain $\|\partial(A^*)\|_D^2 = \Tr(R(D)AA^*)+\Tr(DAA^*)-2\Re\Tr(DAR^\dagger(A)^*)$. The complex conjugate of $\Tr(DAR^\dagger(A)^*)$ is $\Tr(R^\dagger(A)A^*D) = \Tr((DA)^*R^\dagger(A))$, so both cross terms have the same real part as the corresponding expression in the statement. Adding the first identity multiplied by $\mu$ to the second one gives the claim.
\end{proof}

For real $x$ we use the classical integral
\begin{equation}
\label{eq:sech}
 \int_{\R}\frac{\e^{\i xu}}{2\cosh(\pi u)}\d u = \frac{1}{2\cosh(\frac{x}{2})} .
\end{equation}
For completeness we recall its proof. Integrate $f(z) = \tfrac{\e^{\i xz}}{\cosh(\pi z)}$ counterclockwise over the boundary of the rectangle with vertices $\pm T$ and $\pm T+\i$. On the vertical sides $|\cosh(\pi z)| \geq \sinh(\pi T)$ and $|\e^{\i xz}| \leq \e^{|x|}$, so these contributions tend to zero as $T \to \infty$. Since $\cosh(\pi(u+\i)) = -\cosh(\pi u)$, the top side contributes $\e^{-x}$ times the integral over the bottom side. The only pole inside is $z = \tfrac{\i}{2}$, where the residue is $\tfrac{\e^{-x/2}}{\pi\sinh(\i\pi/2)} = \tfrac{\e^{-x/2}}{\i\pi}$. Hence $(1+\e^{-x})\int_{\R}f = 2\e^{-x/2}$, which is \eqref{eq:sech} after division by $2$. Taking $x = 0$ gives $\int_{\R}\tfrac{\d u}{2\cosh(\pi u)} = \tfrac12$.

When $\varphi$ is invertible, $D$ is invertible, and for complex $z$ we put $D^{\i z} \ov{\mathrm{def}}{=} \exp(\i z\log D)$, and similarly for $\varphi$ and $\tau$. The invertibility of $\varphi$ is a genuine hypothesis in the next lemma. If $\varphi$ is singular and $e \neq I$ denotes the support projection of $D$, then the kernel of the map $A \mapsto DA+\mu AD$ on $\M_{m_0}$ is $(I-e)\M_{m_0}(I-e) \neq \{0\}$, so that uniqueness fails. This hypothesis is removed from the final estimate by perturbation in Corollary~\ref{cor:faithful-reduction}.

\begin{lemma}
\label{lem:sylvester}
Suppose that $\varphi$ is invertible and let $\mu > 0$. The equation $DA+\mu AD = \sqrt\mu C$ has a unique solution $A = A_\mu \in \M_{m_0}$, namely
\begin{equation}
\label{eq:Amu}
 A_\mu = \int_{\R}\frac{\mu^{-\i u}}{2\cosh(\pi u)}D^{\i u}YD^{-\i u}\d u .
\end{equation}
It satisfies $\|A_\mu\| \leq \tfrac{M}{2}$ and
\begin{equation}
\label{eq:shell}
 \|\partial A_\mu\|_D \leq 2M\e^{\frac{|\log\mu|}{2}}\sqrt\delta .
\end{equation}
\end{lemma}

\begin{proof}
Let $(\zeta_i)$ be an orthonormal eigenbasis of $D$ with eigenvalues $d_i > 0$, and write $A_{ii'}$ for the matrix entries in this basis. The equation reads $(d_i+\mu d_{i'})A_{ii'} = \sqrt\mu C_{ii'}$ for all $i,i'$, and $d_i+\mu d_{i'} > 0$, which gives existence and uniqueness. By \eqref{eq:Y}, $C_{ii'} = \sqrt{d_id_{i'}}Y_{ii'}$. The $(i,i')$ entry of $D^{\i u}YD^{-\i u}$ is $\e^{\i u(\log d_i-\log d_{i'})}Y_{ii'}$. Applying \eqref{eq:sech} with $x = \log d_i-\log d_{i'}-\log\mu$, the $(i,i')$ entry of the right-hand side of \eqref{eq:Amu} equals
\[
 \frac{Y_{ii'}}{2\cosh(\frac{x}{2})}
 = \frac{Y_{ii'}}{\sqrt{\frac{d_i}{\mu d_{i'}}}+\sqrt{\frac{\mu d_{i'}}{d_i}}}
 = \frac{\sqrt{\mu d_id_{i'}}}{d_i+\mu d_{i'}}Y_{ii'}
 = \frac{\sqrt\mu C_{ii'}}{d_i+\mu d_{i'}} ,
\]
which is the solution. Since $D^{\i u}$ is unitary for real $u$, $\|A_\mu\| \leq \|Y\|\int_{\R}\tfrac{\d u}{2\cosh(\pi u)} = \tfrac{\|Y\|}{2} \leq \tfrac{M}{2}$ by \eqref{eq:Y}.

Put $A \ov{\mathrm{def}}{=} A_\mu$. Then $\Tr((DA+\mu AD)^*R^\dagger(A)) = \sqrt\mu\Tr(CR^\dagger(A)) = \sqrt\mu\Tr(R(C)A)$, since $C$ is selfadjoint. Moreover
\[
 \Tr\big(D(AA^*+\mu A^*A)\big) = \Tr(A^*DA)+\mu\Tr(DA^*A) = \Tr\big((DA+\mu AD)^*A\big) = \sqrt\mu\Tr(CA) ,
\]
and in particular $\sqrt\mu\Tr(CA)$ is real. Writing $R(D)+D = (R(D)-D)+2D$ in Lemma~\ref{lem:defect-energy} we obtain
\[
 \|\partial(A^*)\|_D^2+\mu\|\partial A\|_D^2
 = \Tr\big((R(D)-D)(AA^*+\mu A^*A)\big)+2\sqrt\mu\Re\Tr\big((C-R(C))A\big) .
\]
By trace duality, $|\Tr(Tx)| \leq \|T\|\|x\|_1$, the first term is at most $\|R(D)-D\|_1(1+\mu)\|A\|^2 \leq (1+\mu)\tfrac{M^2}{4}\delta$. Since $C = cB$, the second term is at most $2\sqrt\mu c\|R(B)-B\|_1\|A\| \leq \sqrt\mu cM\delta \leq \sqrt\mu M^2\delta$. Dropping the nonnegative first term on the left and dividing by $\mu$ we get
\[
 \|\partial A\|_D^2 \leq M^2\delta\Big(\frac{1+\mu^{-1}}{4}+\mu^{-\frac12}\Big) .
\]
If $\mu \geq 1$ the bracket is at most $\tfrac12+1 = \tfrac32$. If $\mu < 1$ it is at most $\tfrac{\mu^{-1}}{2}+\mu^{-1} = \tfrac32\mu^{-1}$. In both cases it is at most $\tfrac32\e^{|\log\mu|} \leq 4\e^{|\log\mu|}$, which gives \eqref{eq:shell}.
\end{proof}

\subsection{The smoothing density}
\label{subsec:smoothing}

For $\theta > 0$ and $a \in \R$ let $g_a^\theta(z) \ov{\mathrm{def}}{=} (2\pi\theta)^{-\frac12}\exp(-\tfrac{(z-a)^2}{2\theta})$, an entire function of $z \in \Cbb$, and put
\[
 h^\theta(z) \ov{\mathrm{def}}{=} \frac{k}{2\pi}\int_{-\pi/k}^{\pi/k}g_a^\theta(z)\d a .
\]
On the real line $h^\theta$ is the convolution of the centred normal density of variance $\theta$ with the uniform probability density on $[-\tfrac{\pi}{k},\tfrac{\pi}{k}]$. We write $h \ov{\mathrm{def}}{=} h^1$ and $g_a \ov{\mathrm{def}}{=} g_a^1$. For real $\zeta$ we put $\widehat{h^\theta}(\zeta) \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u)\e^{\i\zeta u}\d u$.

\begin{lemma}
\label{lem:h}
Let $\theta > 0$.
\begin{enumerate}
\item $h^\theta(u) > 0$ for real $u$, $\int_{\R}h^\theta = 1$, and for real $\zeta$
\[
 \widehat{h^\theta}(\zeta) = \e^{-\frac{\theta\zeta^2}{2}} \mathrm{sinc}\Big(\frac{\pi\zeta}{k}\Big),\qquad
 \mathrm{sinc}(x) \ov{\mathrm{def}}{=} \frac{\sin x}{x}\ (x \neq 0),\ \mathrm{sinc}(0) \ov{\mathrm{def}}{=} 1 .
\]
In particular $|\widehat{h^\theta}(\zeta)| \leq \e^{-\theta\zeta^2/2}$ and
\begin{equation}
\label{eq:orth}
 \int_{\R}h^\theta(u)\e^{\i jku}\d u = \mathbf{1}_{\{j = 0\}} \quad (j \in \Z) .
\end{equation}
\item For real $u$, $|h^\theta(u-\tfrac{\i}{2})| \leq \e^{\frac{1}{8\theta}}h^\theta(u)$.
\item For real $\zeta$, $\int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{\i\zeta u}\d u = \e^{-\frac{\zeta}{2}}\widehat{h^\theta}(\zeta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The function $h^\theta$ is positive on $\R$ as an average of positive functions, and $\int_{\R}h^\theta = 1$ by Fubini's theorem. For real $\beta$ we have $\int_{\R}\e^{-\frac{w^2}{2\theta}+\i\beta w}\d w = \sqrt{2\pi\theta} \e^{-\frac{\theta\beta^2}{2}}$. Hence $\int_{\R}g_a^\theta(u)\e^{\i\zeta u}\d u = \e^{\i\zeta a}\e^{-\theta\zeta^2/2}$, and averaging over $a$ by Fubini's theorem gives the formula, since $\tfrac{k}{2\pi}\int_{-\pi/k}^{\pi/k}\e^{\i\zeta a}\d a = \mathrm{sinc}(\tfrac{\pi\zeta}{k})$. For $\zeta = jk$ with $j \in \Z \setminus \{0\}$ the sinc factor is $\tfrac{\sin(j\pi)}{j\pi} = 0$.

2. For real $u$, $\Re((u-a-\tfrac{\i}{2})^2) = (u-a)^2-\tfrac14$, hence $|g_a^\theta(u-\tfrac{\i}{2})| = \e^{\frac{1}{8\theta}}g_a^\theta(u)$. Average over $a$.

3. With $w = u-a$ we have $-\tfrac{(w-\i/2)^2}{2\theta}+\i\zeta(w+a) = -\tfrac{w^2}{2\theta}+\i w(\zeta+\tfrac{1}{2\theta})+\tfrac{1}{8\theta}+\i\zeta a$. By the Gaussian integral with the real number $\beta = \zeta+\tfrac{1}{2\theta}$,
\[
 \int_{\R}g_a^\theta(u-\tfrac{\i}{2})\e^{\i\zeta u}\d u
 = \e^{\i\zeta a}\e^{\frac{1}{8\theta}}\e^{-\frac{\theta}{2}(\zeta+\frac{1}{2\theta})^2}
 = \e^{-\frac{\zeta}{2}}\e^{\i\zeta a}\e^{-\frac{\theta\zeta^2}{2}} .
\]
Averaging over $a$ (Fubini's theorem applies by part 2) gives the claim.
\end{proof}

We call a function $F \co \R \to \cal{X}$ with values in a finite-dimensional complex vector space $\cal{X}$ an exponential polynomial if $F(u) = \sum_{\omega \in \Omega}\e^{\i\omega u}F_\omega$ for a finite set $\Omega \subset \R$ and $F_\omega \in \cal{X}$. We then put $F(u+\i v) \ov{\mathrm{def}}{=} \sum_{\omega}\e^{\i\omega(u+\i v)}F_\omega = \sum_\omega\e^{-\omega v}\e^{\i\omega u}F_\omega$ for real $u,v$. This gives an entire extension of $F$, which does not depend on the chosen representation of $F$. Indeed, if $\Omega$ has $d$ distinct elements, the derivatives $F^{(j)}(0) = \sum_{\omega \in \Omega}(\i\omega)^j F_\omega$ for $0 \leq j < d$ determine the coefficients by the invertibility of the Vandermonde matrix. For two representations we apply this argument to their difference on the union of the frequency sets.

\begin{cor}
\label{cor:shift}
Let $\theta > 0$, let $F$ be an exponential polynomial and let $\xi \in \R$. Then
\[
 \int_{\R}h^\theta(u)\e^{\i\xi u}F(u+\tfrac{\i}{2})\d u
 = \e^{\frac{\xi}{2}}\int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{\i\xi u}F(u)\d u .
\]
\end{cor}

\begin{proof}
Both sides are linear in $F$, so we may assume that $F(u) = \e^{\i\omega u}F_\omega$ with $\omega \in \R$ and $F_\omega \in \cal{X}$. Both sides are then scalar multiples of $F_\omega$, so we may further assume that $F(u) = \e^{\i\omega u}$, for which $F(u+\tfrac{\i}{2}) = \e^{-\frac{\omega}{2}}\e^{\i\omega u}$. The left-hand side is $\e^{-\frac{\omega}{2}}\widehat{h^\theta}(\xi+\omega)$. By Lemma~\ref{lem:h}, part 3, the right-hand side is $\e^{\frac{\xi}{2}}\e^{-\frac{\xi+\omega}{2}}\widehat{h^\theta}(\xi+\omega)$, which is the same number.
\end{proof}

\begin{lemma}
\label{lem:smooth}
Suppose that $\varphi$ is invertible, let $\theta > 0$ and $\xi \in \R$, and put
\[
 Y_\xi^\theta \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u)\e^{\i\xi u}D^{\i u}YD^{-\i u}\d u \in \M_{m_0} .
\]
Then
\begin{equation}
\label{eq:smooth}
 \|\partial Y_\xi^\theta\|_D \leq \frac{8M}{\sqrt{2\pi\theta}}
 \exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{|\xi|}{2}\Big)\sqrt\delta .
\end{equation}
In particular, for $\theta = 1$ we have $\|\partial Y_\xi^1\|_D \leq 8M\exp(\pi^2+\tfrac18+\tfrac{|\xi|}{2})\sqrt\delta$.
\end{lemma}

\begin{proof}
For $a \in [-\tfrac{\pi}{k},\tfrac{\pi}{k}]$ and $x \in \R$ put
\[
 l_a(x) \ov{\mathrm{def}}{=} \frac{1}{2\pi}\sum_{\nu = \pm1}
 \e^{\nu\pi a+\frac{\theta\pi^2}{2}}\e^{\i(x+\xi)(a+\nu\pi\theta)}\e^{-\frac{\theta(x+\xi)^2}{2}} .
\]
We claim that $\int_{\R}l_a(x)\e^{-\i xu}\d x = 2\cosh(\pi u)g_a^\theta(u)\e^{\i\xi u}$ for real $u$. Completing the square, $\nu\pi u-\tfrac{(u-a)^2}{2\theta} = -\tfrac{(u-a-\nu\pi\theta)^2}{2\theta}+\nu\pi a+\tfrac{\theta\pi^2}{2}$, so that $\e^{\nu\pi u}g_a^\theta(u) = \e^{\nu\pi a+\theta\pi^2/2}g_{a+\nu\pi\theta}^\theta(u)$. For real $b'$, the Gaussian integral used in the proof of Lemma~\ref{lem:h}, part 1, with $\theta$ replaced by $\tfrac{1}{\theta}$ and with $\beta = u-b'$, gives $g_{b'}^\theta(u) = \tfrac{1}{2\pi}\int_{\R}\e^{-\theta x^2/2}\e^{\i x(u-b')}\d x$. Multiplying by $\e^{\i\xi u}$ and substituting $x \mapsto -x-\xi$, we obtain $g_{b'}^\theta(u)\e^{\i\xi u} = \tfrac{1}{2\pi}\int_{\R}\e^{-\theta(x+\xi)^2/2}\e^{\i(x+\xi)b'}\e^{-\i xu}\d x$. Summing over $\nu = \pm1$ with $b' = a+\nu\pi\theta$ proves the claim.

Let $\ell(x) \ov{\mathrm{def}}{=} \tfrac{k}{2\pi}\int_{-\pi/k}^{\pi/k}l_a(x)\d a$. Since $|a| \leq \tfrac{\pi}{k}$ we have $|l_a(x)| \leq \tfrac{1}{\pi}\e^{\pi^2/k+\theta\pi^2/2}\e^{-\theta(x+\xi)^2/2}$, so Fubini's theorem applies and $\int_{\R}\ell(x)\e^{-\i xu}\d x = 2\cosh(\pi u)h^\theta(u)\e^{\i\xi u}$. Using $|x| \leq |x+\xi|+|\xi|$ and $\e^{|w|/2} \leq \e^{w/2}+\e^{-w/2}$,
\begin{align*}
 \int_{\R}|\ell(x)|\e^{\frac{|x|}{2}}\d x
 &\leq \frac{1}{\pi}\e^{\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{|\xi|}{2}}\int_{\R}\e^{-\frac{\theta w^2}{2}}\big(\e^{\frac{w}{2}}+\e^{-\frac{w}{2}}\big)\d w
 = \frac{1}{\pi}\e^{\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{|\xi|}{2}} \cdot 2\sqrt{\frac{2\pi}{\theta}}\e^{\frac{1}{8\theta}} \\
 &= \frac{4}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{|\xi|}{2}\Big) .
\end{align*}
Now
\[
 Y_\xi^\theta
 = \int_{\R}\frac{1}{2\cosh(\pi u)}\Big(\int_{\R}\ell(x)\e^{-\i xu}\d x\Big)D^{\i u}YD^{-\i u}\d u
 = \int_{\R}\ell(x)A_{\e^x}\d x
\]
by \eqref{eq:Amu} with $\mu = \e^x$, so that $\mu^{-\i u} = \e^{-\i xu}$. The interchange of integrals is justified by $\int_{\R}\int_{\R}|\ell(x)|\tfrac{\|Y\|}{2\cosh(\pi u)}\d x\d u < \infty$. By \eqref{eq:Amu} and dominated convergence, with the dominating function $\tfrac{\|Y\|}{2\cosh(\pi u)}$, the map $x \mapsto A_{\e^x}$ is continuous. It is bounded by $\tfrac M2$, so that $\int_{\R}\ell(x)A_{\e^x}\d x$ is an absolutely convergent integral in $\M_{m_0}$. The map $\partial$ is linear on the finite-dimensional space $\M_{m_0}$, so it commutes with this integral. By \eqref{eq:shell},
\[
 \|\partial Y_\xi^\theta\|_D \leq \int_{\R}|\ell(x)|\|\partial A_{\e^x}\|_D\d x
 \leq 2M\sqrt\delta\int_{\R}|\ell(x)|\e^{\frac{|x|}{2}}\d x ,
\]
which gives \eqref{eq:smooth}. For $\theta = 1$ use $\tfrac{\pi^2}{k} \leq \tfrac{\pi^2}{2}$ and $\tfrac{8}{\sqrt{2\pi}} \leq 8$.
\end{proof}

\subsection{Three frequencies}
\label{subsec:three-frequencies}

For real $u$ we put $U_u \ov{\mathrm{def}}{=} Q+\e^{\i ku}P$, a unitary of $\Cbb^k$. By \eqref{eq:tau-explicit}, $\tau^{\i u} = \lambda^{-\i u}U_u$. We let $U_u$ act on $\Cbb^k \ot \Cbb^n$ as $U_u \ot I_n$ and on $\Cbb^k \ot \Cbb^n \ot \cal{K}$ as $U_u \ot I_n \ot I_{\cal{K}}$, and we keep the notation $U_u$ for these operators. Similarly $P$ and $Q$ act on the first factor. We define the rotated dilation
\[
 V(u) \ov{\mathrm{def}}{=} U_u^*VU_u \co \Cbb^k \ot \Cbb^n \to \Cbb^k \ot \Cbb^n \ot \cal{K} ,
\]
which is an isometry. For a linear map $T \co \Cbb^k \ot \Cbb^n \to \Cbb^k \ot \Cbb^n \ot \cal{K}$ and $1 \leq a,b \leq k$, the block $T_{ab} \co \Cbb^n \to \Cbb^n \ot \cal{K}$ is $T_{ab} \ov{\mathrm{def}}{=} (e_a^* \ot I_n \ot I_{\cal{K}})T(e_b \ot I_n)$. A matrix $T = [t_{ab}] \in \M_k$ acting on the first factor has blocks $t_{ab}I$, and we use the same rule for blocks of operators on $\Cbb^k \ot \Cbb^n$.

\begin{lemma}
\label{lem:three-modes}
Put $V_+ \ov{\mathrm{def}}{=} QVP$, $V_0 \ov{\mathrm{def}}{=} QVQ+PVP$ and $V_- \ov{\mathrm{def}}{=} PVQ$.
\begin{enumerate}
\item For every real $u$, $V(u) = \e^{\i ku}V_++V_0+\e^{-\i ku}V_-$.
\item The block $(V_+)_{ab}$ does not depend on $b$ and the block $(V_-)_{ab}$ does not depend on $a$. We write $V_a^+ \ov{\mathrm{def}}{=} (V_+)_{ab}$, $V_b^- \ov{\mathrm{def}}{=} (V_-)_{ab}$ and $V_{ab}^0 \ov{\mathrm{def}}{=} (V_0)_{ab}$. Thus
\begin{equation}
\label{eq:Vu-blocks}
 V(u)_{ab} = \e^{\i ku}V_a^++V_{ab}^0+\e^{-\i ku}V_b^- \quad (1 \leq a,b \leq k,\ u \in \R) .
\end{equation}
\item $\sum_{a=1}^kV_a^+ = 0$ and $\sum_{b=1}^kV_b^- = 0$.
\item For each pair $(a,b)$ the three maps $Z_1 \ov{\mathrm{def}}{=} V_a^+$, $Z_0 \ov{\mathrm{def}}{=} V_{ab}^0$ and $Z_{-1} \ov{\mathrm{def}}{=} V_b^-$ satisfy $\sum_{l=-1}^1Z_l^*Z_l \leq I_n$. In particular they are contractions, and every block $V(u)_{ab}$ is a contraction.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Since $U_u^* = Q+\e^{-\i ku}P$, expanding $(Q+\e^{-\i ku}P)V(Q+\e^{\i ku}P)$ gives the formula.

2. All entries of $P$ are equal to $\tfrac{1}{k}$. For any $T$, the block $(TP)_{ab} = \tfrac{1}{k}\sum_{c=1}^kT_{ac}$ does not depend on $b$, and $(PT)_{ab} = \tfrac1k\sum_{c=1}^kT_{cb}$ does not depend on $a$. Apply this to $T = QV$ and $T = VQ$.

3. Since $P\mathbf{p} = \mathbf{p}$, we have $\mathbf{p}^*Q = 0$, so that $\sum_{a=1}^k(QT)_{ab} = \sqrt k(\mathbf{p}^* \ot I)QT(e_b \ot I) = 0$ for any $T$. Similarly $\sum_{b=1}^k(TQ)_{ab} = 0$.

4. Fix $(a,b)$ and put $Z(u) \ov{\mathrm{def}}{=} V(u)_{ab}$. Since $V(u)$ is an isometry, $\sum_{a'=1}^kV(u)_{a'b}^*V(u)_{a'b} = I_n$, hence $Z(u)^*Z(u) \leq I_n$ for every real $u$. By \eqref{eq:Vu-blocks} and \eqref{eq:orth},
\[
 \sum_{l=-1}^1Z_l^*Z_l = \sum_{l,l'=-1}^1Z_l^*Z_{l'}\int_{\R}h(u)\e^{\i(l'-l)ku}\d u
 = \int_{\R}h(u)Z(u)^*Z(u)\d u \leq I_n .
\]
The last assertion follows from $Z(u)^*Z(u) \leq I_n$.
\end{proof}

For a bounded continuous function $T$ on $\R$ with values in a finite-dimensional space and an integer $l$, we put
\[
 \widehat{T}(l) \ov{\mathrm{def}}{=} \int_{\R}h(u)\e^{-\i lku}T(u)\d u .
\]
Thus $\widehat{T}(l)$ is the weighted coefficient at the integer $l$, whereas $\widehat{h^\theta}(\zeta)$ denotes the ordinary Fourier transform defined in Subsection~\ref{subsec:smoothing} with a positive sign in the exponential. By \eqref{eq:orth} and \eqref{eq:Vu-blocks}, for each pair $(a,b)$ the function $Z(u) = V(u)_{ab}$ satisfies $\widehat{Z}(l) = Z_l$ for $l \in \{-1,0,1\}$ and $\widehat{Z}(l) = 0$ for $|l| \geq 2$. We put $Z_l \ov{\mathrm{def}}{=} 0$ for $|l| \geq 2$, and $I_0 \ov{\mathrm{def}}{=} \{-1,0,1\}$.

Suppose now that $\varphi$ is invertible. For complex $z$ and $1 \leq j \leq k$ we define
\begin{equation}
\label{eq:J}
 J_j(z) \ov{\mathrm{def}}{=} \varphi^{\i z}\Big(X_j-\frac{k}{2}I_n\Big)\varphi^{-\i z},\qquad
 J_{j,l} \ov{\mathrm{def}}{=} \widehat{J_j}(l) = \int_{\R}h(u)\e^{-\i lku}J_j(u)\d u \quad (l \in \Z) .
\end{equation}
If $\varphi = \sum_i d_i\pi_i$ is the spectral decomposition, with distinct eigenvalues $d_i > 0$ and spectral projections $\pi_i$, then $J_j(u) = \sum_{i,i'}\e^{\i u(\log d_i-\log d_{i'})}\pi_i(X_j-\tfrac{k}{2})\pi_{i'}$ is an exponential polynomial, and $J_j(u+\i v)$ in the sense defined before Corollary~\ref{cor:shift} coincides with $J_j(z)$ at $z = u+\i v$. The real numbers $\log d_i-\log d_{i'}$ with $\pi_iX_j\pi_{i'} \neq 0$ are called the modular frequencies of $X_j$. For real $u$, $J_j(u)$ is selfadjoint with $\|J_j(u)\| = \|X_j-\tfrac{k}{2}\| \leq \tfrac{k}{2}$, since $0 \leq X_j \leq k$. Consequently
\begin{equation}
\label{eq:J-basic}
 \|J_{j,l}\| \leq \frac{k}{2} ,\qquad J_{j,l}^* = J_{j,-l} ,\qquad \sum_{j=1}^kJ_j(u) = k\Big(1-\frac{k}{2}\Big)I_n ,\qquad
 \sum_{j=1}^kJ_{j,l} = \mathbf{1}_{\{l = 0\}}k\Big(1-\frac{k}{2}\Big)I_n ,
\end{equation}
where the third identity follows from $\sum_jX_j = kI_n$ and the fourth one from \eqref{eq:orth}. The identities $\varphi^{\i(u+\frac{\i}{2})} = \varphi^{\i u}\varphi^{-\frac12}$ and $\varphi^{-\i(u+\frac{\i}{2})} = \varphi^{\frac12}\varphi^{-\i u}$ give $J_j(u+\tfrac{\i}{2}) = \varphi^{-\frac12}J_j(u)\varphi^{\frac12}$. In the same way, $J_j(u-\tfrac{\i}{2}) = \varphi^{\frac12}J_j(u)\varphi^{-\frac12}$. We deduce
\begin{equation}
\label{eq:J-shift}
\begin{aligned}
 &J_j(u)\varphi^{\frac12} = \varphi^{\frac12}J_j(u+\tfrac{\i}{2}) ,\\
 &J_j(u+\tfrac{\i}{2}) = \varphi^{\i u}\Big(\varphi^{-1}\rho_j-\frac k2\Big)\varphi^{-\i u} ,\qquad
 J_j(u-\tfrac{\i}{2}) = \varphi^{\i u}\Big(\rho_j\varphi^{-1}-\frac k2\Big)\varphi^{-\i u} ,
\end{aligned}
\end{equation}
since $\varphi^{-\frac12}X_j\varphi^{\frac12} = \varphi^{-1}\rho_j$ and $\varphi^{\frac12}X_j\varphi^{-\frac12} = \rho_j\varphi^{-1}$. For a linear map $W$ with domain $\Cbb^n$ we put
\[
 \|W\|_\varphi \ov{\mathrm{def}}{=} \|W\varphi^{\frac12}\|_2 .
\]
Left multiplication by an operator $T$ on $\Cbb^n$ is understood as $T \ot I_{\cal{K}}$ when $W$ takes values in $\Cbb^n \ot \cal{K}$.

\begin{lemma}
\label{lem:contour}
Suppose that $\varphi$ is invertible. Let $1 \leq j \leq k$, $l \in \Z$, and let $W$ be a linear map from $\Cbb^n$ to $\Cbb^n$ or to $\Cbb^n \ot \cal{K}$. In the second case $J_{j,l}W$ stands for $(J_{j,l} \ot I_{\cal{K}})W$. Then
\begin{equation}
\label{eq:contour}
 \|J_{j,l}W\|_\varphi \leq \frac{k}{2}\|W\|_\varphi ,\qquad
 \|WJ_{j,l}\|_\varphi \leq \frac{sk}{2}y^{-l}\|W\|_\varphi .
\end{equation}
More precisely,
\begin{equation}
\label{eq:contour-exact}
 \varphi^{-\frac12}J_{j,l}\varphi^{\frac12} = y^{-l}\int_{\R}h(u-\tfrac{\i}{2})\e^{-\i lku}J_j(u)\d u ,\qquad
 y^lJ_{j,l} = \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i lku}J_j(u-\tfrac{\i}{2})\d u .
\end{equation}
\end{lemma}

\begin{proof}
The first inequality in \eqref{eq:contour} follows from $\|J_{j,l}\| \leq \tfrac{k}{2}$. By \eqref{eq:J-shift}, $\varphi^{-\frac12}J_{j,l}\varphi^{\frac12} = \int_{\R}h(u)\e^{-\i lku}J_j(u+\tfrac{\i}{2})\d u$. Corollary~\ref{cor:shift} with $\xi = -lk$ and $F = J_j$ gives the first identity of \eqref{eq:contour-exact}, since $\e^{\xi/2} = y^{-l}$. For the second, apply Corollary~\ref{cor:shift} to the exponential polynomial $F(u) \ov{\mathrm{def}}{=} J_j(u-\tfrac{\i}{2})$, for which $F(u+\tfrac{\i}{2}) = J_j(u)$. Then
\[
 J_{j,l} = \int_{\R}h(u)\e^{-\i lku}F(u+\tfrac{\i}{2})\d u = y^{-l}\int_{\R}h(u-\tfrac{\i}{2})\e^{-\i lku}J_j(u-\tfrac{\i}{2})\d u .
\]
Finally $WJ_{j,l}\varphi^{\frac12} = W\varphi^{\frac12}(\varphi^{-\frac12}J_{j,l}\varphi^{\frac12})$ and, by Lemma~\ref{lem:h}, part 2, the operator norm of the integral in the first identity of \eqref{eq:contour-exact} is at most $\int_{\R}s h(u)\tfrac{k}{2}\d u = \tfrac{sk}{2}$.
\end{proof}

\subsection{The Fourier equations}
\label{subsec:fourier}

For $1 \leq a,b \leq k$ put $d_{ab} \ov{\mathrm{def}}{=} 2k(b-a)$. For every integer $l$ put
\begin{equation}
\label{eq:Ll}
 L(l) \ov{\mathrm{def}}{=} 32M\sqrt\lambda\exp\Big(\pi^2+\frac18+\frac{(|l|+1)k}{2}\Big) .
\end{equation}

\begin{lemma}
\label{lem:rotated-defect}
Suppose that $\varphi$ is invertible. For every real $u$,
\begin{equation}
\label{eq:Yu}
 U_u^*D^{\i u}YD^{-\i u}U_u = \sum_{j=1}^ke_{jj} \ot \Big(2kj+\frac{k}{2}\Big)I_n+\sum_{j=1}^ke_{jj} \ot J_j(u) ,
\end{equation}
and for all $1 \leq a,b \leq k$, with $Z(u) = V(u)_{ab}$,
\begin{equation}
\label{eq:raw-defect}
 \Delta_{ab}(u) \ov{\mathrm{def}}{=} -\big(U_u^* \partial(D^{\i u}YD^{-\i u}) U_u\big)_{ab}
 = d_{ab}Z(u)+Z(u)J_b(u)-J_a(u)Z(u) .
\end{equation}
\end{lemma}

\begin{proof}
We have $D^{\i u} = \tau^{\i u} \ot \varphi^{\i u} = \lambda^{-\i u}U_u(I_k \ot \varphi^{\i u})$, and $U_u$ commutes with $I_k \ot \varphi^{\i u}$. Since $Y$ is block diagonal, $U_u^*D^{\i u}YD^{-\i u}U_u = (I_k \ot \varphi^{\i u})Y(I_k \ot \varphi^{-\i u}) = \sum_je_{jj} \ot (2kjI_n+\varphi^{\i u}X_j\varphi^{-\i u})$, which is \eqref{eq:Yu} by \eqref{eq:J}. Denote this operator by $Y(u)$. Using the covariance identity $U_u^*((A \ot I_{\cal{K}})V-VA)U_u = (U_u^*AU_u \ot I_{\cal{K}})V(u)-V(u)U_u^*AU_u$, we get $U_u^*\partial(D^{\i u}YD^{-\i u})U_u = (Y(u) \ot I_{\cal{K}})V(u)-V(u)Y(u)$. Its $(a,b)$ block is $(2ka+\tfrac k2+J_a(u))Z(u)-Z(u)(2kb+\tfrac k2+J_b(u)) = -d_{ab}Z(u)+J_a(u)Z(u)-Z(u)J_b(u)$.
\end{proof}

\begin{prop}
\label{prop:fourier}
Suppose that $\varphi$ is invertible. For all $1 \leq a,b \leq k$ and every integer $l$, with $Z_m$ the coefficients of $V(u)_{ab}$ defined in Lemma~\ref{lem:three-modes},
\begin{equation}
\label{eq:fourier}
 \Delta_{ab,l} \ov{\mathrm{def}}{=} \widehat{\Delta_{ab}}(l)
 = d_{ab}Z_l+\sum_{m=-1}^1\big(Z_mJ_{b,l-m}-J_{a,l-m}Z_m\big) ,
\end{equation}
and
\begin{equation}
\label{eq:fourier-bound}
 \|\Delta_{ab,l}\|_\varphi \leq L(l)\sqrt\delta .
\end{equation}
\end{prop}

\begin{proof}
Here we take the coefficients of a product with a finite trigonometric polynomial, without expanding $J_j$ in the characters $\e^{\i lku}$. For $m \in I_0$, the function $u \mapsto \e^{\i mku}J_b(u)$ has Fourier coefficient $\widehat{\cdot}(l) = J_{b,l-m}$, and similarly for $J_a$. Since $Z(u) = \sum_{m \in I_0}\e^{\i mku}Z_m$, the identity \eqref{eq:fourier} follows from \eqref{eq:raw-defect} by linearity of $\widehat{\cdot}(l)$, together with $\widehat{Z}(l) = Z_l$.

For the bound, note that for every operator $X$ we have $U_u^*XU_u = QXQ+PXP+\e^{\i ku}QXP+\e^{-\i ku}PXQ$. Thus $U_u^*XU_u = \sum_{(\Pi,\Pi',f)}\e^{\i fku}\Pi X\Pi'$, where $(\Pi,\Pi',f)$ runs over the four triples $(Q,Q,0)$, $(P,P,0)$, $(Q,P,1)$ and $(P,Q,-1)$. Applying this to $X = \partial(D^{\i u}YD^{-\i u})$, integrating against $h(u)\e^{-\i lku}$ and using the linearity of $\partial$, we obtain
\[
 \Delta_{ab,l} = -\sum_{(\Pi,\Pi',f)}\big(\Pi \partial(Y^1_{(f-l)k}) \Pi'\big)_{ab} ,
\]
with $Y_\xi^1$ as in Lemma~\ref{lem:smooth}, since $\int_{\R}h(u)\e^{-\i lku}\e^{\i fku}D^{\i u}YD^{-\i u}\d u = Y^1_{(f-l)k}$. The sign comes from the definition of $\Delta_{ab}$ in \eqref{eq:raw-defect}. For any linear map $X \co \Cbb^{m_0} \to \Cbb^{m_0} \ot \cal{K}$ and $\Pi,\Pi' \in \{P,Q\}$, we have $(\Pi X\Pi')_{ab}\varphi^{\frac12} = (\Pi X\Pi'(I_k \ot \varphi^{\frac12}))_{ab}$. Hence, using that $\Pi'$ commutes with $I_k \ot \varphi^{\frac12}$, that a block has smaller Hilbert--Schmidt norm than the whole operator, and \eqref{eq:D-bounds},
\[
 \|(\Pi X\Pi')_{ab}\|_\varphi \leq \|\Pi X\Pi'(I_k \ot \varphi^{\frac12})\|_2
 \leq \|X(I_k \ot \varphi^{\frac12})\|_2
 = \Tr\big(X(I_k \ot \varphi)X^*\big)^{\frac12} \leq \sqrt\lambda\|X\|_D .
\]
Here $|f-l|k \leq (|l|+1)k$, so Lemma~\ref{lem:smooth} with $\theta = 1$ bounds each of the four terms by $\sqrt\lambda \cdot 8M\exp(\pi^2+\tfrac18+\tfrac{(|l|+1)k}{2})\sqrt\delta$.
\end{proof}

For $l \in I_0$ and $a \neq b$, \eqref{eq:fourier} expresses $Z_l$ through the three coefficients and a small error. For $|l| \geq 2$ the term $d_{ab}Z_l$ vanishes, and \eqref{eq:fourier} is a constraint linking the coefficients through the higher Fourier coefficients of $J_a$ and $J_b$. On the diagonal $d_{aa} = 0$. Written out for the three coefficients of Lemma~\ref{lem:three-modes}, \eqref{eq:fourier} reads
\begin{equation}
\label{eq:fourier-explicit}
 \Delta_{ab,l} = d_{ab}Z_l
 +\big(V_a^+J_{b,l-1}-J_{a,l-1}V_a^+\big)
 +\big(V_{ab}^0J_{b,l}-J_{a,l}V_{ab}^0\big)
 +\big(V_b^-J_{b,l+1}-J_{a,l+1}V_b^-\big) .
\end{equation}
No periodicity of the modular group of $\varphi$ is used: the frequencies of $J_j$ are arbitrary real numbers, and \eqref{eq:orth} is used only for the frequencies of the auxiliary rotation $U_u$.


\section{A power bound for each number of states}
\label{sec:power}

In this section we prove Theorem~\ref{thm:far}. We keep the notation of Section~\ref{sec:fourier-equations}. Until Subsection~\ref{subsec:proof-far} we assume that the mean $\varphi$ is invertible.

\subsection{Triples, two norms and the iteration operator}
\label{subsec:triples}

A triple is a family $W = (W_l)_{l \in I_0}$ of linear maps $W_l \co \Cbb^n \to \Cbb^n \ot \cal{K}$. We identify it with the trigonometric polynomial $W(u) = \sum_{m \in I_0}\e^{\i mku}W_m$. For instance, for a pair $(a,b)$ the coefficients of $V(u)_{ab}$ form the triple $Z = (Z_{-1},Z_0,Z_1) = (V_b^-,V_{ab}^0,V_a^+)$ of Lemma~\ref{lem:three-modes}. We use two norms on triples:
\[
 \|W\|_{\mathrm{col}} \ov{\mathrm{def}}{=} \Big\|\sum_{l \in I_0}W_l^*W_l\Big\|^{\frac12} ,\qquad
 \|W\|_{\mathrm{w}} \ov{\mathrm{def}}{=} \Big(\sum_{l \in I_0}\e^{\frac{lk}{2}}\|W_l\|_\varphi^2\Big)^{\frac12} .
\]
The first one is the operator norm of the column map $x \mapsto (W_lx)_{l \in I_0}$, so that $\|W\|_{\mathrm{col}}^2 = \sup_{\|x\| = 1}\sum_l\|W_lx\|^2$. The second one is a Hilbert space norm. We denote by $\cal{H}$ the finite-dimensional Hilbert space of linear maps $\Cbb^n \to \Cbb^n \ot \cal{K}$ with the Hilbert--Schmidt inner product.

For $a \neq b$ we define the linear map $K_{ab}$ on triples by
\begin{align*}
 (K_{ab}W)_l &\ov{\mathrm{def}}{=} \frac{1}{d_{ab}}\int_{\R}h(u)\e^{-\i lku}\big(J_a(u)W(u)-W(u)J_b(u)\big)\d u\\
 &= \frac{1}{d_{ab}}\sum_{m \in I_0}\big(J_{a,l-m}W_m-W_mJ_{b,l-m}\big) ,\qquad l \in I_0 .
\end{align*}
The second expression follows from $\widehat{\e^{\i mk\cdot}J_j}(l) = J_{j,l-m}$.

\begin{lemma}
\label{lem:telescope}
Let $a \neq b$ and let $Z$ be the triple of coefficients of $V(u)_{ab}$. Put $G_{ab} \ov{\mathrm{def}}{=} (d_{ab}^{-1}\Delta_{ab,l})_{l \in I_0}$. Then
\begin{equation}
\label{eq:telescope}
 Z = K_{ab}Z+G_{ab} ,\qquad
 \|G_{ab}\|_{\mathrm{w}} \leq G_k\sqrt\delta ,\qquad
 G_k \ov{\mathrm{def}}{=} \frac{\sqrt3 \e^{\frac{k}{4}}L(1)}{2k}
 = \frac{16\sqrt3M\sqrt\lambda}{k}\exp\Big(\pi^2+\frac18+\frac{5k}{4}\Big) .
\end{equation}
\end{lemma}

\begin{proof}
For $l \in I_0$, \eqref{eq:fourier} gives $d_{ab}Z_l = \Delta_{ab,l}+\sum_m(J_{a,l-m}Z_m-Z_mJ_{b,l-m}) = \Delta_{ab,l}+d_{ab}(K_{ab}Z)_l$. Since $L(l) \leq L(1)$ for $l \in I_0$ and $|d_{ab}| \geq 2k$, \eqref{eq:fourier-bound} gives $\|G_{ab}\|_{\mathrm{w}}^2 = \tfrac{1}{d_{ab}^2}\sum_{l \in I_0}\e^{\frac{lk}{2}}\|\Delta_{ab,l}\|_\varphi^2 \leq (\e^{-\frac k2}+1+\e^{\frac k2})\tfrac{L(1)^2\delta}{4k^2} \leq 3\e^{\frac k2}\tfrac{L(1)^2\delta}{4k^2}$. Taking square roots gives the inequality in \eqref{eq:telescope}. The second expression of $G_k$ follows from \eqref{eq:Ll}, since
\[
 \frac{\sqrt3\e^{\frac k4}}{2k}L(1) = \frac{\sqrt3\e^{\frac k4}}{2k} \cdot 32M\sqrt\lambda\exp\Big(\pi^2+\frac18+k\Big)
 = \frac{16\sqrt3M\sqrt\lambda}{k}\exp\Big(\pi^2+\frac18+\frac{5k}{4}\Big) .
\]
\end{proof}

We use Bessel's inequality in the following form. Let $\cal{X}$ be a finite-dimensional Hilbert space and $f \co \R \to \cal{X}$ bounded and continuous. Since the functions $u \mapsto \e^{\i lku}$, $l \in \Z$, are orthonormal in $\L^2(\R,h(u)\d u)$ by \eqref{eq:orth},
\begin{equation}
\label{eq:bessel}
 \sum_{l \in \Z}\Big\|\int_{\R}h(u)\e^{-\i lku}f(u)\d u\Big\|^2 \leq \int_{\R}h(u)\|f(u)\|^2\d u ,
\end{equation}
which follows by applying the scalar Bessel inequality to the coordinates of $f$ in an orthonormal basis of $\cal{X}$ and summing. If $f(u) = \sum_{m \in I_0}\e^{\i mku}f_m$, then \eqref{eq:orth} gives the Parseval identity $\int_{\R}h(u)\|f(u)\|^2\d u = \sum_{m}\|f_m\|^2$.

\begin{lemma}
\label{lem:column}
Let $a \neq b$ and let $W$ be a triple.
\begin{enumerate}
\item $\|W\|_{\mathrm{w}} \leq \e^{\frac k4}\|W\|_{\mathrm{col}}$.
\item The triple $Z$ of coefficients of $V(u)_{ab}$ satisfies $\|Z\|_{\mathrm{col}} \leq 1$.
\item $\|K_{ab}W\|_{\mathrm{col}} \leq \tfrac{q}{|b-a|}\|W\|_{\mathrm{col}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. We have $\|W_l\|_\varphi^2 = \Tr(\varphi^{\frac12}W_l^*W_l\varphi^{\frac12})$, hence $\|W\|_{\mathrm{w}}^2 \leq \e^{\frac k2}\Tr(\varphi\sum_lW_l^*W_l) \leq \e^{\frac k2}\|\sum_lW_l^*W_l\|\Tr\varphi$, and $\Tr\varphi = 1$.

2. This is part 4 of Lemma~\ref{lem:three-modes}.

3. Let $x \in \Cbb^n$ be a unit vector. By \eqref{eq:bessel} applied to $f(u) = J_a(u)W(u)x$, then $\|J_a(u)\| \leq \tfrac k2$ and Parseval's identity,
\[
 \sum_{l \in I_0}\Big\|\sum_{m}J_{a,l-m}W_mx\Big\|^2 \leq \frac{k^2}{4}\int_{\R}h(u)\|W(u)x\|^2\d u = \frac{k^2}{4}\sum_m\|W_mx\|^2 \leq \frac{k^2}{4}\|W\|_{\mathrm{col}}^2 .
\]
For the other term apply \eqref{eq:bessel} to $f(u) = W(u)J_b(u)x$. By the Cauchy--Schwarz inequality, $\|W(u)\xi\| \leq \sum_m\|W_m\xi\| \leq \sqrt3(\sum_m\|W_m\xi\|^2)^{\frac12} \leq \sqrt3\|W\|_{\mathrm{col}}\|\xi\|$, so that $\|f(u)\|^2 \leq 3\|W\|_{\mathrm{col}}^2\tfrac{k^2}{4}$. Since $\int_{\R}h = 1$, \eqref{eq:bessel} gives
\[
 \sum_{l \in I_0}\Big\|\sum_{m \in I_0}W_mJ_{b,l-m}x\Big\|^2 \leq \int_{\R}h(u)\|W(u)J_b(u)x\|^2\d u \leq \frac{3k^2}{4}\|W\|_{\mathrm{col}}^2 .
\]
The factor $\sqrt3$ does not occur in the first term, where $J_a(u)$ acts after $W(u)$ and Parseval's identity applies to $W(u)x$. Since the column norm is a norm and $|d_{ab}| = 2k|b-a|$, we get $\|K_{ab}W\|_{\mathrm{col}} \leq \tfrac{1}{2k|b-a|}\cdot\tfrac{k}{2}(1+\sqrt3)\|W\|_{\mathrm{col}}$.
\end{proof}

The next lemma is a consequence of the power inequality $w(T^j) \leq w(T)^j$ for the numerical radius $w$, for which we refer to Pearcy \cite{Pea66}, and of the inequality $\|X\| \leq 2w(X)$, which follows from $X = \Re X+\i\Im X$, since the selfadjoint operators $\Re X$ and $\Im X$ have norms at most $w(X)$. We include the short argument which we use.

\begin{lemma}
\label{lem:numerical-radius}
Let $\cal{X}$ be a complex Hilbert space, not necessarily finite-dimensional, and let $T$ be a bounded operator on $\cal{X}$ with numerical radius $w(T) \ov{\mathrm{def}}{=} \sup_{\|x\| = 1}|\la Tx,x\ra| \leq 1$. Then $\|T^j\| \leq 2$ for every integer $j \geq 1$.
\end{lemma}

\begin{proof}
Let $\alpha \in \Cbb$ with $|\alpha| > 1$. For any $x \in \cal{X}$ we have $|\la(\alpha I-T)x,x\ra| \geq (|\alpha|-1)\|x\|^2$. Hence $\alpha I-T$ and its adjoint are bounded below, so that $\alpha I-T$ is invertible. If $\cal{X}$ is finite-dimensional, this can also be seen on eigenvectors. Indeed, if $Tx = \alpha x$ with $x \neq 0$, then $|\alpha| = \tfrac{|\la Tx,x\ra|}{\|x\|^2} \leq 1$. In all cases the spectral radius of $T$ is at most $1$, and $\sum_{j \geq 0}t^j\|T^j\| < \infty$ for $0 < t < 1$ by the spectral radius formula. Fix such $t$, let $\vartheta \in [0,2\pi]$ and put $T_\vartheta \ov{\mathrm{def}}{=} I-t\e^{\i\vartheta}T$. For every $x$, $\Re\la T_\vartheta x,x\ra \geq (1-t)\|x\|^2$, since $\Re\la\e^{\i\vartheta}Tx,x\ra \leq \|x\|^2$. Hence $T_\vartheta$ is invertible and $L_\vartheta \ov{\mathrm{def}}{=} T_\vartheta^{-1} = \sum_{j \geq 0}t^j\e^{\i j\vartheta}T^j$, the series converging in norm uniformly in $\vartheta$. Writing $\Re X \ov{\mathrm{def}}{=} \tfrac12(X+X^*)$, we have $\Re L_\vartheta = L_\vartheta^*(\Re T_\vartheta)L_\vartheta \geq 0$. Integrating the series term by term,
\[
 \frac{1}{2\pi}\int_0^{2\pi}\Re L_\vartheta\d\vartheta = I ,\qquad
 \frac{1}{2\pi}\int_0^{2\pi}\e^{-\i j\vartheta}\Re L_\vartheta\d\vartheta = \frac{t^jT^j}{2} \quad (j \geq 1) .
\]
For unit vectors $x,z$, the Cauchy--Schwarz inequality, first for the positive operator $\Re L_\vartheta$ and then for the integral, gives
\begin{align*}
 \frac{t^j}{2}|\la T^jx,z\ra|
 &\leq \frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)x,x\ra^{\frac12}\la(\Re L_\vartheta)z,z\ra^{\frac12}\d\vartheta\\
 &\leq \Big(\frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)x,x\ra\d\vartheta\Big)^{\frac12}\Big(\frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)z,z\ra\d\vartheta\Big)^{\frac12} = 1 .
\end{align*}
Thus $\|T^j\| \leq 2t^{-j}$, and we let $t \to 1$.
\end{proof}

\begin{lemma}
\label{lem:powers}
Let $a \neq b$. For every triple $W$ and every integer $j \geq 0$,
\[
 \|K_{ab}^jW\|_{\mathrm{w}} \leq 2\Big(\frac{r_k}{|b-a|}\Big)^j\|W\|_{\mathrm{w}} .
\]
\end{lemma}

\begin{proof}
For $j = 0$ there is nothing to prove. On the Hilbert space $\cal{H}^3$ of triples $\xi = (\xi_m)_{m \in I_0}$ of elements of $\cal{H}$, with the norm $\|\xi\|^2 = \sum_m\|\xi_m\|_2^2$, let $S$ be the positive invertible operator $(S\xi)_m \ov{\mathrm{def}}{=} \e^{\frac{mk}{4}}\xi_m$. The map $\Phi_\varphi \co W \mapsto (W_m\varphi^{\frac12})_{m \in I_0}$ is a linear bijection from triples onto $\cal{H}^3$, since $\varphi$ is invertible, and $\|W\|_{\mathrm{w}} = \|S\Phi_\varphi W\|$. Define operators $\cal{A}$ and $\cal{A}'$ on $\cal{H}^3$ by
\[
 (\cal{A}\xi)_l \ov{\mathrm{def}}{=} \sum_{m \in I_0}J_{a,l-m}\xi_m ,\qquad
 (\cal{A}'\xi)_l \ov{\mathrm{def}}{=} \sum_{m \in I_0}\xi_mJ'_{b,l-m} ,\qquad
 J'_{b,p} \ov{\mathrm{def}}{=} \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}J_b(u)\d u .
\]
By the first identity of \eqref{eq:contour-exact}, $W_mJ_{b,l-m}\varphi^{\frac12} = W_m\varphi^{\frac12} \varphi^{-\frac12}J_{b,l-m}\varphi^{\frac12} = y^{m-l}(W_m\varphi^{\frac12})J'_{b,l-m}$. Since $(S^2\xi)_m = y^m\xi_m$, we have
\[
 (S^{-2}\cal{A}'S^2\xi)_l = y^{-l}\sum_{m \in I_0}y^m\xi_mJ'_{b,l-m} \quad (l \in I_0) .
\]
With $\xi = \Phi_\varphi W$ this gives
\[
 \Phi_\varphi K_{ab}W = \frac{1}{d_{ab}}\big(\cal{A}-S^{-2}\cal{A}'S^2\big)\xi ,\qquad
 S\Phi_\varphi K_{ab}W = T(S\xi) ,\qquad
 T \ov{\mathrm{def}}{=} \frac{1}{d_{ab}}\big(S\cal{A}S^{-1}-S^{-1}\cal{A}'S\big) .
\]
Here $S(S^{-2}\cal{A}'S^2)S^{-1} = S^{-1}\cal{A}'S$. Applying the second identity successively to the triples $W,K_{ab}W,\ldots,K_{ab}^{j-1}W$, we obtain $S\Phi_\varphi K_{ab}^jW = T^j(S\Phi_\varphi W)$. This uses only the intertwining relation between $K_{ab}$ and $T$, and not the surjectivity of $\Phi_\varphi$. Consequently $\|K_{ab}^jW\|_{\mathrm{w}} \leq \|T^j\|\|W\|_{\mathrm{w}}$.

We have $\|\cal{A}\| \leq \tfrac k2$. Indeed, put $\xi(u) \ov{\mathrm{def}}{=} \sum_m\e^{\i mku}\xi_m$. Then
\[
 (\cal{A}\xi)_l = \int_{\R}h(u)\e^{-\i lku}J_a(u)\xi(u)\d u ,
\]
and \eqref{eq:bessel} and Parseval's identity give $\sum_l\|(\cal{A}\xi)_l\|_2^2 \leq \tfrac{k^2}{4}\int_{\R}h(u)\|\xi(u)\|_2^2\d u = \tfrac{k^2}{4}\|\xi\|^2$. Similarly $(\cal{A}'\xi)_l = \int_{\R}h(u)\e^{-\i lku}\kappa(u)\xi(u)J_b(u)\d u$ with $\kappa(u) \ov{\mathrm{def}}{=} \tfrac{h(u-\i/2)}{h(u)}$, and $|\kappa(u)| \leq s$ by Lemma~\ref{lem:h}, part 2. In particular, Bessel's inequality applied to the $\cal{H}$-valued function $u \mapsto \kappa(u)\xi(u)J_b(u)$ gives
\[
 \sum_{l \in I_0}\|(\cal{A}'\xi)_l\|_2^2
 \leq \int_{\R}h(u)|\kappa(u)|^2\|\xi(u)J_b(u)\|_2^2\d u
 \leq \frac{s^2k^2}{4}\sum_{m \in I_0}\|\xi_m\|_2^2 .
\]
Hence $\|\cal{A}'\| \leq \tfrac{sk}{2}$. This estimate uses only the modulus of $\kappa$ and does not require the shifted density to be positive.

For $\xi \in \cal{H}^3$ we have $\|S\xi\|^2+\|S^{-1}\xi\|^2 = \sum_m2\cosh(\tfrac{mk}{2})\|\xi_m\|_2^2 \leq 2\cosh(\tfrac k2)\|\xi\|^2$, hence $\|S\xi\|\|S^{-1}\xi\| \leq \cosh(\tfrac k2)\|\xi\|^2$. Since $S$ is selfadjoint, $d_{ab}\la T\xi,\xi\ra = \la\cal{A}S^{-1}\xi,S\xi\ra-\la\cal{A}'S\xi,S^{-1}\xi\ra$. With $\|\cal{A}\| \leq \tfrac k2$, $\|\cal{A}'\| \leq \tfrac{sk}{2}$ and $|d_{ab}| = 2k|b-a|$ we obtain
\begin{align*}
 |\la T\xi,\xi\ra| &\leq \frac{1}{|d_{ab}|}\big(|\la\cal{A}S^{-1}\xi,S\xi\ra|+|\la\cal{A}'S\xi,S^{-1}\xi\ra|\big)\\
 &\leq \frac{1}{2k|b-a|}\cdot\frac{(1+s)k}{2}\cosh\Big(\frac k2\Big)\|\xi\|^2 = \frac{r_k}{|b-a|}\|\xi\|^2 .
\end{align*}
Lemma~\ref{lem:numerical-radius} applied to $\tfrac{|b-a|}{r_k}T$ gives $\|T^j\| \leq 2(\tfrac{r_k}{|b-a|})^j$.
\end{proof}

\subsection{Pairs of distant labels}
\label{subsec:far-pairs}

Put
\begin{equation}
\label{eq:F0}
 b_k^\circ \ov{\mathrm{def}}{=} \min\Big\{\frac12,\frac{\log(H/q)}{2\log(r_k/q)}\Big\} ,\qquad
 F_0 \ov{\mathrm{def}}{=} \e^{\frac k4}\Big(\frac{\e^{\frac k4}H}{q}+\frac{2G_k}{|1-r_k/H|}\Big) .
\end{equation}
By Lemma~\ref{lem:rk}, $r_k \neq H$, so $F_0 < \infty$. Moreover $q < r_k$, so that the quotient $\tfrac{\log(H/q)}{2\log(r_k/q)}$ is larger than $\tfrac12$ if $r_k < H$ and smaller than $\tfrac12$ if $r_k > H$. Hence $b_k^\circ = b_k$ for $k \neq 4$, whereas $b_4^\circ = 0.4985\ldots < b_4 = \tfrac12$.

\begin{prop}
\label{prop:far-pairs}
Suppose that $\varphi$ is invertible and $\delta \leq 1$. Let $a \neq b$ with $|b-a| \geq H$, and let $Z$ be the triple of coefficients of $V(u)_{ab}$. Then $\|Z\|_{\mathrm{w}} \leq \e^{-\frac k4}F_0\delta^{b_k^\circ}$, and $\|Z_l\|_\varphi \leq F_0\delta^{b_k^\circ}$ for $l \in I_0$.
\end{prop}

\begin{proof}
Write $K = K_{ab}$ and $G = G_{ab}$. Iterating \eqref{eq:telescope} gives $Z = K^NZ+\sum_{j=0}^{N-1}K^jG$ for every integer $N \geq 0$, with an empty sum for $N = 0$. The two terms will be estimated in different norms. The column norm controls the remainder without a factor depending on the least eigenvalue of $\varphi$, while the weighted norm retains the factor $\sqrt\delta$ in the error terms. By Lemma~\ref{lem:column}, $\|K^NZ\|_{\mathrm{w}} \leq \e^{\frac k4}\|K^NZ\|_{\mathrm{col}} \leq \e^{\frac k4}(\tfrac{q}{H})^N$, and by Lemmas~\ref{lem:powers} and \ref{lem:telescope}, $\|K^jG\|_{\mathrm{w}} \leq 2(\tfrac{r_k}{H})^jG_k\sqrt\delta$. Hence
\begin{equation}
\label{eq:balance}
 \|Z\|_{\mathrm{w}} \leq \e^{\frac k4}\Big(\frac qH\Big)^N+2G_k\sqrt\delta\sum_{j=0}^{N-1}\Big(\frac{r_k}{H}\Big)^j \quad (N \geq 0).
\end{equation}
If $r_k < H$, which happens exactly for $k \in \{2,3\}$ by Lemma~\ref{lem:rk}, then $b_k^\circ = \tfrac12$, and letting $N \to \infty$ gives $\|Z\|_{\mathrm{w}} \leq \tfrac{2G_k}{1-r_k/H}\sqrt\delta$. If $r_k > H$ and $\delta = 0$, letting $N \to \infty$ gives $Z = 0$. Suppose $r_k > H$ and $0 < \delta \leq 1$. Put $\alpha \ov{\mathrm{def}}{=} \log(H/q) > 0$ and $\beta \ov{\mathrm{def}}{=} \log(r_k/H) > 0$, so that $b_k^\circ = \tfrac{\alpha}{2(\alpha+\beta)}$, and choose $N \ov{\mathrm{def}}{=} \lfloor\tfrac{\log(1/\delta)}{2(\alpha+\beta)}\rfloor \geq 0$. Since $N+1 > \tfrac{\log(1/\delta)}{2(\alpha+\beta)}$,
\[
 \Big(\frac qH\Big)^N = \e^{\alpha}\e^{-\alpha(N+1)} \leq \frac Hq \delta^{b_k^\circ} ,
\]
and since $N \leq \tfrac{\log(1/\delta)}{2(\alpha+\beta)}$,
\[
 \sqrt\delta\sum_{j=0}^{N-1}\Big(\frac{r_k}{H}\Big)^j \leq \frac{\sqrt\delta \e^{\beta N}}{r_k/H-1}
 \leq \frac{1}{r_k/H-1}\exp\Big(-\frac{\log(1/\delta)}{2}+\frac{\beta\log(1/\delta)}{2(\alpha+\beta)}\Big) = \frac{\delta^{b_k^\circ}}{r_k/H-1} .
\]
In the last step we used $\tfrac12-\tfrac{\beta}{2(\alpha+\beta)} = \tfrac{\alpha}{2(\alpha+\beta)} = b_k^\circ$. The integer part in the choice of $N$ costs the factor $\e^\alpha = \tfrac Hq$ in the first estimate and nothing in the second one. If $\log(\tfrac1\delta) < 2(\alpha+\beta)$, then $N = 0$, the sum is empty and both estimates remain true. Thus, both for $r_k < H$ and for $r_k > H$, we have $\|Z\|_{\mathrm{w}} \leq (\tfrac{\e^{k/4}H}{q}+\tfrac{2G_k}{|1-r_k/H|})\delta^{b_k^\circ}$, using $\sqrt\delta \leq \delta^{b_k^\circ}$ if $r_k < H$. Finally, for $l \in I_0$ we have $\|Z_l\|_\varphi = \e^{-\frac{lk}{4}}\big(\e^{\frac{lk}{2}}\|Z_l\|_\varphi^2\big)^{\frac12} \leq \e^{\frac k4}\|Z\|_{\mathrm{w}}$.
\end{proof}

The choice of $N$ is optimal for the inequality \eqref{eq:balance}, up to a constant. Indeed, suppose that $r_k > H$ and $0 < \delta \leq 1$, and let $\alpha,\beta > 0$ be as in the proof. Let $N \geq 0$ be an integer. If $\e^{-\alpha N} \geq \delta^{b_k^\circ}$, then the first term of the right-hand side of \eqref{eq:balance} is at least $\e^{\frac k4}\delta^{b_k^\circ}$. Otherwise $N > \tfrac{b_k^\circ}{\alpha}\log(\tfrac1\delta) = \tfrac{\log(1/\delta)}{2(\alpha+\beta)}$, hence $N \geq 1$, and the term $j = N-1$ of the sum gives the lower bound $2G_k\sqrt\delta\e^{\beta(N-1)} > \tfrac{2G_kH}{r_k}\delta^{b_k^\circ}$. Thus for every $N$ the right-hand side of \eqref{eq:balance} is at least $\min\{\e^{\frac k4},\tfrac{2G_kH}{r_k}\}\delta^{b_k^\circ}$. This concerns the inequality \eqref{eq:balance} only. It gives no lower bound for $\|Z\|_{\mathrm{w}}$ or for $\eta_k$.

\begin{cor}
\label{cor:outer-coefficients}
Suppose that $\varphi$ is invertible and $\delta \leq 1$. Then $\|V_a^+\|_\varphi \leq (k-1)F_0\delta^{b_k^\circ}$ and $\|V_b^-\|_\varphi \leq (k-1)F_0\delta^{b_k^\circ}$ for all $1 \leq a,b \leq k$.
\end{cor}

\begin{proof}
Let $1 \leq a \leq k$. The distances of $a$ to the two endpoints are $a-1$ and $k-a$. If $k = 2H$ is even, then $a \leq H$ gives $k-a \geq H$, and $a \geq H+1$ gives $a-1 \geq H$. If $k = 2H-1$ is odd, the same argument works for $a \neq H$, and fails only for the middle index $a = H$. Hence for every $a$, except the middle index when $k$ is odd, there is an endpoint $b \in \{1,k\}$ with $|b-a| \geq H$. For this pair, $V_a^+ = Z_1$, and Proposition~\ref{prop:far-pairs} gives $\|V_a^+\|_\varphi \leq F_0\delta^{b_k^\circ}$. If $k$ is odd, the identity $V_H^+ = -\sum_{a \neq H}V_a^+$ of Lemma~\ref{lem:three-modes}, part 3, gives $\|V_H^+\|_\varphi \leq (k-1)F_0\delta^{b_k^\circ}$. The argument for $V_b^- = Z_{-1}$, using pairs $(a,b)$ with $a \in \{1,k\}$ and the identity $V_H^- = -\sum_{b \neq H}V_b^-$ for odd $k$, is the same. For instance, if $k = 4$, then $H = 2$, the labels $1,2$ are paired with the endpoint $4$ and the labels $3,4$ with the endpoint $1$. If $k = 5$, then $H = 3$, the labels $1,2$ are paired with $5$ and the labels $4,5$ with $1$, and $V_3^+ = -(V_1^++V_2^++V_4^++V_5^+)$.
\end{proof}

\subsection{From the outer coefficients to all blocks}
\label{subsec:near-pairs}

The coefficient $V_{ab}^0$ of frequency zero is not shared between rows or columns. It is recovered from the equation \eqref{eq:fourier-explicit} at $l = 0$, in which $d_{ab}V_{ab}^0$ dominates the other terms involving $V_{ab}^0$.

\begin{prop}
\label{prop:blocks}
Suppose that $\varphi$ is invertible and let $F \geq 0$. Let $a \neq b$ with $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$. Then for every real $u$,
\[
 \|V(u)_{ab}\|_\varphi \leq \cal{D}(F) \ov{\mathrm{def}}{=}
 2F+\frac{L(0)\sqrt\delta+\frac k2\big(2+s(y+y^{-1})\big)F}{\frac{k(3-s)}{2}} .
\]
The number $\cal{D}(F)$ also depends on $k$ and on $\delta$, which we do not indicate in the notation.
\end{prop}

\begin{proof}
By \eqref{eq:fourier-explicit} at $l = 0$,
\[
 d_{ab}V_{ab}^0 = \Delta_{ab,0}-\big(V_{ab}^0J_{b,0}-J_{a,0}V_{ab}^0\big)-\big(V_a^+J_{b,-1}-J_{a,-1}V_a^+\big)-\big(V_b^-J_{b,1}-J_{a,1}V_b^-\big) .
\]
By \eqref{eq:contour}, the second term has $\|\cdot\|_\varphi$ at most $(1+s)\tfrac k2\|V_{ab}^0\|_\varphi$, the third one at most $(sy+1)\tfrac k2F$ and the fourth one at most $(sy^{-1}+1)\tfrac k2F$. With $|d_{ab}| \geq 2k$ and \eqref{eq:fourier-bound} we get $(2k-\tfrac{(1+s)k}{2})\|V_{ab}^0\|_\varphi \leq L(0)\sqrt\delta+\tfrac k2(2+s(y+y^{-1}))F$. Here $2k-\tfrac{(1+s)k}{2} = \tfrac{k(3-s)}{2} > 0$. Finally $\|V(u)_{ab}\|_\varphi \leq \|V_a^+\|_\varphi+\|V_{ab}^0\|_\varphi+\|V_b^-\|_\varphi$ by \eqref{eq:Vu-blocks}.
\end{proof}

\subsection{From the blocks to the channel}
\label{subsec:reconstruction}

We now return from the off-diagonal blocks of the rotated dilation to the given channel. Two rotations suffice: $u = 0$, for which $V(0) = V$, and $u_0 \ov{\mathrm{def}}{=} \tfrac{\pi}{2k}$. Put
\begin{equation}
\label{eq:Nk}
 N_k \ov{\mathrm{def}}{=} \sqrt{k(k-1)+16k^3} .
\end{equation}

\begin{lemma}
\label{lem:two-rotations}
Suppose that $\varphi$ is invertible and let $\epsi \geq 0$ be such that $\|V(u)_{ab}\|_\varphi \leq \epsi$ for all $a \neq b$ and $u \in \{0,u_0\}$. Put $W \ov{\mathrm{def}}{=} V(u_0)_{11}$, a contraction from $\Cbb^n$ to $\Cbb^n \ot \cal{K}$. Then
\[
 \big\|(V-I_k \ot W)(I_k \ot \varphi^{\frac12})\big\|_2 \leq N_k\epsi .
\]
\end{lemma}

\begin{proof}
Let $U \ov{\mathrm{def}}{=} U_{u_0} = Q+\i P = I_k+(\i-1)P$, with entries $U_{al} = \delta_{al}+\tfrac{\i-1}{k}$. Thus $|U_{al}| = \tfrac{\sqrt2}{k}$ for $a \neq l$ and $|U_{aa}| = \tfrac{\sqrt{(k-1)^2+1}}{k} \in [\tfrac{\sqrt2}{k},1]$, since $k \geq 2$. From $V(u_0) = U^*VU$ we get $VU = UV(u_0)$. The $(a,1)$ block of this identity is $\sum_lV_{al}U_{l1} = \sum_lU_{al}V(u_0)_{l1}$. Separating the terms $l = a$ on the left and $l = 1$ on the right, we obtain
\[
 U_{a1}(V_{aa}-W) = \sum_{l \neq 1}U_{al}V(u_0)_{l1}-\sum_{l \neq a}V_{al}U_{l1} .
\]
All blocks on the right are off-diagonal. If $a \neq 1$, each sum has one coefficient of modulus at most one (namely $U_{aa}$, respectively $U_{11}$) and $k-2$ coefficients of modulus $\tfrac{\sqrt2}{k}$. Since $|U_{a1}| = \tfrac{\sqrt2}{k}$, we get $\|V_{aa}-W\|_\varphi \leq \tfrac{k}{\sqrt2}\cdot2(1+\tfrac{(k-2)\sqrt2}{k})\epsi = (\sqrt2k+2k-4)\epsi \leq 4k\epsi$. If $a = 1$, all $2(k-1)$ coefficients on the right have modulus $\tfrac{\sqrt2}{k}$, and $|U_{11}| \geq \tfrac{\sqrt2}{k}$, so that $\|V_{11}-W\|_\varphi \leq 2(k-1)\epsi \leq 4k\epsi$. The squared Hilbert--Schmidt norm in the statement is the sum over all blocks of $\|(V-I_k \ot W)_{ab}\|_\varphi^2$. The $k(k-1)$ off-diagonal blocks are the $V_{ab} = V(0)_{ab}$ and contribute at most $k(k-1)\epsi^2$, and the $k$ diagonal blocks $V_{aa}-W$ contribute at most $k(4k\epsi)^2 = 16k^3\epsi^2$. The sum is at most $N_k^2\epsi^2$ by \eqref{eq:Nk}.
\end{proof}

\begin{lemma}
\label{lem:compare}
Let $W \co \Cbb^n \to \Cbb^n \ot \cal{K}$ be a contraction and let $R_W(z) \ov{\mathrm{def}}{=} \Tr_{\cal{K}}(WzW^*)$ for $z \in \M_n$. Suppose that $\|(V-I_k \ot W)(I_k \ot \varphi^{\frac12})\|_2 \leq \eta'$. Then for every $\mu' \geq 0$ and every $x \in \M_k \ot \M_n$ with $0 \leq x \leq \mu'D$,
\begin{equation}
\label{eq:compare}
 \big\|R(x)-(\Id_{\M_k} \ot R_W)(x)\big\|_1 \leq 2\mu'\eta' .
\end{equation}
\end{lemma}

\begin{proof}
The map $R_W$ is completely positive. It need not preserve the trace, since $\Tr(R_W(z)) = \Tr(zW^*W)$ and we only know that $W^*W \leq I_n$. We have $(\Id \ot R_W)(x) = \Tr_{\cal{K}}((I_k \ot W)x(I_k \ot W)^*)$, since both sides are linear in $x$ and both equal $t \ot \Tr_{\cal{K}}(WzW^*)$ for $x = t \ot z$ with $t \in \M_k$ and $z \in \M_n$. Put $L \ov{\mathrm{def}}{=} Vx^{\frac12}$ and $L' \ov{\mathrm{def}}{=} (I_k \ot W)x^{\frac12}$. Then $\|L\|_2^2 = \Tr x \leq \mu'\Tr D = \mu'$ and $\|L'\|_2^2 = \Tr((I_k \ot W^*W)x) \leq \Tr x \leq \mu'$. By \eqref{eq:D-bounds}, $x \leq \mu'(I_k \ot \varphi)$, hence
\[
 \|L-L'\|_2^2 = \Tr\big((V-I_k \ot W)x(V-I_k \ot W)^*\big) \leq \mu'\|(V-I_k \ot W)(I_k \ot \varphi^{\frac12})\|_2^2 \leq \mu'\eta'^2 .
\]
Since $LL^*-L'L'^* = (L-L')L^*+L'(L-L')^*$, Hölder's inequality gives $\|LL^*-L'L'^*\|_1 \leq \|L-L'\|_2(\|L\|_2+\|L'\|_2) \leq 2\mu'\eta'$. The partial trace is a channel, hence contractive for the trace norm, and $R(x)-(\Id \ot R_W)(x) = \Tr_{\cal{K}}(LL^*-L'L'^*)$.
\end{proof}

\begin{prop}
\label{prop:reconstruction}
Suppose that $\varphi$ is invertible and let $\epsi \geq 0$ be such that $\|V(u)_{ab}\|_\varphi \leq \epsi$ for all $a \neq b$ and $u \in \{0,u_0\}$. Then
\begin{equation}
\label{eq:reconstruction}
 E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\epsi .
\end{equation}
\end{prop}

\begin{proof}
Let $W$ and $R_W$ be as in Lemmas~\ref{lem:two-rotations} and \ref{lem:compare}, with $\eta' = N_k\epsi$.

\emph{Step 1: the mean.} Apply \eqref{eq:compare} to $x = D$ and $\mu' = 1$. Since $(\Id \ot R_W)(D) = \tau \ot R_W(\varphi)$ and $\|\tau \ot z\|_1 = \|z\|_1$,
\[
 \|R_W(\varphi)-\varphi\|_1 = \|\tau \ot R_W(\varphi)-D\|_1 \leq \|\tau \ot R_W(\varphi)-R(D)\|_1+\|R(D)-D\|_1 \leq 2N_k\epsi+\delta .
\]

\emph{Step 2: the slices of $C$.} By \eqref{eq:Y}, $0 \leq C \leq MD$, so \eqref{eq:compare} and $\|R(C)-C\|_1 = c\|R(B)-B\|_1 \leq c\delta$ give $\|(\Id \ot R_W)(C)-C\|_1 \leq 2MN_k\epsi+c\delta$. For $1 \leq j \leq k$ let $g_j \ov{\mathrm{def}}{=} \tau^{-\frac12}e_{jj}\tau^{-\frac12} \in \M_k$ and let $\Sigma_j \co \M_k \ot \M_n \to \M_n$ be the slice map $\Sigma_j(t \ot z) \ov{\mathrm{def}}{=} \Tr(g_jt)z$. For $w \in \M_n$ we have $\Tr(\Sigma_j(x)w) = \Tr(x(g_j \ot w))$, so trace duality gives $\|\Sigma_j(x)\|_1 \leq \|g_j\|\|x\|_1 \leq \lambda\|x\|_1$, since $\|g_j\| = \la\tau^{-1}e_j,e_j\ra \leq \|\tau^{-1}\| = \lambda$. Moreover $\Tr(g_j\tau^{\frac12}e_{ll}\tau^{\frac12}) = \Tr(e_{jj}e_{ll}) = \mathbf{1}_{\{j = l\}}$, hence
\[
 \Sigma_j(C) = \sum_{l=1}^k\Tr\big(g_j\tau^{\frac12}e_{ll}\tau^{\frac12}\big)(2kl\varphi+\rho_l) = 2kj\varphi+\rho_j .
\]
Since $\Sigma_j \circ (\Id \ot R_W) = R_W \circ \Sigma_j$ on elementary tensors, we get $\Sigma_j((\Id \ot R_W)(C)-C) = R_W(2kj\varphi+\rho_j)-(2kj\varphi+\rho_j)$. By linearity of $R_W$, $R_W(\rho_j)-\rho_j = \Sigma_j((\Id \ot R_W)(C)-C)-2kj(R_W(\varphi)-\varphi)$. Therefore
\[
 \|R_W(\rho_j)-\rho_j\|_1 \leq \lambda(c\delta+2MN_k\epsi)+2kj\|R_W(\varphi)-\varphi\|_1
 \leq \lambda(c\delta+2MN_k\epsi)+2kj(\delta+2N_k\epsi) .
\]

\emph{Step 3: the coded states.} Since $\rho_j \leq k\varphi$, we have $0 \leq \sigma_j \leq kD$, and \eqref{eq:compare} gives $\|R(\sigma_j)-\tau \ot R_W(\rho_j)\|_1 \leq 2kN_k\epsi$. Moreover $\|\tau \ot R_W(\rho_j)-\sigma_j\|_1 = \|R_W(\rho_j)-\rho_j\|_1$. Hence, by the triangle inequality, Step 2 and $j \leq k$,
\begin{align*}
 \|R(\sigma_j)-\sigma_j\|_1 &\leq 2kN_k\epsi+\lambda(c\delta+2MN_k\epsi)+2k^2(\delta+2N_k\epsi)\\
 &= (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\epsi ,
\end{align*}
which is \eqref{eq:reconstruction}.
\end{proof}

\begin{cor}
\label{cor:outer-control}
Suppose that $\varphi$ is invertible and let $F \geq 0$ be such that $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$ for all $1 \leq a,b \leq k$. Then $E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\cal{D}(F)$.
\end{cor}

\begin{proof}
Combine Propositions~\ref{prop:blocks} and \ref{prop:reconstruction} with $\epsi = \cal{D}(F)$.
\end{proof}

Corollary~\ref{cor:outer-control} reduces the power bounds for the binary coding with invertible mean to estimates of the $2k$ outer coefficients $V_a^+$ and $V_b^-$ in the weighted norm $\|\cdot\|_\varphi$. For a fixed dilation these coefficients are blocks of $QVP$ and $PVQ$, so they do not depend on the smoothing density.

\subsection{Proof of Theorem~\ref{thm:far}}
\label{subsec:proof-far}

We first remove the assumption that $\varphi$ is invertible.

\begin{lemma}
\label{lem:continuity}
Let $(\rho_j)_{j=1}^k$ and $(\rho'_j)_{j=1}^k$ be two families of densities in $\M_n$, let $R$ be a channel on $(\M_k \ot \M_n)_*$, and let $\delta,E$ and $\delta',E'$ be the corresponding numbers. If $\max_j\|\rho_j-\rho'_j\|_1 \leq \eta$, then $|\delta-\delta'| \leq 2\eta$ and $|E-E'| \leq 2\eta$.
\end{lemma}

\begin{proof}
The map $x \mapsto \|R(x)-x\|_1$ is $2$-Lipschitz for the trace norm, since $R$ is contractive. We have $\|\sigma_j-\sigma'_j\|_1 = \|\rho_j-\rho'_j\|_1 \leq \eta$ and $\|D-D'\|_1 = \|\varphi-\varphi'\|_1 \leq \eta$. Moreover $\|C-C'\|_1 \leq \sum_{j=1}^k\|\tau^{\frac12}e_{jj}\tau^{\frac12}\|_1(2kj+1)\eta = \tfrac1k\sum_{j=1}^k(2kj+1)\eta = c\eta$, so that $\|B-B'\|_1 \leq \eta$. Taking maxima gives the claim.
\end{proof}

\begin{cor}
\label{cor:faithful-reduction}
Let $\Psi \co [0,\infty) \to [0,\infty)$ be continuous and nondecreasing. If $E \leq \Psi(\delta)$ holds for all data with invertible mean, then it holds for all data.
\end{cor}

\begin{proof}
For $0 < \epsilon < 1$ put $\rho_j^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\rho_j+\epsilon\tfrac{I_n}{n}$. Their mean $(1-\epsilon)\varphi+\epsilon\tfrac{I_n}{n}$ is invertible and $\|\rho_j^\epsilon-\rho_j\|_1 \leq 2\epsilon$. With $R$ fixed, Lemma~\ref{lem:continuity} gives $\delta^\epsilon \to \delta$ and $E^\epsilon \to E$ as $\epsilon \to 0$, and $E^\epsilon \leq \Psi(\delta^\epsilon) \to \Psi(\delta)$.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:far} for $k \neq 4$]
Put
\begin{equation}
\label{eq:Ck}
\begin{aligned}
 A_k &\ov{\mathrm{def}}{=} 2(k-1)F_0+\frac{L(0)+\frac k2\big(2+s(y+y^{-1})\big)(k-1)F_0}{\frac{k(3-s)}{2}} ,\\
 C_k &\ov{\mathrm{def}}{=} 2+c\lambda+2k^2+2N_k(k+M\lambda+2k^2)A_k .
\end{aligned}
\end{equation}
Suppose first that $\varphi$ is invertible and $\delta \leq 1$. By Corollary~\ref{cor:outer-coefficients}, the hypothesis of Corollary~\ref{cor:outer-control} holds with $F = (k-1)F_0\delta^{b_k}$, since $b_k^\circ = b_k$ for $k \neq 4$. As $\sqrt\delta \leq \delta^{b_k}$, we have
\[
 \cal{D}(F) = 2(k-1)F_0\delta^{b_k}+\frac{L(0)\sqrt\delta+\frac k2\big(2+s(y+y^{-1})\big)(k-1)F_0\delta^{b_k}}{\frac{k(3-s)}{2}} \leq A_k\delta^{b_k} .
\]
Since also $\delta \leq \delta^{b_k}$, Corollary~\ref{cor:outer-control} gives $E \leq (c\lambda+2k^2+2N_k(k+\lambda M+2k^2)A_k)\delta^{b_k} \leq C_k\delta^{b_k}$. If $\delta > 1$, then $E \leq 2 \leq C_k\delta^{b_k}$. Corollary~\ref{cor:faithful-reduction} with $\Psi(t) = C_kt^{b_k}$ removes the invertibility assumption.
\end{proof}

\subsection{Other smoothing densities and the case of four labels}
\label{subsec:k4}

The density $h = h^1$ was used through its positivity and the orthonormality \eqref{eq:orth}, the shift identity of Corollary~\ref{cor:shift}, the bound $|h(u-\tfrac{\i}{2})| \leq sh(u)$, and Lemma~\ref{lem:smooth} with $\theta = 1$. For every $\theta > 0$ the density $h^\theta$ is positive, it has the same orthonormality property and it satisfies the identity of Corollary~\ref{cor:shift}. Moreover $|h^\theta(u-\tfrac{\i}{2})| \leq \e^{\frac{1}{8\theta}}h^\theta(u)$ for real $u$, by Lemma~\ref{lem:h}.

\begin{remark}
\label{rem:variance}
\normalfont
Let $\theta > 0$ and replace $h$ by $h^\theta$ in the definitions of $\widehat{T}(l)$, $J_{j,l}$, $\Delta_{ab,l}$ and $K_{ab}$. The coefficients $V_a^+$, $V_{ab}^0$ and $V_b^-$ do not change. The proofs of Lemma~\ref{lem:three-modes}, part 4, Corollary~\ref{cor:shift}, Lemma~\ref{lem:contour}, Proposition~\ref{prop:fourier}, Lemmas~\ref{lem:telescope}, \ref{lem:column} and \ref{lem:powers} apply verbatim, with $s$ replaced by $s_\theta \ov{\mathrm{def}}{=} \e^{1/(8\theta)}$, with $L(l)$ replaced by
\[
 L_\theta(l) \ov{\mathrm{def}}{=} \frac{32M\sqrt\lambda}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{(|l|+1)k}{2}\Big) ,
\]
which comes from Lemma~\ref{lem:smooth} for $\theta$, since $\Delta_{ab,l}$ is the sum of four terms, each of which is bounded by $\sqrt\lambda$ times the right-hand side of \eqref{eq:smooth} with $|\xi| \leq (|l|+1)k$, and correspondingly $G_k$ replaced by $\tfrac{\sqrt3\e^{k/4}L_\theta(1)}{2k}$ and $r_k$ replaced by $\tfrac{(1+s_\theta)\cosh(k/2)}{4}$. The quantity $q$ does not change.

To use Proposition~\ref{prop:blocks} with the same replacements one needs $s_\theta < 3$, equivalently $\theta > \tfrac{1}{8\log 3} \approx 0.1138$. Indeed, the coefficient of $\|V_{ab}^0\|_\varphi$ after absorption is $2k-(1+s_\theta)k/2 = k(3-s_\theta)/2$, by which we must divide. For every $\theta > 0$ we may instead use $h^\theta$ to estimate $V_a^+$ and $V_b^-$ and then return to $h^1$ in Corollary~\ref{cor:outer-control}, since the two outer coefficients have not changed. For $\theta \geq 1$ we have $L_\theta(l) \leq 32M\sqrt\lambda\exp(\tfrac{\pi^2}{2}+\tfrac{\theta\pi^2}{2}+\tfrac18+\tfrac{(|l|+1)k}{2})$ and $s_\theta \leq s$.
\end{remark}

\begin{prop}
\label{prop:k4}
For $k = 4$ there is a constant $C'_4 < \infty$ such that $E \leq C'_4\delta^{\frac12}$ for all data. One may take $C'_4 \approx 3.961 \cdot 10^{19}$, as defined in the proof.
\end{prop}

\begin{proof}
Let $k = 4$, so that $H = 2$, and assume first that $\varphi$ is invertible and $\delta \leq 1$. For $\theta = 1$ we have $r_4 > 2 = H$, and Proposition~\ref{prop:far-pairs} gives only the exponent $b_4^\circ = 0.4985\ldots$. The geometric series in \eqref{eq:balance} becomes convergent for distances at least $2$ as soon as $(1+s_\theta)\cosh(2) < 8$, which holds if and only if $\theta > \theta_\star$ for a number $\theta_\star \approx 1.0500$. We use Remark~\ref{rem:variance} with $\theta = 2$. The rotation constant becomes $r^{(2)} \ov{\mathrm{def}}{=} \tfrac{(1+\e^{1/16})\cosh(2)}{4}$. Since $\e^{1/16} \leq \tfrac{16}{15}$, and since $\e < 2.7183$ and $\e^2 > 7$ give $\cosh(2) = \tfrac{\e^2+\e^{-2}}{2} < \tfrac12(7.3892+\tfrac17) < \tfrac{19}{5}$, we have $r^{(2)} \leq \tfrac{31}{15}\cdot\tfrac{19}{5}\cdot\tfrac14 = \tfrac{589}{300} < 2 = H$. Hence $1-\tfrac{r^{(2)}}{2} \geq \tfrac{11}{600} > 0$. Moreover $L_2(1) \leq 32M\sqrt\lambda\exp(\tfrac{5\pi^2}{4}+\tfrac{1}{16}+4)$, since $\tfrac{\pi^2}{4}+\pi^2 = \tfrac{5\pi^2}{4}$ and $\tfrac{1}{\sqrt{4\pi}} \leq 1$. Put
\[
 G_4^{(2)} \ov{\mathrm{def}}{=} \frac{16\sqrt3M\sqrt\lambda\e}{4}\exp\Big(\frac{5\pi^2}{4}+\frac1{16}+4\Big) ,\qquad
 F_0^{(2)} \ov{\mathrm{def}}{=} \frac{2\e G_4^{(2)}}{1-r^{(2)}/2} .
\]
For a pair with $|b-a| \geq 2$, the iteration \eqref{eq:balance} with these constants and $N \to \infty$ gives $\|Z\|_{\mathrm{w}} \leq \tfrac{2G_4^{(2)}}{1-r^{(2)}/2}\sqrt\delta$, hence $\|Z_l\|_\varphi \leq F_0^{(2)}\sqrt\delta$ for $l \in I_0$. The norm $\|\cdot\|_{\mathrm{w}}$ does not depend on $\theta$. Since $k = 4$ is even, every index has distance at least $2$ from one endpoint, and the argument of Corollary~\ref{cor:outer-coefficients} gives $\|V_a^+\|_\varphi,\|V_b^-\|_\varphi \leq F_0^{(2)}\sqrt\delta \leq 3F_0^{(2)}\sqrt\delta$. These coefficients do not depend on the density, so Corollary~\ref{cor:outer-control}, which is stated with $h = h^1$, applies with $F = 3F_0^{(2)}\sqrt\delta$. Therefore $E \leq C'_4\sqrt\delta$ with
\[
 C'_4 \ov{\mathrm{def}}{=} 2+c\lambda+2k^2+2N_k(k+M\lambda+2k^2)\Big(6F_0^{(2)}+\frac{L(0)+\frac k2(2+s(y+y^{-1}))3F_0^{(2)}}{\frac{k(3-s)}{2}}\Big) ,\quad k = 4 .
\]
If $\delta > 1$, $E \leq 2 \leq C'_4\sqrt\delta$. Corollary~\ref{cor:faithful-reduction} removes the invertibility assumption.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:far} for $k = 4$]
This is Proposition~\ref{prop:k4}, since $b_4 = \tfrac12$.
\end{proof}

\subsection{Constants and comments}
\label{subsec:constants}

All the constants above are explicit. The following values were computed with fifty significant digits by a script, and the rational inequalities used in Lemma~\ref{lem:rk}, Proposition~\ref{prop:k4} and in the proofs of Section~\ref{sec:half} were checked there in exact rational arithmetic. We refer to the data availability statement.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|ccccccc}
$k$ & $2$ & $3$ & $4$ & $5$ & $8$ & $16$ & $32$\\ \hline
$r_k$ & $0.8229$ & $1.2545$ & $2.0063$ & $3.2703$ & $14.563$ & $794.85$ & $2.3694 \cdot 10^{6}$\\
$C_k$ & $2.12 \cdot 10^{13}$ & $2.32 \cdot 10^{15}$ & $3.96 \cdot 10^{19}$ & $1.06 \cdot 10^{20}$ & $1.30 \cdot 10^{24}$ & $2.10 \cdot 10^{36}$ & $1.32 \cdot 10^{59}$
\end{tabular}
\end{center}
For $k = 4$ the table gives $C'_4$. The constants are very large, and the interest of Theorem~\ref{thm:far} lies in the uniformity in the dimension and in the exponent. The ratio $\tfrac{kb_k}{\log k}$ tends to one slowly. Indeed, for even $k \geq 6$ we have $\log\tfrac Hq = \log k-\log(2q)$ and $\tfrac{r_k}{q} = \tfrac{(1+s)(1+\e^{-k})}{8q}\e^{\frac k2}$, hence
\[
 \frac{kb_k}{\log k} = \frac{1-\frac{\log(2q)}{\log k}}{1+\frac2k\log\frac{(1+s)(1+\e^{-k})}{8q}} ,\qquad \log(2q) \approx 0.3119 .
\]
The numerator is $1+O(\tfrac{1}{\log k})$ and the denominator is $1+O(\tfrac1k)$. For odd $k$ the same estimates hold, since $\log H = \log\tfrac k2+O(\tfrac1k)$. For instance the ratio is approximately $0.9501$ for $k = 10^2$ and $0.9729$ for $k = 10^5$.

For $k \neq 4$ the number $b_k$ is the exponent which this proof gives with the density $h^1$, whereas for $k = 4$ this density gives $b_4^\circ < b_4$. For $k \in \{3,4\}$ the exponent $b_k = \tfrac12$ is optimal for the function $\eta_k$ by Proposition~\ref{prop:half-optimal}. For the other values of $k$ we do not claim that $b_k$ is optimal, either for the function $\eta_k$ or for the method of this section. For $k \geq 5$ and $\theta \geq 1$ put
\[
 r_k^{(\theta)} \ov{\mathrm{def}}{=} \frac{(1+s_\theta)\cosh(\frac k2)}{4} ,\qquad
 b_k^{(\theta)} \ov{\mathrm{def}}{=} \frac{\log(H/q)}{2\log(r_k^{(\theta)}/q)} ,
\]
so that $b_k^{(1)} = b_k$. We have $r_k^{(\theta)} > \tfrac12\cosh(\tfrac k2) > H$. For $k = 5$ this follows from $\cosh(\tfrac52) > 6.09$, for $k = 6$ from $\cosh(3) \geq 1+\tfrac92+\tfrac{27}{8} > 6$, and then by induction as in the proof of Lemma~\ref{lem:rk}. Hence the proofs of Proposition~\ref{prop:far-pairs} and of Corollary~\ref{cor:outer-coefficients} with the density $h^\theta$, followed by Corollary~\ref{cor:outer-control} with $h^1$ as in Remark~\ref{rem:variance}, give $E \leq C_{k,\theta}\delta^{b_k^{(\theta)}}$ with a constant $C_{k,\theta}$ depending only on $k$ and $\theta$. As in the proof of Theorem~\ref{thm:far}, this holds first for invertible $\varphi$ and $\delta \leq 1$, and then for all data. Since $s_\theta$ decreases strictly to $1$, the exponent $b_k^{(\theta)}$ increases strictly with $\theta$, and tends as $\theta \to \infty$ to
\[
 \frac{\log(H/q)}{2\log\big(\tfrac{1}{2q}\cosh(\tfrac k2)\big)} < \frac12 .
\]
For $k = 5$ this limit is approximately $0.4927$, compared with $b_5 \approx 0.4725$, and for $k = 8$ it is approximately $0.2951$, compared with $b_8 \approx 0.2888$. The constant given by this argument contains the factor $\tfrac{1}{\sqrt\theta}\e^{\frac{\theta\pi^2}{2}}$, so it is unbounded as $\theta \to \infty$. For each fixed $\theta$ we still have $b_k^{(\theta)} \sim \tfrac{\log k}{k}$ as $k \to \infty$. For $k \geq 5$ and $0 < \theta < 1$ we have $s_\theta > s$, so that the number $r_k^{(\theta)}$ given by the same formula is larger than $r_k$, and the exponent obtained in this way is smaller than $b_k$. Thus the choice of the variance alone yields the exponent $\tfrac12$ in this argument for $k \leq 4$ and not for $k \geq 5$.

\begin{remark}
\label{rem:adjacent}
\normalfont
Lemma~\ref{lem:powers} holds for all pairs $a \neq b$. Assume first that $\varphi$ is invertible and $\delta \leq 1$. Since $\cosh(\tfrac32) \geq 1+\tfrac98 > 2$, we have $r_k \geq r_3 > 1$ for $k \geq 3$, whereas $r_2 < 1$. If one iterates \eqref{eq:telescope} for every pair, with the factor $|b-a| \geq 1$ replaced by one, the argument of Proposition~\ref{prop:far-pairs} with $H$ replaced by $1$ gives $\|V(u)_{ab}\|_\varphi \leq \sqrt3\e^{k/4}(\tfrac{\e^{k/4}}{q}+\tfrac{2G_k}{|1-r_k|})\delta^{a_k}$ for all $a \neq b$ and $u \in \R$, with $a_2 = \tfrac12$ and $a_k = \tfrac{\log(1/q)}{2\log(r_k/q)}$ for $k \geq 3$, without Proposition~\ref{prop:blocks}. Indeed, by Cauchy--Schwarz,
\[
 \|V(u)_{ab}\|_\varphi \leq \sum_{l \in I_0}\|Z_l\|_\varphi
 \leq \Big(\sum_{l \in I_0}\e^{-lk/2}\Big)^{\frac12}\|Z\|_{\mathrm{w}}
 \leq \sqrt3\e^{k/4}\|Z\|_{\mathrm{w}} .
\]
Proposition~\ref{prop:reconstruction} then gives $E \leq C\delta^{a_k}$. The case $\delta > 1$ follows on increasing $C$ to at least $2$, and Corollary~\ref{cor:faithful-reduction} removes the invertibility assumption. For $k \geq 3$ the exponent $a_k = \tfrac{\alpha}{2(\alpha+\beta)}$ comes from the balance in the proof of Proposition~\ref{prop:far-pairs} with $\alpha = \log\tfrac1q$ and $\beta = \log r_k > 0$. We have $a_k \leq b_k$ for every $k \geq 2$. Indeed $a_2 = b_2$, for $k \in \{3,4\}$ we have $a_k < \tfrac12 = b_k$ since $r_k > 1$, and for $k \geq 5$ the inequality follows from $H \geq 1$. Since $2\log\tfrac{r_k}{q} = k+O(1)$ as $k \to \infty$, we have $ka_k \to \log\tfrac1q \approx 0.3812$, whereas $\tfrac{kb_k}{\log k} \to 1$. For adjacent labels the numerator $\log\tfrac1q$ does not grow with $k$, and the logarithm in the asymptotics of $b_k$ comes from $\log\tfrac Hq$. The gain comes from keeping the factor $\tfrac{1}{|b-a|}$ at every power of $K_{ab}$, which gives a strict improvement over the factor one whenever $|b-a| > 1$, and from the shared structure of Lemma~\ref{lem:three-modes}, part 2. The loss in Lemma~\ref{lem:powers} is the factor $\cosh(\tfrac k2)$ of the balancing operator $S$. Theorem~\ref{thm:iteration-obstruction} below shows that, already for the adjacent labels $(1,2)$ and in an estimate of the individual terms $K_{12}^jG_{12}$ in the weighted norm by $B_\star\sqrt\delta$ times the $j$th power of a common base, with a constant $B_\star$ independent of $n$, of the densities, of the channel and of $j$, the base $r_k$ cannot be replaced by a base smaller than $\tfrac{1}{8}\e^{\frac k2}$, so that $r_k$ is optimal for this estimate up to the factor $2.43$ (Remark~\ref{rem:iteration-obstruction}, part 1). This excludes neither a better exponent for $\eta_k$ nor a better estimate of the full sum $\sum_{j \geq 0}K_{12}^jG_{12}$.
\end{remark}

\subsection{Transfer to compression}
\label{subsec:transfer}

We use the errors $e(\mathcal E,\cal{B})$ and $e_m(\mathcal E)$ of \eqref{eq:qerrors} and the binary experiment $\mathcal{E}_{\mathrm{bin}} = (D,B)$ on $\M_k \ot \M_n$ associated with a matrix experiment $\mathcal E = (\rho_j)_{j=1}^k$.

\begin{prop}
\label{prop:transfer}
Let $k \geq 2$, let $\mathcal E = (\rho_j)_{j=1}^k$ be an experiment on $\M_n$ and let $\cal{B}$ be a finite direct sum of matrix algebras. Then
\[
 e(\mathcal E,\cal{B}) \leq C_k e(\mathcal{E}_{\mathrm{bin}},\cal{B})^{b_k}
 \quad\text{and}\quad
 e_m(\mathcal E) \leq C_k e_m(\mathcal{E}_{\mathrm{bin}})^{b_k} \quad (m \geq 1) ,
\]
with $C_k$ from \eqref{eq:Ck} for $k \neq 4$ and $C'_4$ from Proposition~\ref{prop:k4} for $k = 4$.
\end{prop}

\begin{proof}
By Lemma~\ref{lem:binary-transfer}, $e(\mathcal E,\cal{B}) \leq \inf_{t > e(\mathcal{E}_{\mathrm{bin}},\cal{B})}\eta_k(t)$. By Theorem~\ref{thm:far}, $\eta_k(t) \leq C_kt^{b_k}$, and $t \mapsto C_kt^{b_k}$ is continuous, which gives the first inequality. Concretely, for channels $\Gamma \co (\M_k \ot \M_n)_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to (\M_k \ot \M_n)_*$ with binary error $t$, the channels $\rho \mapsto \Gamma(\tau \ot \rho)$ and $x \mapsto \Tr_{\M_k}(\Psi(x))$ have error at most $\max_j\|\Psi\Gamma(\sigma_j)-\sigma_j\|_1 \leq C_kt^{b_k}$ on $\mathcal E$, with the same memory $\cal{B}$. Taking the infimum over $\cal{B}$ with block sizes at most $m$ and using that $t \mapsto C_kt^{b_k}$ is nondecreasing and continuous gives the second inequality.
\end{proof}

Corollary~\ref{vn:cor-transfer} extends this proposition to experiments on arbitrary von Neumann algebras.

For the next corollary, recall the eight-state experiment $\mathcal{E}(\bd)$ of Definition~\ref{def:eight} associated with a pair $\bd = (b_1,b_2)$ of matrices, condition (G) of Section~\ref{sec:oh}, and the constant $\epsi_0 > 0$ of \cite[Theorem~14.5]{ArhA}.

\begin{cor}
\label{cor:binary-G-explicit}
For every sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G), the binary experiments $\mathcal{B}_j \ov{\mathrm{def}}{=} \mathcal{E}(\bd^{(j)})_{\mathrm{bin}}$, which consist of two densities of size $8n_j$, satisfy
\[
 \inf_{m \geq 1}\liminf_{j \to \infty}e_m(\mathcal{B}_j) \geq \Big(\frac{\epsi_0}{4C_8}\Big)^{1/b_8}
 .
\]
\end{cor}

Here $b_8$ and $C_8$ are the exact constants of Theorem~\ref{thm:far} and \eqref{eq:Ck}. For orientation, $b_8 \approx 0.28884$ and $C_8 \approx 1.302 \cdot 10^{24}$.

\begin{proof}
Fix $m \geq 1$. By Proposition~\ref{prop:transfer} with $k = 8$, $e_m(\mathcal{E}(\bd^{(j)})) \leq C_8e_m(\mathcal{B}_j)^{b_8}$, that is $e_m(\mathcal{B}_j) \geq \psi(e_m(\mathcal{E}(\bd^{(j)})))$ with $\psi(x) \ov{\mathrm{def}}{=} (\tfrac{x}{C_8})^{1/b_8}$. The function $\psi$ is continuous and nondecreasing on $[0,\infty)$, hence $\liminf_j\psi(x_j) = \psi(\liminf_jx_j)$ for bounded sequences $(x_j)$ of nonnegative numbers. Indeed $\inf_{j \geq J}\psi(x_j) = \psi(\inf_{j \geq J}x_j)$ for any integer $J \geq 1$, and we let $J \to \infty$. By Theorem~\ref{thm:qrate-em}, $\liminf_je_m(\mathcal{E}(\bd^{(j)})) \geq \tfrac{\epsi_0}{4}$. Hence $\liminf_je_m(\mathcal{B}_j) \geq \psi(\tfrac{\epsi_0}{4})$ for each $m$, and we take the infimum over $m$.
\end{proof}

\begin{remark}
\label{rem:binary-G}
\normalfont
1. The lower bound of Corollary~\ref{cor:binary-G-explicit} is the same for all sequences satisfying (G). It is a formula in terms of $\epsi_0$, which has not been evaluated numerically. Corollary~\ref{cor:binary-G} gives positivity for each limit. The qualitative continuity lemma immediately following its proof already gives a common positive lower bound via Lemma~\ref{lem:binary-transfer}. Theorem~\ref{thm:far} supplies the power dependence on the defect.

2. The binary experiment $\mathcal{B}_j$ consists of the two states $D$ and $B$ of size $8n_j$ built from the eight states of $\mathcal{E}(\bd^{(j)})$.

3. The padded coding of Corollary~\ref{cor:padding} uses nine labels and gives the lower bound $(\tfrac{\epsi_0}{4C_9^{\mathrm{com}}})^2$ with $C_9^{\mathrm{com}} \approx 2.54 \cdot 10^{27}$ (Proposition~\ref{prop:commuting}), for a different binary experiment on $\M_9 \ot \M_{n_j}$. We refer to Remark~\ref{rem:padding-compression}.
\end{remark}

\begin{remark}
\label{rem:literature-compression}
\normalfont
Binary incompressibility has earlier precedents. For every sufficiently large integer $n$, Song and Zong \cite[Theorem~1 p.~2]{SZ} give two equiprobable full-rank states in dimension $d = 4n$ for which compression to total output dimension $d' \leq d$ loses at least $c_{\mathrm{SZ}}(1-d'/d)^2$ bits of mutual information, with an absolute constant $c_{\mathrm{SZ}} > 0$. The dimension $d'$ includes every retained classical register. Their weighted rigidity lemma \cite[Lemma~4 p.~3]{SZ} assumes that the channel preserves the mean state exactly and admits a Kraus representation in which each Kraus operator has rank at most a given number. None of these assumptions is made here: Theorem~\ref{thm:far} concerns arbitrary channels and the specific pair $(D,B)$ built from an arbitrary experiment with $k$ states. For estimates of Stinespring blocks with costs depending on singular values we refer to the thesis of Kuroiwa \cite[Section 4.2, Lemmas 4.6 and 4.7, Theorems 4.8 and 4.9]{Kuroiwa21}, and for the robustness of exact fixed points, a different perturbation problem in which the channel and the state are both replaced by nearby ones, to Salzmann, Bergh and Datta \cite[Theorem 5.1]{SBD24}. None of these results is used in our proofs.
\end{remark}


\section{Classes with the exponent one half}
\label{sec:half}

In this section we keep the notation of Sections~\ref{sec:fourier-equations} and \ref{sec:power}. We show that the exponent $\tfrac12$ holds, with constants depending on $k$, as soon as one label is regular with respect to the mean (Theorem~\ref{thm:regular}), or as soon as the first modular harmonic of one endpoint label vanishes (Theorem~\ref{thm:end}), and that a spectral gap at one endpoint gives an exponent independent of $k$ (Corollary~\ref{cor:gap}). The first result yields a variant of the coding which has exponent $\tfrac12$ for every family (Corollary~\ref{cor:padding}). By Corollary~\ref{cor:outer-control}, in each case it suffices to estimate the outer coefficients $V_a^+$ and $V_b^-$. These results are extended to arbitrary von Neumann algebras in Subsections~\ref{vn:subsec-padded}, \ref{vn:subsec-end} and \ref{vn:subsec-regular}.

\subsection{One commuting label}
\label{subsec:commuting}

We begin with the simplest case, which already covers the padded coding. Put
\begin{equation}
\label{eq:B0}
 B_0 \ov{\mathrm{def}}{=} \frac{\sqrt3 y^2L(1)}{\frac{k(3-s)}{2}} .
\end{equation}

\begin{prop}
\label{prop:commuting}
Suppose that $\rho_{j_0}$ commutes with $\varphi$ for some $1 \leq j_0 \leq k$. If $\varphi$ is invertible, then
\[
 E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\cal{D}(B_0\sqrt\delta) .
\]
In general, $E \leq C_k^{\mathrm{com}}\sqrt\delta$ with $C_k^{\mathrm{com}} \ov{\mathrm{def}}{=} 2+c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(B_0)|_{\delta = 1}$.
\end{prop}

\begin{proof}
Suppose first that $\varphi$ is invertible. Then $X_{j_0} = \varphi^{-\frac12}\rho_{j_0}\varphi^{-\frac12}$ commutes with $\varphi$, so $J_{j_0}(u) = X_{j_0}-\tfrac k2$ does not depend on $u$, and $J_{j_0,l} = \mathbf{1}_{\{l = 0\}}(X_{j_0}-\tfrac k2)$ by \eqref{eq:orth}.

\emph{Pairs $(a,j_0)$ with $a \neq j_0$.} Let $Z$ be the triple of coefficients of $V(u)_{aj_0}$ and $\xi_l \ov{\mathrm{def}}{=} Z_l\varphi^{\frac12}$, $l \in I_0$, elements of the Hilbert space $\cal{H}$ of Subsection~\ref{subsec:triples}. Since $X_{j_0}$ commutes with $\varphi^{\frac12}$, \eqref{eq:fourier} gives for $l \in I_0$
\[
 \Delta_{aj_0,l}\varphi^{\frac12} = d_{aj_0}\xi_l+\xi_l\Big(X_{j_0}-\frac k2\Big)-\sum_{m \in I_0}J_{a,l-m}\xi_m .
\]
The map $(\xi_m)_{m \in I_0} \mapsto (\sum_mJ_{a,l-m}\xi_m)_{l \in I_0}$ has norm at most $\tfrac k2$ on $\cal{H}^3$, as shown in the proof of Lemma~\ref{lem:powers}, and right multiplication by $X_{j_0}-\tfrac k2$ has norm at most $\tfrac k2$. Indeed the first map is the compression of pointwise left multiplication by $J_a(u)$ along the isometry $(\xi_m)_{m \in I_0} \mapsto \sum_{m \in I_0}\e^{\i mku}\xi_m$ for the measure $h(u)\d u$, while $0 \leq X_{j_0} \leq kI_n$. Subtracting these two norm bounds from $|d_{aj_0}|$ leaves at least $2k-k/2-k/2 = k$. With $|d_{aj_0}| \geq 2k$ we obtain $k(\sum_l\|\xi_l\|_2^2)^{\frac12} \leq (\sum_{l \in I_0}\|\Delta_{aj_0,l}\|_\varphi^2)^{\frac12} \leq \sqrt3L(1)\sqrt\delta$ by \eqref{eq:fourier-bound}. Hence $\|Z_l\|_\varphi \leq \tfrac{\sqrt3L(1)}{k}\sqrt\delta \leq B_0\sqrt\delta$, since $\tfrac{k(3-s)}{2} \leq k \leq ky^2$.

\emph{Pairs $(j_0,b)$ with $b \neq j_0$.} Let $Z$ be the triple of coefficients of $V(u)_{j_0b}$ and put $\xi_l \ov{\mathrm{def}}{=} y^lZ_l\varphi^{\frac12}$. By \eqref{eq:contour-exact}, $y^lZ_mJ_{b,l-m}\varphi^{\frac12} = \xi_mJ'_{b,l-m}$ with $J'_{b,p}$ as in the proof of Lemma~\ref{lem:powers}. Hence
\[
 y^l\Delta_{j_0b,l}\varphi^{\frac12} = d_{j_0b}\xi_l-\Big(X_{j_0}-\frac k2\Big)\xi_l+\sum_{m \in I_0}\xi_mJ'_{b,l-m} \quad (l \in I_0) .
\]
The last map has norm at most $\tfrac{sk}{2}$ on $\cal{H}^3$ by the proof of Lemma~\ref{lem:powers}, so $(2k-\tfrac k2-\tfrac{sk}{2})(\sum_l\|\xi_l\|_2^2)^{\frac12} \leq (\sum_ly^{2l}L(l)^2\delta)^{\frac12} \leq \sqrt3yL(1)\sqrt\delta$. Since $\|Z_l\|_\varphi = y^{-l}\|\xi_l\|_2 \leq y\|\xi_l\|_2$, we get \[ \|Z_l\|_\varphi \leq y \cdot \frac{\sqrt3yL(1)\sqrt\delta}{\frac{k(3-s)}{2}} \ov{\eqref{eq:B0}}{=} B_0\sqrt\delta . \] Here the margin is $k(3-s)/2 > 0$. One factor $y$ comes from the right hand side of the weighted system and a second one from undoing the weight. Both orientations exist even for $k = 2$.

The pairs $(a,j_0)$ give $V_a^+$ for $a \neq j_0$ and $V_{j_0}^-$, and the pairs $(j_0,b)$ give $V_b^-$ for $b \neq j_0$ and $V_{j_0}^+$. Thus all outer coefficients satisfy the hypothesis of Corollary~\ref{cor:outer-control} with $F = B_0\sqrt\delta$, which gives the first inequality. For $\delta \leq 1$ we have $\delta \leq \sqrt\delta$ and $\cal{D}(B_0\sqrt\delta) \leq \cal{D}(B_0)|_{\delta=1}\sqrt\delta$, since $\cal{D}(F)$ is a sum of a multiple of $F$ and a multiple of $\sqrt\delta$. For $\delta > 1$ use $E \leq 2$. If $\varphi$ is singular, the families $\rho_j^\epsilon = (1-\epsilon)\rho_j+\epsilon\tfrac{I_n}{n}$ of Corollary~\ref{cor:faithful-reduction} still have $\rho_{j_0}^\epsilon$ commuting with their mean, and the bound $E \leq C_k^{\mathrm{com}}\sqrt\delta$ passes to the limit by Lemma~\ref{lem:continuity}.
\end{proof}

\subsection{A padded coding}
\label{subsec:padding}

The following variant of Definition~\ref{def:binary-coding} has exponent $\tfrac12$ for every family. It is a different coding: the auxiliary space has dimension $k+1$ and the two test states differ from $D$ and $B$.

\begin{defi}
\label{def:padded}
Let $\rho_1,\ldots,\rho_k \in \M_n$ be densities with mean $\varphi$, and put $\rho_{k+1} \ov{\mathrm{def}}{=} \varphi$. The family $(\rho_j)_{j=1}^{k+1}$ has mean $\varphi$. The padded coding of $(\rho_j)_{j=1}^k$ is the coding of Definition~\ref{def:binary-coding} applied to the $k+1$ densities $\rho_1,\ldots,\rho_k,\varphi$. We denote its states by $D^{\mathrm{pad}} = \tau_{k+1} \ot \varphi$ and $B^{\mathrm{pad}}$ on $\M_{k+1} \ot \M_n$, where $\tau_{k+1}$ is the density $\tau$ of Definition~\ref{def:binary-coding} for $k+1$ labels.
\end{defi}

\begin{cor}
\label{cor:padding}
Let $k \geq 2$. For all densities $\rho_1,\ldots,\rho_k \in \M_n$ and every channel $R$ on $(\M_{k+1} \ot \M_n)_*$,
\[
 \max_{1 \leq j \leq k}\|R(\tau_{k+1} \ot \rho_j)-\tau_{k+1} \ot \rho_j\|_1
 \leq C_{k+1}^{\mathrm{com}}\Big(\max_{x \in \{D^{\mathrm{pad}},B^{\mathrm{pad}}\}}\|R(x)-x\|_1\Big)^{\frac12} .
\]
\end{cor}

\begin{proof}
The label $k+1$ of the family $(\rho_1,\ldots,\rho_k,\varphi)$ commutes with its mean $\varphi$. Apply Proposition~\ref{prop:commuting} with $k+1$ labels and $j_0 = k+1$, and discard the label $k+1$ in the maximum.
\end{proof}

\begin{remark}
\label{rem:padding-compression}
\normalfont

1. The argument of Proposition~\ref{prop:transfer}, applied to the padded coding, gives $e_m(\mathcal E) \leq C_{k+1}^{\mathrm{com}}e_m(\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}})^{\frac12}$, where $\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}} = (D^{\mathrm{pad}},B^{\mathrm{pad}})$. Indeed a code for $\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}}$ with error $t$, preceded by the preparation of $\tau_{k+1}$ and followed by the partial trace over $\M_{k+1}$, recovers the first $k$ labels with error at most $C_{k+1}^{\mathrm{com}}t^{1/2}$ through the same memory. For a sequence satisfying (G) and the eight states $\mathcal{E}(\bd^{(j)})$, Theorem~\ref{thm:qrate-em} then gives $\inf_{m}\liminf_je_m(\mathcal{E}(\bd^{(j)})^{\mathrm{pad}}_{\mathrm{bin}}) \geq (\tfrac{\epsi_0}{4C_9^{\mathrm{com}}})^2$, as in the proof of Corollary~\ref{cor:binary-G-explicit}. Numerically $C_9^{\mathrm{com}} \approx 2.54 \cdot 10^{27}$. More precisely, for each $\zeta > 0$ take a code with binary defect less than $e_m(\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}})+\zeta$. Prepare the auxiliary state of dimension $k+1$, apply this code, and take the partial trace over the first factor. The intermediate memory algebra is unchanged. The error on the first $k$ labels is at most $C_{k+1}^{\mathrm{com}}(e_m(\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}})+\zeta)^{1/2}$. Let $\zeta \to 0^+$.

2. The constant $C_k^{\mathrm{com}}$ uses that all $2k$ outer coefficients are estimated directly in the proof of Proposition~\ref{prop:commuting}, without the zero sums of Lemma~\ref{lem:three-modes}, part 3.
\end{remark}

\subsection{One regular label}
\label{subsec:regular}

For a positive matrix $\varphi$ we denote by $\varphi^\dagger$ its Moore--Penrose inverse, that is the inverse of $\varphi$ on its support and zero on its kernel.

\begin{thm}
\label{thm:regular}
Let $k \geq 2$ and $\Lambda \geq 0$. There is a constant $C_{k,\Lambda} < \infty$, depending only on $k$ and $\Lambda$, with the following property. If $\|\rho_{j_0}\varphi^\dagger\| \leq \Lambda$ for one index $j_0$, then $E \leq C_{k,\Lambda}\sqrt\delta$ for every channel $R$. No assumption is made on the other labels.
\end{thm}

The proof uses the full set of equations \eqref{eq:fourier} for all integers $l$, organized as a convolution equation, truncated by Fej\'er weights and inverted by a polynomial identity. We first collect the operators involved. Let $\ell^2 \ov{\mathrm{def}}{=} \ell^2(\Z;\cal{H})$, with norm $\|\xi\|^2 = \sum_{l \in \Z}\|\xi_l\|_2^2$, and let $\ell_c \subset \ell^2$ be the subspace of finitely supported sequences. Let $\Phi \co \ell^2 \to \L^2(\R,h(u)\d u;\cal{H})$, $(\Phi\xi)(u) \ov{\mathrm{def}}{=} \sum_l\e^{\i lku}\xi_l$. The sum runs over $l \in \Z$ and converges in the indicated $\L^2$ space by orthogonality of its summands and square summability of the coefficients. By \eqref{eq:orth}, $\Phi$ is an isometry, and $(\Phi^*f)_l = \int_{\R}h(u)\e^{-\i lku}f(u)\d u$. For a bounded continuous function $F$ on $\R$ with values in $\M_n$ we put
\[
 \cal{L}_F \ov{\mathrm{def}}{=} \Phi^*\big(f \mapsto (F \ot I_{\cal{K}})f\big)\Phi ,\qquad
 \cal{R}_F \ov{\mathrm{def}}{=} \Phi^*\big(f \mapsto fF\big)\Phi .
\]
These are bounded operators on $\ell^2$ with $\|\cal{L}_F\|,\|\cal{R}_F\| \leq \sup_u\|F(u)\|$. The operator $\cal{L}_F$ is selfadjoint if $F(u)$ is selfadjoint for every $u$. For $\xi \in \ell_c$ they act by convolution: $(\cal{L}_F\xi)_l = \sum_m\widehat{F}(l-m)\xi_m$ and $(\cal{R}_F\xi)_l = \sum_m\xi_m\widehat{F}(l-m)$. Here $\widehat F(p) = \int_{\R}h(u)\e^{-\i pku}F(u)\d u$, and left multiplication includes the identity on $\cal{K}$. Left and right multiplications commute. For finite convolutions the products in either order are equal after interchanging two finite sums. For bounded convolutions of infinite support the same conclusion follows by taking the strong limits of the finite averages below, first in one factor and then in the other.

Let $D_y$ be the diagonal operator $(D_y\xi)_l \ov{\mathrm{def}}{=} y^l\xi_l$ on its maximal domain $\{\xi \in \ell^2 : \sum_{l \in \Z} y^{2l}\|\xi_l\|_2^2 < \infty\}$, and define $D_y^{-1}$ similarly with $y^{-1}$. These operators are unbounded. The operator $D_y$ is positive, selfadjoint and injective. If $\eta = D_y\xi$ with $\xi$ in the domain of $D_y$, then $(y^{-l}\eta_l)_{l \in \Z} = \xi$ belongs to $\ell^2$, and conversely each $\eta \in \ell^2$ with $\sum_{l \in \Z}y^{-2l}\|\eta_l\|_2^2 < \infty$ is of this form. Hence the range of $D_y$ is the domain of $D_y^{-1}$ and the two operators are inverse to each other, as the notation suggests. Both domains contain $\ell_c$, and each of the two operators maps $\ell_c$ onto $\ell_c$. For a bounded operator $\cal{O}$ on $\ell^2$, the product $D_y\cal{O}D_y^{-1}$ is defined on the vectors $\xi$ of the domain of $D_y^{-1}$ such that $\cal{O}D_y^{-1}\xi$ belongs to the domain of $D_y$. For a convolution $\cal{O}$ with coefficients $(\cal{O}_p)_{p \in \Z}$ and $\xi \in \ell_c$ the formal coordinates of $D_y\cal{O}D_y^{-1}\xi$ are
\[
 y^l \sum_{m \in \Z} \cal{O}_{l-m}y^{-m}\xi_m
 = \sum_{m \in \Z} y^{l-m}\cal{O}_{l-m}\xi_m .
\]
They define the indicated product precisely when the resulting sequence is square summable. This holds in particular if the coefficients $y^p\cal{O}_p$ are those of a bounded convolution, in which case that convolution extends the product from $\ell_c$. Boundedness of $\cal{O}$ alone would not suffice. For instance, scalar coefficients $y^{-p}$ for $p \geq 0$ and zero otherwise are summable, whereas the weighted column at zero has infinitely many entries equal to one.

\emph{Fej\'er averages.} For an integer $N \geq 2$ let $w_p \ov{\mathrm{def}}{=} (1-\tfrac{|p|}{N})_+$ and $\Theta_N(t) \ov{\mathrm{def}}{=} \tfrac{1}{2\pi N}|\sum_{j=0}^{N-1}\e^{\i jt}|^2$ for $t \in [0,2\pi]$. Then $\Theta_N \geq 0$ and $\int_0^{2\pi}\Theta_N(t)\e^{\i pt}\d t = \tfrac{1}{N}\card\{(j,j') \in \{0,\ldots,N-1\}^2 : j'-j = p\} = w_p$. Let $(U_t\xi)_l \ov{\mathrm{def}}{=} \e^{\i lt}\xi_l$. For a bounded operator $\cal{O}$ on $\ell^2$ put $\cal{O}^{(N)} \ov{\mathrm{def}}{=} \int_0^{2\pi}\Theta_N(t)U_t\cal{O}U_t^*\d t$. This is a strong operator integral, since $t \mapsto U_t$ is strongly continuous by dominated convergence. Moreover $\cal{O}^{(N)} \to \cal{O}$ strongly as $N \to \infty$. Indeed for fixed $\xi$ use continuity of $U_t\cal{O}U_t^*\xi$ at zero modulo $2\pi$, and on $[\epsilon,2\pi-\epsilon]$, $0 < \epsilon < \pi$, the geometric sum gives $\Theta_N(t) \leq 1/(2\pi N\sin^2(\epsilon/2))$. Then $\|\cal{O}^{(N)}\| \leq \|\cal{O}\|$, $\cal{O}^{(N)}$ is selfadjoint if $\cal{O}$ is, and if $\cal{O}$ acts on $\ell_c$ by convolution with coefficients $(\cal{O}_p)$, then $\cal{O}^{(N)}$ acts on $\ell_c$ by convolution with the finitely supported coefficients $(w_p\cal{O}_p)$, since $U_t\cal{O}U_t^*$ is the convolution with coefficients $(\e^{\i pt}\cal{O}_p)$. In particular $\cal{O}^{(N)}$ maps $\ell_c$ into $\ell_c$, and $(D_y^\nu\cal{O}D_y^{-\nu})^{(N)} = D_y^\nu\cal{O}^{(N)}D_y^{-\nu}$ on $\ell_c$ for $\nu \in \{0,1\}$ whenever the conjugation on the left has the bounded extension just described. Indeed both coefficients are $w_p y^{\nu p}\cal{O}_p$.

\emph{Two polynomials.} For a positive integer $m_\star$ put $v(x) \ov{\mathrm{def}}{=} \tfrac{1+4x}{5}$ and
\[
 p_1(x) \ov{\mathrm{def}}{=} \sum_{i=3m_\star}^{7m_\star}\binom{7m_\star}{i}v(x)^i\big(1-v(x)\big)^{7m_\star-i} ,\qquad
 p_2(z) \ov{\mathrm{def}}{=} 1-p_1(1-z) .
\]
The polynomial $p_1(x)-p_1(1-z)$ in the variables $x,z$ vanishes on the line $x+z = 1$. Writing $p_1(X)-p_1(Y) = (X-Y)\tilde p(X,Y)$ with a polynomial $\tilde p$, we obtain the identity of polynomials
\begin{equation}
\label{eq:poly-identity}
 1 = p_1(x)+p_2(z)+(1-x-z)p_3(x,z) ,\qquad p_3(x,z) \ov{\mathrm{def}}{=} \tilde p(x,1-z) .
\end{equation}
Indeed $1-p_1(x)-p_2(z) = p_1(1-z)-p_1(x) = -(x-(1-z))\tilde p(x,1-z)$.
For $\Upsilon \geq 1$ we write $\|p_3\|_\Upsilon \ov{\mathrm{def}}{=} \sum_{\alpha,\beta}|c_{\alpha\beta}|\Upsilon^{\alpha+\beta}$ if $p_3(x,z) = \sum_{\alpha,\beta}c_{\alpha\beta}x^\alpha z^\beta$. If $X$ and $Z$ are commuting operators with $\|X\|,\|Z\| \leq \Upsilon$, then $\|p_3(X,Z)\| \leq \|p_3\|_\Upsilon$.

\begin{lemma}
\label{lem:binomial}
Let $X$ be a selfadjoint operator with $\|X\| \leq \tfrac14$ and $Z$ an operator with $\|Z\| \leq \tfrac s4$. Then $\|p_1(X)\| \leq 0.99^{m_\star}$ and $\|p_2(Z)\| \leq (\tfrac23)^{m_\star}$.
\end{lemma}

\begin{proof}
Write $P_\star(v) \ov{\mathrm{def}}{=} \sum_{i=3m_\star}^{7m_\star}\binom{7m_\star}{i}v^i(1-v)^{7m_\star-i}$. For $0 \leq v \leq \tfrac25$, multiplying each term by $(\tfrac98)^{i-3m_\star} \geq 1$ and completing the binomial sum,
\[
 0 \leq P_\star(v) \leq \Big(\frac89\Big)^{3m_\star}\Big(\frac{9v}{8}+1-v\Big)^{7m_\star}
 \leq \Big(\frac89\Big)^{3m_\star}\Big(\frac{21}{20}\Big)^{7m_\star} \leq 0.99^{m_\star} ,
\]
since $(\tfrac{21}{20})^7(\tfrac89)^3 = 0.98825\ldots$. The spectrum of $v(X)$ lies in $[0,\tfrac25]$ and $p_1(X) = P_\star(v(X))$, so the spectral theorem gives the first bound. Since $\sum_{i=0}^{7m_\star}\binom{7m_\star}{i}v^i(1-v)^{7m_\star-i} = 1$ and $v(1-z) = 1-\tfrac{4z}{5}$,
\[
 p_2(Z) = \sum_{i=0}^{3m_\star-1}\binom{7m_\star}{i}\Big(I-\frac{4Z}{5}\Big)^i\Big(\frac{4Z}{5}\Big)^{7m_\star-i} .
\]
Here $\|I-\tfrac{4Z}{5}\| \leq 1+\tfrac{s}{5} \leq 1.23$ and $\|\tfrac{4Z}{5}\| \leq \tfrac s5 \leq 0.23$, because $s < \tfrac87$ and $\tfrac{8}{35} < 0.23$. Multiplying each term by $7^{3m_\star-i} \geq 1$,
\[
 \|p_2(Z)\| \leq 7^{3m_\star}\sum_{i=0}^{7m_\star}\binom{7m_\star}{i}\Big(\frac{1.23}{7}\Big)^i0.23^{7m_\star-i}
 = \Big(7^3\Big(0.23+\frac{1.23}{7}\Big)^7\Big)^{m_\star} \leq \Big(\frac23\Big)^{m_\star} ,
\]
since $7^3(0.23+\tfrac{1.23}{7})^7 = 0.6206\ldots$.
\end{proof}

From now on we fix the smallest positive integer $m_\star$ with $0.99^{m_\star} \leq \tfrac14$ and $(\tfrac23)^{m_\star} \leq \tfrac{\e^{-k}}{4} = \tfrac{1}{4y^2}$. It depends only on $k$.

\begin{proof}[of Theorem~\ref{thm:regular}]
\emph{Step 1: setting.} Suppose first that $\varphi$ is invertible, so that $\|\rho_{j_0}\varphi^{-1}\| \leq \Lambda$. Put
\[
 \Upsilon \ov{\mathrm{def}}{=} 1+\frac{s(\Lambda+\frac k2)}{2k} \geq 1 .
\]
Fix a pair $a \neq b$ with $j_0 \in \{a,b\}$, put $d = d_{ab}$, and let $\nu \ov{\mathrm{def}}{=} 0$ if $b = j_0$ and $\nu \ov{\mathrm{def}}{=} 1$ if $a = j_0$. Let $Z$ be the triple of coefficients of $V(u)_{ab}$, extended by $Z_l = 0$ for $|l| \geq 2$, and define $\xi \in \ell_c$ and $\chi \in \ell^2$ by
\[
 \xi_l \ov{\mathrm{def}}{=} Z_l\varphi^{\frac12} ,\qquad
 \chi_l \ov{\mathrm{def}}{=} \frac{1}{d}\Delta_{ab,l}\varphi^{\frac12} \qquad (l \in \Z) .
\]
Let $\cal{A} \ov{\mathrm{def}}{=} \cal{L}_{J_a/d}$ and $\cal{B} \ov{\mathrm{def}}{=} \cal{R}_{-J_b(\cdot+\i/2)/d}$, where $J_b(u+\tfrac{\i}{2}) = \varphi^{\i u}(\varphi^{-1}\rho_b-\tfrac k2)\varphi^{-\i u}$ by \eqref{eq:J-shift}. Since $Z_mJ_{b,p}\varphi^{\frac12} = \xi_m\varphi^{-\frac12}J_{b,p}\varphi^{\frac12}$ and $\varphi^{-\frac12}J_{b,p}\varphi^{\frac12} = \int_{\R}h(u)\e^{-\i pku}J_b(u+\tfrac{\i}{2})\d u$, the equations \eqref{eq:fourier} for all $l \in \Z$, multiplied on the right by $\tfrac1d\varphi^{\frac12}$, read
\begin{equation}
\label{eq:convolution-equation}
 \chi = (I-\cal{A}-\cal{B})\xi .
\end{equation}

\emph{Step 2: bounds after rescaling.} The operator $\cal{A}$ is selfadjoint with $\|\cal{A}\| \leq \tfrac{k}{2|d|} \leq \tfrac14$. By \eqref{eq:contour-exact}, on $\ell_c$ the operators $D_y\cal{A}D_y^{-1}$ and $D_y\cal{B}D_y^{-1}$ coincide with $\cal{L}_{\kappa J_a(\cdot-\i/2)/d}$ and $\cal{R}_{-\kappa J_b/d}$ respectively, where $\kappa(u) = \tfrac{h(u-\i/2)}{h(u)}$ satisfies $|\kappa| \leq s$, and where $J_a(u-\tfrac{\i}{2}) = \varphi^{\i u}(\rho_a\varphi^{-1}-\tfrac k2)\varphi^{-\i u}$. More explicitly, \eqref{eq:contour-exact} identifies the weighted coefficients before we take the product of operators. Both displayed multipliers are bounded for the fixed invertible matrix $\varphi$, so their compressed multiplication operators provide the required square summability on $\ell_c$. We denote by $\cal{A}_\nu$ and $\cal{B}_\nu$ the bounded operators which coincide with $D_y^\nu\cal{A}D_y^{-\nu}$ and $D_y^\nu\cal{B}D_y^{-\nu}$ on $\ell_c$. We claim
\begin{equation}
\label{eq:Upsilon}
 \|\cal{A}_\nu\| \leq \Upsilon-1 ,\qquad \|I-\cal{A}_\nu\| \leq \Upsilon ,\qquad \|\cal{B}_\nu\| \leq \Upsilon ,\qquad \|\cal{B}_1\| \leq \frac{s}{4} .
\end{equation}
Recall $|d| \geq 2k$, $s \geq 1$ and $\Upsilon-1 = \tfrac{s(\Lambda+k/2)}{2k}$. If $\nu = 0$, then $b = j_0$ and $\|\varphi^{-1}\rho_b\| = \|(\rho_b\varphi^{-1})^*\| \leq \Lambda$, so $\|\cal{B}_0\| \leq \tfrac{\Lambda+k/2}{|d|} \leq \Upsilon-1$, while $\|\cal{A}_0\| \leq \tfrac{k}{2|d|} \leq \Upsilon-1$. If $\nu = 1$, then $a = j_0$ and $\|\cal{A}_1\| \leq \tfrac{s(\Lambda+k/2)}{|d|} \leq \Upsilon-1$. In both cases $\|\cal{B}_1\| \leq \tfrac{sk}{2|d|} \leq \tfrac s4 < 1 \leq \Upsilon$. The second inequality in \eqref{eq:Upsilon} follows from the first one.

\emph{Step 3: Fej\'er truncation.} Let $N \geq 2$ be an integer and put $A \ov{\mathrm{def}}{=} \cal{A}^{(N)}$, $B' \ov{\mathrm{def}}{=} \cal{B}^{(N)}$. They are finite convolutions, they commute, $A$ is selfadjoint with $\|A\| \leq \tfrac14$, and the bounded operators $A_\nu,B'_\nu$ which coincide with $D_y^\nu AD_y^{-\nu}$ and $D_y^\nu B'D_y^{-\nu}$ on $\ell_c$ are the Fej\'er averages of $\cal{A}_\nu$ and $\cal{B}_\nu$, hence satisfy the bounds \eqref{eq:Upsilon}, and $\|B'_1\| \leq \tfrac s4$. Put $q_N \ov{\mathrm{def}}{=} (I-A-B')\xi \in \ell_c$ and $(w \odot \chi)_l \ov{\mathrm{def}}{=} w_l\chi_l$. We claim
\begin{equation}
\label{eq:fejer-error}
 \|D_y^\nu(q_N-w \odot \chi)\| \leq \frac{2\sqrt3 \Upsilon}{N}\|D_y^\nu\xi\| .
\end{equation}
By \eqref{eq:convolution-equation}, $\chi_l = \xi_l-\sum_m(\cal{A}_{l-m}+\cal{B}_{l-m})\xi_m$, where $(\cal{A}_p)$ and $(\cal{B}_p)$ are the convolution coefficients. Since $\xi_l = 0$ for $l \notin I_0$ and $w_0 = 1$,
\begin{align*}
 (q_N-w \odot \chi)_l &= (1-w_l)\xi_l+\sum_{m \in I_0}(w_l-w_{l-m})(\cal{A}_{l-m}+\cal{B}_{l-m})\xi_m\\
 &= \sum_{m \in I_0}(w_l-w_{l-m})\big((\cal{A}-I+\cal{B})(\delta_m \ot \xi_m)\big)_l ,
\end{align*}
where $\delta_m \ot \xi_m \in \ell_c$ is the sequence with $\xi_m$ at the place $m$ and zero elsewhere. For each $m \in I_0$ the scalars $w_l-w_{l-m}$ have modulus at most $\tfrac1N$ and vanish for $|l| > N+1$. Multiplying the $l$-th coordinate by $y^{\nu l} = y^{\nu(l-m)}y^{\nu m}$, the $m$-th term becomes the coordinatewise product of $(w_l-w_{l-m})_l$ with $(\cal{A}_\nu-I+\cal{B}_\nu)(\delta_m \ot y^{\nu m}\xi_m)$. By \eqref{eq:Upsilon} its norm is at most $\tfrac{2\Upsilon}{N}y^{\nu m}\|\xi_m\|_2$. Summing over $m \in I_0$ and using the Cauchy--Schwarz inequality gives \eqref{eq:fejer-error}.

\emph{Step 4: inversion.} By \eqref{eq:poly-identity} in the commutative algebra generated by $A$ and $B'$,
\[
 \xi = p_1(A)\xi+p_2(B')\xi+p_3(A,B')q_N .
\]
Let $P_{I_0}$ be the projection onto the coordinates $l \in I_0$, so that $P_{I_0}\xi = \xi$. By Lemma~\ref{lem:binomial}, $\|P_{I_0}p_1(A)\xi\| \leq \tfrac14\|\xi\|$. The finite convolutions preserve $\ell_c$ under each multiplication in these polynomials. On $\ell_c$ we have $p_2(B') = D_y^{-1}p_2(B'_1)D_y$, and $\|P_{I_0}D_y^{-1}\eta\| \leq y\|\eta\|$, $\|D_y\xi\| \leq y\|\xi\|$ since only the coordinates $|l| \leq 1$ occur. Hence, by Lemma~\ref{lem:binomial} and the choice of $m_\star$, $\|P_{I_0}p_2(B')\xi\| \leq y \cdot \tfrac{1}{4y^2} \cdot y\|\xi\| = \tfrac14\|\xi\|$. Similarly $p_3(A,B')q_N = D_y^{-\nu}p_3(A_\nu,B'_\nu)D_y^\nu q_N$, so that $\|P_{I_0}p_3(A,B')q_N\| \leq y\|p_3\|_\Upsilon\|D_y^\nu q_N\|$. By \eqref{eq:fejer-error} and $\|D_y^\nu\xi\| \leq y\|\xi\|$,
\[
 \|\xi\| \leq \frac12\|\xi\|+y\|p_3\|_\Upsilon\|D_y^\nu(w \odot \chi)\|+\frac{2\sqrt3 \Upsilon y^2\|p_3\|_\Upsilon}{N}\|\xi\| .
\]
Choose $N \ov{\mathrm{def}}{=} \max\{2,\lceil8\sqrt3 y^2\Upsilon\|p_3\|_\Upsilon\rceil\}$, which depends only on $k$ and $\Lambda$. Then the last coefficient is at most $\tfrac14$, and
\[
 \|\xi\| \leq 4y\|p_3\|_\Upsilon\Big(\sum_{|l| < N}y^{2\nu l}\|\chi_l\|_2^2\Big)^{\frac12}
 \leq \frac{4y\|p_3\|_\Upsilon\sqrt{2N-1} y^{N-1}L(N-1)}{2k}\sqrt\delta \ov{\mathrm{def}}{=} \beta_{k,\Lambda}\sqrt\delta ,
\]
by \eqref{eq:fourier-bound}, $|d| \geq 2k$ and the monotonicity of $L(l)$ in $|l|$.

\emph{Step 5: conclusion.} Since $\|Z_l\|_\varphi = \|\xi_l\|_2 \leq \|\xi\|$, the pairs $(a,j_0)$, $a \neq j_0$, whose coefficients are $Z_1 = V_a^+$ and $Z_{-1} = V_{j_0}^-$, give $\|V_a^+\|_\varphi,\|V_{j_0}^-\|_\varphi \leq \beta_{k,\Lambda}\sqrt\delta$, and the pairs $(j_0,b)$, $b \neq j_0$, whose coefficients are $Z_1 = V_{j_0}^+$ and $Z_{-1} = V_b^-$, give $\|V_b^-\|_\varphi,\|V_{j_0}^+\|_\varphi \leq \beta_{k,\Lambda}\sqrt\delta$, as in the proof of Proposition~\ref{prop:commuting}. Corollary~\ref{cor:outer-control} with $F = \beta_{k,\Lambda}\sqrt\delta$ gives $E \leq C^{\mathrm{inv}}_{k,\Lambda}\sqrt\delta$ for $\delta \leq 1$, with $C^{\mathrm{inv}}_{k,\Lambda} \ov{\mathrm{def}}{=} c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(\beta_{k,\Lambda})|_{\delta=1}$, which is nondecreasing in $\Lambda$. Indeed $\Upsilon$ is nondecreasing in $\Lambda$, hence so are $\|p_3\|_\Upsilon$, $N$ and $\beta_{k,\Lambda}$. For $\delta > 1$ we use $E \leq 2 \leq 2k^2 \leq C^{\mathrm{inv}}_{k,\Lambda}\sqrt\delta$.

\emph{Step 6: singular means.} Let $e = \varphi^\dagger\varphi$ be the support projection of $\varphi$. Since $\rho_{j_0} \leq k\varphi$, we have $\rho_{j_0} = \rho_{j_0}e = \rho_{j_0}\varphi^\dagger\varphi$. For $0 < \epsilon < 1$ let $\rho_j^\epsilon$ and $\varphi^\epsilon = (1-\epsilon)\varphi+\epsilon\tfrac{I_n}{n}$ be as in Corollary~\ref{cor:faithful-reduction}. The matrices $\varphi$ and $(\varphi^\epsilon)^{-1}$ commute, $\|\varphi(\varphi^\epsilon)^{-1}\| \leq \tfrac{1}{1-\epsilon}$ and $\|\tfrac{\epsilon}{n}(\varphi^\epsilon)^{-1}\| \leq 1$. Hence
\[
 \|\rho_{j_0}^\epsilon(\varphi^\epsilon)^{-1}\| \leq (1-\epsilon)\|\rho_{j_0}\varphi^\dagger\|\|\varphi(\varphi^\epsilon)^{-1}\|+\Big\|\frac{\epsilon}{n}(\varphi^\epsilon)^{-1}\Big\| \leq \Lambda+1 .
\]
The invertible case gives $E^\epsilon \leq \max(C^{\mathrm{inv}}_{k,\Lambda+1},2)\sqrt{\delta^\epsilon}$, and Lemma~\ref{lem:continuity} gives the theorem with $C_{k,\Lambda} \ov{\mathrm{def}}{=} \max(C^{\mathrm{inv}}_{k,\Lambda+1},2)$.
\end{proof}

\begin{remark}
\label{rem:regular-examples}
\normalfont
1. If $\rho_{j_0}$ commutes with $\varphi$, then $\|\rho_{j_0}\varphi^\dagger\| \leq k$, since $\rho_{j_0} \leq k\varphi$. Proposition~\ref{prop:commuting} gives a much smaller constant in this case, since it avoids the polynomial of high degree of Lemma~\ref{lem:binomial}.

2. Suppose that $\varphi$ is invertible and that the modular frequencies of $X_{j_0}$ are at most $\Omega \geq 0$, that is $\pi_iX_{j_0}\pi_{i'} = 0$ whenever $\log d_i-\log d_{i'} > \Omega$, in the notation preceding \eqref{eq:J-basic}. Then $\|\rho_{j_0}\varphi^{-1}\| \leq k\e^{\Omega/2}$, so that Theorem~\ref{thm:regular} applies with $\Lambda = k\e^{\Omega/2}$. Indeed, fix unit vectors $\eta,\zeta$ and put $f(z) \ov{\mathrm{def}}{=} \e^{-\i\Omega z}\la\varphi^{\i z}X_{j_0}\varphi^{-\i z}\eta,\zeta\ra$ for $z \in \Cbb$. This is a finite sum of terms $c \e^{\i z(\omega-\Omega)}$ with $\omega \leq \Omega$, hence an entire function which is bounded on the closed lower half-plane $\{\Im z \leq 0\}$, where $|\e^{\i z(\omega-\Omega)}| = \e^{\Im z(\Omega-\omega)} \leq 1$. On the real line, $|f(u)| \leq \|X_{j_0}\| \leq k$. For $\epsilon > 0$ the function $f(z)/(1+\i\epsilon z)$ is holomorphic on the lower half-plane, tends to zero at infinity there since $|1+\i\epsilon z| \geq \max(1,\epsilon|z|-1)$ when $\Im z \leq 0$, and is bounded by $k$ on the real line. By the maximum principle on large half-discs, $|f(z)| \leq k|1+\i\epsilon z|$ for $\Im z \leq 0$, and letting $\epsilon \to 0$ gives $|f(z)| \leq k$. At $z = -\tfrac{\i}{2}$ we have $f(-\tfrac{\i}{2}) = \e^{-\Omega/2}\la\varphi^{\frac12}X_{j_0}\varphi^{-\frac12}\eta,\zeta\ra$, and $\varphi^{\frac12}X_{j_0}\varphi^{-\frac12} = \rho_{j_0}\varphi^{-1}$.

3. The hypothesis concerns a single label. In the proof the regular label serves twice: it bounds the right action in the columns $(a,j_0)$, and, after the rescaling $D_y$, the left action in the rows $(j_0,b)$. The Fej\'er truncation is needed because the equations \eqref{eq:fourier} for large $|l|$ have errors growing like $y^{|l|}$.

4. We describe the dependence of the constant on $\Lambda$. By trace duality, $1 = \Tr\rho_{j_0} = \Tr(\rho_{j_0}\varphi^\dagger\varphi) \leq \|\rho_{j_0}\varphi^\dagger\|$, so the hypothesis of Theorem~\ref{thm:regular} is never satisfied with $\Lambda < 1$. The polynomial $p_3$ has total degree at most $7m_\star-1$. Since $\Upsilon \geq 1$, we have $\|p_3\|_\Upsilon \leq \Upsilon^{7m_\star-1}\|p_3\|_1$, hence $N \leq c_k\Upsilon^{7m_\star}$ with a constant $c_k$ depending only on $k$. By \eqref{eq:Ll}, $y^{N-1}L(N-1)$ is the product of $y^{2N} = \e^{kN}$ and of a constant depending only on $k$. Since $\|p_3\|_\Upsilon \leq N$ by the choice of $N$, we obtain $\log\beta_{k,\Lambda} \leq kN+\tfrac32\log N+c'_k$, where $c'_k$ depends only on $k$. Consequently
\[
 C_{k,\Lambda} \leq \exp\big(c''_k(1+\Lambda)^{7m_\star}\big)
\]
with $c''_k$ depending only on $k$. For $2 \leq k \leq 54$ the definition gives $m_\star = 138$. Thus the regularity of the label affects the constant and not the exponent, but this constant is not of practical size. We do not claim that this growth in $\Lambda$ is necessary.
\end{remark}

\subsection{A missing harmonic at an endpoint}
\label{subsec:end}

When $\varphi$ is singular we compute $X_j$, $J_j$ and $J_{j,l}$ on the support of $\varphi$, where the restriction of $\varphi$ is invertible.

\begin{thm}
\label{thm:end}
Let $k \geq 2$. There is a constant $C_k^{\mathrm{end}} < \infty$ depending only on $k$ with the following property. If $J_{b,1} = 0$ for at least one endpoint $b \in \{1,k\}$, then $E \leq C_k^{\mathrm{end}}\sqrt\delta$ for every channel $R$. The condition $J_{b,1} = 0$ holds if and only if all modular frequencies of $X_b$ belong to $k\Z \setminus \{-k,k\}$, for instance if they all belong to $2k\Z$.
\end{thm}

\begin{proof}
\emph{The frequency condition.} In the notation preceding \eqref{eq:J-basic}, $\pi_iJ_{b,1}\pi_{i'} = \widehat{h}(\omega_{ii'}-k)\pi_i(X_b-\tfrac k2)\pi_{i'}$ with $\omega_{ii'} = \log d_i-\log d_{i'}$. By Lemma~\ref{lem:h}, $\widehat{h}(\zeta) = 0$ if and only if $\zeta \in k\Z \setminus \{0\}$. The diagonal blocks have $\omega_{ii} = 0$ and $\widehat{h}(-k) = 0$. Hence $J_{b,1} = 0$ if and only if $\omega_{ii'} \in k\Z \setminus \{k\}$ whenever $\pi_iX_b\pi_{i'} \neq 0$. Since $X_b$ is selfadjoint, $\pi_{i'}X_b\pi_i = (\pi_iX_b\pi_{i'})^*$ and $\omega_{i'i} = -\omega_{ii'}$, so this is equivalent to the stated condition. Moreover $J_{b,-1} = J_{b,1}^* = 0$.

For $k \leq 4$ the theorem follows from Theorem~\ref{thm:far}, since $b_k = \tfrac12$. Let $k \geq 5$, suppose first that $\varphi$ is invertible and $\delta \leq 1$, and put
\[
 t \ov{\mathrm{def}}{=} \frac{2L(1)\sqrt\delta}{k} ,\quad
 W \ov{\mathrm{def}}{=} \max_{a \neq b}\|V_a^+\|_\varphi ,\quad
 U \ov{\mathrm{def}}{=} \max_{a \neq b}\|V_{ab}^0\|_\varphi ,\quad
 V_\circ \ov{\mathrm{def}}{=} \|V_b^-\|_\varphi .
\]
We use $s < \tfrac87$, $s\e^{-k} < 0.01$ and $\tfrac{2|d_{ab}|}{k} = 4|b-a| \geq 4$ for $a \neq b$.

\emph{Step 1: the column $b$.} Let $a \neq b$. By \eqref{eq:fourier-explicit} at $l = 0$ and $J_{b,\pm1} = 0$,
\[
 d_{ab}V_{ab}^0 = \Delta_{ab,0}-V_{ab}^0J_{b,0}+J_{a,0}V_{ab}^0+J_{a,-1}V_a^++J_{a,1}V_b^- .
\]
By \eqref{eq:contour} and \eqref{eq:fourier-bound}, $|d_{ab}|\|V_{ab}^0\|_\varphi \leq L(0)\sqrt\delta+(1+s)\tfrac k2\|V_{ab}^0\|_\varphi+\tfrac k2W+\tfrac k2V_\circ$. Dividing by $\tfrac k2$ and using $L(0) \leq L(1)$ we obtain $(3-s)U \leq t+W+V_\circ$. At $l = 1$, \eqref{eq:fourier-explicit} and $J_{b,1} = 0$ give
\[
 d_{ab}V_a^+ = \Delta_{ab,1}-V_a^+J_{b,0}+J_{a,0}V_a^++J_{a,1}V_{ab}^0-V_b^-J_{b,2}+J_{a,2}V_b^- ,
\]
and $\|V_b^-J_{b,2}\|_\varphi \leq \tfrac{sk}{2}y^{-2}V_\circ = \tfrac{sk}{2}\e^{-k}V_\circ$ by \eqref{eq:contour}. Hence $(3-s)W \leq t+U+(1+s\e^{-k})V_\circ$. With $m_\circ \ov{\mathrm{def}}{=} \max(U,W)$, the two inequalities give $(3-s)m_\circ \leq t+m_\circ+1.01V_\circ$, hence
\begin{equation}
\label{eq:end-column}
 \max(U,W) \leq \frac{t+1.01V_\circ}{2-s} \leq \frac76(t+1.01V_\circ) \leq 1.2(t+V_\circ) .
\end{equation}

\emph{Step 2: the averaged equation.} For every $a$, including $a = b$, \eqref{eq:fourier-explicit} at $l = -1$ reads
\[
 \Delta_{ab,-1} = d_{ab}V_b^-+\big(V_a^+J_{b,-2}-J_{a,-2}V_a^+\big)+\big(V_{ab}^0J_{b,-1}-J_{a,-1}V_{ab}^0\big)+\big(V_b^-J_{b,0}-J_{a,0}V_b^-\big) .
\]
We sum over $a = 1,\ldots,k$. We have $\sum_ad_{ab} = 2k(kb-\tfrac{k(k+1)}{2}) = kg_b$ with $g_b \ov{\mathrm{def}}{=} 2k(b-\tfrac{k+1}{2})$, $\sum_aV_a^+J_{b,-2} = 0$ by Lemma~\ref{lem:three-modes}, part 3, $V_{ab}^0J_{b,-1} = 0$, and $\sum_aJ_{a,0} = k(1-\tfrac k2)I_n$ by \eqref{eq:J-basic}. Moreover, for $a = b$ the term $J_{b,-1}V_{bb}^0$ vanishes, so the diagonal coefficient $V_{bb}^0$, on which we have no information, does not occur. We obtain
\[
 V_b^-\big(\gamma_bI_n+J_{b,0}\big) = \frac1k\sum_{a=1}^k\big(\Delta_{ab,-1}+J_{a,-2}V_a^++J_{a,-1}V_{ab}^0\big) ,\qquad
 \gamma_b \ov{\mathrm{def}}{=} g_b+\frac k2-1 .
\]
Since $b$ is an endpoint, $|g_b| = k(k-1)$. Explicitly $\gamma_k = k^2-\tfrac k2-1$ and $\gamma_1 = -\big(k^2-\tfrac{3k}{2}+1\big)$, and $\big(k^2-\tfrac k2-1\big)-\big(k^2-\tfrac{3k}{2}+1\big) = k-2 \geq 0$. In both cases $|\gamma_b| \geq k^2-\tfrac{3k}{2}+1$. By \eqref{eq:contour}, the left-hand side has $\|\cdot\|_\varphi$ at least $(|\gamma_b|-\tfrac{sk}{2})V_\circ$. On the right, $\|V_b^+\|_\varphi \leq (k-1)W$ by Lemma~\ref{lem:three-modes}, part 3, so $\sum_a\|J_{a,-2}V_a^+\|_\varphi \leq \tfrac k2 \cdot 2(k-1)W$ and $\sum_a\|J_{a,-1}V_{ab}^0\|_\varphi \leq \tfrac k2(k-1)U$, the term $a = b$ being zero. By \eqref{eq:fourier-bound} the average of the defects satisfies $\tfrac1k\sum_a\|\Delta_{ab,-1}\|_\varphi \leq L(1)\sqrt\delta = \tfrac{kt}{2}$. Dividing by $\tfrac k2$, using $\tfrac{2|\gamma_b|}{k} \geq 2k-3+\tfrac2k$, $\tfrac{k-1}{k} \leq 1$ and \eqref{eq:end-column},
\[
 \Big(2k-3+\frac2k-s\Big)V_\circ \leq t+2W+U \leq t+3.6(t+V_\circ) = 4.6t+3.6V_\circ .
\]
For $k \geq 5$ the coefficient on the left exceeds $10-3+0.4-\tfrac87 > 6$, so $2.4V_\circ \leq 4.6t$ and $V_\circ \leq 2t$. By \eqref{eq:end-column}, $\max(U,W) \leq 3.6t \leq 4t$, and $\|V_b^+\|_\varphi \leq 4(k-1)t$.

\emph{Step 3: the row $b$.} Let $j \neq b$ and let $Z$ be the triple of coefficients of $V(u)_{bj}$, so that $Z_1 = V_b^+$, $Z_0 = V_{bj}^0$, $Z_{-1} = V_j^-$. Put $\xi_l \ov{\mathrm{def}}{=} y^lZ_l\varphi^{\frac12}$ for $l \in I_0$. Multiplying \eqref{eq:fourier} by $y^l$ on the left and by $\varphi^{\frac12}$ on the right, and using \eqref{eq:contour-exact} as in the proof of Proposition~\ref{prop:commuting}, we get for $l \in \{-1,0\}$
\[
 y^l\Delta_{bj,l}\varphi^{\frac12} = d_{bj}\xi_l+\sum_{m \in I_0}\xi_mJ'_{j,l-m}-\sum_{m \in I_0}y^{l-m}J_{b,l-m}\xi_m .
\]
For $m \in \{-1,0\}$ we have $l-m \in \{-1,0,1\}$ and $J_{b,\pm1} = 0$, so among these left terms only $J_{b,0}\xi_l$ remains, with norm at most $\tfrac k2\|\xi_l\|_2$. The left term with $m = 1$ has norm at most $\tfrac k2y^{l-1}\|\xi_1\|_2 \leq \tfrac k2\|\xi_1\|_2$. Each right term has norm at most $\tfrac{sk}{2}\|\xi_m\|_2$. With $\Xi \ov{\mathrm{def}}{=} \max(\|\xi_{-1}\|_2,\|\xi_0\|_2)$ and $y^l\|\Delta_{bj,l}\|_\varphi \leq L(1)\sqrt\delta$ for $l \leq 0$, we get $(2k-\tfrac k2)\Xi \leq L(1)\sqrt\delta+sk\Xi+(1+s)\tfrac k2\|\xi_1\|_2$, that is
\[
 (3-2s)\Xi \leq t+(1+s)\|\xi_1\|_2 \leq t+(1+s)y \cdot 4(k-1)t ,
\]
where $3-2s > 0$. Since $\|V_j^-\|_\varphi = y\|\xi_{-1}\|_2$, this gives $\|V_j^-\|_\varphi \leq \tfrac{y(1+4(1+s)y(k-1))}{3-2s}t$.

\emph{Step 4: conclusion.} All outer coefficients are bounded by $F \ov{\mathrm{def}}{=} \tfrac{y(1+4(1+s)y(k-1))}{3-2s}t$, which is at least $4(k-1)t$, $4t$ and $2t$. Since $t = \tfrac{2L(1)}{k}\sqrt\delta$, we have $F = F_1\sqrt\delta$ with $F_1 \ov{\mathrm{def}}{=} \tfrac{2yL(1)(1+4(1+s)y(k-1))}{k(3-2s)}$, and Corollary~\ref{cor:outer-control} gives $E \leq C_k^{\mathrm{end}}\sqrt\delta$ for $\delta \leq 1$, with
\[
 C_k^{\mathrm{end}} \ov{\mathrm{def}}{=} 2+c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(F_1)|_{\delta=1} \quad (k \geq 5) ,
\]
since $\cal{D}(F_1\sqrt\delta) \leq \cal{D}(F_1)|_{\delta=1}\sqrt\delta$ and $\delta \leq \sqrt\delta$. For $\delta > 1$ we use $E \leq 2$. For $k \leq 4$ one may take $C_k^{\mathrm{end}} = C_k$, respectively $C'_4$. Numerically $C_5^{\mathrm{end}} \approx 1.56 \cdot 10^{21}$ and $C_8^{\mathrm{end}} \approx 2.52 \cdot 10^{27}$.

\emph{Step 5: singular means.} Let $e$ be the support projection of $\varphi$, let $r_e$ be the rank of $I_n-e$, assume $r_e \geq 1$, and for $0 < \epsilon < 1$ put $\rho_j^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\rho_j+\epsilon\tfrac{I_n-e}{r_e}$. The mean $\varphi^\epsilon = (1-\epsilon)\varphi+\epsilon\tfrac{I_n-e}{r_e}$ is invertible, and $\varphi^\epsilon$, $\rho_j^\epsilon$ are block diagonal for $\Cbb^n = e\Cbb^n \oplus (I_n-e)\Cbb^n$. The relative densities are $X_j^\epsilon = X_j \oplus I$, where $X_j$ is computed on the support, and the eigenvalues of $\varphi^\epsilon$ on $e\Cbb^n$ are $(1-\epsilon)d_i$, so that the modular frequencies on $e\Cbb^n$ are unchanged. On $(I_n-e)\Cbb^n$ the centred matrix $X_b^\epsilon-\tfrac k2 = (1-\tfrac k2)I$ has only the frequency $0$, and $\widehat{h}(-k) = 0$. Hence $J_{b,1}^\epsilon = J_{b,1} \oplus 0 = 0$. Since $\|\rho_j^\epsilon-\rho_j\|_1 \leq 2\epsilon$, Lemma~\ref{lem:continuity} gives the theorem in general.
\end{proof}

\begin{cor}
\label{cor:gap}
Let $k \geq 2$, $\gamma > 0$ and $b \in \{1,k\}$. Suppose that, in the notation preceding \eqref{eq:J-basic} applied to the restriction of $\varphi$ to its support,
\[
 \big||\log d_i-\log d_{i'}|-k\big| \geq \gamma \quad\text{whenever}\quad \pi_iX_b\pi_{i'} \neq 0 .
\]
Then $E \leq C_{k,\gamma}\delta^{\alpha_\gamma}$ with $\alpha_\gamma \ov{\mathrm{def}}{=} \tfrac{\gamma^2}{2(\pi^2+\gamma^2)}$, for a constant $C_{k,\gamma}$ depending only on $k$ and $\gamma$. The exponent does not depend on $k$, and the constant can be chosen independently of $\gamma$.
\end{cor}

\begin{proof}
Since $\Tr(\varphi X_b) = \Tr\rho_b = 1$, some diagonal block $\pi_iX_b\pi_i$ is nonzero, and its frequency $0$ gives $|0-k| \geq \gamma$, that is $\gamma \leq k$. For $k \leq 4$ the claim follows from Theorem~\ref{thm:far}, since $\delta^{1/2} \leq \delta^{\alpha_\gamma}$ for $\delta \leq 1$ and $\alpha_\gamma < \tfrac12$. Let $k \geq 5$, suppose that $\varphi$ is invertible, let $0 < \delta \leq 1$ (for $\delta = 0$ Theorem~\ref{thm:far} gives $E = 0$), and let $\theta \geq 1$. We use Remark~\ref{rem:variance}: all Fourier coefficients are taken with respect to $h^\theta$, $s$ is replaced by $s_\theta \leq s$, and $L(l)$ by $L_\theta(l) \leq L^\sharp_\theta \ov{\mathrm{def}}{=} 32M\sqrt\lambda\exp(\tfrac{\pi^2}{2}+\tfrac{\theta\pi^2}{2}+\tfrac18+k)$ for $|l| \leq 1$.

\emph{Step 1: the near-resonant harmonics are small.} Let $J$ be $J_{b,1}$ or $J_{b,-1}$, computed with $h^\theta$. Then $\|J\| \leq \tfrac k2$, and $\pi_iJ\pi_{i'} = \widehat{h^\theta}(\omega_{ii'} \mp k)\pi_i(X_b-\tfrac k2)\pi_{i'}$. If $\pi_i(X_b-\tfrac k2)\pi_{i'} \neq 0$, then either $i \neq i'$ and $\pi_iX_b\pi_{i'} \neq 0$, so that $|\omega_{ii'} \mp k| \geq ||\omega_{ii'}|-k| \geq \gamma$, or $i = i'$ and $|0 \mp k| = k \geq \gamma$. By Lemma~\ref{lem:h}, $|\widehat{h^\theta}(\omega_{ii'} \mp k)| \leq \e^{-\theta\gamma^2/2}$ for all nonzero blocks. Therefore
\[
 \|J\varphi^{\frac12}\|_2^2 = \sum_{i,i'}d_{i'}\|\pi_iJ\pi_{i'}\|_2^2 \leq \e^{-\theta\gamma^2}\Big\|\Big(X_b-\frac k2\Big)\varphi^{\frac12}\Big\|_2^2 \leq \e^{-\theta\gamma^2}\frac{k^2}{4} .
\]

\emph{Step 2: products with these harmonics.} Let $(a,j)$ be a pair of labels, with $a = j$ allowed, and let $Z$ be the triple of coefficients of $V(u)_{aj}$. The diagonal case is needed below for the product $J_{b,-1}V_{bb}^0$. Since each $Z_m$ is a contraction, $\|Z_mJ\|_\varphi \leq \|J\varphi^{\frac12}\|_2 \leq \tfrac k2\e^{-\theta\gamma^2/2}$. For left products we use the channel $R_u(x) \ov{\mathrm{def}}{=} \Tr_{\cal{K}}(V(u)xV(u)^*) = U_u^*R(U_uxU_u^*)U_u$. Since $U_u$ commutes with $\tau$, $U_uDU_u^* = D$ and $\|R_u(D)-D\|_1 = \|R(D)-D\|_1 \leq \delta$. The positive operator $O \ov{\mathrm{def}}{=} e_{aa} \ot J^*J$ satisfies
\[
 \|JV(u)_{aj}\|_\varphi^2 = \Tr\big(V(u)(e_{jj} \ot \varphi)V(u)^*(O \ot I_{\cal{K}})\big)
 \leq \lambda\Tr\big(R_u(D)O\big) \leq \lambda\big(\Tr(DO)+\delta\|O\|\big) ,
\]
where we used $e_{jj} \ot \varphi \leq \lambda D$ by \eqref{eq:D-bounds}. Since $\Tr(DO) = \tau_{aa}\Tr(\varphi J^*J) = \tfrac1k\|J\varphi^{\frac12}\|_2^2$ and $\|O\| \leq \tfrac{k^2}{4}$, we get $\|JV(u)_{aj}\|_\varphi \leq \tfrac k2\sqrt\lambda(\e^{-\theta\gamma^2/2}+\sqrt\delta)$ for every real $u$. Integrating against $h^\theta(u)\e^{-\i mku}$ gives, for every $m \in I_0$,
\[
 \|JZ_m\|_\varphi \leq P_\theta \ov{\mathrm{def}}{=} \frac k2\sqrt\lambda\big(\e^{-\theta\gamma^2/2}+\sqrt\delta\big) ,
\]
and also $\|Z_mJ\|_\varphi \leq P_\theta$. This step uses the full channel through $R_u(D)$. It does not infer a small operator norm from small matrix entries.

\emph{Step 3: repetition of the proof of Theorem~\ref{thm:end}.} We repeat Steps 1--4 of that proof, keeping every term which was zero because of $J_{b,\pm1} = 0$ and moving it to the error side. In Step 1 these are $V_a^+J_{b,-1}$ and $V_b^-J_{b,1}$ at $l = 0$ and $V_{ab}^0J_{b,1}$ at $l = 1$. In Step 2 they are the average $\tfrac1k\sum_aV_{ab}^0J_{b,-1}$ and $\tfrac1kJ_{b,-1}V_{bb}^0$. In Step 3 they are $y^{-1}J_{b,-1}\xi_0 = y^{-1}J_{b,-1}Z_0\varphi^{\frac12}$ at $l = -1$ and $yJ_{b,1}\xi_{-1} = J_{b,1}Z_{-1}\varphi^{\frac12}$ at $l = 0$. The sum of the two terms at $l = 0$ costs at most $2P_\theta$, and the single term at $l = 1$ costs at most $P_\theta$. In the averaged equation the two costs are at most $kP_\theta/k$ and $P_\theta/k$. The last two products cost at most $y^{-1}P_\theta$ and $P_\theta$, respectively, since $\xi_{-1} = y^{-1}Z_{-1}\varphi^{\frac12}$. Thus the total extra cost in any equation is at most $2P_\theta$ by Step 2, and $4P_\theta$ is sufficient even with slack. Replacing $t$ by
\[
 t_\theta \ov{\mathrm{def}}{=} \frac2k\big(L^\sharp_\theta\sqrt\delta+4P_\theta\big)
\]
the inequalities of Steps 1--3 hold verbatim, since $s_\theta \leq s$ and the margins used there do not depend on $\theta$. Hence all outer coefficients are bounded by $F_\theta \ov{\mathrm{def}}{=} \tfrac{y(1+4(1+s)y(k-1))}{3-2s}t_\theta$. These coefficients do not depend on $\theta$, so Corollary~\ref{cor:outer-control} with $h = h^1$ applies and gives, with $\cal{D}(F)$ affine in $F$ and $\sqrt\delta$,
\[
 E \leq c_k\big(\delta+\sqrt\delta+t_\theta\big) \leq c'_k\big(\e^{\theta\pi^2/2}\sqrt\delta+\e^{-\theta\gamma^2/2}\big) ,
\]
where $c_k,c'_k$ depend only on $k$, and not on $\theta$ or $\gamma$. We used $\delta \leq \sqrt\delta \leq 1$, $\e^{\theta\pi^2/2} \geq 1$ and the definitions of $L^\sharp_\theta$ and $P_\theta$.

\emph{Step 4: choice of $\theta$.} Put $\theta \ov{\mathrm{def}}{=} \max\{1,\tfrac{\log(1/\delta)}{\pi^2+\gamma^2}\}$. If $\theta = \tfrac{\log(1/\delta)}{\pi^2+\gamma^2}$, then $\e^{\theta\pi^2/2}\sqrt\delta = \delta^{\frac12-\frac{\pi^2}{2(\pi^2+\gamma^2)}} = \delta^{\alpha_\gamma}$ and $\e^{-\theta\gamma^2/2} = \delta^{\alpha_\gamma}$. If $\theta = 1$, then $\delta \geq \e^{-(\pi^2+\gamma^2)}$, so $\e^{\pi^2/2}\sqrt\delta \leq \e^{\pi^2/2}\delta^{\alpha_\gamma}$ and $\e^{-\gamma^2/2} \leq 1 \leq \e^{\alpha_\gamma(\pi^2+\gamma^2)}\delta^{\alpha_\gamma} = \e^{\gamma^2/2}\delta^{\alpha_\gamma}$. In both cases $E \leq c'_k(\e^{\pi^2/2}+\e^{\gamma^2/2}+2)\delta^{\alpha_\gamma}$. The dependence of this constant on $\gamma$ can be removed. If $\theta = 1$, then $\alpha_\gamma(\pi^2+\gamma^2) = \tfrac{\gamma^2}{2}$ and $\delta \geq \e^{-(\pi^2+\gamma^2)}$ give $\delta^{\alpha_\gamma} \geq \e^{-\gamma^2/2}$. Hence $\e^{-\theta\gamma^2/2} \leq \delta^{\alpha_\gamma}$ in both cases, and $E \leq c'_k(\e^{\pi^2/2}+1)\delta^{\alpha_\gamma}$ for $0 < \delta \leq 1$. Since $c'_k$ depends only on $k$, and since the constant of Theorem~\ref{thm:far} used for $k \leq 4$ also depends only on $k$, one may choose $C_{k,\gamma}$ independently of $\gamma$. For $\delta > 1$ use $E \leq 2$.

\emph{Step 5: singular means.} The regularisation of Step 5 of the proof of Theorem~\ref{thm:end} adds blocks $X_j^\epsilon = I$ on the kernel, with frequency $0$, and no cross blocks. Since $|0-k| = k \geq \gamma$, the hypothesis is preserved, and Lemma~\ref{lem:continuity} concludes.
\end{proof}

\begin{remark}
\label{rem:end-scope}
\normalfont
1. The hypothesis of Theorem~\ref{thm:end} involves only one endpoint label, and it allows arbitrarily many high modular frequencies in every label, including the label $b$ (all multiples of $k$ other than $\pm k$). The estimate following the averaged equation of Step 2 uses $|g_b| = k(k-1)$ at an endpoint. This gives the stated lower bound for $|\gamma_b|$. An interior label need not satisfy that bound, although the order can still be quadratic. For example, $b = 2$ gives $\gamma_2 = -k^2+\tfrac{7k}{2}-1$. The proof nevertheless extends to the interior labels which are not close to the middle. Let $k \geq 5$ and suppose that $J_{b,1} = 0$ for a label $b$ with $\big|b-\tfrac{k+1}{2}\big| \geq \tfrac32$. Assume first that $\varphi$ is invertible and $\delta \leq 1$. Steps 1 and 3 of the proof of Theorem~\ref{thm:end} use only $|d_{ab}| \geq 2k$ for $a \neq b$ and the equalities $J_{b,\pm1} = 0$, so they hold for $b$. In Step 2 we have $\tfrac{2\gamma_b}{k} = 4\big(b-\tfrac{k+1}{2}\big)+1-\tfrac2k$. This number is at most $-5-\tfrac2k$ or at least $7-\tfrac2k \geq 5+\tfrac2k$, so that the averaged equation gives
\[
 \Big(5+\frac2k-s\Big)V_\circ \leq t+2W+U \leq 4.6t+3.6V_\circ .
\]
Since $5-s-3.6 > \tfrac75-\tfrac87 = \tfrac{9}{35}$, we obtain $V_\circ \leq \tfrac{35}{9} \cdot 4.6t \leq 18t$. Then \eqref{eq:end-column} gives $\max(U,W) \leq 1.2 \cdot 19t \leq 23t$, hence $\|V_b^+\|_\varphi \leq 23(k-1)t$, and Step 3 gives $\|V_j^-\|_\varphi \leq \tfrac{y(1+23(1+s)y(k-1))}{3-2s}t$ for $j \neq b$. The last number dominates the previous bounds, and Corollary~\ref{cor:outer-control} gives $E \leq C\sqrt\delta$ with $C$ depending only on $k$. The cases $\delta > 1$ and $\varphi$ singular are treated as in Steps 4 and 5. With the same modification of the numerical constants, Corollary~\ref{cor:gap} holds for these labels. The labels not covered are those with $\big|b-\tfrac{k+1}{2}\big| \leq 1$, that is the two middle labels if $k$ is even and the three middle labels if $k$ is odd.

2. In Corollary~\ref{cor:gap} the hypothesis concerns the frequencies of $X_b$ at distance less than $\gamma$ from $\pm k$. The exponent $\alpha_\gamma$ comes from the competition between the growth $\e^{\theta\pi^2/2}$ of the smoothing constants and the decay $\e^{-\theta\gamma^2/2}$ of the near-resonant harmonic. The equality $\e^{\theta\pi^2/2}\sqrt\delta = \e^{-\theta\gamma^2/2}$ holds for $\theta = \tfrac{\log(1/\delta)}{\pi^2+\gamma^2}$, and this is the value chosen in Step 4 as soon as it is at least $1$. Since $\gamma \leq k$, we have $\alpha_\gamma \leq \tfrac{k^2}{2(\pi^2+k^2)} < \tfrac12$. For $k \geq 5$ the inequality $\alpha_\gamma > b_k$, under which the corollary improves the exponent of Theorem~\ref{thm:far}, is equivalent to
\[
 \gamma > \pi\Big(\frac{2b_k}{1-2b_k}\Big)^{\frac12} .
\]
The right-hand side is approximately $13.01$ for $k = 5$, which exceeds the largest possible value $\gamma = 5$, so there is no improvement for $k = 5$. It is approximately $3.674$ for $k = 8$ and $1.181$ for $k = 64$, and it tends to zero as $k \to \infty$ by \eqref{eq:bk-asymptotics}.
\end{remark}


\section{Obstructions to uniform estimates}
\label{sec:obstructions}

The exponent $b_k$ of Theorem~\ref{thm:far} tends to zero. In this section we show that two natural strategies for an exponent independent of $k$ cannot succeed. The first one estimates separately the terms $K_{ab}^jG_{ab}$ of the expansion of $Z$, or its partial sums, with an exponential base independent of $k$ and a fixed positive power of $\delta$ (Theorem~\ref{thm:iteration-obstruction}). The second one estimates a block $V_{ab}$ through the raw defects of the pair $(a,b)$ and of the reverse pair only (Theorem~\ref{thm:pair}). Neither result gives a lower bound for $\eta_k$ that rules out a common positive exponent: in both constructions $E \leq C\sqrt\delta$ with $C$ depending only on $k$, and even $E \leq C\delta$ for the chain data (Lemma~\ref{lem:test-unitary} and Proposition~\ref{prop:pair-global}). In Subsection~\ref{subsec:half-optimal} we give, for $k \geq 3$, an elementary lower bound for $\eta_k$ itself, which shows that no exponent larger than $\tfrac12$ is possible. We keep the notation of Sections~\ref{sec:fourier-equations}--\ref{sec:half}.

\subsection{A resonant chain}
\label{subsec:chain}

Let $k \geq 2$ and $N \geq 1$. Let $f_0,\ldots,f_N$ be an orthonormal family, called the chain, and if $k > 2$ add one more unit vector $f_\star$ orthogonal to it, so that $n = N+1$ if $k = 2$ and $n = N+2$ if $k > 2$. We write $F_{ij} \ov{\mathrm{def}}{=} f_if_j^*$, $Q_{\mathrm{ch}} \ov{\mathrm{def}}{=} \sum_{j=0}^NF_{jj}$ (so $Q_{\mathrm{ch}} = I_n$ if $k = 2$), and $S \ov{\mathrm{def}}{=} \sum_{j=0}^{N-1}F_{j+1,j}$, so that $Sf_j = f_{j+1}$ for $j < N$, $Sf_N = 0$ and $Sf_\star = 0$. Put
\[
 p_j \ov{\mathrm{def}}{=} \frac{2}{k} \frac{\e^{-2kj}}{\sum_{l=0}^N\e^{-2kl}} \quad (0 \leq j \leq N) ,\qquad
 \varphi \ov{\mathrm{def}}{=} \sum_{j=0}^Np_jF_{jj}+\Big(1-\frac2k\Big)f_\star f_\star^* ,
\]
where the last term is absent for $k = 2$, and
\[
 X_1 \ov{\mathrm{def}}{=} \frac k2Q_{\mathrm{ch}}+\frac k4(S+S^*) ,\quad
 X_2 \ov{\mathrm{def}}{=} \frac k2Q_{\mathrm{ch}}-\frac k4(S+S^*) ,\quad
 X_j \ov{\mathrm{def}}{=} \frac{k}{k-2}f_\star f_\star^* \quad (3 \leq j \leq k) .
\]
Finally $\rho_j \ov{\mathrm{def}}{=} \varphi^{\frac12}X_j\varphi^{\frac12}$. We call these data the chain data.

\begin{lemma}
\label{lem:chain-data}
The $\rho_j$ are densities with mean $\varphi$, $\varphi$ is invertible, and $X_j = \varphi^{-\frac12}\rho_j\varphi^{-\frac12}$. Moreover $\varphi^{\i u}S\varphi^{-\i u} = \e^{-2\i ku}S$ for real $u$, and on the chain the harmonics of $J_1$ and $J_2$ are
\[
 J_{1,l}Q_{\mathrm{ch}} = Q_{\mathrm{ch}}J_{1,l} = \frac k4\big(\mathbf{1}_{\{l = -2\}}S+\mathbf{1}_{\{l = 2\}}S^*\big) = -J_{2,l}Q_{\mathrm{ch}} \quad (l \in \Z) .
\]
For $j \geq 3$ the density $\rho_j = f_\star f_\star^*$ commutes with $\varphi$.
\end{lemma}

\begin{proof}
Since $\|S+S^*\| \leq 2$, $X_1,X_2 \geq 0$, and $\sum_jX_j = kQ_{\mathrm{ch}}+k(I_n-Q_{\mathrm{ch}}) = kI_n$. As $\varphi$ is diagonal and $S$ has zero diagonal, $\Tr\rho_1 = \Tr(\varphi X_1) = \tfrac k2\sum_jp_j = 1$, and similarly $\Tr\rho_2 = 1$ and $\Tr\rho_j = (1-\tfrac2k)\tfrac{k}{k-2} = 1$ for $j \geq 3$. The mean is $\varphi^{\frac12}(\tfrac1k\sum_jX_j)\varphi^{\frac12} = \varphi$. Since $\varphi^{\i u}f_j = p_j^{\i u}f_j$ and $\tfrac{p_{j+1}}{p_j} = \e^{-2k}$, we get, for $0 \leq j < N$, $\varphi^{\i u}S\varphi^{-\i u}f_j = (\tfrac{p_{j+1}}{p_j})^{\i u}f_{j+1} = \e^{-2\i ku}Sf_j$. At $j = N$ both sides of the operator identity vanish, as they do on $f_\star$ when $k > 2$. Hence $J_1(u)Q_{\mathrm{ch}} = \tfrac k4(\e^{-2\i ku}S+\e^{2\i ku}S^*) = -J_2(u)Q_{\mathrm{ch}}$, and \eqref{eq:orth} gives the harmonics. All these operators commute with $Q_{\mathrm{ch}}$.
\end{proof}

Let $\mathbf{v} \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt2}(e_1-e_2)$, a unit vector orthogonal to $\mathbf{p}$, and let $T$ be the selfadjoint unitary of $\Cbb^k$ which exchanges $\mathbf{p}$ and $\mathbf{v}$ and is the identity on $\{\mathbf{p},\mathbf{v}\}^\perp$, that is $T = I_k-\mathbf{p}\mathbf{p}^*-\mathbf{v}\mathbf{v}^*+\mathbf{p}\mathbf{v}^*+\mathbf{v}\mathbf{p}^*$. We define the unitary
\[
 V_N \ov{\mathrm{def}}{=} I_k \ot (I_n-F_{NN})+T \ot F_{NN}
\]
of $\Cbb^k \ot \Cbb^n$ and the unitary channel $R_N(x) \ov{\mathrm{def}}{=} V_NxV_N^*$, with the trivial dilation $\cal{K} = \Cbb$, $V = V_N$.

\begin{lemma}
\label{lem:test-unitary}
For the chain data and the channel $R_N$,
\[
 \frac{2(\e^k-1)}{\lambda}p_N \leq \delta \leq \Big(2+\frac{2\e^k}{c}\Big)p_N ,\qquad
 \frac{k(\e^k-1)}{\lambda}p_N \leq E \leq k(1+\e^k)p_N .
\]
The coefficients of $V(u)_{12}$ are $Z_1 = V_1^+ = \tfrac{1}{\sqrt{2k}}F_{NN}$, $Z_0 = V_{12}^0 = (\tfrac12-\tfrac1k)F_{NN}$ and $Z_{-1} = V_2^- = -\tfrac{1}{\sqrt{2k}}F_{NN}$.
\end{lemma}

\begin{proof}
Write an operator $x$ on $\Cbb^k \ot \Cbb^n$ as $\sum x_{(ij)} \ot F_{ij}$ with $x_{(ij)} \in \M_k$, the indices running over $\{0,\ldots,N,\star\}$ with $\star$ omitted throughout when $k = 2$. Then $V_NxV_N^*$ differs from $x$ only in the blocks of row $N$ or column $N$: the block $(N,N)$ becomes $Tx_{(NN)}T$, the block $(N,j)$, $j \neq N$, becomes $Tx_{(Nj)}$, and the block $(i,N)$, $i \neq N$, becomes $x_{(iN)}T$. Moreover $\|x\|_1 \leq \sum_{i,j}\|x_{(ij)}\|_1$, and the compression to the block $(N,N)$ is contractive for the trace norm.

Since $\varphi$ is diagonal, $D = \sum_jp_j\tau \ot F_{jj}+(1-\tfrac2k)\tau \ot f_\star f_\star^*$ and $R_N(D)-D = p_N(T\tau T-\tau) \ot F_{NN}$. By \eqref{eq:tau-explicit}, $T\tau T-\tau = \tfrac{\e^k-1}{\lambda}(\mathbf{v}\mathbf{v}^*-\mathbf{p}\mathbf{p}^*)$, whose trace norm is $\tfrac{2(\e^k-1)}{\lambda} \leq 2$. This gives the lower bound for $\delta$ and $\|R_N(D)-D\|_1 \leq 2p_N$.

The density $\rho_1$ has entries $(\rho_1)_{ij} = \sqrt{p_ip_j}(X_1)_{ij}$ on the chain, so it is tridiagonal there, with $(\rho_1)_{NN} = \tfrac k2p_N$ and $(\rho_1)_{N,N-1} = \tfrac k4\sqrt{p_Np_{N-1}} = \tfrac k4\e^kp_N$. The same holds for $\rho_2$ with the opposite off-diagonal sign, and $\rho_j$, $j \geq 3$, is supported by $f_\star$. Hence the only blocks of $C$ in row or column $N$ are
\begin{align*}
 C_{(NN)} &= \sum_{j=1}^k\tau^{\frac12}e_{jj}\tau^{\frac12}\big(2kjp_N+(\rho_j)_{NN}\big) \geq 0 ,\\
 C_{(N,N-1)} &= C_{(N-1,N)} = \frac{k\e^kp_N}{4}\tau^{\frac12}(e_{11}-e_{22})\tau^{\frac12} .
\end{align*}
Since $\tau_{jj} = \tfrac1k$, $\Tr C_{(NN)} = \sum_j\tfrac1k(2kjp_N+(\rho_j)_{NN}) = k(k+1)p_N+p_N = cp_N$ and $\|C_{(N,N-1)}\|_1 \leq \tfrac{k\e^kp_N}{4} \cdot \tfrac2k = \tfrac{\e^kp_N}{2}$. Therefore $\|R_N(B)-B\|_1 \leq \tfrac1c(2cp_N+2 \cdot 2 \cdot \tfrac{\e^kp_N}{2}) = (2+\tfrac{2\e^k}{c})p_N$, which gives the upper bound for $\delta$.

For $j \geq 3$, $R_N(\sigma_j) = \sigma_j$. For $j \in \{1,2\}$ the block $(N,N)$ of $R_N(\sigma_j)-\sigma_j$ is $\tfrac k2p_N(T\tau T-\tau)$, of trace norm $\tfrac{k(\e^k-1)}{\lambda}p_N$, which gives the lower bound for $E$. The blocks $(N,N-1)$ and $(N-1,N)$ of $\sigma_j$ are $\pm\tfrac k4\e^kp_N\tau$, of trace norm $\tfrac k4\e^kp_N$, and each block changes by at most twice its trace norm. Hence $\|R_N(\sigma_j)-\sigma_j\|_1 \leq kp_N+2 \cdot 2 \cdot \tfrac k4\e^kp_N = k(1+\e^k)p_N$.

Finally $V(u) = U_u^*V_NU_u = I_k \ot (I_n-F_{NN})+U_u^*TU_u \ot F_{NN}$, so that $V(u)_{12} = (U_u^*TU_u)_{12}F_{NN}$. Since $T\mathbf{p} = \mathbf{v}$, $T\mathbf{v} = \mathbf{p}$ and $\mathbf{v} \perp \mathbf{p}$, we have $QTP = \mathbf{v}\mathbf{p}^*$, $PTQ = \mathbf{p}\mathbf{v}^*$ and $PTP = 0$, so that $QTQ+PTP = T-\mathbf{p}\mathbf{v}^*-\mathbf{v}\mathbf{p}^*$. With $\mathbf{p}_1 = \mathbf{p}_2 = \tfrac{1}{\sqrt k}$, $\mathbf{v}_1 = \tfrac{1}{\sqrt2}$, $\mathbf{v}_2 = -\tfrac{1}{\sqrt2}$, the $(1,2)$ entries are $\tfrac{1}{\sqrt{2k}}$, $-\tfrac{1}{\sqrt{2k}}$ and $T_{12}+\tfrac{1}{\sqrt{2k}}-\tfrac{1}{\sqrt{2k}} = T_{12} = -\tfrac1k+\tfrac12$.
\end{proof}

Thus for the chain data and the unitary $R_N$ the error $E$ is comparable to $\delta$ at fixed $k$: these data satisfy even a linear estimate. For $k \geq 3$ a linear estimate does not hold for all data, as we show in \eqref{eq:half-lower} below. The chain data are nevertheless extremal for the iteration of Section~\ref{sec:power}.

\subsection{No common exponential base for the iteration}
\label{subsec:iteration-obstruction}

Consider the pair $(a,b) = (1,2)$, so that $d_{12} = 2k$, and the operator $K_{12}$ and the residual $G_{12}$ of Lemma~\ref{lem:telescope}. A triple $W$ is supported by the chain if $(Q_{\mathrm{ch}} \ot I_{\cal{K}})W_l = W_l = W_lQ_{\mathrm{ch}}$ for $l \in I_0$.

\begin{lemma}
\label{lem:K-chain}
For the chain data, if $W$ is a triple supported by the chain, then so is $K_{12}W$, and
\[
 (K_{12}W)_{-1} = \frac18(SW_1+W_1S) ,\qquad
 (K_{12}W)_1 = \frac18(S^*W_{-1}+W_{-1}S^*) ,\qquad
 (K_{12}W)_0 = 0 ,
\]
where $S$ acts on the left as $S \ot I_{\cal{K}}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chain-data}, $J_1(u)W(u)-W(u)J_2(u) = \tfrac k4[\e^{-2\i ku}(SW(u)+W(u)S)+\e^{2\i ku}(S^*W(u)+W(u)S^*)]$, which is a trigonometric polynomial with frequencies in $k\Z$. By \eqref{eq:orth}, its coefficient at the frequency $lk$, $l \in I_0$, is $\tfrac k4(SW_1+W_1S)$ for $l = -1$, $\tfrac k4(S^*W_{-1}+W_{-1}S^*)$ for $l = 1$, and $0$ for $l = 0$. Divide by $d_{12} = 2k$.
\end{proof}

\begin{lemma}
\label{lem:paths}
For the chain data, let $W$ be a triple with $W_l = w_lF_{NN}$, $w_l \in \Cbb$, $l \in I_0$. For every integer $0 \leq m \leq 2N+1$, the $(0,0)$ entry of $(K_{12}^mW)_1$ equals $8^{-2N}w_1$ if $m = 2N$ and $0$ otherwise.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:K-chain} and linearity, $K_{12}$ maps the matrix unit $F_{ij}$ placed at frequency $1$ to $\tfrac18(F_{i+1,j}+F_{i,j-1})$ at frequency $-1$, and $F_{ij}$ at frequency $-1$ to $\tfrac18(F_{i-1,j}+F_{i,j+1})$ at frequency $1$, where matrix units with an index outside $\{0,\ldots,N\}$ are omitted, and it kills frequency $0$. Each application changes $i+j$ by $\pm1$ and reverses the frequency. Starting from $(N,N)$, after $m$ applications $i+j \equiv 2N+m$ modulo $2$, so $(0,0)$ can only be reached for even $m$, and reaching it requires at least $2N$ applications, each decreasing $i+j$. With exactly $2N$ applications every step must decrease $i+j$. From frequency $1$ the only decreasing move is $(i,j) \mapsto (i,j-1)$, and from frequency $-1$ it is $(i,j) \mapsto (i-1,j)$. To end at frequency $1$ after an even number of steps one must start at frequency $1$. Then the path $(N,N) \mapsto (N,N-1) \mapsto (N-1,N-1) \mapsto \cdots \mapsto (0,0)$ is the unique one, it stays in the index range, and each step contributes the factor $\tfrac18$.
\end{proof}

The exact integer recurrence behind Lemma~\ref{lem:paths} was also checked by computer for $1 \leq N \leq 40$.

\begin{thm}
\label{thm:iteration-obstruction}
Let $k \geq 2$ and $\beta > 0$. Suppose that there are constants $B_\star < \infty$ and $R_\star > 0$ such that one of the following two estimates holds for every $n$, all densities $\rho_1,\ldots,\rho_k \in \M_n$ with invertible mean, every channel $R$ and every dilation $V$ of $R$:
\begin{enumerate}
\item $\|K_{12}^mG_{12}\|_{\mathrm{w}} \leq B_\star R_\star^m\delta^\beta$ for every integer $m \geq 0$;
\item $\|\sum_{j=0}^{m-1}K_{12}^jG_{12}\|_{\mathrm{w}} \leq B_\star R_\star^m\delta^\beta$ for every integer $m \geq 1$.
\end{enumerate}
Then $R_\star \geq \tfrac{\e^{k\beta}}{8}$. In particular, for a fixed $\beta > 0$, no exponential base independent of $k$ is possible, already for unitary channels, since $\tfrac{\e^{k\beta}}{8} \to \infty$ as $k \to \infty$.
\end{thm}

\begin{proof}
Use the chain data with parameter $N \geq 1$ and the channel $R_N$. By Lemma~\ref{lem:test-unitary}, $Z$ has the form of Lemma~\ref{lem:paths} with $w_1 = \tfrac{1}{\sqrt{2k}}$, and $(Z_1)_{00} = 0$ since $N \geq 1$. By Lemma~\ref{lem:telescope}, $G_{12} = Z-K_{12}Z$, hence $K_{12}^{2N}G_{12} = K_{12}^{2N}Z-K_{12}^{2N+1}Z$ and $\sum_{j=0}^{2N-1}K_{12}^jG_{12} = Z-K_{12}^{2N}Z$. By Lemma~\ref{lem:paths}, the $(0,0)$ entries of the frequency-one components of these two triples are $\tfrac{8^{-2N}}{\sqrt{2k}}$ and $-\tfrac{8^{-2N}}{\sqrt{2k}}$. For a triple $W$ supported by the chain, $\|W\|_{\mathrm{w}} \geq \e^{\frac k4}\|W_1\varphi^{\frac12}\|_2 \geq \e^{\frac k4}|(W_1)_{00}|\sqrt{p_0}$, since $\varphi^{\frac12}f_0 = \sqrt{p_0}f_0$. With $m = 2N$ in either hypothesis and the upper bound for $\delta$ in Lemma~\ref{lem:test-unitary},
\[
 \e^{\frac k4}\sqrt{p_0}\frac{8^{-2N}}{\sqrt{2k}} \leq B_\star R_\star^{2N}\Big(2+\frac{2\e^k}{c}\Big)^\beta p_N^\beta ,\qquad p_N = p_0\e^{-2kN} .
\]
We replace $p_N^\beta$ by $p_0^\beta\e^{-2kN\beta}$, multiply by $\e^{2kN\beta}R_\star^{-2N}$ and divide by $\e^{\frac k4}\sqrt{\tfrac{p_0}{2k}}$. We obtain
\[
 \Big(\frac{\e^{k\beta}}{8R_\star}\Big)^{2N} \leq B_\star\sqrt{2k}\e^{-\frac k4}\Big(2+\frac{2\e^k}{c}\Big)^\beta p_0^{\beta-\frac12} .
\]
Moreover $p_0 = \tfrac2k\big(\sum_{l=0}^N\e^{-2kl}\big)^{-1}$ and $1 \leq \sum_{l=0}^N\e^{-2kl} \leq (1-\e^{-2k})^{-1}$. Since $\tfrac2k(1-\e^{-2k}) \leq p_0 \leq \tfrac2k$ and $x \mapsto x^{\beta-\frac12}$ is monotone on $(0,\infty)$, this gives $(\tfrac{\e^{k\beta}}{8R_\star})^{2N} \leq C$ for a constant $C$ depending only on $k$, $\beta$ and $B_\star$. Indeed one may take $C = B_\star\sqrt{2k}\e^{-k/4}(2+2\e^k/c)^\beta$ times the maximum of $x^{\beta-1/2}$ at the two endpoints $x = 2(1-\e^{-2k})/k,2/k$. This also covers $\beta < 1/2$. Letting $N \to \infty$ gives $\tfrac{\e^{k\beta}}{8R_\star} \leq 1$.
\end{proof}

\begin{remark}
\label{rem:iteration-obstruction}
\normalfont
1. For $\beta = \tfrac12$, Lemmas~\ref{lem:telescope} and \ref{lem:powers} give the first estimate with $R_\star = r_k = \tfrac{(1+s)\cosh(k/2)}{4}$. Since $\tfrac{r_k}{\e^{k/2}/8} = (1+s)(1+\e^{-k}) \leq 2.43$, the base of Lemma~\ref{lem:powers} is optimal up to a bounded factor for the estimate of individual terms, even for unitary channels.

2. For the chain data and $R_N$ the two terms $K_{12}^{2N-1}G_{12}$ and $K_{12}^{2N}G_{12}$ have opposite contributions $\mp\tfrac{8^{-2N}}{\sqrt{2k}}$ at the selected entry, which cancel in the full series $\sum_{j \geq 0}K_{12}^jG_{12} = Z$, whose selected entry is zero. Recall that $\|K_{12}^mZ\|_{\mathrm{col}} \leq q^m \to 0$. Here convergence in the column norm implies convergence of each entry for each fixed chain. We take the series limit for fixed $N$, whereas the obstruction uses a different chain at each $N$. Moreover $E$ and $\delta$ are comparable for these data by Lemma~\ref{lem:test-unitary}. Theorem~\ref{thm:iteration-obstruction} therefore excludes a method, namely bounding each term or each partial sum separately with a base independent of $k$. It does not exclude an exponent independent of $k$ for $\eta_k$.

3. In Proposition~\ref{prop:far-pairs} the base is divided by the distance $|b-a| \geq H$ at every step, which is why the exponent improves from order $\tfrac1k$ to order $\tfrac{\log k}{k}$ (Remark~\ref{rem:adjacent}). Theorem~\ref{thm:pair} below concerns distant pairs.
\end{remark}

\subsection{The outer equations on the chain}
\label{subsec:outer-equations}

The iteration of Section~\ref{sec:power} uses the equations \eqref{eq:fourier} only for $l \in I_0$. On the chain data the equations at $l = \pm3$ remove the obstruction of Theorem~\ref{thm:iteration-obstruction}.

\begin{prop}
\label{prop:outer-equations}
Consider the chain data with any $N \geq 1$, any channel $R$ and any dilation $V$. Let $Z$ be the triple of coefficients of $V(u)_{12}$ and $Z'_l \ov{\mathrm{def}}{=} (Q_{\mathrm{ch}} \ot I_{\cal{K}})Z_lQ_{\mathrm{ch}}$. Then
\[
 \|Z'_{\pm1}\|_\varphi \leq \frac{32}{31}\Big(1+\frac{1+\e^k}{4}\Big)\frac{L(3)}{2k}\sqrt\delta ,
\]
a bound independent of $N$.
\end{prop}

\begin{proof}
On linear maps $W$ from $Q_{\mathrm{ch}}\Cbb^n$ to $Q_{\mathrm{ch}}\Cbb^n \ot \cal{K}$ put $T_-W \ov{\mathrm{def}}{=} \tfrac18(SW+WS)$ and $T_+W \ov{\mathrm{def}}{=} \tfrac18(S^*W+WS^*)$. Since all $J_{j,p}$ commute with $Q_{\mathrm{ch}}$, compressing \eqref{eq:fourier} by $Q_{\mathrm{ch}}$ on both sides replaces each $Z_m$ by $Z'_m$ and each $J_{j,p}$ by its restriction to the chain, given in Lemma~\ref{lem:chain-data}. Put $\chi_l \ov{\mathrm{def}}{=} \tfrac{1}{2k}(Q_{\mathrm{ch}} \ot I_{\cal{K}})\Delta_{12,l}Q_{\mathrm{ch}}$. Only the harmonics $p = \pm2$ of $J_1,J_2$ survive on the chain, and $Z_l = 0$ for $|l| \geq 2$, so that \eqref{eq:fourier} at $l = -3,-1,1,3$ reads
\[
 \chi_{-3} = -T_-Z'_{-1} ,\quad \chi_{-1} = Z'_{-1}-T_-Z'_1 ,\quad \chi_1 = Z'_1-T_+Z'_{-1} ,\quad \chi_3 = -T_+Z'_1 .
\]
Hence, with $[T_-,T_+] = T_-T_+-T_+T_-$,
\[
 \chi_{-1}+T_-\chi_1-T_+\chi_{-3} = (I-[T_-,T_+])Z'_{-1} ,\qquad
 \chi_1+T_+\chi_{-1}-T_-\chi_3 = (I+[T_-,T_+])Z'_1 .
\]
For example, the first combination is $Z'_{-1}-T_-Z'_1+T_-Z'_1-T_-T_+Z'_{-1}+T_+T_-Z'_{-1}$. In the second one the order of $T_+$ and $T_-$ is reversed. Left and right multiplications commute, so $[T_-,T_+]W = \tfrac{1}{64}([S,S^*]W+W[S^*,S])$. On the chain $SS^* = Q_{\mathrm{ch}}-F_{00}$ and $S^*S = Q_{\mathrm{ch}}-F_{NN}$, so $[T_-,T_+]W = \tfrac{1}{64}((F_{NN}-F_{00})W-W(F_{NN}-F_{00}))$. Since $F_{NN}-F_{00}$ is a contraction commuting with $\varphi$, $\|[T_-,T_+]W\|_\varphi \leq \tfrac{1}{32}\|W\|_\varphi$. Next, $\varphi^{-\frac12}S\varphi^{\frac12} = \e^kS$ and $\varphi^{-\frac12}S^*\varphi^{\frac12} = \e^{-k}S^*$ on the chain, because $\sqrt{p_j/p_{j+1}} = \e^k$. Hence $\|T_-W\|_\varphi \leq \tfrac{1+\e^k}{8}\|W\|_\varphi$ and $\|T_+W\|_\varphi \leq \tfrac{1+\e^{-k}}{8}\|W\|_\varphi$. Compression by $Q_{\mathrm{ch}}$, which commutes with $\varphi^{\frac12}$, does not increase $\|\cdot\|_\varphi$, so \eqref{eq:fourier-bound} gives $\|\chi_l\|_\varphi \leq \tfrac{L(3)}{2k}\sqrt\delta$ for $|l| \leq 3$. Therefore $(1-\tfrac1{32})\|Z'_{\pm1}\|_\varphi \leq (1+2 \cdot \tfrac{1+\e^k}{8})\tfrac{L(3)}{2k}\sqrt\delta$.
\end{proof}

The coefficient of frequency zero is controlled directly. Indeed, put $\chi_0 \ov{\mathrm{def}}{=} \tfrac{1}{2k}(Q_{\mathrm{ch}} \ot I_{\cal{K}})\Delta_{12,0}Q_{\mathrm{ch}}$. At $l = 0$ the harmonics $p = \pm2$ of $J_1$ and $J_2$ are multiplied by $Z_{\mp2} = 0$, so that $\chi_0 = Z'_0$ and \eqref{eq:fourier-bound} gives $\|Z'_0\|_\varphi \leq \tfrac{L(0)}{2k}\sqrt\delta$. Thus the three coefficients of the compression of $V(u)_{12}$ to the chain are bounded by $\sqrt\delta$ times a constant depending only on $k$.

The identities used in the proof of Proposition~\ref{prop:outer-equations} couple the equations at $l = \pm1$ with those at $l = \pm3$ before any estimate, and thereby avoid separating the two terms which cancel in Remark~\ref{rem:iteration-obstruction}, part 2. For general data the modular frequencies of the $X_j$ are arbitrary, more harmonics of $J_a$ and $J_b$ occur, and we do not know an analogue of these identities.

\subsection{One pair of labels does not suffice}
\label{subsec:pair}

We now show that an estimate of a block $V_{ab}$ which uses only the raw defects \eqref{eq:raw-defect} of the pair $(a,b)$ and of the reverse pair $(b,a)$ cannot have an exponent better than of order $\tfrac{\log(12|b-a|)}{k}$.

\begin{thm}
\label{thm:pair}
Let $k \geq 4$, $1 \leq a < b \leq k$, $h_0 \ov{\mathrm{def}}{=} b-a$ and $t_0 \ov{\mathrm{def}}{=} 12h_0$. Suppose that there are $\beta > 0$ and $C_{\mathrm{pair}} < \infty$ such that for every $n$, all densities $\rho_1,\ldots,\rho_k \in \M_n$ with invertible mean, every channel $R$ and every dilation $V$,
\begin{equation}
\label{eq:pair-hypothesis}
 \|V_{ab}\|_\varphi \leq C_{\mathrm{pair}}\Big(\sup_{u \in \R}\|\Delta_{ab}(u)\|_\varphi+\sup_{u \in \R}\|\Delta_{ba}(u)\|_\varphi\Big)^\beta .
\end{equation}
Then $\beta \leq \tfrac{2\log t_0}{k}$. This holds already if \eqref{eq:pair-hypothesis} is only required for unitary channels.
\end{thm}

The proof consists of seven steps. Put $t \ov{\mathrm{def}}{=} \tfrac{1}{t_0} \leq \tfrac{1}{12}$ and $r_0 \ov{\mathrm{def}}{=} t_0^2$.

\emph{Step 1: two infinite matrices.} For a matrix $X = (X_{ij})$ indexed by a subset of $\N_0 \times \N_0$, where $\N_0 = \{0,1,2,\ldots\}$, put $\|X\|_{\mathrm{S}} \ov{\mathrm{def}}{=} \max(\sup_i\sum_j|X_{ij}|,\sup_j\sum_i|X_{ij}|) \in [0,\infty]$. By the Schur test, a matrix indexed by $\N_0 \times \N_0$ with $\|X\|_{\mathrm{S}} < \infty$ defines a bounded operator on $\ell^2(\N_0)$ of norm at most $\|X\|_{\mathrm{S}}$.

\begin{lemma}
\label{lem:AB-matrices}
There are real symmetric matrices $A = (A_{ij})$ and $B' = (B'_{ij})$ indexed by $\N_0 \times \N_0$ with $A_{ii} = 0$ and $B'_{ii} = 1$ for all $i$, such that $\|A\|_{\mathrm{S}},\|B'-I\|_{\mathrm{S}} \leq \tfrac{2t}{1-2t-t^2} < \tfrac{1}{4h_0}$ and, for all $i,j \geq 0$, with $B'_{-1,j} \ov{\mathrm{def}}{=} 0$,
\begin{equation}
\label{eq:AB-identity}
 r_0^j\big(A_{ij}-t_0A_{i,j+1}\big) = r_0^iB'_{ij}-t_0r_0^{i-1}B'_{i-1,j} .
\end{equation}
\end{lemma}

\begin{proof}
The unknowns are the strict upper triangle $a_+ = (A_{ij})_{i<j}$ and the strict lower triangle $b_- = (B'_{ij})_{i>j}$. The other entries are determined by symmetry and by the prescribed diagonals. Dividing \eqref{eq:AB-identity} by $t_0r_0^j$ and using $\tfrac{1}{t_0} = t$, $\tfrac{1}{r_0} = t^2$, we see that \eqref{eq:AB-identity} for $i \leq j$ is equivalent to
\begin{equation}
\label{eq:AB-upper}
 A_{i,j+1} = tA_{ij}-tr_0^{i-j}\big(B'_{ij}-tB'_{i-1,j}\big) \qquad (i \leq j) ,
\end{equation}
and, dividing by $r_0^i$ instead, that \eqref{eq:AB-identity} for $i > j$ is equivalent to
\begin{equation}
\label{eq:AB-lower}
 B'_{ij} = tB'_{i-1,j}+r_0^{j-i}\big(A_{ij}-t_0A_{i,j+1}\big) \qquad (i > j) .
\end{equation}
Every entry $(i,j')$ of the strict upper triangle is of the form $(i,j+1)$ with $j = j'-1 \geq i$. Hence the right-hand sides of \eqref{eq:AB-upper} and \eqref{eq:AB-lower}, computed from $(a_+,b_-)$, define a map $\Psi(a_+,b_-) = (a'_+,b'_-)$, and its fixed points are exactly the solutions of \eqref{eq:AB-identity}. We use the Banach space $\mathfrak{X}$ of pairs $(a_+,b_-)$ with $\|(a_+,b_-)\| \ov{\mathrm{def}}{=} \max(\|a_+\|_{\mathrm{S}},\|b_-\|_{\mathrm{S}}) < \infty$. Completeness follows from entrywise completeness and the uniform bounds on finite partial sums.

Moving the entries of a triangle by a fixed injective map of the index set of the form $(i,j) \mapsto (i,j+1)$, $(i,j) \mapsto (i+1,j)$ or $(i,j) \mapsto (j,i)$, and their compositions, does not increase $\|\cdot\|_{\mathrm{S}}$, and multiplying the entries by scalars of modulus at most $\kappa$ multiplies $\|\cdot\|_{\mathrm{S}}$ by at most $\kappa$. In \eqref{eq:AB-upper}, the term $tA_{ij}$ is $0$ for $i = j$ and a shifted entry of $a_+$ with coefficient $t$ for $i < j$. The term $-tr_0^{i-j}B'_{ij}$ equals $-t$ for $i = j$, and for $i < j$ it is a reflected and shifted entry of $b_-$ with coefficient of modulus at most $tr_0^{-1} \leq t$. The term $t^2r_0^{i-j}B'_{i-1,j}$ vanishes for $i = 0$, and for $i \geq 1$ it is a reflected and shifted entry of $b_-$, since $i-1 < j$, with coefficient at most $t^2$. In \eqref{eq:AB-lower}, the term $tB'_{i-1,j}$ equals $t$ for $i-1 = j$ and is a shifted entry of $b_-$ with coefficient $t$ for $i-1 > j$. The term $r_0^{j-i}A_{ij}$ is a reflected entry of $a_+$ with coefficient at most $r_0^{-1} = t^2$. The term $-t_0r_0^{j-i}A_{i,j+1}$ vanishes for $i = j+1$, and for $i \geq j+2$ it is a reflected and shifted entry of $a_+$ with coefficient at most $t_0r_0^{-2} = t^3 \leq t$. Thus $\Psi(x) = c_0+\Lambda_0x$, where $c_0$ has the entries $-t$ on the first superdiagonal and $t$ on the first subdiagonal, so that $\|c_0\| = t$, and $\Lambda_0$ is linear with $\|\Lambda_0\| \leq 2t+t^2 < 1$. The fixed point $x = \sum_{m \geq 0}\Lambda_0^mc_0$ satisfies $\|x\| \leq \tfrac{t}{1-2t-t^2}$. The matrix $A$ has off-diagonal part $a_++a_+^{\mathsf T}$, so $\|A\|_{\mathrm{S}} \leq \tfrac{2t}{1-2t-t^2}$, and similarly for $B'-I$. All entries are real. More explicitly, on the second triangle the shift coming from $A_{i,j+1}$ restricts to $i \geq j+2$, transposes the upper triangle and shifts the column back by one. Deleting the missing boundary entries can only decrease each absolute row or column sum. Finally, with $t = \tfrac{1}{12h_0}$, $1-2t-t^2 \geq 1-\tfrac16-\tfrac{1}{144} > \tfrac{2.4}{3}$, so $\tfrac{2t}{1-2t-t^2} < \tfrac{2.5}{12h_0} < \tfrac{1}{4h_0}$.
\end{proof}

\emph{Step 2: finite sections.} For $N \geq 1$ let $A_N$ and $B'_N$ be the compressions of $A$ and $B'$ to the indices $0,\ldots,N$, viewed as matrices on $\Cbb^{N+1}$ with basis $f_0,\ldots,f_N$. They satisfy $\|A_N\| \leq \|A\| < \tfrac{1}{4h_0}$ and $\|B'_N-I\| < \tfrac{1}{4h_0}$. Let $S_N$ be the shift $f_j \mapsto f_{j+1}$ ($j < N$), $f_N \mapsto 0$, let $D'_N \ov{\mathrm{def}}{=} \diag(r_0^{j-N})_{j=0}^N$ and $W_N \ov{\mathrm{def}}{=} (I-t_0S_N)D'_N$. Then
\begin{equation}
\label{eq:AB-section}
 A_NW_N-W_NB'_N = t_0 a^{(N)}f_N^* ,\qquad a^{(N)} \ov{\mathrm{def}}{=} \sum_{i=0}^NA_{i,N+1}f_i ,\qquad \|a^{(N)}\| \leq \|A\| .
\end{equation}
Indeed, for $0 \leq i,j \leq N$ the $(i,j)$ entry of $A_NW_N$ is $r_0^{j-N}(A_{ij}-t_0A_{i,j+1}\mathbf{1}_{\{j < N\}})$ and that of $W_NB'_N$ is $r_0^{-N}(r_0^iB'_{ij}-t_0r_0^{i-1}B'_{i-1,j})$. By \eqref{eq:AB-identity} their difference is $t_0A_{i,N+1}\mathbf{1}_{\{j = N\}}$. The vector $a^{(N)}$ is a compression of the column $Af_{N+1}$.

\emph{Step 3: the densities.} Let $\Lambda_N \ov{\mathrm{def}}{=} \diag(\e^{-2kj})_{j=0}^N$ and $\pi_j \ov{\mathrm{def}}{=} \tfrac{\e^{-2kj}}{\sum_{l=0}^N\e^{-2kl}}$. Let the system space be the orthogonal sum of a chain $\cal{R}' \cong \Cbb^{N+1}$ with basis $(f_j^{\cal{R}'})$, of $k$ chains $\cal{L}_1,\ldots,\cal{L}_k \cong \Cbb^{N+1}$ with bases $(f_j^{(\iota)})$, and of a line $\Cbb f_\star$. Choose $m_R,m_L > 0$ with $m_L = \e^{-4kN}m_R$ and $m_R+m_L = \tfrac2k$, and let $\varphi$ be the diagonal density with weights $m_R\pi_j$ on $\cal{R}'$, $\tfrac{m_L}{k}\pi_j$ on each $\cal{L}_\iota$, and $1-\tfrac2k$ at $f_\star$. On each $\cal{L}_\iota$ put $X_a \ov{\mathrm{def}}{=} \tfrac k2+2kh_0A_N$ and $X_b \ov{\mathrm{def}}{=} \tfrac k2-2kh_0A_N$. On $\cal{R}'$ put $X_b \ov{\mathrm{def}}{=} \tfrac k2+2kh_0(B'_N-I)$ and $X_a \ov{\mathrm{def}}{=} \tfrac k2-2kh_0(B'_N-I)$. Put $X_j \ov{\mathrm{def}}{=} 0$ on all chains for $j \notin \{a,b\}$. At $f_\star$ put $X_a = X_b \ov{\mathrm{def}}{=} 0$ and $X_j \ov{\mathrm{def}}{=} \tfrac{k}{k-2}$ for $j \notin \{a,b\}$. All $X_j$ are block diagonal. Since $2kh_0\|A_N\|,2kh_0\|B'_N-I\| < \tfrac k2$, all $X_j$ are positive, and $\sum_jX_j = kI$. Put $\rho_j \ov{\mathrm{def}}{=} \varphi^{\frac12}X_j\varphi^{\frac12}$. The diagonals of $A_N$ and $B'_N-I$ vanish, so $\Tr\rho_a = \Tr\rho_b = \tfrac k2(m_R+m_L) = 1$, and $\Tr\rho_j = (1-\tfrac2k)\tfrac{k}{k-2} = 1$ for $j \notin \{a,b\}$. The mean is $\varphi$, which is invertible, and $X_j = \varphi^{-\frac12}\rho_j\varphi^{-\frac12}$. On each chain, $\varphi$ is a scalar multiple of $\Lambda_N$, so that $\varphi^{\i u}X\varphi^{-\i u} = \vartheta_u(X) \ov{\mathrm{def}}{=} \Lambda_N^{\i u}X\Lambda_N^{-\i u}$ for $X$ acting on one chain. We have $\vartheta_u(S_N) = \e^{-2\i ku}S_N$ and $\vartheta_u(D'_N) = D'_N$, hence $\vartheta_u(W_N) = (I-t_0\e^{-2\i ku}S_N)D'_N$.

\emph{Step 4: the unitary.} Fix $a' \notin \{a,b\}$ and put $\mathbf{q} \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt2}(e_b-e_{a'})$, a unit vector orthogonal to $\mathbf{p}$ with $\mathbf{q}_a = 0$ and $\mathbf{q}_b = \tfrac{1}{\sqrt2}$. Let $\cal{E} \ov{\mathrm{def}}{=} \{\mathbf{p},e_b\}^\perp \subset \Cbb^k$, of dimension $k-2 \geq 2$. By Gram--Schmidt, the orthogonal projection of $e_a$ onto $\cal{E}$ has squared norm $1-\tfrac1k-\tfrac{1}{k(k-1)} = \tfrac{k-2}{k-1} \geq \tfrac23$. Since $\dim\cal{E} \geq 2$, there is a real unit vector $\mathbf{v} \in \cal{E}$ with $\la\mathbf{v},e_a\ra = \tfrac{1}{t_0\sqrt2}$, because $\tfrac{1}{t_0\sqrt2} \leq \sqrt{2/3}$. For instance, take the normalized projection $v_0$ of $e_a$ and a real unit vector $v_1$ of $\cal{E}$ orthogonal to $v_0$. With $d_0 = \sqrt{(k-2)/(k-1)}$ and $t_1 = 1/(t_0\sqrt{2}d_0)$ the choice $t_1v_0+\sqrt{1-t_1^2}v_1$ works, since $\la v_1,e_a\ra = 0$. Thus $\mathbf{v} \perp \mathbf{p}$, $\mathbf{v}_b = 0$ and $\mathbf{v}_a = \tfrac{1}{t_0\sqrt2}$. Let $\mathbf{w}$ be a unit vector orthogonal to $\mathbf{p},e_a,e_b$, which exists since $k \geq 4$, and let $\mathbf{x}_1,\ldots,\mathbf{x}_{k-2}$ be an orthonormal basis of $\{\mathbf{p},\mathbf{q}\}^\perp$. Define $J \co \Cbb^k \ot \cal{R}' \to \Cbb^k \ot (\cal{L}_1 \oplus \cdots \oplus \cal{L}_k)$ on the orthonormal basis by
\begin{align*}
 &\mathbf{p} \ot f_j^{\cal{R}'} \mapsto \mathbf{v} \ot f_j^{(1)} ,\qquad
 \mathbf{q} \ot f_j^{\cal{R}'} \mapsto -\mathbf{p} \ot f_{j+1}^{(1)}\quad (j < N) ,\\
 &\mathbf{q} \ot f_N^{\cal{R}'} \mapsto \mathbf{w} \ot f_0^{(2)} ,\qquad
 \mathbf{x}_i \ot f_j^{\cal{R}'} \mapsto \mathbf{w} \ot f_j^{(i+2)}\quad (1 \leq i \leq k-2) .
\end{align*}
The images are orthonormal, since $\mathbf{v} \perp \mathbf{p}$ and different copies are orthogonal, so $J$ is an isometry. Put $L_0 \ov{\mathrm{def}}{=} J(I_k \ot D'_N)$, a contraction with $L_0^*L_0 = I_k \ot D_N'^2$. On $(\Cbb^k \ot \cal{R}') \oplus (\Cbb^k \ot \bigoplus_\iota\cal{L}_\iota)$ let
\[
 V \ov{\mathrm{def}}{=} \begin{pmatrix} (I-L_0^*L_0)^{\frac12} & -L_0^* \\ L_0 & (I-L_0L_0^*)^{\frac12}\end{pmatrix} ,
\]
extended by the identity on $\Cbb^k \ot \Cbb f_\star$. Since $L_0f(L_0^*L_0) = f(L_0L_0^*)L_0$ for every continuous function $f$ on $[0,1]$, which holds for polynomials by induction on the degree and then for continuous functions by uniform approximation, $V$ is unitary. Let $R(x) \ov{\mathrm{def}}{=} VxV^*$, with the trivial dilation $\cal{K} = \Cbb$.

\emph{Step 5: the blocks of the rotated unitary.} The block of $V$ from $\Cbb^k \ot \cal{R}'$ to itself is $I_k \ot (I-D_N'^2)^{\frac12}$, which commutes with $U_u$ and has vanishing off-diagonal blocks. The block from $\Cbb^k \ot \cal{R}'$ to $\Cbb^k \ot \cal{L}_1$ is $L_0$ followed by the projection onto the first copy, that is $(\mathbf{v}\mathbf{p}^* \ot I-\mathbf{p}\mathbf{q}^* \ot S_N)(I \ot D'_N)$, after identifying $\cal{R}'$ and $\cal{L}_1$ with $\Cbb^{N+1}$. Since $U_u^*\mathbf{v} = \mathbf{v}$, $U_u^*\mathbf{p} = \e^{-\i ku}\mathbf{p}$ and $U_u^*\mathbf{q} = \mathbf{q}$, conjugation by $U_u$ multiplies $\mathbf{v}\mathbf{p}^*$ by $\e^{\i ku}$ and $\mathbf{p}\mathbf{q}^*$ by $\e^{-\i ku}$. The $(a,b)$ entries are $(\mathbf{v}\mathbf{p}^*)_{ab} = \tfrac{1}{t_0\sqrt{2k}}$ and $(\mathbf{p}\mathbf{q}^*)_{ab} = \tfrac{1}{\sqrt{2k}}$, so that
\begin{equation}
\label{eq:pair-block}
 P_{\cal{L}_1}V(u)_{ab}|_{\cal{R}'} = \frac{\e^{\i ku}}{t_0\sqrt{2k}}\big(I-t_0\e^{-2\i ku}S_N\big)D'_N = \frac{\e^{\i ku}}{t_0\sqrt{2k}}\vartheta_u(W_N) .
\end{equation}
The blocks from $\Cbb^k \ot \cal{R}'$ to the other copies involve $\mathbf{w}\mathbf{q}^*$ and $\mathbf{w}\mathbf{x}_i^*$, which commute with $U_u$ and have vanishing $(a,b)$ and $(b,a)$ entries since $\mathbf{w}_a = \mathbf{w}_b = 0$. The $(b,a)$ entries of $\mathbf{v}\mathbf{p}^*$ and $\mathbf{p}\mathbf{q}^*$ are $\mathbf{v}_b\overline{\mathbf{p}_a} = 0$ and $\mathbf{p}_b\overline{\mathbf{q}_a} = 0$. Hence $V(u)_{ab}$ restricted to $\cal{R}'$ is given by \eqref{eq:pair-block} with range in $\cal{L}_1$, and $V(u)_{ba}$ vanishes on $\cal{R}'$. Both vanish on $f_\star$.

\emph{Step 6: the raw defects.} Let $Z(u) = V(u)_{ab}$. Since all $X_j$ and $\varphi$ are block diagonal, the restriction of $\Delta_{ab}(u) = d_{ab}Z(u)+Z(u)J_b(u)-J_a(u)Z(u)$ to $\cal{R}'$ only involves $J_b(u)|_{\cal{R}'} = 2kh_0\vartheta_u(B'_N-I)$ and $J_a(u)|_{\cal{L}_1} = 2kh_0\vartheta_u(A_N)$. With $d_{ab} = 2kh_0$ and \eqref{eq:pair-block}, \eqref{eq:AB-section},
\[
 \Delta_{ab}(u)|_{\cal{R}'} = \frac{2kh_0\e^{\i ku}}{t_0\sqrt{2k}}\vartheta_u\big(W_NB'_N-A_NW_N\big) = -\frac{2kh_0\e^{\i ku}}{\sqrt{2k}}\vartheta_u\big(a^{(N)}f_N^*\big) .
\]
In this computation the term $d_{ab}Z(u)$ cancels the contribution of $-I$ in $B'_N-I$. The notation $\vartheta_u(W_N)$ uses the fixed identification of the two chains and the same diagonal $\Lambda_N$ on both sides. The unequal scalar masses cancel within each conjugation of $X_a$ or $X_b$ separately. Since $f_N^*\Lambda_N^{-\i u}\varphi^{\frac12}|_{\cal{R}'} = \e^{2\i kuN}\sqrt{m_R\pi_N}f_N^*$, $\|a^{(N)}\| < \tfrac{1}{4h_0}$, $m_R \leq \tfrac2k$ and $\pi_N \leq \e^{-2kN}$, we get $\|\Delta_{ab}(u)|_{\cal{R}'}\varphi^{\frac12}|_{\cal{R}'}\|_2 \leq \tfrac{2kh_0}{\sqrt{2k}} \cdot \tfrac{1}{4h_0} \cdot \sqrt{\tfrac2k}\e^{-kN} = \tfrac12\e^{-kN}$. On the chains $\cal{L}_\iota$, since $Z(u)$ is a contraction and $\|J_j(u)\| \leq \tfrac k2$, we have $\|\Delta_{ab}(u)\| \leq |d_{ab}|+\|J_b(u)\|+\|J_a(u)\| \leq |d_{ab}|+k \leq 2k(k-1)+k \leq 2k^2$, and the restriction of $\varphi$ to $\bigoplus_\iota\cal{L}_\iota$ has trace $m_L \leq \tfrac2k\e^{-4kN}$, so this part contributes at most $2k^2\sqrt{2/k} \e^{-2kN}$. Both defects vanish on $f_\star$, and $\Delta_{ba}(u)$ vanishes on $\cal{R}'$. Summing the contributions of the orthogonal input blocks, there is a constant $c_k$ depending only on $k$ with
\[
 \sup_{u \in \R}\|\Delta_{ab}(u)\|_\varphi+\sup_{u \in \R}\|\Delta_{ba}(u)\|_\varphi \leq c_k\e^{-kN} .
\]

Explicitly, $\|\Delta_{ab}(u)\|_\varphi \leq \tfrac12\e^{-kN}+2k^2\sqrt{\tfrac2k}\e^{-2kN}$ and $\|\Delta_{ba}(u)\|_\varphi \leq 2k^2\sqrt{\tfrac2k}\e^{-2kN}$, so that one may take $c_k \ov{\mathrm{def}}{=} \tfrac12+4\sqrt2k^{\frac32}$.

\emph{Step 7: conclusion.} By \eqref{eq:pair-block} at $u = 0$ and $W_Nf_0 = r_0^{-N}(f_0-t_0f_1)$,
\[
 \|V_{ab}\|_\varphi \geq \big\|V(0)_{ab}\varphi^{\frac12}f_0^{\cal{R}'}\big\| = \sqrt{m_R\pi_0} \frac{\sqrt{1+t_0^2}}{t_0\sqrt{2k}} r_0^{-N} \geq c'_kr_0^{-N} ,
\]
with $c'_k \ov{\mathrm{def}}{=} \tfrac{\sqrt{1-\e^{-2k}}}{\sqrt2k} > 0$ independent of $N$. Indeed $m_R \geq m_L$ and $m_R+m_L = \tfrac2k$ give $m_R \geq \tfrac1k$, the bound $\sum_{l=0}^N\e^{-2kl} \leq (1-\e^{-2k})^{-1}$ gives $\pi_0 \geq 1-\e^{-2k}$, and $\sqrt{1+t_0^2} \geq t_0$. The hypothesis \eqref{eq:pair-hypothesis} gives $c'_kr_0^{-N} \leq C_{\mathrm{pair}}(c_k\e^{-kN})^\beta$ for every $N \geq 1$. Equivalently, on taking logarithms, $(k\beta-\log r_0)N \leq \log(C_{\mathrm{pair}}c_k^\beta/c'_k)$, with the right hand side bounded for fixed labels and fixed $k$. Then, dividing by $N$ and letting $N \to \infty$ gives $k\beta \leq \log r_0 = 2\log t_0$. \qed

The assumption $a < b$ in Theorem~\ref{thm:pair} only fixes a sign. Suppose that $1 \leq b < a \leq k$ and put $h_0 \ov{\mathrm{def}}{=} a-b$. We keep the construction above and reverse the signs of the perturbations in Step 3. On each $\cal{L}_\iota$ we put $X_a \ov{\mathrm{def}}{=} \tfrac k2-2kh_0A_N$ and $X_b \ov{\mathrm{def}}{=} \tfrac k2+2kh_0A_N$, and on $\cal{R}'$ we put $X_b \ov{\mathrm{def}}{=} \tfrac k2-2kh_0(B'_N-I)$ and $X_a \ov{\mathrm{def}}{=} \tfrac k2+2kh_0(B'_N-I)$. The positivity, the identity $\sum_{j=1}^kX_j = kI$ and the traces are unchanged. Now $d_{ab} = -2kh_0$, $J_b(u)|_{\cal{R}'} = -2kh_0\vartheta_u(B'_N-I)$ and $J_a(u)|_{\cal{L}_1} = -2kh_0\vartheta_u(A_N)$, so that $\Delta_{ab}(u)|_{\cal{R}'}$ is the opposite of the operator computed in Step 6. The other steps do not use the sign of $b-a$. Hence \eqref{eq:pair-hypothesis} implies $\beta \leq \tfrac{2\log(12|b-a|)}{k}$ for all $a \neq b$. This number is smaller than $1$ for every pair as soon as $k \geq 10$, since $2\log(12(k-1)) < k$ for these $k$.

\begin{prop}
\label{prop:pair-global}
In the construction of the proof of Theorem~\ref{thm:pair},
\[
 \delta \geq \frac{\e^k}{\lambda}m_R\pi_0\sqrt{1-r_0^{-2N}} r_0^{-N}-m_L .
\]
Consequently $\delta \geq c''_kr_0^{-N}$ for all large $N$ and some $c''_k > 0$, whereas the raw defects of the selected pairs are at most $c_k\e^{-kN}$. Moreover the labels $j \notin \{a,b\}$ commute with $\varphi$, so that $E \leq C_k^{\mathrm{com}}\sqrt\delta$ for these data by Proposition~\ref{prop:commuting}.
\end{prop}

\begin{proof}
Put $x \ov{\mathrm{def}}{=} \mathbf{p} \ot f_0^{\cal{R}'}$ and $z \ov{\mathrm{def}}{=} \mathbf{v} \ot f_0^{(1)} = Jx$. Write $D = D_{\cal{R}'}+D_{\cal{L}}+D_\star$ according to the three summands. Since $D$ is block diagonal, $\la Dx,z\ra = 0$, and $\la VD_\star V^*x,z\ra = \la D_\star V^*x,V^*z\ra = 0$. Moreover $|\la VD_{\cal{L}}V^*x,z\ra| \leq \|D_{\cal{L}}\|_1 = m_L$. Finally, $V^*x$ has component $(I-L_0^*L_0)^{\frac12}x = \sqrt{1-r_0^{-2N}}x$ in $\Cbb^k \ot \cal{R}'$ and $V^*z$ has component $L_0^*z = (I \ot D'_N)J^*z = r_0^{-N}x$ there. Since $\tau\mathbf{p} = \tfrac{\e^k}{\lambda}\mathbf{p}$, we get $\la VD_{\cal{R}'}V^*x,z\ra = \sqrt{1-r_0^{-2N}} r_0^{-N}\tfrac{\e^k}{\lambda}m_R\pi_0$. Hence $\delta \geq \|R(D)-D\| \geq |\la(R(D)-D)x,z\ra|$ is at least the stated quantity. Since $r_0 = 144h_0^2 \leq 144(k-1)^2 < \e^{4k}$ for $k \geq 4$ (at $k = 4$, $1296 < \e^{16}$, and the left side is multiplied by at most $\tfrac{16}{9} < \e^4$ when $k$ increases by one), $m_L \leq \tfrac2k\e^{-4kN}$ is negligible compared with $r_0^{-N}$. For $j \notin \{a,b\}$, $\rho_j = f_\star f_\star^*$ commutes with $\varphi$.
\end{proof}

\begin{remark}
\label{rem:pair-scope}
\normalfont
1. Since $\int_{\R}h = 1$, the hypothesis \eqref{eq:pair-hypothesis} is weaker than the analogous estimate in which the suprema are replaced by any finite collection of Fourier coefficients $\int_{\R}h(u)\e^{-\i\xi u}\Delta_{ab}(u)\d u$, $\xi \in \R$, of the two raw defects. Indeed each norm of a Fourier coefficient is bounded by the supremum of the corresponding norm, and summing a fixed finite number only changes the constant. Theorem~\ref{thm:pair} thus applies to power estimates of this form using only the equations \eqref{eq:fourier} of one pair and of its reverse.

2. For $h_0 \geq H$ the bound of Theorem~\ref{thm:pair} is $\tfrac{2\log(12h_0)}{k} \leq \tfrac{2\log(12k)}{k}$. The iteration of Proposition~\ref{prop:far-pairs} uses only the equations of one pair with $h_0 \geq H$, and its input is the residual of size $\sqrt\delta$. Measured against the raw residual it gives the exponent $2b_k^\circ \sim \tfrac{2\log k}{k}$. Thus, among arguments which use one pair at a time, Proposition~\ref{prop:far-pairs} has the optimal order of magnitude. More precisely, let $a \neq b$ with $h_0 \ov{\mathrm{def}}{=} |b-a| < r_k$, a condition satisfied by all pairs when $k \geq 6$, as we check at the end of this part. Put $\zeta \ov{\mathrm{def}}{=} \sup_{u \in \R}\|\Delta_{ab}(u)\|_\varphi$ and suppose that $0 < \zeta \leq 1$. Since $\int_{\R}h = 1$, we have $\|\Delta_{ab,l}\|_\varphi \leq \zeta$ for $l \in I_0$, hence $\|G_{ab}\|_{\mathrm{w}} \leq \tfrac{\sqrt3\e^{k/4}}{2kh_0}\zeta$. The argument of Proposition~\ref{prop:far-pairs}, with $H$ replaced by $h_0$, with $G_k\sqrt\delta$ replaced by this bound and with $N \ov{\mathrm{def}}{=} \lfloor\tfrac{\log(1/\zeta)}{\log(r_k/q)}\rfloor$ iterations, gives
\[
 \|V_{ab}\|_\varphi \leq \sum_{l \in I_0}\|Z_l\|_\varphi \leq C\zeta^{\beta(h_0)} ,\qquad
 \beta(h_0) \ov{\mathrm{def}}{=} \frac{\log(h_0/q)}{\log(r_k/q)} ,
\]
where $C$ depends only on $k$. For $\zeta = 0$ the same iteration gives $V_{ab} = 0$, and for $\zeta > 1$ we use $\|V_{ab}\|_\varphi \leq 1$. Consequently, for $k \geq 4$, the supremum of the exponents $\beta$ admissible in \eqref{eq:pair-hypothesis} for the pair $(a,b)$ lies between $\beta(h_0)$ and $\tfrac{2\log(12h_0)}{k}$. For $h_0 \geq H$ both numbers are equivalent to $\tfrac{2\log k}{k}$ as $k \to \infty$, since $\log r_k = \tfrac k2+O(1)$ and $\log h_0 = \log k+O(1)$. In this range the leading term is therefore determined. It remains to check that $r_k > k-1$ for $k \geq 6$. As in the proof of Lemma~\ref{lem:rk} we have $1+s \geq \tfrac{273}{128}$, hence
\[
 r_6 \geq \frac{273}{512}\Big(1+\frac92+\frac{27}{8}+\frac{81}{80}\Big) > 5 ,\qquad
 r_7 \geq \frac{273}{512}\Big(1+\frac{49}{8}+\frac{2401}{384}\Big) > 6 ,
\]
by the first terms of the power series of $\cosh(3)$ and $\cosh(\tfrac72)$. Moreover $r_{k+2} \geq \tfrac32r_k$ by that proof, and $\tfrac32(k-1) \geq k+1$ for $k \geq 5$, so that the assertion follows by induction.

3. By Proposition~\ref{prop:pair-global}, when $k > \log r_0 = 2\log(12h_0)$ the raw defects of the selected pairs decay strictly faster than $\delta$ as $N \to \infty$, so that their smallness is not a smallness of $\delta$ of the same order. For every $k \geq 4$, whether or not this inequality on $k$ holds, the bound $E \leq C_k^{\mathrm{com}}\sqrt\delta$ of the same proposition shows that the construction is not a counterexample to a power bound for $\eta_k$. Within estimates of the form \eqref{eq:pair-hypothesis} the exponent cannot exceed $\tfrac{2\log(12h_0)}{k}$, so that its order of magnitude cannot be improved. An exponent independent of $k$ must therefore use information beyond the raw defects of one pair and of its reverse, for instance from several columns simultaneously and from the approximate conservation of $D$, as in Step 2 of the proof of Corollary~\ref{cor:gap}.
\end{remark}

\subsection{No exponent larger than one half for at least three labels}
\label{subsec:half-optimal}

The two preceding theorems concern methods. We now give an elementary example which bounds the function $\eta_k$ itself from below. It uses a label whose relative density commutes with a matrix which does not commute with all the other relative densities.

\begin{prop}
\label{prop:half-optimal}
Let $k \geq 3$ be an integer and let $\lambda = \e^k+k-1$ as in Definition~\ref{def:binary-coding}. Then
\begin{equation}
\label{eq:half-lower}
 \eta_k(t) \geq \frac{1}{\sqrt{5k\lambda}} t^{\frac12} \qquad \Big(0 \leq t \leq \frac{1}{5k\lambda}\Big) .
\end{equation}
In particular, if $\alpha > 0$ and $C_\star < \infty$ satisfy $\eta_k(t) \leq C_\star t^\alpha$ for any $t \in [0,2]$, then $\alpha \leq \tfrac12$. For $k \in \{3,4\}$ the exponent $b_k = \tfrac12$ of Theorem~\ref{thm:far} is optimal.
\end{prop}

\begin{proof}
\emph{Step 1: the data.} Let $n \ov{\mathrm{def}}{=} 2$, let $(f_1,f_2)$ be the canonical basis of $\Cbb^2$, and put $\rho_1 \ov{\mathrm{def}}{=} f_1f_1^*$, $\rho_2 \ov{\mathrm{def}}{=} f_2f_2^*$ and $\rho_j \ov{\mathrm{def}}{=} \tfrac12I_2$ for $3 \leq j \leq k$. The mean is $\varphi = \tfrac1k(I_2+\tfrac{k-2}{2}I_2) = \tfrac12I_2$. Put
\[
 g \ov{\mathrm{def}}{=} f_1f_2^*-f_2f_1^* ,\qquad
 p_i \ov{\mathrm{def}}{=} I_k \ot f_if_i^* \quad (i = 1,2) ,\qquad
 G \ov{\mathrm{def}}{=} \tau^{\frac12}e_{33}\tau^{-\frac12} \ot g .
\]
Then $g^* = -g$ and $g^*g = I_2$. Since $2kj\varphi = kjI_2$, we have $C = \sum_{j=1}^k\tau^{\frac12}e_{jj}\tau^{\frac12} \ot (kjI_2+\rho_j)$, and $\rho_3 = \tfrac12I_2$ commutes with $g$. For $1 \leq j \leq k$ we have $\tau^{\frac12}e_{33}\tau^{-\frac12} \cdot \tau^{\frac12}e_{jj}\tau^{\frac12} = \delta_{3j}\tau^{\frac12}e_{33}\tau^{\frac12}$. Hence
\begin{align*}
 GD+DG^* &= \frac12\tau^{\frac12}e_{33}\tau^{\frac12} \ot (g+g^*) = 0 ,\\
 GC+CG^* &= \Big(3k+\frac12\Big)\tau^{\frac12}e_{33}\tau^{\frac12} \ot (g+g^*) = 0 ,\\
 G\sigma_1+\sigma_1G^* &= \tau^{\frac12}e_{33}\tau^{\frac12} \ot (g\rho_1-\rho_1g) = -\tau^{\frac12}e_{33}\tau^{\frac12} \ot (f_1f_2^*+f_2f_1^*) .
\end{align*}
Since $f_1f_2^*+f_2f_1^*$ has trace norm $2$, the last operator has trace norm $2\tau_{33} = \tfrac2k$. Thus the map $x \mapsto Gx+xG^*$ annihilates $D$ and $C$ but not $\sigma_1$.

\emph{Step 2: the channel.} Let $0 < \epsi \leq \tfrac{1}{5\lambda}$. We have $G^*G = \tau^{-\frac12}e_{33}\tau e_{33}\tau^{-\frac12} \ot g^*g = \tfrac1k\tau^{-\frac12}e_{33}\tau^{-\frac12} \ot I_2$, which commutes with $p_1$ and $p_2$. Since $\|\tau^{-\frac12}e_{33}\tau^{-\frac12}\| = \la\tau^{-1}e_3,e_3\ra \leq \lambda$, we obtain $\|G\|^2 \leq \tfrac\lambda k$, and the operator $T_\epsi \ov{\mathrm{def}}{=} I+\epsi^2G^*G$ satisfies $I \leq T_\epsi \leq (1+\tfrac{\epsi^2\lambda}{k})I$. Moreover $p_iGp_i = 0$, since $f_i^*gf_i = 0$. Put $K_i \ov{\mathrm{def}}{=} (I+\epsi G)p_iT_\epsi^{-\frac12}$ for $i = 1,2$. Then
\[
 \sum_{i=1}^2K_i^*K_i = T_\epsi^{-\frac12}\Big(\sum_{i=1}^2p_i(I+\epsi G^*)(I+\epsi G)p_i\Big)T_\epsi^{-\frac12}
 = T_\epsi^{-\frac12}(I+\epsi^2G^*G)T_\epsi^{-\frac12} = I ,
\]
so that $R(x) \ov{\mathrm{def}}{=} K_1xK_1^*+K_2xK_2^*$ defines a channel $R$ on $(\M_k \ot \M_2)_*$.

\emph{Step 3: the expansion.} Let $x$ be a density commuting with $p_1$ and $p_2$, for instance $D$, $B$ or $\sigma_1$, and put $x' \ov{\mathrm{def}}{=} T_\epsi^{-\frac12}xT_\epsi^{-\frac12}$. Since $x'$ commutes with $p_1$ and $p_2$, we have $\sum_{i=1}^2p_ix'p_i = x'$, hence $R(x) = (I+\epsi G)x'(I+\epsi G^*)$ and
\[
 R(x)-x-\epsi(Gx+xG^*) = \epsi^2GxG^*+(I+\epsi G)(x'-x)(I+\epsi G^*) .
\]
The inequality $1-(1+r)^{-\frac12} \leq \tfrac r2$ for $r \geq 0$ gives $\|I-T_\epsi^{-\frac12}\| \leq \tfrac{\epsi^2\lambda}{2k}$. From $x'-x = (T_\epsi^{-\frac12}-I)xT_\epsi^{-\frac12}+x(T_\epsi^{-\frac12}-I)$ we deduce $\|x'-x\|_1 \leq \tfrac{\epsi^2\lambda}{k}$. Since $\epsi\|G\| \leq \tfrac{1}{5\lambda}\sqrt{\tfrac\lambda k} \leq 1$, the right-hand side of the preceding identity has trace norm at most $\tfrac{\epsi^2\lambda}{k}+4\tfrac{\epsi^2\lambda}{k} = \tfrac{5\lambda\epsi^2}{k}$. By Step 1, taking $x = D$ and $x = B$ we get $\delta \leq \tfrac{5\lambda\epsi^2}{k}$, and taking $x = \sigma_1$ we get
\[
 E \geq \|R(\sigma_1)-\sigma_1\|_1 \geq \frac{2\epsi}{k}-\frac{5\lambda\epsi^2}{k} \geq \frac{\epsi}{k} .
\]

\emph{Step 4: conclusion.} For $0 < t \leq \tfrac{1}{5k\lambda}$ the number $\epsi \ov{\mathrm{def}}{=} \sqrt{\tfrac{kt}{5\lambda}}$ satisfies $\epsi \leq \tfrac{1}{5\lambda}$. For this choice $\delta \leq t$ and $E \geq \tfrac\epsi k = \sqrt{\tfrac{t}{5k\lambda}}$, which proves \eqref{eq:half-lower}, the case $t = 0$ being trivial. If $\eta_k(t) \leq C_\star t^\alpha$ for any $t \in [0,2]$, we divide by $t^{\frac12}$ and let $t \to 0^+$ in $\tfrac{1}{\sqrt{5k\lambda}} \leq C_\star t^{\alpha-\frac12}$ to obtain $\alpha \leq \tfrac12$.
\end{proof}

In this example the densities $\rho_1,\ldots,\rho_k$ do not depend on $t$, we have $\rho_3 = \varphi$ and $\varphi$ is a multiple of the identity. Thus $\rho_3$ commutes with $\varphi$, we have $\|\rho_3\varphi^\dagger\| = 1$, and all the modular frequencies are equal to $0$, so that $J_{b,1} = 0$ for $b \in \{1,k\}$. Hence for $k \geq 3$ the exponent $\tfrac12$ is also optimal in Proposition~\ref{prop:commuting}, in Theorem~\ref{thm:regular} for any $\Lambda \geq 1$ and in Theorem~\ref{thm:end}. For $\Lambda < 1$ the hypothesis of Theorem~\ref{thm:regular} is never satisfied, since $1 = \Tr(\rho_{j_0}\varphi^\dagger\varphi) \leq \|\rho_{j_0}\varphi^\dagger\|\Tr(\varphi)$. For $k \geq 2$, the family of the $k+1$ densities $\rho_1,\rho_2,\tfrac12I_2,\ldots,\tfrac12I_2$ is the padded family of its first $k$ members, and the lower bound of Step 3, for $k+1$ labels, concerns the label $1$, which is one of them. Hence the exponent $\tfrac12$ of Corollary~\ref{cor:padding} is optimal for any $k \geq 2$. The construction needs at least three labels. Indeed, suppose that a matrix $G \in \M_k \ot \M_n$ satisfies $GD+DG^* = 0$ and $GC+CG^* = 0$, as in Step 1. Let $e$ be the support projection of $D$. Multiplying the first relation on the left by $I-e$ we obtain $(I-e)GD = 0$, hence $Ge = eGe$. By \eqref{eq:binary-domination} we have $C = eCe$ and $\sigma_l = e\sigma_le$ for $1 \leq l \leq k$. Hence the two relations and the operators $G\sigma_l+\sigma_lG^*$ do not change if $G$ is replaced by $eGe$, and, restricting to the support of $\varphi$, we may suppose that $\varphi$ is invertible. The first relation shows that $G_0 \ov{\mathrm{def}}{=} -\i D^{-\frac12}GD^{\frac12}$ is selfadjoint. Since $C = D^{\frac12}YD^{\frac12}$ by \eqref{eq:Y}, the second one shows that $G_0$ commutes with $Y$. The spectra of the diagonal blocks $2kjI_n+X_j$ of $Y$ are contained in the pairwise disjoint intervals $[2kj,2kj+k]$. Hence $G_0 = \sum_{j=1}^ke_{jj} \ot w_j$, where $w_j$ commutes with $X_j$, and
\[
 G\sigma_l+\sigma_lG^* = \i D^{\frac12}\Big(\sum_{j=1}^ke_{jj} \ot (w_jX_l-X_lw_j)\Big)D^{\frac12} \quad (1 \leq l \leq k) .
\]
Thus $G$ moves a coded state at the first order if and only if some $w_j$, which commutes with $X_j$, does not commute with all the other relative densities. This is impossible for $k = 2$, since $X_1+X_2 = 2I_n$, and we do not know whether the exponent $\tfrac12$ is optimal for $k = 2$. For $k \geq 5$ we have $b_k < \tfrac12$, so that \eqref{eq:half-lower} leaves a gap with Theorem~\ref{thm:far}, and it does not decide whether an exponent independent of $k$ exists.


\section{The power bound over arbitrary von Neumann algebras}
\label{vn:sec}

The estimates of Sections~\ref{sec:fourier-equations} and \ref{sec:power} are uniform in the dimension $n$, but their proofs use the trace of $\M_n$, eigenbases of $D$ and finite-dimensional dilations. In this section we show that Theorem~\ref{thm:far} holds for normal states on an arbitrary von Neumann algebra, with the same exponents and the same constants. Subsections~\ref{vn:subsec-corner}--\ref{vn:subsec-proof} contain the proof. Subsections~\ref{vn:subsec-padded}, \ref{vn:subsec-end} and \ref{vn:subsec-regular} extend the results of Section~\ref{sec:half}, and Subsection~\ref{inj:subsec} gives a short proof for injective von Neumann algebras, which is independent of the general proof. We use the notation of Remark~\ref{rem:binary-general} and of Section~\ref{sec:fourier-equations} for the numbers $\lambda$, $c$, $M$, $q$, $s$, $y$, $H$ and $r_k$, for the matrices $\tau$, $P$ and $Q$ and for the functions $h^\theta$.

\begin{thm}
\label{vn:thm-main}
Let $k \geq 2$ be an integer, let $\cal{M}$ be a von Neumann algebra and let $\rho_1,\ldots,\rho_k$ be normal states on $\cal{M}$. Let $\varphi$ be their mean, let $D$, $B$, $C$ and $\sigma_1,\ldots,\sigma_k$ be the normal functionals on $\M_k \otvn \cal{M}$ of Remark~\ref{rem:binary-general}, and let $R$ be a channel on $(\M_k \otvn \cal{M})_*$. Put
\[
 \delta \ov{\mathrm{def}}{=} \max_{x \in \{D,B\}}\|R(x)-x\| ,\qquad
 E \ov{\mathrm{def}}{=} \max_{1 \leq j \leq k}\|R(\sigma_j)-\sigma_j\| .
\]
Then $E \leq C_k\delta^{b_k}$, where $b_k$ is the exponent of Definition~\ref{def:bk}, where $C_k$ is given by \eqref{eq:Ck} if $k \neq 4$, and where $C_4$ is the constant $C'_4$ of Proposition~\ref{prop:k4}.
\end{thm}

No hypothesis is made on $\cal{M}$: it need not be injective, semifinite or $\sigma$-finite, its predual need not be separable, and $\varphi$ need not be faithful. Since $\M_k$ is finite-dimensional, $\M_k \otvn \cal{M}$ is the algebraic tensor product $\M_k \ot \cal{M}$, and we put
\[
 \cal{L} \ov{\mathrm{def}}{=} \M_k \otvn \cal{M} .
\]
Its elements are the sums $Z = \sum_{a,b=1}^ke_{ab} \ot z_{ab}$ with $z_{ab} \in \cal{M}$. For a channel $R$ on $\cal{L}_*$ we denote by $R^\dagger \co \cal{L} \to \cal{L}$ its Heisenberg map, a normal ucp map with $R(\omega) = \omega \circ R^\dagger$ for any $\omega \in \cal{L}_*$. We refer to $(\cal{M},(\rho_j)_{j=1}^k,R)$ as the data. For matrix algebras these conventions are those of Section~\ref{sec:fourier-equations}.

The proof follows the same path as in the matrix case. We first pass to a corner in which the mean is faithful. We then replace the Hilbert--Schmidt norms by the norms of the states $\varphi$ and $D$ on spaces of intertwining operators, the eigenbases by the modular operators of $\varphi$ and $D$ and the right multiplications by a representation of the commutant $\cal{M}'$ on the space of the minimal Stinespring dilation. Every place where trace, eigenbases or finite dimension were used is listed in Subsection~\ref{vn:subsec-table}.

\subsection{The corner carrying the inputs and the outputs}
\label{vn:subsec-corner}

Let $\cal{N}$ be a von Neumann algebra and let $q_0 \in \cal{N}$ be a nonzero projection. We say that a normal functional $\omega \in \cal{N}_*$ is carried by $q_0$ if $\omega(Z) = \omega(q_0Zq_0)$ for any $Z \in \cal{N}$. The functionals carried by $q_0$ form a linear subspace of $\cal{N}_*$.

\begin{lemma}
\label{vn:lem-carried}
\begin{enumerate}
\item A normal positive functional $\omega$ on $\cal{N}$ with $\omega(1-q_0) = 0$ is carried by $q_0$.
\item If $\omega \in \cal{N}_*$ is carried by $q_0$, then its restriction to $q_0\cal{N}q_0$ has the same norm as $\omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The Cauchy--Schwarz inequality for the positive functional $\omega$ gives, for any $Z \in \cal{N}$,
\[
 |\omega((1-q_0)Z)|^2 \leq \omega(1-q_0)\omega(Z^*Z) = 0 ,\qquad
 |\omega(Z(1-q_0))|^2 \leq \omega(ZZ^*)\omega(1-q_0) = 0 .
\]
Hence $\omega(Z) = \omega(q_0Z) = \omega(q_0Zq_0)$, where the second equality is the second relation applied to $q_0Z$.

2. If $\|Z\| \leq 1$, then $q_0Zq_0$ belongs to the unit ball of $q_0\cal{N}q_0$. Hence
\[
 \|\omega\| = \sup_{\|Z\| \leq 1}|\omega(q_0Zq_0)| \leq \big\|\omega|_{q_0\cal{N}q_0}\big\| ,
\]
and the converse inequality holds since the unit ball of $q_0\cal{N}q_0$ is contained in that of $\cal{N}$.
\end{proof}

\begin{prop}
\label{vn:prop-corner}
Let $\Psi \co [0,\infty) \to [0,\infty)$ be a continuous function. Suppose that $E \leq \Psi(\delta)$ holds for all data whose mean is faithful. Then it holds for all data.
\end{prop}

\begin{proof}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be arbitrary data.

\emph{Step 1: the corner.} Consider the normal state $\psi \ov{\mathrm{def}}{=} \tfrac{1}{2}(\varphi+\Tr_1R(D))$ on $\cal{M}$, its support $p \ov{\mathrm{def}}{=} s(\psi)$ and the projection $\mathbf{q} \ov{\mathrm{def}}{=} 1 \ot p$ of $\cal{L}$. Since $\varphi \leq 2\psi$ and $\Tr_1R(D) \leq 2\psi$, both functionals vanish on $1-p$. Hence
\[
 D(1-\mathbf{q}) = \Tr(\tau)\varphi(1-p) = 0 ,\qquad
 R(D)(1-\mathbf{q}) = R(D)(1 \ot (1-p)) = (\Tr_1R(D))(1-p) = 0 .
\]
By \eqref{eq:binary-domination}, $0 \leq B \leq \tfrac{M}{c}D$ and $0 \leq \sigma_j \leq kD$. Since $R$ is positive, $0 \leq R(B) \leq \tfrac{M}{c}R(D)$ and $0 \leq R(\sigma_j) \leq kR(D)$. Thus each of the positive functionals $D$, $B$, $\sigma_j$, $R(D)$, $R(B)$ and $R(\sigma_j)$, $1 \leq j \leq k$, vanishes on $1-\mathbf{q}$, and by the first part of Lemma~\ref{vn:lem-carried} it is carried by $\mathbf{q}$.

\emph{Step 2: a channel on the corner.} We have $\mathbf{q}\cal{L}\mathbf{q} = \M_k \ot p\cal{M}p$, with unit $\mathbf{q}$. Fix a normal state $\chi$ on $\mathbf{q}\cal{L}\mathbf{q}$, for instance the restriction of $D$, and put
\[
 T_{\mathbf{q}}(x) \ov{\mathrm{def}}{=} \mathbf{q}R^\dagger(x)\mathbf{q}+\chi(x)\big(\mathbf{q}-\mathbf{q}R^\dagger(\mathbf{q})\mathbf{q}\big) ,\quad x \in \mathbf{q}\cal{L}\mathbf{q} .
\]
Since $0 \leq R^\dagger(\mathbf{q}) \leq R^\dagger(1) = 1$, the element $\mathbf{q}-\mathbf{q}R^\dagger(\mathbf{q})\mathbf{q}$ is positive. Hence $T_{\mathbf{q}}$ is a sum of two normal completely positive maps from $\mathbf{q}\cal{L}\mathbf{q}$ into itself, and $T_{\mathbf{q}}(\mathbf{q}) = \mathbf{q}R^\dagger(\mathbf{q})\mathbf{q}+\mathbf{q}-\mathbf{q}R^\dagger(\mathbf{q})\mathbf{q} = \mathbf{q}$. Let $R_{\mathbf{q}}$ be the channel on $(\mathbf{q}\cal{L}\mathbf{q})_*$ with Heisenberg map $T_{\mathbf{q}}$. Let $\omega \in \{D,B,\sigma_1,\ldots,\sigma_k\}$ and let $\omega_{\mathbf{q}}$ be its restriction to $\mathbf{q}\cal{L}\mathbf{q}$. Since $\omega$ is carried by $\mathbf{q}$, for any $x \in \mathbf{q}\cal{L}\mathbf{q}$ we have
\begin{align*}
 R_{\mathbf{q}}(\omega_{\mathbf{q}})(x)
 &= \omega(\mathbf{q}R^\dagger(x)\mathbf{q})+\chi(x)\big(\omega(\mathbf{q})-\omega(\mathbf{q}R^\dagger(\mathbf{q})\mathbf{q})\big)\\
 &= \omega(R^\dagger(x))+\chi(x)\big(\omega(1)-\omega(R^\dagger(\mathbf{q}))\big)
 = R(\omega)(x)+\chi(x)R(\omega)(1-\mathbf{q})
 = R(\omega)(x) ,
\end{align*}
where we used $\omega(1) = \omega(R^\dagger(1)) = R(\omega)(1)$ in the third equality and Step 1 in the last one. Thus $R_{\mathbf{q}}(\omega_{\mathbf{q}})-\omega_{\mathbf{q}}$ is the restriction of $R(\omega)-\omega$ to $\mathbf{q}\cal{L}\mathbf{q}$. Since $R(\omega)-\omega$ is carried by $\mathbf{q}$, the second part of Lemma~\ref{vn:lem-carried} gives
\begin{equation}
\label{vn:eq-corner}
 \|R_{\mathbf{q}}(\omega_{\mathbf{q}})-\omega_{\mathbf{q}}\| = \|R(\omega)-\omega\| ,\quad \omega \in \{D,B,\sigma_1,\ldots,\sigma_k\} .
\end{equation}
Let $\rho_{j,p}$, $\varphi_p$ and $\psi_p$ be the restrictions of $\rho_j$, $\varphi$ and $\psi$ to $p\cal{M}p$. They are normal states, $\varphi_p$ is the mean of the $\rho_{j,p}$, and $\psi_p$ is faithful by definition of the support. For $\alpha \in \M_k$ and a normal functional $\zeta$ on $\cal{M}$, the restriction of $\alpha \ot \zeta$ to $\M_k \ot p\cal{M}p$ is $\alpha \ot \zeta|_{p\cal{M}p}$. Hence $D_{\mathbf{q}}$, $B_{\mathbf{q}}$ and $(\sigma_j)_{\mathbf{q}}$ are the functionals attached by Remark~\ref{rem:binary-general} to the states $\rho_{1,p},\ldots,\rho_{k,p}$. By \eqref{vn:eq-corner}, the numbers $\delta$ and $E$ of the data $(p\cal{M}p,(\rho_{j,p})_{j=1}^k,R_{\mathbf{q}})$ are those of the initial data.

\emph{Step 3: regularisation in the corner.} For $0 < \epsilon < 1$ put $\rho_j^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\rho_{j,p}+\epsilon\psi_p$ for $1 \leq j \leq k$. The mean $\varphi^\epsilon = (1-\epsilon)\varphi_p+\epsilon\psi_p$ satisfies $\varphi^\epsilon \geq \epsilon\psi_p$, hence is faithful, and $\|\rho_j^\epsilon-\rho_{j,p}\| = \epsilon\|\psi_p-\rho_{j,p}\| \leq 2\epsilon$. Denote by $D^\epsilon,B^\epsilon,C^\epsilon,\sigma_j^\epsilon$ the functionals attached to $(\rho_j^\epsilon)_{j=1}^k$, and by $\delta^\epsilon,E^\epsilon$ the numbers attached to these states and to the fixed channel $R_{\mathbf{q}}$. By Remark~\ref{rem:binary-general}, $\|\alpha \ot \zeta\| \leq \Tr(\alpha)\|\zeta\|$ for $\alpha \geq 0$ in $\M_k$ and any normal functional $\zeta$. Hence $\|\sigma_j^\epsilon-(\sigma_j)_{\mathbf{q}}\| \leq 2\epsilon$ and $\|D^\epsilon-D_{\mathbf{q}}\| \leq \|\varphi^\epsilon-\varphi_p\| \leq 2\epsilon$. Moreover
\[
 C^\epsilon-C_{\mathbf{q}} = \sum_{j=1}^k\tau^{\frac12}e_{jj}\tau^{\frac12} \ot \big(2kj(\varphi^\epsilon-\varphi_p)+\rho_j^\epsilon-\rho_{j,p}\big) ,\qquad
 \Tr(\tau^{\frac12}e_{jj}\tau^{\frac12}) = \tau_{jj} \ov{\eqref{eq:tau-explicit}}{=} \frac{1}{k} ,
\]
so that $\|C^\epsilon-C_{\mathbf{q}}\| \leq \sum_{j=1}^k\tfrac{1}{k}(2kj+1)2\epsilon = (k(k+1)+1)2\epsilon = 2c\epsilon$ and $\|B^\epsilon-B_{\mathbf{q}}\| \leq 2\epsilon$. Since $R_{\mathbf{q}}$ is contractive, the map $x \mapsto \|R_{\mathbf{q}}(x)-x\|$ is $2$-Lipschitz on $(\mathbf{q}\cal{L}\mathbf{q})_*$. Therefore $|\delta^\epsilon-\delta| \leq 4\epsilon$ and $|E^\epsilon-E| \leq 4\epsilon$. The assumption applied to the data $(p\cal{M}p,(\rho_j^\epsilon)_{j=1}^k,R_{\mathbf{q}})$ gives $E^\epsilon \leq \Psi(\delta^\epsilon)$. Letting $\epsilon \to 0^+$ and using the continuity of $\Psi$ we obtain $E \leq \Psi(\delta)$.
\end{proof}

\begin{remark}
\label{vn:rem-corner}
\normalfont
The von Neumann algebra $p\cal{M}p$ carries the faithful normal state $\psi_p$, hence it is $\sigma$-finite, even if $\cal{M}$ is not. No separability is obtained and none is used below. The projection $1 \ot s(\varphi)$, which suffices in Theorem~\ref{thm:rigidity} because $R(D) = D$ there, does not carry $R(D)$ in general, however small $\delta > 0$ is. This is why the corner is defined by the support of $\varphi+\Tr_1R(D)$. In this corner $\varphi_p$ need not be faithful, so that $\mathbf{q}-\mathbf{q}R^\dagger(\mathbf{q})\mathbf{q}$, which is annihilated by $D$, need not vanish. The compression $x \mapsto \mathbf{q}R^\dagger(x)\mathbf{q}$ alone is therefore not unital in general, and the second term of $T_{\mathbf{q}}$ repairs this without changing the images of $D$, $B$ and the $\sigma_j$.
\end{remark}

\subsection{Integrals of operators}
\label{vn:subsec-integrals}

We use integrals over $\R$ of operator-valued functions on Hilbert spaces which need not be separable. Let $\cal{X}_1$ and $\cal{X}_2$ be Hilbert spaces. We say that a function $f \co \R \to \B(\cal{X}_1,\cal{X}_2)$ is bounded and strongly continuous if $\sup_{u \in \R}\|f(u)\| < \infty$ and if $u \mapsto f(u)\xi$ is norm continuous for any $\xi \in \cal{X}_1$.

\begin{lemma}
\label{vn:lem-integral}
Let $f \co \R \to \B(\cal{X}_1,\cal{X}_2)$ be bounded and strongly continuous, and let $w \co \R \to \Cbb$ be continuous and integrable.
\begin{enumerate}
\item The formula $F\xi \ov{\mathrm{def}}{=} \int_{\R}w(u)f(u)\xi\d u$, $\xi \in \cal{X}_1$, where the integral is a Bochner integral in $\cal{X}_2$, defines a bounded operator $F$ with $\|F\| \leq \sup_{u \in \R}\|f(u)\|\int_{\R}|w(u)|\d u$. We write $F = \int_{\R}w(u)f(u)\d u$. If $S_1$ and $S_2$ are bounded operators into $\cal{X}_1$ and from $\cal{X}_2$ respectively, then $S_2FS_1 = \int_{\R}w(u)S_2f(u)S_1\d u$.
\item For any $\zeta_1,\ldots,\zeta_r \in \cal{X}_1$,
\[
 \Big(\sum_{i=1}^r\|F\zeta_i\|^2\Big)^{\frac12} \leq \int_{\R}|w(u)|\Big(\sum_{i=1}^r\|f(u)\zeta_i\|^2\Big)^{\frac12}\d u .
\]
\item Suppose that $\cal{X}_1 = \cal{X}_2$ and that $f$ takes its values in a von Neumann algebra $\cal{N} \subset \B(\cal{X}_1)$. Then $F \in \cal{N}$ and $\omega(F) = \int_{\R}w(u)\omega(f(u))\d u$ for any $\omega \in \cal{N}_*$. If $\varpi$ is a normal unital $*$-representation of $\cal{N}$ on a Hilbert space, then $u \mapsto \varpi(f(u))$ is bounded and strongly continuous and $\varpi(F) = \int_{\R}w(u)\varpi(f(u))\d u$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. For $\xi \in \cal{X}_1$ the function $u \mapsto w(u)f(u)\xi$ is continuous. Its range is contained in a separable subspace of $\cal{X}_2$, so that it is strongly measurable, and its norm is at most $|w(u)|\sup_v\|f(v)\|\|\xi\|$, which is integrable. This gives the existence of the integral and the estimate. The last assertion holds since bounded operators commute with Bochner integrals.

2. This is the triangle inequality $\|\int_{\R}g(u)\d u\| \leq \int_{\R}\|g(u)\|\d u$ for the continuous function $g(u) \ov{\mathrm{def}}{=} w(u)(f(u)\zeta_1,\ldots,f(u)\zeta_r)$ with values in the Hilbert space $\cal{X}_2^r$.

3. If $S$ belongs to the commutant $\cal{N}'$, the first part gives $SF = \int_{\R}w(u)Sf(u)\d u = \int_{\R}w(u)f(u)S\d u = FS$. Hence $F \in \cal{N}'' = \cal{N}$. Let $\omega \in \cal{N}_*$ and put $m \ov{\mathrm{def}}{=} \sup_{u \in \R}\|f(u)\|$. There are vectors $\xi_i,\eta_i \in \cal{X}_1$, $i \geq 1$, with $\sum_i\|\xi_i\|^2 < \infty$, $\sum_i\|\eta_i\|^2 < \infty$ and $\omega(x) = \sum_{i \geq 1}\la x\xi_i,\eta_i\ra$ for any $x \in \cal{N}$. Since $\sum_i\int_{\R}|w(u)||\la f(u)\xi_i,\eta_i\ra|\d u \leq m\int_{\R}|w(u)|\d u\sum_i\|\xi_i\|\|\eta_i\| < \infty$, the sum and the integral may be interchanged, which gives the formula for $\omega(F)$.

Let $\varpi$ be as in the statement and let $\eta$ be a vector of its space. The functional $x \mapsto \la\varpi(x)\eta,\eta\ra$ is normal and positive on $\cal{N}$, hence of the form $x \mapsto \sum_{i \geq 1}\la x\xi_i,\xi_i\ra$ with $\sum_i\|\xi_i\|^2 < \infty$. For $u,v \in \R$ we obtain, with $x \ov{\mathrm{def}}{=} f(u)-f(v)$,
\[
 \|\varpi(f(u))\eta-\varpi(f(v))\eta\|^2 = \la\varpi(x^*x)\eta,\eta\ra = \sum_{i \geq 1}\|(f(u)-f(v))\xi_i\|^2 .
\]
Each term tends to $0$ as $u \to v$ and is at most $4m^2\|\xi_i\|^2$. By dominated convergence for series, $\varpi(f(\cdot))\eta$ is continuous. Finally, for vectors $\eta,\eta'$ the functional $x \mapsto \la\varpi(x)\eta,\eta'\ra$ is normal, and the formula for $\omega(F)$ gives $\la\varpi(F)\eta,\eta'\ra = \int_{\R}w(u)\la\varpi(f(u))\eta,\eta'\ra\d u$, which is the last assertion.
\end{proof}

\subsection{The minimal dilation and the lifting of the commutant}
\label{vn:subsec-dilation}

From now on and until Subsection~\ref{vn:subsec-proof} we assume that the mean $\varphi$ is faithful. We put $\cal{H}_\varphi \ov{\mathrm{def}}{=} \L^2(\cal{M},\varphi)$ and $\Omega \ov{\mathrm{def}}{=} \Omega_\varphi$, and we regard $\cal{M}$ as acting on $\cal{H}_\varphi$. The vector $\Omega$ is cyclic and separating for $\cal{M}$, hence also for the commutant $\cal{M}'$. The algebra $\cal{L}$ acts on $\Cbb^k \ot \cal{H}_\varphi$. A bounded operator commuting with $e_{ab} \ot 1$ for $1 \leq a,b \leq k$ is of the form $1 \ot b'$ with $b' \in \B(\cal{H}_\varphi)$, so that $\cal{L}' = 1 \ot \cal{M}'$. We write $R^\dagger(A)$ for the operator on $\Cbb^k \ot \cal{H}_\varphi$ associated with the element $R^\dagger(A)$ of $\cal{L}$.

\begin{lemma}
\label{vn:lem-dilation}
There exist a Hilbert space $\cal{K}_0$, a normal unital $*$-representation $\pi_0 \co \cal{M} \to \B(\cal{K}_0)$, an isometry $V \co \Cbb^k \ot \cal{H}_\varphi \to \Cbb^k \ot \cal{K}_0$ and a normal unital $*$-representation $\pi' \co \cal{M}' \to \pi_0(\cal{M})'$ such that, with $\pi \ov{\mathrm{def}}{=} \Id_{\M_k} \ot \pi_0 \co \cal{L} \to \B(\Cbb^k \ot \cal{K}_0)$,
\begin{equation}
\label{vn:eq-dilation}
 R^\dagger(A) = V^*\pi(A)V \quad (A \in \cal{L}) ,\qquad
 V(1 \ot b') = (1 \ot \pi'(b'))V \quad (b' \in \cal{M}') ,
\end{equation}
and such that the vectors $\pi(A)V\xi$, $A \in \cal{L}$, $\xi \in \Cbb^k \ot \cal{H}_\varphi$, span a dense subspace of $\Cbb^k \ot \cal{K}_0$.
\end{lemma}

\begin{proof}
Put $\widehat{\cal{H}} \ov{\mathrm{def}}{=} \Cbb^k \ot \cal{H}_\varphi$.

\emph{Step 1: the minimal dilation.} On the algebraic tensor product $\cal{L} \odot \widehat{\cal{H}}$ consider the sesquilinear form
\[
 \Big[\sum_iA_i \ot \xi_i,\sum_jB_j \ot \zeta_j\Big] \ov{\mathrm{def}}{=} \sum_{i,j}\la R^\dagger(B_j^*A_i)\xi_i,\zeta_j\ra .
\]
For $A_1,\ldots,A_r \in \cal{L}$ the matrix $[A_j^*A_i]_{j,i=1}^r = \mathsf{A}^*\mathsf{A}$, where $\mathsf{A} \ov{\mathrm{def}}{=} (A_1,\ldots,A_r)$ is a row, is positive in $\M_r(\cal{L})$. Since $R^\dagger$ is completely positive, $[R^\dagger(A_j^*A_i)]_{j,i=1}^r$ is a positive operator on $\widehat{\cal{H}}^r$, so that the form is positive semidefinite. Let $\widetilde{\cal{K}}$ be the Hilbert space obtained by separation and completion, and let $[A \ot \xi]$ be the class of $A \ot \xi$. For $A \in \cal{L}$ put $\widetilde\pi(A)[B \ot \xi] \ov{\mathrm{def}}{=} [AB \ot \xi]$. With $\mathsf{A}$ as before, $\|A\|^2\mathsf{A}^*\mathsf{A}-\mathsf{A}^*A^*A\mathsf{A} = \mathsf{A}^*(\|A\|^2-A^*A)\mathsf{A} \geq 0$ in $\M_r(\cal{L})$, and applying the amplification of $R^\dagger$ we get $\|\sum_i[AA_i \ot \xi_i]\| \leq \|A\|\|\sum_i[A_i \ot \xi_i]\|$. Hence $\widetilde\pi(A)$ is well defined on the span of the classes and extends to $\widetilde{\cal{K}}$ with $\|\widetilde\pi(A)\| \leq \|A\|$. The map $\widetilde\pi$ is linear, multiplicative and unital by construction, and
\[
 \la\widetilde\pi(A)[B \ot \xi],[B' \ot \zeta]\ra = \la R^\dagger(B'^*AB)\xi,\zeta\ra = \la[B \ot \xi],[A^*B' \ot \zeta]\ra
 = \la[B \ot \xi],\widetilde\pi(A^*)[B' \ot \zeta]\ra ,
\]
so that $\widetilde\pi$ is a unital $*$-representation. It is normal: by the previous formula the functional $A \mapsto \la\widetilde\pi(A)\eta,\eta'\ra$ is normal on $\cal{L}$ for $\eta,\eta'$ in the dense span of the classes, since $R^\dagger$ and the multiplications are normal, and for arbitrary $\eta,\eta' \in \widetilde{\cal{K}}$ it is a limit in norm of such functionals, hence normal since $\cal{L}_*$ is closed in the dual space of $\cal{L}$. Put $\widetilde V\xi \ov{\mathrm{def}}{=} [1 \ot \xi]$ for $\xi \in \widehat{\cal{H}}$. Since $R^\dagger(1) = 1$, $\widetilde V$ is an isometry, and
\begin{equation}
\label{vn:eq-stinespring}
 [A \ot \xi] = \widetilde\pi(A)\widetilde V\xi ,\qquad
 \la\widetilde\pi(A)\widetilde V\xi,\widetilde\pi(B)\widetilde V\zeta\ra = \la R^\dagger(B^*A)\xi,\zeta\ra \quad (A,B \in \cal{L},\ \xi,\zeta \in \widehat{\cal{H}}) .
\end{equation}
Taking $B = 1$ we get $\widetilde V^*\widetilde\pi(A)\widetilde V = R^\dagger(A)$.

\emph{Step 2: the first tensor factor.} Put $\cal{K}_0 \ov{\mathrm{def}}{=} \widetilde\pi(e_{11} \ot 1)\widetilde{\cal{K}}$ and define $\Theta \co \Cbb^k \ot \cal{K}_0 \to \widetilde{\cal{K}}$ by $\Theta(\sum_{a=1}^ke_a \ot \eta_a) \ov{\mathrm{def}}{=} \sum_{a=1}^k\widetilde\pi(e_{a1} \ot 1)\eta_a$. For $\eta,\eta' \in \cal{K}_0$ we have
\[
 \la\widetilde\pi(e_{a1} \ot 1)\eta,\widetilde\pi(e_{b1} \ot 1)\eta'\ra = \la\widetilde\pi(e_{1b}e_{a1} \ot 1)\eta,\eta'\ra = \delta_{ab}\la\eta,\eta'\ra ,
\]
so that $\Theta$ is isometric. It is surjective, since for $\zeta \in \widetilde{\cal{K}}$ we have $\zeta = \sum_{a=1}^k\widetilde\pi(e_{aa} \ot 1)\zeta = \sum_{a=1}^k\widetilde\pi(e_{a1} \ot 1)\widetilde\pi(e_{1a} \ot 1)\zeta$ and $\widetilde\pi(e_{1a} \ot 1)\zeta \in \cal{K}_0$. For $x \in \cal{M}$ the operator $\widetilde\pi(1 \ot x)$ commutes with $\widetilde\pi(e_{11} \ot 1)$, hence leaves $\cal{K}_0$ invariant, and we denote by $\pi_0(x)$ its restriction to $\cal{K}_0$. This defines a normal unital $*$-representation $\pi_0$ of $\cal{M}$ on $\cal{K}_0$. For $\eta \in \cal{K}_0$ and $1 \leq a,b,d \leq k$,
\[
 \widetilde\pi(e_{ab} \ot x)\Theta(e_d \ot \eta) = \widetilde\pi(e_{ab}e_{d1} \ot x)\eta = \delta_{bd}\widetilde\pi(e_{a1} \ot 1)\pi_0(x)\eta = \Theta(e_{ab}e_d \ot \pi_0(x)\eta) .
\]
Hence $\Theta^*\widetilde\pi(\cdot)\Theta = \Id_{\M_k} \ot \pi_0 = \pi$. Put $V \ov{\mathrm{def}}{=} \Theta^*\widetilde V$. Then $V$ is an isometry, $V^*\pi(A)V = \widetilde V^*\widetilde\pi(A)\widetilde V = R^\dagger(A)$, and \eqref{vn:eq-stinespring} holds with $\pi$ and $V$. The density assertion holds by construction of $\widetilde{\cal{K}}$.

\emph{Step 3: the lifting.} Let $b' \in \cal{M}'$ and put $\beta \ov{\mathrm{def}}{=} 1 \ot b' \in \cal{L}'$. For $A_1,\ldots,A_r \in \cal{L}$ and $\xi_1,\ldots,\xi_r \in \widehat{\cal{H}}$ consider the positive operator $G \ov{\mathrm{def}}{=} [R^\dagger(A_j^*A_i)]_{j,i=1}^r \in \M_r(\cal{L})$ on $\widehat{\cal{H}}^r$, the vector $\boldsymbol\xi \ov{\mathrm{def}}{=} (\xi_i)_{i=1}^r$ and the diagonal operator $\boldsymbol\beta \ov{\mathrm{def}}{=} \diag(\beta,\ldots,\beta)$. Both $\boldsymbol\beta$ and $\boldsymbol\beta^*$ commute with $G$, since the entries of $G$ belong to $\cal{L}$. Hence $\boldsymbol\beta$ commutes with $G^{\frac12}$, and
\[
 \Big\|\sum_{i=1}^r\pi(A_i)V\beta\xi_i\Big\|^2 \ov{\eqref{vn:eq-stinespring}}{=} \la G\boldsymbol\beta\boldsymbol\xi,\boldsymbol\beta\boldsymbol\xi\ra
 = \|\boldsymbol\beta G^{\frac12}\boldsymbol\xi\|^2 \leq \|b'\|^2\|G^{\frac12}\boldsymbol\xi\|^2
 \ov{\eqref{vn:eq-stinespring}}{=} \|b'\|^2\Big\|\sum_{i=1}^r\pi(A_i)V\xi_i\Big\|^2 .
\]
In particular the left-hand side vanishes if $\sum_i\pi(A_i)V\xi_i = 0$. Therefore the formula
\begin{equation}
\label{vn:eq-lifting}
 \widetilde\pi'(b')\sum_{i=1}^r\pi(A_i)V\xi_i \ov{\mathrm{def}}{=} \sum_{i=1}^r\pi(A_i)V(1 \ot b')\xi_i
\end{equation}
defines without ambiguity an operator on a dense subspace, which extends to a bounded operator $\widetilde\pi'(b')$ on $\Cbb^k \ot \cal{K}_0$ with $\|\widetilde\pi'(b')\| \leq \|b'\|$. By \eqref{vn:eq-lifting}, the map $\widetilde\pi'$ is linear, multiplicative and unital. For $A,B \in \cal{L}$ and $\xi,\zeta \in \widehat{\cal{H}}$, since $R^\dagger(B^*A) \in \cal{L}$ commutes with $1 \ot b'$,
\begin{align*}
 \la\widetilde\pi'(b')\pi(A)V\xi,\pi(B)V\zeta\ra
 &= \la R^\dagger(B^*A)(1 \ot b')\xi,\zeta\ra = \la R^\dagger(B^*A)\xi,(1 \ot b'^*)\zeta\ra\\
 &= \la\pi(A)V\xi,\widetilde\pi'(b'^*)\pi(B)V\zeta\ra .
\end{align*}
Hence $\widetilde\pi'(b')^* = \widetilde\pi'(b'^*)$. The first of these expressions is $\la(1 \ot b')\xi,R^\dagger(B^*A)^*\zeta\ra$, which depends normally on $b' \in \cal{M}'$. By the approximation argument of Step 1, $\widetilde\pi'$ is normal. For $A,B \in \cal{L}$ and $\xi \in \widehat{\cal{H}}$,
\[
 \widetilde\pi'(b')\pi(A)\pi(B)V\xi = \pi(AB)V(1 \ot b')\xi = \pi(A)\widetilde\pi'(b')\pi(B)V\xi ,
\]
so that $\widetilde\pi'(b')$ commutes with $\pi(\cal{L})$. Since it commutes with $\pi(e_{ab} \ot 1) = e_{ab} \ot 1$ for $1 \leq a,b \leq k$, it is of the form $1 \ot \pi'(b')$ with $\pi'(b') \in \B(\cal{K}_0)$, and since it commutes with $\pi(1 \ot x) = 1 \ot \pi_0(x)$ for $x \in \cal{M}$, we have $\pi'(b') \in \pi_0(\cal{M})'$. The map $\pi'$ is a normal unital $*$-representation of $\cal{M}'$ because $\widetilde\pi'$ is. Finally \eqref{vn:eq-lifting} with $r = 1$ and $A_1 = 1$ is the second relation of \eqref{vn:eq-dilation}.
\end{proof}

In Subsection~\ref{subsec:sylvester} any dilation is allowed. Here we use the minimal one, since the density of the span of the vectors $\pi(A)V\xi$ is needed in \eqref{vn:eq-lifting} to define $\pi'$ on the whole space. We do not identify $\cal{K}_0$ with a tensor product $\cal{H}_\varphi \ot \cal{K}$, and the action $\pi_0$ of $\cal{M}$ is not assumed to be a multiple of the identity representation. The replacement for the second tensor factor is the space
\[
 \cal{I} \ov{\mathrm{def}}{=} \big\{W \in \B(\cal{H}_\varphi,\cal{K}_0) : Wb' = \pi'(b')W \text{ for any } b' \in \cal{M}'\big\} .
\]
For a bounded operator $X \co \Cbb^k \ot \cal{H}_\varphi \to \Cbb^k \ot \cal{K}_0$ the blocks are $X_{ab} \ov{\mathrm{def}}{=} (e_a^* \ot 1)X(e_b \ot 1) \in \B(\cal{H}_\varphi,\cal{K}_0)$ for $1 \leq a,b \leq k$, and we denote by $\M_k(\cal{I})$ the space of the operators $X$ all of whose blocks belong to $\cal{I}$. Comparing blocks, $X \in \M_k(\cal{I})$ if and only if $X(1 \ot b') = (1 \ot \pi'(b'))X$ for any $b' \in \cal{M}'$. A matrix $t \in \M_k$ acts on both spaces through the first tensor factor, and $\pi(t \ot 1) = t \ot 1$. We often write $t$ for $t \ot 1$.

\begin{lemma}
\label{vn:lem-intertwiners}
\begin{enumerate}
\item We have $V \in \M_k(\cal{I})$. If $W \in \cal{I}$ and $x,y \in \cal{M}$, then $\pi_0(x)Wy \in \cal{I}$. If $X \in \M_k(\cal{I})$ and $A,A' \in \cal{L}$, then $\pi(A)XA' \in \M_k(\cal{I})$. The integral of Lemma~\ref{vn:lem-integral} of a bounded and strongly continuous function with values in $\cal{I}$ belongs to $\cal{I}$, and similarly for $\M_k(\cal{I})$.
\item If $W_1,W_2 \in \cal{I}$, then $W_1^*W_2 \in \cal{M}$. If $X_1,X_2 \in \M_k(\cal{I})$, then $X_1^*X_2 \in \cal{L}$.
\item The formulas
\begin{align*}
 \|W\|_\varphi &\ov{\mathrm{def}}{=} \varphi(W^*W)^{\frac12} = \|W\Omega\| ,\\
 \|X\|_D &\ov{\mathrm{def}}{=} D(X^*X)^{\frac12} = \Big(\sum_{j=1}^k\|X(\tau^{\frac12}e_j \ot \Omega)\|^2\Big)^{\frac12} ,\\
 \|X\|_{\Tr \ot \varphi} &\ov{\mathrm{def}}{=} (\Tr \ot \varphi)(X^*X)^{\frac12} = \Big(\sum_{a,b=1}^k\|X_{ab}\|_\varphi^2\Big)^{\frac12}
\end{align*}
define norms on $\cal{I}$ and on $\M_k(\cal{I})$, with $\|W\|_\varphi \leq \|W\|$ and $\|X\|_D \leq \|X\|$.
\item For any $X \in \M_k(\cal{I})$, any $\Pi,\Pi' \in \{P,Q\}$ and $1 \leq a,b \leq k$,
\begin{equation}
\label{vn:eq-sqrtlambda}
\begin{aligned}
 \|X\|_D &\leq \|X\|_{\Tr \ot \varphi} \leq \sqrt\lambda\|X\|_D ,\\
 \|(\Pi X\Pi')_{ab}\|_\varphi &\leq \|\Pi X\Pi'\|_{\Tr \ot \varphi} \leq \|X\|_{\Tr \ot \varphi} \leq \sqrt\lambda\|X\|_D .
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. The assertion on $V$ is \eqref{vn:eq-dilation}. For $b' \in \cal{M}'$ we have $\pi_0(x)Wyb' = \pi_0(x)Wb'y = \pi_0(x)\pi'(b')Wy = \pi'(b')\pi_0(x)Wy$, since $\pi'(b') \in \pi_0(\cal{M})'$. The argument for $\M_k(\cal{I})$ is the same, with $1 \ot b' \in \cal{L}'$ and $1 \ot \pi'(b') \in \pi(\cal{L})'$. The assertion on integrals follows from the last sentence of the first part of Lemma~\ref{vn:lem-integral}, applied with $S_1 = b'$ and with $S_2 = \pi'(b')$.

2. For $b' \in \cal{M}'$ we have $W_1^*W_2b' = W_1^*\pi'(b')W_2 = (\pi'(b'^*)W_1)^*W_2 = (W_1b'^*)^*W_2 = b'W_1^*W_2$. Hence $W_1^*W_2 \in \cal{M}'' = \cal{M}$. In the same way $X_1^*X_2$ commutes with $1 \ot \cal{M}' = \cal{L}'$, hence belongs to $\cal{L}$.

3. The first equality follows from $\varphi(x) = \la x\Omega,\Omega\ra$. For $y \in \M_k$ and $x \in \cal{M}$,
\[
 \sum_{j=1}^k\la(y \ot x)(\tau^{\frac12}e_j \ot \Omega),\tau^{\frac12}e_j \ot \Omega\ra = \Tr(\tau^{\frac12}y\tau^{\frac12})\varphi(x) = D(y \ot x) ,
\]
which gives the second equality by linearity. Since $(X^*X)_{bb} = \sum_{a=1}^kX_{ab}^*X_{ab}$, we have $(\Tr \ot \varphi)(X^*X) = \sum_{a,b=1}^k\varphi(X_{ab}^*X_{ab})$, which is the third one. Thus the three expressions are Hilbert space norms of vectors depending linearly on $W$ and $X$, hence seminorms. Suppose that $\|W\|_\varphi = 0$. Then $W\Omega = 0$ and $Wb'\Omega = \pi'(b')W\Omega = 0$ for any $b' \in \cal{M}'$. Since $\Omega$ is cyclic for $\cal{M}'$, we get $W = 0$. Hence $\|\cdot\|_\varphi$ and $\|\cdot\|_{\Tr \ot \varphi}$ are norms, and so is $\|\cdot\|_D$ by the first relation of \eqref{vn:eq-sqrtlambda}. The last inequalities hold since $\varphi$ and $D$ are states.

4. By \eqref{eq:tau-explicit}, the matrices $1-\tau$ and $\lambda\tau-1$ are positive, so that the functionals $(1-\tau) \ot \varphi$ and $(\lambda\tau-1) \ot \varphi$ are positive on $\cal{L}$, that is
\begin{equation}
\label{vn:eq-D-bounds}
 D \leq \Tr \ot \varphi \leq \lambda D .
\end{equation}
Applying this to $X^*X \geq 0$ gives the first relation. Let $Z = \sum_{c,d}e_{cd} \ot z_{cd} \geq 0$ in $\cal{L}$. Since $\Tr(\Pi'e_{cd}\Pi') = \Tr(\Pi'e_{cd})$ and $0 \leq \Pi' \leq 1$,
\[
 (\Tr \ot \varphi)(\Pi'Z\Pi') = \sum_{c,d=1}^k\Tr(\Pi'e_{cd})\varphi(z_{cd}) = (\Pi' \ot \varphi)(Z) \leq (\Tr \ot \varphi)(Z) ,
\]
where $\Pi' \ot \varphi$ is the functional of Remark~\ref{rem:binary-general}. We apply this to $Z = X^*\Pi X \leq X^*X$ and obtain
\[
 \|\Pi X\Pi'\|_{\Tr \ot \varphi}^2 = (\Tr \ot \varphi)(\Pi'X^*\Pi X\Pi') \leq (\Tr \ot \varphi)(X^*\Pi X) \leq (\Tr \ot \varphi)(X^*X) .
\]
A block contributes one term of the sum of the third part, which gives the first inequality of the second relation.
\end{proof}

\begin{remark}
\label{vn:rem-sqrtlambda}
\normalfont
The factor $\sqrt\lambda$ in \eqref{vn:eq-sqrtlambda} is the only cost of the passage from the norm of $D$ to the norms of the blocks, and it is the factor of the matrix case. It cannot be improved in the first relation: for $W \in \cal{I}$ and $X = Q \ot W$ we have $\|X\|_{\Tr \ot \varphi}^2 = (k-1)\|W\|_\varphi^2$ and $\|X\|_D^2 = \Tr(\tau Q)\|W\|_\varphi^2 = \tfrac{k-1}{\lambda}\|W\|_\varphi^2$, by \eqref{eq:tau-explicit}.
\end{remark}

\subsection{The Sylvester relation in standard form}
\label{vn:subsec-sylvester}

For $A \in \cal{L}$ we define the defect
\[
 \partial A \ov{\mathrm{def}}{=} \pi(A)V-VA \in \M_k(\cal{I}) ,
\]
which is linear in $A$ and satisfies $\|\partial A\| \leq 2\|A\|$. It belongs to $\M_k(\cal{I})$ by the first part of Lemma~\ref{vn:lem-intertwiners}.

\begin{lemma}
\label{vn:lem-energy}
For any $A \in \cal{L}$ and any $\mu > 0$ we have
\[
 \|\partial(A^*)\|_D^2+\mu\|\partial A\|_D^2
 = (R(D)+D)(AA^*+\mu A^*A)-2\Re\big(D(R^\dagger(A)A^*)+\mu D(A^*R^\dagger(A))\big) .
\]
\end{lemma}

\begin{proof}
Since $V^*V = 1$ and $\pi$ is a $*$-representation, \eqref{vn:eq-dilation} gives
\begin{align*}
 (\partial A)^*(\partial A)
 &= V^*\pi(A^*A)V-V^*\pi(A^*)VA-A^*V^*\pi(A)V+A^*V^*VA\\
 &= R^\dagger(A^*A)-R^\dagger(A)^*A-A^*R^\dagger(A)+A^*A .
\end{align*}
We apply $D$. Since $D(R^\dagger(A^*A)) = R(D)(A^*A)$ and $D(R^\dagger(A)^*A) = \ovl{D(A^*R^\dagger(A))}$, we obtain
\[
 \|\partial A\|_D^2 = (R(D)+D)(A^*A)-2\Re D(A^*R^\dagger(A)) .
\]
Replacing $A$ by $A^*$ and using $R^\dagger(A^*) = R^\dagger(A)^*$ we get $\|\partial(A^*)\|_D^2 = (R(D)+D)(AA^*)-2\Re D(AR^\dagger(A)^*)$, and $D(AR^\dagger(A)^*) = \ovl{D(R^\dagger(A)A^*)}$ has the same real part as $D(R^\dagger(A)A^*)$. Adding the first identity multiplied by $\mu$ gives the claim.
\end{proof}

We now use the GNS representation of the state $D$ described in Lemma~\ref{lem:binary-standard}. Let $\S^2_k$ be the space $\M_k$ with the Hilbert--Schmidt inner product. The algebra $\cal{L}$ acts on $\S^2_k \ot \cal{H}_\varphi$ by left multiplication on the first factor, the vector $\Omega_D = \tau^{\frac12} \ot \Omega$ is cyclic and separating and induces the faithful state $D$, and $J_D = J_\tau \ot J_\varphi$, $\Delta_D^{\i u} = \Delta_\tau^{\i u} \ot \Delta_\varphi^{\i u}$ for $u \in \R$. This representation is used only in the present subsection. It is a normal representation of $\cal{L}$ different from the one on $\Cbb^k \ot \cal{H}_\varphi$. For $Z \in \cal{L}$ we write $Z\Omega_D$ for the image of $\Omega_D$ under the action of $Z$. The modular group of $D$ satisfies $\sigma_u^D(y \ot x) = \tau^{\i u}y\tau^{-\i u} \ot \sigma_u^\varphi(x)$ for $y \in \M_k$, $x \in \cal{M}$ and $u \in \R$. Hence, on $\Cbb^k \ot \cal{H}_\varphi$,
\begin{equation}
\label{vn:eq-modular}
 \sigma_u^D(Z) = \Lambda_uZ\Lambda_u^* ,\quad \Lambda_u \ov{\mathrm{def}}{=} \tau^{\i u} \ot \Delta_\varphi^{\i u} \quad (Z \in \cal{L},\ u \in \R) .
\end{equation}
Since $(\Lambda_u)_{u \in \R}$ is a strongly continuous unitary group, $u \mapsto \sigma_u^D(Z)$ is bounded and strongly continuous on $\Cbb^k \ot \cal{H}_\varphi$. By the third part of Lemma~\ref{vn:lem-integral} the same holds in every normal representation of $\cal{L}$.

Let $X_j \in \cal{M}$, $1 \leq j \leq k$, and $Y = \sum_{j=1}^ke_{jj} \ot (2kj+X_j) \in \cal{L}$ be the elements given by Lemma~\ref{lem:binary-standard}. We have $0 \leq X_j \leq k$, hence
\begin{equation}
\label{vn:eq-Y}
 0 \leq Y \leq 2k^2+k = M ,\qquad
 C(Z) = \la Z\Omega_D,J_DY\Omega_D\ra \quad (Z \in \cal{L}) .
\end{equation}

\begin{lemma}
\label{vn:lem-sylvester}
For $\mu > 0$ put
\begin{equation}
\label{vn:eq-Amu}
 A_\mu \ov{\mathrm{def}}{=} \int_{\R}\frac{\mu^{-\i u}}{2\cosh(\pi u)}\sigma_u^D(Y)\d u \in \cal{L} ,
\end{equation}
an integral in the sense of Lemma~\ref{vn:lem-integral} on $\Cbb^k \ot \cal{H}_\varphi$.
\begin{enumerate}
\item We have $\|A_\mu\| \leq \tfrac{M}{2}$.
\item The vector $Y\Omega_D$ belongs to $\dom\Delta_D^{\frac12}$, the vector $A_\mu\Omega_D$ belongs to $\dom\Delta_D$, and
\begin{equation}
\label{vn:eq-resolvent}
 A_\mu\Omega_D = \sqrt\mu \Delta_D^{\frac12}(\Delta_D+\mu)^{-1}Y\Omega_D ,\qquad
 \Delta_DA_\mu\Omega_D+\mu A_\mu\Omega_D = \sqrt\mu \Delta_D^{\frac12}Y\Omega_D = \sqrt\mu J_DY\Omega_D ,
\end{equation}
where $\Delta_D^{\frac12}(\Delta_D+\mu)^{-1}$ denotes the bounded operator given by the functional calculus.
\item For any $Z \in \cal{L}$,
\begin{equation}
\label{vn:eq-sylvester}
 D(ZA_\mu^*)+\mu D(A_\mu^*Z) = \sqrt\mu C(Z) ,
\end{equation}
and $A_\mu$ is the only element of $\cal{L}$ with this property.
\item We have
\begin{equation}
\label{vn:eq-shell}
 \|\partial A_\mu\|_D \leq 2M\e^{\frac{|\log\mu|}{2}}\sqrt\delta .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. By \eqref{eq:sech} with $x = 0$, $\int_{\R}\tfrac{\d u}{2\cosh(\pi u)} = \tfrac12$. Since $\|\sigma_u^D(Y)\| = \|Y\| \leq M$, the first part of Lemma~\ref{vn:lem-integral} gives the estimate, and $A_\mu \in \cal{L}$ by the third part of that lemma.

2. The vector $Y\Omega_D$ belongs to the domain of $S_D = J_D\Delta_D^{\frac12}$, which is $\dom\Delta_D^{\frac12}$. Since $\Delta_D^{-\i u}\Omega_D = \Omega_D$, we have $\sigma_u^D(Y)\Omega_D = \Delta_D^{\i u}Y\Omega_D$. By the third part of Lemma~\ref{vn:lem-integral}, applied to the normal representation of $\cal{L}$ on $\S^2_k \ot \cal{H}_\varphi$,
\begin{equation}
\label{vn:eq-Amu-vector}
 A_\mu\Omega_D = \int_{\R}\frac{\mu^{-\i u}}{2\cosh(\pi u)}\Delta_D^{\i u}Y\Omega_D\d u .
\end{equation}
Let $\mathsf{e}$ be the spectral measure of the selfadjoint operator $\log\Delta_D$. For a vector $\eta$ let $\nu_\eta$ be the complex measure $\nu_\eta(\cdot) \ov{\mathrm{def}}{=} \la\mathsf{e}(\cdot)Y\Omega_D,\eta\ra$ on $\R$, whose total variation is at most $\|Y\Omega_D\|\|\eta\|$. By Fubini's theorem, which applies since $\tfrac{1}{2\cosh(\pi u)}$ is integrable and $|\nu_\eta|$ is finite,
\[
 \la A_\mu\Omega_D,\eta\ra
 = \int_{\R}\Big(\int_{\R}\frac{\e^{\i u(x-\log\mu)}}{2\cosh(\pi u)}\d u\Big)\d\nu_\eta(x)
 \ov{\eqref{eq:sech}}{=} \int_{\R}\frac{1}{2\cosh(\frac{x-\log\mu}{2})}\d\nu_\eta(x) .
\]
Moreover
\[
 2\cosh\Big(\frac{x-\log\mu}{2}\Big) = \mu^{-\frac12}\e^{\frac x2}+\mu^{\frac12}\e^{-\frac x2} = \frac{\e^x+\mu}{\sqrt\mu \e^{\frac x2}} ,
\]
so that $A_\mu\Omega_D = m_\mu(\Delta_D)Y\Omega_D$ with $m_\mu(t) \ov{\mathrm{def}}{=} \tfrac{\sqrt\mu t^{\frac12}}{t+\mu}$ for $t > 0$, a function bounded by $\tfrac12$. This is the first identity of \eqref{vn:eq-resolvent}. Let $\nu$ be the finite positive measure on $(0,\infty)$ associated with $Y\Omega_D$ and with the spectral resolution of $\Delta_D$. Since $Y\Omega_D \in \dom\Delta_D^{\frac12}$ we have $\int t\d\nu(t) < \infty$, hence
\[
 \int_{(0,\infty)}t^2m_\mu(t)^2\d\nu(t) = \int_{(0,\infty)}\frac{\mu t^3}{(t+\mu)^2}\d\nu(t) \leq \mu\int_{(0,\infty)}t\d\nu(t) < \infty .
\]
Therefore $A_\mu\Omega_D \in \dom\Delta_D$, and the relation $(t+\mu)m_\mu(t) = \sqrt\mu t^{\frac12}$ gives $\Delta_DA_\mu\Omega_D+\mu A_\mu\Omega_D = \sqrt\mu\Delta_D^{\frac12}Y\Omega_D$. Finally $J_D\Delta_D^{\frac12}Y\Omega_D = S_DY\Omega_D = Y^*\Omega_D = Y\Omega_D$, and $J_D^2 = 1$ gives $\Delta_D^{\frac12}Y\Omega_D = J_DY\Omega_D$. We can also write this in resolvent form. Since $Y\Omega_D \in \dom\Delta_D^{\frac12}$, the bounded operator $(\Delta_D+\mu)^{-1}$ can be exchanged with $\Delta_D^{\frac12}$ on this vector, and the first identity of \eqref{vn:eq-resolvent} reads $A_\mu\Omega_D = \sqrt\mu(\Delta_D+\mu)^{-1}J_DY\Omega_D$. This gives again $A_\mu\Omega_D \in \dom\Delta_D$, because the resolvent maps the whole space into $\dom\Delta_D$.

3. Put $A \ov{\mathrm{def}}{=} A_\mu$ and let $Z \in \cal{L}$. The vectors $Z\Omega_D$ and $A\Omega_D$ belong to $\dom\Delta_D^{\frac12}$ and $J_D$ is antiunitary, that is $\la J_D\eta,J_D\eta'\ra = \la\eta',\eta\ra$ for all vectors $\eta,\eta'$. Hence
\begin{align*}
 D(ZA^*) &= \la A^*\Omega_D,Z^*\Omega_D\ra = \la J_D\Delta_D^{\frac12}A\Omega_D,J_D\Delta_D^{\frac12}Z\Omega_D\ra\\
 &= \la\Delta_D^{\frac12}Z\Omega_D,\Delta_D^{\frac12}A\Omega_D\ra = \la Z\Omega_D,\Delta_DA\Omega_D\ra ,
\end{align*}
where the last equality holds since $\Delta_D^{\frac12}$ is selfadjoint and $\Delta_D^{\frac12}A\Omega_D \in \dom\Delta_D^{\frac12}$ by the second part. Moreover $D(A^*Z) = \la Z\Omega_D,A\Omega_D\ra$. Since $\mu$ is real,
\[
 D(ZA^*)+\mu D(A^*Z) = \la Z\Omega_D,(\Delta_D+\mu)A\Omega_D\ra
 \ov{\eqref{vn:eq-resolvent}}{=} \sqrt\mu\la Z\Omega_D,J_DY\Omega_D\ra
 \ov{\eqref{vn:eq-Y}}{=} \sqrt\mu C(Z) .
\]
If $A' \in \cal{L}$ has the same property, then $A'' \ov{\mathrm{def}}{=} A-A'$ satisfies $D(ZA''^*)+\mu D(A''^*Z) = 0$ for any $Z \in \cal{L}$. For $Z = A''$ this gives $D(A''^*A'') = 0$, hence $A'' = 0$ since $D$ is faithful. The uniqueness is not used below.

4. Put $A \ov{\mathrm{def}}{=} A_\mu$. We evaluate \eqref{vn:eq-sylvester} at two elements. For $Z = R^\dagger(A)$ we obtain
\[
 D(R^\dagger(A)A^*)+\mu D(A^*R^\dagger(A)) = \sqrt\mu C(R^\dagger(A)) = \sqrt\mu R(C)(A) ,
\]
and for $Z = A$ we obtain $D(AA^*+\mu A^*A) = \sqrt\mu C(A)$. In particular $C(A)$ is real. Writing $R(D)+D = (R(D)-D)+2D$ in Lemma~\ref{vn:lem-energy} we get
\begin{align*}
 \|\partial(A^*)\|_D^2+\mu\|\partial A\|_D^2
 &= (R(D)-D)(AA^*+\mu A^*A)+2\sqrt\mu C(A)-2\sqrt\mu\Re R(C)(A)\\
 &= (R(D)-D)(AA^*+\mu A^*A)+2\sqrt\mu\Re\big((C-R(C))(A)\big) .
\end{align*}
The first term is at most $\|R(D)-D\|(1+\mu)\|A\|^2 \leq (1+\mu)\tfrac{M^2}{4}\delta$. Since $C = cB$, the second term is at most $2\sqrt\mu c\|R(B)-B\|\|A\| \leq \sqrt\mu cM\delta \leq \sqrt\mu M^2\delta$, because $c = k^2+k+1 \leq 2k^2+k = M$. Dropping the nonnegative term $\|\partial(A^*)\|_D^2$ and dividing by $\mu$ we get
\[
 \|\partial A\|_D^2 \leq M^2\delta\Big(\frac{1+\mu^{-1}}{4}+\mu^{-\frac12}\Big) .
\]
If $\mu \geq 1$ the bracket is at most $\tfrac12+1 = \tfrac32$. If $\mu < 1$ it is at most $\tfrac{\mu^{-1}}{2}+\mu^{-1} = \tfrac32\mu^{-1}$. In both cases it is at most $\tfrac32\e^{|\log\mu|} \leq 4\e^{|\log\mu|}$, which gives \eqref{vn:eq-shell}.
\end{proof}

\subsection{The smoothed defects}
\label{vn:subsec-smooth}

We first isolate the scalar inversion of the kernel $\tfrac{1}{2\cosh(\pi u)}$.

\begin{lemma}
\label{vn:lem-kernel}
Let $\theta > 0$ and $\xi \in \R$. There is a continuous function $\ell \co \R \to \Cbb$ such that $\int_{\R}\ell(x)\e^{-\i xu}\d x = 2\cosh(\pi u)h^\theta(u)\e^{\i\xi u}$ for any $u \in \R$ and
\[
 \int_{\R}|\ell(x)|\e^{\frac{|x|}{2}}\d x \leq \frac{4}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{|\xi|}{2}\Big) .
\]
\end{lemma}

\begin{proof}
For $a \in [-\tfrac{\pi}{k},\tfrac{\pi}{k}]$ and $x \in \R$ put
\[
 l_a(x) \ov{\mathrm{def}}{=} \frac{1}{2\pi}\sum_{\nu = \pm1}\e^{\nu\pi a+\frac{\theta\pi^2}{2}}\e^{\i(x+\xi)(a+\nu\pi\theta)}\e^{-\frac{\theta(x+\xi)^2}{2}} ,\qquad
 \ell(x) \ov{\mathrm{def}}{=} \frac{k}{2\pi}\int_{-\frac{\pi}{k}}^{\frac{\pi}{k}}l_a(x)\d a .
\]
Substituting $x = v-\xi$ and using the Gaussian integral $\int_{\R}\e^{-\frac{\theta v^2}{2}+\i v\beta}\d v = \sqrt{\tfrac{2\pi}{\theta}}\e^{-\frac{\beta^2}{2\theta}}$ for $\beta \in \R$, with $\beta = a+\nu\pi\theta-u$, we get
\begin{align*}
 \int_{\R}l_a(x)\e^{-\i xu}\d x
 &= \frac{\e^{\i\xi u}}{2\pi}\sum_{\nu = \pm1}\e^{\nu\pi a+\frac{\theta\pi^2}{2}}\int_{\R}\e^{\i v(a+\nu\pi\theta-u)}\e^{-\frac{\theta v^2}{2}}\d v\\
 &= \e^{\i\xi u}\sum_{\nu = \pm1}\e^{\nu\pi a+\frac{\theta\pi^2}{2}}\frac{1}{\sqrt{2\pi\theta}}\e^{-\frac{(u-a-\nu\pi\theta)^2}{2\theta}} .
\end{align*}
Since $-\tfrac{(u-a-\nu\pi\theta)^2}{2\theta} = -\tfrac{(u-a)^2}{2\theta}+\nu\pi(u-a)-\tfrac{\theta\pi^2}{2}$ for $\nu = \pm1$, the $\nu$th term equals $\e^{\nu\pi u}g_a^\theta(u)$, where $g_a^\theta(u) = (2\pi\theta)^{-\frac12}\exp(-\tfrac{(u-a)^2}{2\theta})$. Hence $\int_{\R}l_a(x)\e^{-\i xu}\d x = 2\cosh(\pi u)g_a^\theta(u)\e^{\i\xi u}$. For $|a| \leq \tfrac{\pi}{k}$ we have $|l_a(x)| \leq \tfrac{1}{\pi}\e^{\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}}\e^{-\frac{\theta(x+\xi)^2}{2}}$. This bound shows that $\ell$ is continuous and that Fubini's theorem applies to the integral over $(a,x)$, and averaging over $a$ gives the first assertion by definition of $h^\theta$. Using $|x| \leq |x+\xi|+|\xi|$ and $\e^{\frac{|v|}{2}} \leq \e^{\frac v2}+\e^{-\frac v2}$,
\begin{align*}
 \int_{\R}|\ell(x)|\e^{\frac{|x|}{2}}\d x
 &\leq \frac{1}{\pi}\e^{\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{|\xi|}{2}}\int_{\R}\e^{-\frac{\theta v^2}{2}}\big(\e^{\frac v2}+\e^{-\frac v2}\big)\d v\\
 &= \frac{1}{\pi}\e^{\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{|\xi|}{2}} \cdot 2\sqrt{\frac{2\pi}{\theta}}\e^{\frac{1}{8\theta}} ,
\end{align*}
and $\tfrac{2}{\pi}\sqrt{\tfrac{2\pi}{\theta}} = \tfrac{4}{\sqrt{2\pi\theta}}$.
\end{proof}

\begin{lemma}
\label{vn:lem-smooth}
Let $\theta > 0$ and $\xi \in \R$ and put $Y_\xi^\theta \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u)\e^{\i\xi u}\sigma_u^D(Y)\d u \in \cal{L}$. Then
\begin{equation}
\label{vn:eq-smooth}
 \|\partial Y_\xi^\theta\|_D \leq \frac{8M}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{|\xi|}{2}\Big)\sqrt\delta .
\end{equation}
\end{lemma}

\begin{proof}
Let $\ell$ be the function of Lemma~\ref{vn:lem-kernel}. The map $x \mapsto A_{\e^x}$ from $\R$ to $\cal{L}$ is bounded by $\tfrac{M}{2}$, and it is continuous for the operator norm: by \eqref{vn:eq-Amu} with $\mu = \e^x$, so that $\mu^{-\i u} = \e^{-\i xu}$,
\[
 \|A_{\e^x}-A_{\e^{x'}}\| \leq M\int_{\R}\frac{|\e^{-\i xu}-\e^{-\i x'u}|}{2\cosh(\pi u)}\d u \quad (x,x' \in \R) ,
\]
which tends to $0$ as $x' \to x$ by dominated convergence. Hence $F \ov{\mathrm{def}}{=} \int_{\R}\ell(x)A_{\e^x}\d x$ is a Bochner integral in the Banach space $\cal{L}$. We claim that $F = Y_\xi^\theta$. Let $\zeta \in \Cbb^k \ot \cal{H}_\varphi$. The function $(x,u) \mapsto \ell(x)\e^{-\i xu}\tfrac{1}{2\cosh(\pi u)}\sigma_u^D(Y)\zeta$ is continuous on $\R^2$, and the integral of its norm is at most $\tfrac{M}{2}\|\zeta\|\int_{\R}|\ell(x)|\d x < \infty$. Fubini's theorem for Bochner integrals gives
\begin{align*}
 F\zeta &= \int_{\R}\ell(x)\Big(\int_{\R}\frac{\e^{-\i xu}}{2\cosh(\pi u)}\sigma_u^D(Y)\zeta\d u\Big)\d x
 = \int_{\R}\frac{1}{2\cosh(\pi u)}\Big(\int_{\R}\ell(x)\e^{-\i xu}\d x\Big)\sigma_u^D(Y)\zeta\d u\\
 &= \int_{\R}h^\theta(u)\e^{\i\xi u}\sigma_u^D(Y)\zeta\d u = Y_\xi^\theta\zeta .
\end{align*}
The linear map $\partial$ is bounded from $\cal{L}$ into the space of bounded operators from $\Cbb^k \ot \cal{H}_\varphi$ into $\Cbb^k \ot \cal{K}_0$, hence it commutes with the Bochner integral, that is $\partial Y_\xi^\theta = \int_{\R}\ell(x)\partial A_{\e^x}\d x$. Since $\|X\|_D$ is the norm of the vector $(X(\tau^{\frac12}e_j \ot \Omega))_{j=1}^k$, the second part of Lemma~\ref{vn:lem-integral} gives
\[
 \|\partial Y_\xi^\theta\|_D \leq \int_{\R}|\ell(x)|\|\partial A_{\e^x}\|_D\d x
 \ov{\eqref{vn:eq-shell}}{\leq} 2M\sqrt\delta\int_{\R}|\ell(x)|\e^{\frac{|x|}{2}}\d x ,
\]
and Lemma~\ref{vn:lem-kernel} gives \eqref{vn:eq-smooth}.
\end{proof}

\subsection{Three frequencies and the Fourier equations}
\label{vn:subsec-fourier}

For $u \in \R$ let $U_u = Q+\e^{\i ku}P \in \M_k$, so that $\tau^{\i u} = \lambda^{-\i u}U_u$ by \eqref{eq:tau-explicit}. We define the rotated dilation $V(u) \ov{\mathrm{def}}{=} U_u^*VU_u \in \M_k(\cal{I})$, which is an isometry. We put $I_0 \ov{\mathrm{def}}{=} \{-1,0,1\}$. By the first part of Lemma~\ref{lem:h}, for any $\theta > 0$ and any $j \in \Z$,
\begin{equation}
\label{vn:eq-orth}
 \int_{\R}h^\theta(u)\e^{\i jku}\d u = \mathbf{1}_{\{j = 0\}} .
\end{equation}

\begin{lemma}
\label{vn:lem-bessel}
Let $\cal{X}$ be a Hilbert space, let $f \co \R \to \cal{X}$ be bounded and norm continuous and let $\theta > 0$. Then
\begin{equation}
\label{vn:eq-bessel}
 \sum_{l \in \Z}\Big\|\int_{\R}h^\theta(u)\e^{-\i lku}f(u)\d u\Big\|^2 \leq \int_{\R}h^\theta(u)\|f(u)\|^2\d u .
\end{equation}
If $f(u) = \sum_{m \in I_0}\e^{\i mku}f_m$ with $f_m \in \cal{X}$, then $\int_{\R}h^\theta(u)\|f(u)\|^2\d u = \sum_{m \in I_0}\|f_m\|^2$.
\end{lemma}

\begin{proof}
Put $c_l \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u)\e^{-\i lku}f(u)\d u$ for $l \in \Z$ and let $\Gamma \subset \Z$ be finite. For $l \in \Gamma$ we have $\int_{\R}h^\theta(u)\la f(u),\e^{\i lku}c_l\ra\d u = \la c_l,c_l\ra$. Expanding the square and using \eqref{vn:eq-orth} for the last sum we get
\begin{align*}
 0 &\leq \int_{\R}h^\theta(u)\Big\|f(u)-\sum_{l \in \Gamma}\e^{\i lku}c_l\Big\|^2\d u\\
 &= \int_{\R}h^\theta(u)\|f(u)\|^2\d u-2\sum_{l \in \Gamma}\|c_l\|^2+\sum_{l,l' \in \Gamma}\la c_l,c_{l'}\ra\int_{\R}h^\theta(u)\e^{\i(l-l')ku}\d u\\
 &= \int_{\R}h^\theta(u)\|f(u)\|^2\d u-\sum_{l \in \Gamma}\|c_l\|^2 .
\end{align*}
Taking the supremum over $\Gamma$ gives \eqref{vn:eq-bessel}. The last assertion follows from \eqref{vn:eq-orth} by expanding $\|f(u)\|^2 = \sum_{m,m' \in I_0}\e^{\i(m-m')ku}\la f_m,f_{m'}\ra$.
\end{proof}

\begin{lemma}
\label{vn:lem-modes}
Put $V_+ \ov{\mathrm{def}}{=} QVP$, $V_0 \ov{\mathrm{def}}{=} QVQ+PVP$ and $V_- \ov{\mathrm{def}}{=} PVQ$, which belong to $\M_k(\cal{I})$.
\begin{enumerate}
\item For any $u \in \R$, $V(u) = \e^{\i ku}V_++V_0+\e^{-\i ku}V_-$.
\item For $1 \leq a,b \leq k$ the block $(V_+)_{ab}$ does not depend on $b$ and the block $(V_-)_{ab}$ does not depend on $a$. With $V_a^+ \ov{\mathrm{def}}{=} (V_+)_{ab}$, $V_{ab}^0 \ov{\mathrm{def}}{=} (V_0)_{ab}$ and $V_b^- \ov{\mathrm{def}}{=} (V_-)_{ab}$,
\begin{equation}
\label{vn:eq-Vu-blocks}
 V(u)_{ab} = \e^{\i ku}V_a^++V_{ab}^0+\e^{-\i ku}V_b^- \quad (u \in \R) .
\end{equation}
\item $\sum_{a=1}^kV_a^+ = 0$ and $\sum_{b=1}^kV_b^- = 0$.
\item For $1 \leq a,b \leq k$ the elements $Z_1 \ov{\mathrm{def}}{=} V_a^+$, $Z_0 \ov{\mathrm{def}}{=} V_{ab}^0$ and $Z_{-1} \ov{\mathrm{def}}{=} V_b^-$ of $\cal{I}$ satisfy $\sum_{l \in I_0}Z_l^*Z_l \leq 1$, and $V(u)_{ab}$ is a contraction for any $u \in \R$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. We expand $V(u) = (Q+\e^{-\i ku}P)V(Q+\e^{\i ku}P)$.

2. All entries of $P$ are equal to $\tfrac1k$. For $X \in \M_k(\cal{I})$ the block $(XP)_{ab} = \tfrac1k\sum_{c=1}^kX_{ac}$ does not depend on $b$ and $(PX)_{ab} = \tfrac1k\sum_{c=1}^kX_{cb}$ does not depend on $a$. We take $X = QV$ and $X = VQ$, and the formula follows from the first part.

3. For $X \in \M_k(\cal{I})$ we have $\tfrac1k\sum_{a=1}^k(QX)_{ab} = (PQX)_{1b} = 0$, since $PQ = 0$, and similarly $\tfrac1k\sum_{b=1}^k(XQ)_{ab} = (XQP)_{a1} = 0$.

4. Put $Z(u) \ov{\mathrm{def}}{=} V(u)_{ab}$. Since $V(u)$ is an isometry, $\sum_{a'=1}^kV(u)_{a'b}^*V(u)_{a'b} = 1$, hence $Z(u)^*Z(u) \leq 1$. Let $x \in \cal{H}_\varphi$. By \eqref{vn:eq-Vu-blocks} and the last assertion of Lemma~\ref{vn:lem-bessel} for $f(u) = Z(u)x$ and $\theta = 1$,
\[
 \sum_{l \in I_0}\|Z_lx\|^2 = \int_{\R}h(u)\|Z(u)x\|^2\d u \leq \|x\|^2 .
\]
\end{proof}

For $\theta > 0$, a bounded and strongly continuous function $f$ on $\R$ with values in $\cal{I}$ or in a von Neumann algebra and $l \in \Z$ we put
\[
 \cal{F}^\theta_l(f) \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u)\e^{-\i lku}f(u)\d u .
\]
For $\theta = 1$ this is the coefficient $\widehat f(l)$ of Subsection~\ref{subsec:three-frequencies}. By \eqref{vn:eq-Vu-blocks} and \eqref{vn:eq-orth}, for each pair $(a,b)$ the function $Z(u) = V(u)_{ab} = \sum_{m \in I_0}\e^{\i mku}Z_m$ satisfies $\cal{F}^\theta_l(Z) = Z_l$ for $l \in I_0$, for every $\theta > 0$.

For $1 \leq j \leq k$ and $u \in \R$ put
\begin{equation}
\label{vn:eq-J}
 J_j(u) \ov{\mathrm{def}}{=} \sigma_u^\varphi\Big(X_j-\frac k2\Big) = \Delta_\varphi^{\i u}\Big(X_j-\frac k2\Big)\Delta_\varphi^{-\i u} ,\qquad
 J^\theta_{j,l} \ov{\mathrm{def}}{=} \cal{F}^\theta_l(J_j) \in \cal{M} \quad (l \in \Z) .
\end{equation}
The labels $j$ belong to $\{1,\ldots,k\}$, so that no confusion with the conjugations $J_\varphi$ and $J_D$ is possible, and the same applies to the function $\Delta_{ab}$ introduced below and the modular operators $\Delta_\varphi$ and $\Delta_D$. Since $0 \leq X_j \leq k$, the element $J_j(u)$ is selfadjoint and $\|J_j(u)\| \leq \tfrac k2$. Moreover $u \mapsto J_j(u)$ is strongly continuous, hence $J^\theta_{j,l}$ is well defined and $\|J^\theta_{j,l}\| \leq \tfrac k2\int_{\R}h^\theta = \tfrac k2$. For $1 \leq a,b \leq k$ let $d_{ab} = 2k(b-a)$, and for $\theta > 0$ and $l \in \Z$ let
\begin{equation}
\label{vn:eq-Ltheta}
 L_\theta(l) \ov{\mathrm{def}}{=} \frac{32M\sqrt\lambda}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{(|l|+1)k}{2}\Big) .
\end{equation}
Since $k \geq 2$ and $2\pi \geq 1$, we have $L_1(l) \leq L(l)$ with $L(l)$ from \eqref{eq:Ll}.

\begin{prop}
\label{vn:prop-fourier}
Let $1 \leq a,b \leq k$, let $Z(u) = V(u)_{ab}$ and let $Z_m$, $m \in I_0$, be its coefficients. Put
\begin{equation}
\label{vn:eq-raw-defect}
 \Delta_{ab}(u) \ov{\mathrm{def}}{=} -\big(U_u^* \partial(\sigma_u^D(Y)) U_u\big)_{ab}
 = d_{ab}Z(u)+Z(u)J_b(u)-\pi_0(J_a(u))Z(u) \quad (u \in \R) .
\end{equation}
Then, for any $\theta > 0$ and any $l \in \Z$, with $Z_l \ov{\mathrm{def}}{=} 0$ for $|l| \geq 2$,
\begin{equation}
\label{vn:eq-fourier}
 \Delta^\theta_{ab,l} \ov{\mathrm{def}}{=} \cal{F}^\theta_l(\Delta_{ab})
 = d_{ab}Z_l+\sum_{m \in I_0}\big(Z_mJ^\theta_{b,l-m}-\pi_0(J^\theta_{a,l-m})Z_m\big) ,
\end{equation}
and $\|\Delta^\theta_{ab,l}\|_\varphi \leq L_\theta(l)\sqrt\delta$.
\end{prop}

\begin{proof}
\emph{Step 1: the second equality in \eqref{vn:eq-raw-defect}.} By \eqref{vn:eq-modular} we have $\Lambda_u = \lambda^{-\i u}(U_u \ot 1)(1 \ot \Delta_\varphi^{\i u})$, and the two factors commute. Since $Y = \sum_je_{jj} \ot (2kj+X_j)$,
\begin{equation}
\label{vn:eq-Yu}
 U_u^*\sigma_u^D(Y)U_u = (1 \ot \Delta_\varphi^{\i u})Y(1 \ot \Delta_\varphi^{-\i u}) = \sum_{j=1}^ke_{jj} \ot \Big(2kj+\frac k2+J_j(u)\Big) .
\end{equation}
Denote this element by $Y(u)$. Since $\pi(U_u \ot 1) = U_u \ot 1$, for any $A \in \cal{L}$ we have
\[
 U_u^*(\partial A)U_u = U_u^*\pi(A)U_uU_u^*VU_u-U_u^*VU_uU_u^*AU_u = \pi(U_u^*AU_u)V(u)-V(u)U_u^*AU_u .
\]
For $A = \sigma_u^D(Y)$ this is $\pi(Y(u))V(u)-V(u)Y(u)$. Since $Y(u)$ and $\pi(Y(u))$ are block diagonal, its $(a,b)$ block is
\[
 \pi_0\Big(2ka+\frac k2+J_a(u)\Big)Z(u)-Z(u)\Big(2kb+\frac k2+J_b(u)\Big) = -d_{ab}Z(u)+\pi_0(J_a(u))Z(u)-Z(u)J_b(u) .
\]

\emph{Step 2: the coefficients.} The function $\Delta_{ab}$ is bounded and strongly continuous, since $Z$ is norm continuous, $J_b$ and $\pi_0 \circ J_a$ are bounded and strongly continuous, the latter by the third part of Lemma~\ref{vn:lem-integral}, and products of bounded strongly continuous functions are strongly continuous. For $m \in I_0$, the first and the third part of Lemma~\ref{vn:lem-integral} give
\begin{align*}
 \int_{\R}h^\theta(u)\e^{-\i lku}\e^{\i mku}Z_mJ_b(u)\d u &= Z_m\int_{\R}h^\theta(u)\e^{-\i(l-m)ku}J_b(u)\d u = Z_mJ^\theta_{b,l-m} ,\\
 \int_{\R}h^\theta(u)\e^{-\i lku}\e^{\i mku}\pi_0(J_a(u))Z_m\d u &= \pi_0\Big(\int_{\R}h^\theta(u)\e^{-\i(l-m)ku}J_a(u)\d u\Big)Z_m = \pi_0(J^\theta_{a,l-m})Z_m .
\end{align*}
Summing over $m \in I_0$ and using $\cal{F}^\theta_l(Z) = Z_l$ we obtain \eqref{vn:eq-fourier}.

\emph{Step 3: the bound.} For $X \in \M_k(\cal{I})$ we have $U_u^*XU_u = QXQ+PXP+\e^{\i ku}QXP+\e^{-\i ku}PXQ$, that is $U_u^*XU_u = \sum_{(\Pi,\Pi',f)}\e^{\i fku}\Pi X\Pi'$, where $(\Pi,\Pi',f)$ runs over $(Q,Q,0)$, $(P,P,0)$, $(Q,P,1)$ and $(P,Q,-1)$. We take $X = \partial(\sigma_u^D(Y))$. By the first and the third part of Lemma~\ref{vn:lem-integral}, for any continuous integrable function $w$ we have
\[
 \int_{\R}w(u)\partial(\sigma_u^D(Y))\d u = \int_{\R}w(u)\big(\pi(\sigma_u^D(Y))V-V\sigma_u^D(Y)\big)\d u = \partial\Big(\int_{\R}w(u)\sigma_u^D(Y)\d u\Big) .
\]
With $w(u) = h^\theta(u)\e^{\i(f-l)ku}$ and $Y^\theta_\xi$ as in Lemma~\ref{vn:lem-smooth} we get
\[
 \Delta^\theta_{ab,l} = -\sum_{(\Pi,\Pi',f)}\big(\Pi \partial(Y^\theta_{(f-l)k}) \Pi'\big)_{ab} .
\]
By \eqref{vn:eq-sqrtlambda} each of the four terms has norm $\|\cdot\|_\varphi$ at most $\sqrt\lambda\|\partial(Y^\theta_{(f-l)k})\|_D$. Since $|f-l|k \leq (|l|+1)k$, Lemma~\ref{vn:lem-smooth} gives
\[
 \|\Delta^\theta_{ab,l}\|_\varphi \leq 4\sqrt\lambda\frac{8M}{\sqrt{2\pi\theta}}\exp\Big(\frac{\pi^2}{k}+\frac{\theta\pi^2}{2}+\frac{1}{8\theta}+\frac{(|l|+1)k}{2}\Big)\sqrt\delta = L_\theta(l)\sqrt\delta .
\]
\end{proof}

\subsection{The imaginary shift and the right action}
\label{vn:subsec-shift}

In the matrix case the right multiplication by $J_{b,p}$ is estimated in the norm $\|\cdot\|_\varphi$ through $\varphi^{-\frac12}J_{b,p}\varphi^{\frac12}$. In general the elements $J_b(u)$ have no analytic extension in $u$. We put the imaginary shift on the weight $h^\theta$ and we transfer the right multiplication to the commutant. Consider the map
\[
 \gamma \co \cal{M} \to \cal{M}' ,\quad \gamma(x) \ov{\mathrm{def}}{=} J_\varphi x^*J_\varphi .
\]
It is linear, since $x \mapsto x^*$ and the conjugation by $J_\varphi$ are both antilinear. It is isometric and normal, and $\gamma(xy) = \gamma(y)\gamma(x)$. For $x \in \cal{M}$ we have $x\Omega \in \dom\Delta_\varphi^{\frac12}$, and since $J_\varphi\Omega = \Omega$ and $J_\varphi^2 = 1$,
\begin{equation}
\label{vn:eq-gamma}
 \gamma(x)\Omega = J_\varphi x^*\Omega = J_\varphi S_\varphi x\Omega = J_\varphi J_\varphi\Delta_\varphi^{\frac12}x\Omega = \Delta_\varphi^{\frac12}x\Omega .
\end{equation}
For $\theta > 0$ put $s_\theta \ov{\mathrm{def}}{=} \e^{\frac{1}{8\theta}}$, so that $s_1 = s$ and, by the second part of Lemma~\ref{lem:h},
\begin{equation}
\label{vn:eq-stheta}
 |h^\theta(u-\tfrac{\i}{2})| \leq s_\theta h^\theta(u) \quad (u \in \R) .
\end{equation}

\begin{lemma}
\label{vn:lem-shift}
Let $\theta > 0$, $1 \leq j \leq k$ and $l \in \Z$, and put
\[
 \widetilde J^\theta_{j,l} \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}J_j(u)\d u \in \cal{M} .
\]
\begin{enumerate}
\item We have $\|\widetilde J^\theta_{j,l}\| \leq \tfrac{s_\theta k}{2}$ and
\begin{equation}
\label{vn:eq-shift-vector}
 \Delta_\varphi^{\frac12}\widetilde J^\theta_{j,l}\Omega = y^lJ^\theta_{j,l}\Omega .
\end{equation}
\item For any $W \in \cal{I}$,
\begin{equation}
\label{vn:eq-shift}
 WJ^\theta_{j,l}\Omega = y^{-l}\pi'\big(\gamma(\widetilde J^\theta_{j,l})\big)W\Omega ,
\end{equation}
and
\begin{equation}
\label{vn:eq-contour}
 \|\pi_0(J^\theta_{j,l})W\|_\varphi \leq \frac k2\|W\|_\varphi ,\qquad
 \|WJ^\theta_{j,l}\|_\varphi \leq \frac{s_\theta k}{2}y^{-l}\|W\|_\varphi .
\end{equation}
\item The function $u \mapsto \pi'(\gamma(J_j(u)))$ is bounded by $\tfrac k2$ and strongly continuous, and
\begin{equation}
\label{vn:eq-shift-integral}
 \pi'\big(\gamma(\widetilde J^\theta_{j,l})\big) = \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}\pi'\big(\gamma(J_j(u))\big)\d u .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. The norm estimate follows from Lemma~\ref{vn:lem-integral}, \eqref{vn:eq-stheta}, $\|J_j(u)\| \leq \tfrac k2$ and $\int_{\R}h^\theta = 1$. Put $\zeta \ov{\mathrm{def}}{=} (X_j-\tfrac k2)\Omega$. Since $\Delta_\varphi^{-\i u}\Omega = \Omega$, we have $J_j(u)\Omega = \Delta_\varphi^{\i u}\zeta$. Let $\mathsf{e}$ be the spectral measure of $\log\Delta_\varphi$, and for $\eta \in \cal{H}_\varphi$ let $\nu_\eta$ be the complex measure $\nu_\eta(\cdot) \ov{\mathrm{def}}{=} \la\mathsf{e}(\cdot)\zeta,\eta\ra$, which has finite total variation. By Fubini's theorem, whose use is justified by the integrability of $u \mapsto h^\theta(u-\tfrac{\i}{2})$, and by the third part of Lemma~\ref{lem:h},
\begin{align*}
 \la\widetilde J^\theta_{j,l}\Omega,\eta\ra
 &= \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}\Big(\int_{\R}\e^{\i ux}\d\nu_\eta(x)\Big)\d u
 = \int_{\R}\Big(\int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{\i(x-lk)u}\d u\Big)\d\nu_\eta(x)\\
 &= \int_{\R}\e^{-\frac{x-lk}{2}}\widehat{h^\theta}(x-lk)\d\nu_\eta(x) .
\end{align*}
In the same way $\la J^\theta_{j,l}\Omega,\eta\ra = \int_{\R}\widehat{h^\theta}(x-lk)\d\nu_\eta(x)$. Put $m(x) \ov{\mathrm{def}}{=} \widehat{h^\theta}(x-lk)$ and $\widetilde m(x) \ov{\mathrm{def}}{=} \e^{-\frac{x-lk}{2}}\widehat{h^\theta}(x-lk)$ for $x \in \R$. Both functions are bounded, by the estimate $|\widehat{h^\theta}(\zeta')| \leq \e^{-\frac{\theta\zeta'^2}{2}}$ of Lemma~\ref{lem:h}, and we have proved that $J^\theta_{j,l}\Omega = m(\log\Delta_\varphi)\zeta$ and $\widetilde J^\theta_{j,l}\Omega = \widetilde m(\log\Delta_\varphi)\zeta$. Since $\e^{\frac x2}\widetilde m(x) = \e^{\frac{lk}{2}}m(x) = y^lm(x)$ is a bounded function of $x$, the functional calculus gives $\widetilde m(\log\Delta_\varphi)\zeta \in \dom\Delta_\varphi^{\frac12}$ and $\Delta_\varphi^{\frac12}\widetilde m(\log\Delta_\varphi)\zeta = y^lm(\log\Delta_\varphi)\zeta$, which is \eqref{vn:eq-shift-vector}.

2. By \eqref{vn:eq-shift-vector} and \eqref{vn:eq-gamma}, $J^\theta_{j,l}\Omega = y^{-l}\gamma(\widetilde J^\theta_{j,l})\Omega$. Since $\gamma(\widetilde J^\theta_{j,l}) \in \cal{M}'$ and $W \in \cal{I}$,
\[
 WJ^\theta_{j,l}\Omega = y^{-l}W\gamma(\widetilde J^\theta_{j,l})\Omega = y^{-l}\pi'\big(\gamma(\widetilde J^\theta_{j,l})\big)W\Omega .
\]
As $\pi'$ is contractive and $\gamma$ is isometric, the first part gives the second estimate of \eqref{vn:eq-contour}. The first one follows from $\|\pi_0(J^\theta_{j,l})W\Omega\| \leq \|J^\theta_{j,l}\|\|W\Omega\|$.

3. Since $J_j(u)$ is selfadjoint, $\gamma(J_j(u)) = J_\varphi J_j(u)J_\varphi$, which is bounded by $\tfrac k2$ and strongly continuous in $u$. Taking adjoints in the definition of $\widetilde J^\theta_{j,l}$ and using that $J_j(u)$ is selfadjoint, we have $(\widetilde J^\theta_{j,l})^* = \int_{\R}\ovl{h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}}J_j(u)\d u$. For $\eta \in \cal{H}_\varphi$, the antilinear isometry $J_\varphi$ commutes with Bochner integrals up to the conjugation of the scalars, so that
\[
 \gamma(\widetilde J^\theta_{j,l})\eta = J_\varphi\int_{\R}\ovl{h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}}J_j(u)J_\varphi\eta\d u
 = \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}J_\varphi J_j(u)J_\varphi\eta\d u .
\]
Thus $\gamma(\widetilde J^\theta_{j,l}) = \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}\gamma(J_j(u))\d u$, and we apply the third part of Lemma~\ref{vn:lem-integral} to the normal representation $\pi'$ of $\cal{M}' \subset \B(\cal{H}_\varphi)$.
\end{proof}

\begin{remark}
\label{vn:rem-analytic}
\normalfont
The element $J^\theta_{j,l}$ is analytic for the modular group. Indeed, for $z \in \Cbb$ the element $x(z) \ov{\mathrm{def}}{=} \int_{\R}h^\theta(u-z)\e^{-\i lk(u-z)}J_j(u)\d u$ of $\cal{M}$ depends analytically on $z$ for the norm of $\cal{M}$, since $z \mapsto h^\theta(\cdot-z)\e^{-\i lk(\cdot-z)}$ is an analytic function with values in $\L^1(\R)$, and for $t \in \R$ the substitution $u \mapsto u+t$ gives $x(t) = \int_{\R}h^\theta(u)\e^{-\i lku}J_j(u+t)\d u = \sigma_t^\varphi(J^\theta_{j,l})$. For $z = \tfrac{\i}{2}$ we have $\e^{-\i lk(u-\frac{\i}{2})} = \e^{-\frac{lk}{2}}\e^{-\i lku} = y^{-l}\e^{-\i lku}$, so that $\sigma^\varphi_{\frac{\i}{2}}(J^\theta_{j,l}) = x(\tfrac{\i}{2}) = y^{-l}\widetilde J^\theta_{j,l}$. If $\cal{M} = \M_n$, then $\sigma^\varphi_{\frac{\i}{2}}(x) = \varphi^{-\frac12}x\varphi^{\frac12}$ and this is the first identity of \eqref{eq:contour-exact}. The proof of Lemma~\ref{vn:lem-shift} only uses real values of the modular parameter and the shifted scalar weight.
\end{remark}

\subsection{Triples and the iteration operator}
\label{vn:subsec-triples}

A triple is a family $W = (W_l)_{l \in I_0}$ of elements of $\cal{I}$, with the associated function $W(u) \ov{\mathrm{def}}{=} \sum_{m \in I_0}\e^{\i mku}W_m$, $u \in \R$. On the space $\cal{I}^3$ of triples we use the two norms
\[
 \|W\|_{\mathrm{col}} \ov{\mathrm{def}}{=} \Big\|\sum_{l \in I_0}W_l^*W_l\Big\|^{\frac12} = \sup_{x \in \cal{H}_\varphi,\ \|x\| \leq 1}\Big(\sum_{l \in I_0}\|W_lx\|^2\Big)^{\frac12} ,\qquad
 \|W\|_{\mathrm{w}} \ov{\mathrm{def}}{=} \Big(\sum_{l \in I_0}\e^{\frac{lk}{2}}\|W_l\|_\varphi^2\Big)^{\frac12} .
\]
Fix $\theta > 0$. For $a \neq b$ we define the linear map $K^\theta_{ab} \co \cal{I}^3 \to \cal{I}^3$ by
\begin{equation}
\label{vn:eq-K}
 (K^\theta_{ab}W)_l \ov{\mathrm{def}}{=} \frac{1}{d_{ab}}\cal{F}^\theta_l\big(\pi_0(J_a)W-WJ_b\big)
 = \frac{1}{d_{ab}}\sum_{m \in I_0}\big(\pi_0(J^\theta_{a,l-m})W_m-W_mJ^\theta_{b,l-m}\big) ,\quad l \in I_0 ,
\end{equation}
where $\pi_0(J_a)W-WJ_b$ is the function $u \mapsto \pi_0(J_a(u))W(u)-W(u)J_b(u)$. The second expression is obtained as in Step 2 of the proof of Proposition~\ref{vn:prop-fourier}, and it belongs to $\cal{I}$ by Lemma~\ref{vn:lem-intertwiners}. Put
\begin{equation}
\label{vn:eq-Gr}
 G_{k,\theta} \ov{\mathrm{def}}{=} \frac{\sqrt3 \e^{\frac k4}L_\theta(1)}{2k} ,\qquad
 r_{k,\theta} \ov{\mathrm{def}}{=} \frac{(1+s_\theta)\cosh(\frac k2)}{4} .
\end{equation}
Then $r_{k,1} = r_k$, and $G_{k,1} \leq G_k$ since $L_1(1) \leq L(1)$, with $G_k$ from \eqref{eq:telescope}.

\begin{lemma}
\label{vn:lem-column}
Let $a \neq b$, let $\theta > 0$ and let $Z = (V_b^-,V_{ab}^0,V_a^+)$ be the triple of the coefficients $(Z_{-1},Z_0,Z_1)$ of $V(u)_{ab}$.
\begin{enumerate}
\item $Z = K^\theta_{ab}Z+G^\theta_{ab}$ with $G^\theta_{ab} \ov{\mathrm{def}}{=} (d_{ab}^{-1}\Delta^\theta_{ab,l})_{l \in I_0}$ and $\|G^\theta_{ab}\|_{\mathrm{w}} \leq G_{k,\theta}\sqrt\delta$.
\item $\|Z\|_{\mathrm{col}} \leq 1$, and $\|W\|_{\mathrm{w}} \leq \e^{\frac k4}\|W\|_{\mathrm{col}}$ for any triple $W$.
\item $\|K^\theta_{ab}W\|_{\mathrm{col}} \leq \tfrac{q}{|b-a|}\|W\|_{\mathrm{col}}$ for any triple $W$, where $q = \tfrac{1+\sqrt3}{4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. For $l \in I_0$, \eqref{vn:eq-fourier} reads $d_{ab}Z_l = \Delta^\theta_{ab,l}+d_{ab}(K^\theta_{ab}Z)_l$. By Proposition~\ref{vn:prop-fourier}, $\|\Delta^\theta_{ab,l}\|_\varphi \leq L_\theta(1)\sqrt\delta$ for $l \in I_0$, and $|d_{ab}| \geq 2k$. Hence
\[
 \|G^\theta_{ab}\|_{\mathrm{w}}^2 \leq \big(\e^{-\frac k2}+1+\e^{\frac k2}\big)\frac{L_\theta(1)^2\delta}{4k^2} \leq 3\e^{\frac k2}\frac{L_\theta(1)^2\delta}{4k^2} = G_{k,\theta}^2\delta .
\]

2. The first assertion is the fourth part of Lemma~\ref{vn:lem-modes}. Since $\varphi$ is a state,
\[
 \|W\|_{\mathrm{w}}^2 \leq \e^{\frac k2}\sum_{l \in I_0}\varphi(W_l^*W_l) = \e^{\frac k2}\varphi\Big(\sum_{l \in I_0}W_l^*W_l\Big) \leq \e^{\frac k2}\|W\|_{\mathrm{col}}^2 .
\]

3. Let $x \in \cal{H}_\varphi$ be a unit vector. The function $f(u) \ov{\mathrm{def}}{=} \pi_0(J_a(u))W(u)x$ is bounded and norm continuous, and its coefficient $\int_{\R}h^\theta(u)\e^{-\i lku}f(u)\d u$ is $\sum_{m \in I_0}\pi_0(J^\theta_{a,l-m})W_mx$. By Lemma~\ref{vn:lem-bessel} and $\|J_a(u)\| \leq \tfrac k2$,
\[
 \sum_{l \in I_0}\Big\|\sum_{m \in I_0}\pi_0(J^\theta_{a,l-m})W_mx\Big\|^2
 \leq \frac{k^2}{4}\int_{\R}h^\theta(u)\|W(u)x\|^2\d u = \frac{k^2}{4}\sum_{m \in I_0}\|W_mx\|^2 \leq \frac{k^2}{4}\|W\|_{\mathrm{col}}^2 .
\]
For the second term we take $f(u) \ov{\mathrm{def}}{=} W(u)J_b(u)x$. For any $\xi \in \cal{H}_\varphi$ and $u \in \R$, the Cauchy--Schwarz inequality gives $\|W(u)\xi\| \leq \sum_{m \in I_0}\|W_m\xi\| \leq \sqrt3(\sum_{m \in I_0}\|W_m\xi\|^2)^{\frac12} \leq \sqrt3\|W\|_{\mathrm{col}}\|\xi\|$, hence $\|f(u)\|^2 \leq \tfrac{3k^2}{4}\|W\|_{\mathrm{col}}^2$, and Lemma~\ref{vn:lem-bessel} gives
\[
 \sum_{l \in I_0}\Big\|\sum_{m \in I_0}W_mJ^\theta_{b,l-m}x\Big\|^2 \leq \int_{\R}h^\theta(u)\|f(u)\|^2\d u \leq \frac{3k^2}{4}\|W\|_{\mathrm{col}}^2 .
\]
By the triangle inequality in $\cal{K}_0^3$ and $|d_{ab}| = 2k|b-a|$, we obtain $\|K^\theta_{ab}W\|_{\mathrm{col}} \leq \tfrac{1}{2k|b-a|}(\tfrac k2+\tfrac{\sqrt3k}{2})\|W\|_{\mathrm{col}} = \tfrac{q}{|b-a|}\|W\|_{\mathrm{col}}$.
\end{proof}

Lemma~\ref{lem:numerical-radius} holds on a Hilbert space of arbitrary dimension, where an operator may have no eigenvector. We apply it to the space $\cal{K}_0^3$, which is infinite-dimensional in general. For the convenience of the reader we repeat its statement and we give a version of the proof based on the operators $1-zT$, which uses neither eigenvectors nor a basis.

\begin{lemma}
\label{vn:lem-numerical-radius}
Let $\cal{X}$ be a complex Hilbert space and let $T \in \B(\cal{X})$ have numerical radius $w(T) \ov{\mathrm{def}}{=} \sup_{\|x\| = 1}|\la Tx,x\ra| \leq 1$. Then $\|T^j\| \leq 2$ for any integer $j \geq 1$.
\end{lemma}

\begin{proof}
Let $z \in \Cbb$ with $|z| < 1$. For any $x \in \cal{X}$ we have $\Re\la(1-zT)x,x\ra \geq (1-|z|)\|x\|^2$, and the same inequality holds for $(1-zT)^* = 1-\ovl zT^*$, since $\la T^*x,x\ra = \ovl{\la Tx,x\ra}$. By the Cauchy--Schwarz inequality,
\[
 \|(1-zT)x\| \geq (1-|z|)\|x\| ,\qquad \|(1-zT)^*x\| \geq (1-|z|)\|x\| .
\]
The first estimate shows that $1-zT$ is injective with closed range, and the second one that its range is dense, because the orthogonal complement of the range is the kernel of $(1-zT)^*$. Hence $1-zT$ is invertible for $|z| < 1$, that is, $\alpha-T$ is invertible for $|\alpha| > 1$. Thus the spectral radius of $T$ is at most $1$, and the spectral radius formula $\lim_{j \to \infty}\|T^j\|^{\frac1j} \leq 1$ gives $\sum_{j \geq 0}t^j\|T^j\| < \infty$ for $0 < t < 1$.

Fix $t \in (0,1)$ and for $\vartheta \in [0,2\pi]$ put $T_\vartheta \ov{\mathrm{def}}{=} 1-t\e^{\i\vartheta}T$ and $L_\vartheta \ov{\mathrm{def}}{=} T_\vartheta^{-1} = \sum_{j \geq 0}t^j\e^{\i j\vartheta}T^j$, where the series converges in norm uniformly in $\vartheta$. With $\Re X = \tfrac12(X+X^*)$ we have $\Re T_\vartheta \geq 0$ and
\[
 \Re L_\vartheta = \frac12\big(L_\vartheta^*T_\vartheta^*L_\vartheta+L_\vartheta^*T_\vartheta L_\vartheta\big) = L_\vartheta^*(\Re T_\vartheta)L_\vartheta \geq 0 .
\]
Since $\Re L_\vartheta = 1+\tfrac12\sum_{j \geq 1}t^j(\e^{\i j\vartheta}T^j+\e^{-\i j\vartheta}T^{*j})$, integrating term by term we obtain
\[
 \frac{1}{2\pi}\int_0^{2\pi}\Re L_\vartheta\d\vartheta = 1 ,\qquad
 \frac{1}{2\pi}\int_0^{2\pi}\e^{-\i j\vartheta}\Re L_\vartheta\d\vartheta = \frac{t^jT^j}{2} \quad (j \geq 1) .
\]
For unit vectors $x,z \in \cal{X}$, the Cauchy--Schwarz inequality, first for the positive operators $\Re L_\vartheta$ and then for the integral, gives
\begin{align*}
 \frac{t^j}{2}|\la T^jx,z\ra|
 &\leq \frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)x,x\ra^{\frac12}\la(\Re L_\vartheta)z,z\ra^{\frac12}\d\vartheta\\
 &\leq \Big(\frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)x,x\ra\d\vartheta\Big)^{\frac12}\Big(\frac{1}{2\pi}\int_0^{2\pi}\la(\Re L_\vartheta)z,z\ra\d\vartheta\Big)^{\frac12} = 1 .
\end{align*}
Hence $\|T^j\| \leq 2t^{-j}$, and we let $t \to 1^-$.
\end{proof}

The lemma can also be deduced from the finite-dimensional case. For $x \in \cal{X}$ and $j \geq 1$ let $\cal{Y}$ be the span of $x,Tx,\ldots,T^jx$ and let $T_{\cal{Y}}$ be the compression of $T$ to $\cal{Y}$. Then $w(T_{\cal{Y}}) \leq 1$ and $T_{\cal{Y}}^jx = T^jx$, so that Lemma~\ref{lem:numerical-radius} gives $\|T^jx\| \leq 2\|x\|$.

\begin{lemma}
\label{vn:lem-powers}
Let $a \neq b$ and $\theta > 0$. For any triple $W$ and any integer $j \geq 0$,
\[
 \|(K^\theta_{ab})^jW\|_{\mathrm{w}} \leq 2\Big(\frac{r_{k,\theta}}{|b-a|}\Big)^j\|W\|_{\mathrm{w}} .
\]
\end{lemma}

\begin{proof}
For $j = 0$ there is nothing to prove. On the Hilbert space $\cal{K}_0^3$ of the families $\xi = (\xi_m)_{m \in I_0}$ with the norm $\|\xi\|^2 = \sum_{m \in I_0}\|\xi_m\|^2$, let $S$ be the positive invertible operator $(S\xi)_m \ov{\mathrm{def}}{=} \e^{\frac{mk}{4}}\xi_m$. Consider the linear map
\[
 \Phi \co \cal{I}^3 \to \cal{K}_0^3 ,\quad \Phi W \ov{\mathrm{def}}{=} (W_m\Omega)_{m \in I_0} .
\]
It is injective by Lemma~\ref{vn:lem-intertwiners}, and $\|W\|_{\mathrm{w}} = \|S\Phi W\|$. It need not be surjective, and this is not used. Define bounded operators $\cal{A}$ and $\cal{A}'$ on $\cal{K}_0^3$ by
\[
 (\cal{A}\xi)_l \ov{\mathrm{def}}{=} \sum_{m \in I_0}\pi_0(J^\theta_{a,l-m})\xi_m ,\qquad
 (\cal{A}'\xi)_l \ov{\mathrm{def}}{=} \sum_{m \in I_0}\pi'\big(\gamma(\widetilde J^\theta_{b,l-m})\big)\xi_m \quad (l \in I_0) .
\]

\emph{Step 1: intertwining.} Let $W \in \cal{I}^3$ and $\xi = \Phi W$. By \eqref{vn:eq-shift}, for $l,m \in I_0$ we have $W_mJ^\theta_{b,l-m}\Omega = y^{m-l}\pi'(\gamma(\widetilde J^\theta_{b,l-m}))\xi_m$. Since $(S^2\xi)_m = y^m\xi_m$, we get from \eqref{vn:eq-K}
\[
 (\Phi K^\theta_{ab}W)_l = \frac{1}{d_{ab}}\sum_{m \in I_0}\Big(\pi_0(J^\theta_{a,l-m})\xi_m-y^{-l}\pi'\big(\gamma(\widetilde J^\theta_{b,l-m})\big)y^m\xi_m\Big)
 = \frac{1}{d_{ab}}\big((\cal{A}-S^{-2}\cal{A}'S^2)\xi\big)_l .
\]
Applying $S$ we obtain
\begin{equation}
\label{vn:eq-intertwining}
 S\Phi K^\theta_{ab}W = T_0S\Phi W ,\qquad
 T_0 \ov{\mathrm{def}}{=} \frac{1}{d_{ab}}\big(S\cal{A}S^{-1}-S^{-1}\cal{A}'S\big) \in \B(\cal{K}_0^3) .
\end{equation}
Since $K^\theta_{ab}$ maps $\cal{I}^3$ into itself, we may iterate this relation, and $S\Phi(K^\theta_{ab})^jW = T_0^jS\Phi W$. Hence $\|(K^\theta_{ab})^jW\|_{\mathrm{w}} \leq \|T_0^j\|\|W\|_{\mathrm{w}}$.

\emph{Step 2: the norms of $\cal{A}$ and $\cal{A}'$.} Let $\xi \in \cal{K}_0^3$ and put $\xi(u) \ov{\mathrm{def}}{=} \sum_{m \in I_0}\e^{\i mku}\xi_m$. Then $(\cal{A}\xi)_l = \int_{\R}h^\theta(u)\e^{-\i lku}\pi_0(J_a(u))\xi(u)\d u$, and Lemma~\ref{vn:lem-bessel} in $\cal{X} = \cal{K}_0$ gives
\[
 \|\cal{A}\xi\|^2 \leq \int_{\R}h^\theta(u)\|\pi_0(J_a(u))\xi(u)\|^2\d u \leq \frac{k^2}{4}\int_{\R}h^\theta(u)\|\xi(u)\|^2\d u = \frac{k^2}{4}\|\xi\|^2 .
\]
Put $\kappa_\theta(u) \ov{\mathrm{def}}{=} \tfrac{h^\theta(u-\frac{\i}{2})}{h^\theta(u)}$ for $u \in \R$. This is a continuous function, since $h^\theta > 0$ on $\R$, and $|\kappa_\theta(u)| \leq s_\theta$ by \eqref{vn:eq-stheta}. By \eqref{vn:eq-shift-integral},
\[
 (\cal{A}'\xi)_l = \int_{\R}h^\theta(u-\tfrac{\i}{2})\e^{-\i lku}\pi'\big(\gamma(J_b(u))\big)\xi(u)\d u
 = \int_{\R}h^\theta(u)\e^{-\i lku}\kappa_\theta(u)\pi'\big(\gamma(J_b(u))\big)\xi(u)\d u ,
\]
and the integrand divided by $h^\theta(u)\e^{-\i lku}$ is a bounded norm continuous function of $u$ which does not depend on $l$. Lemma~\ref{vn:lem-bessel} gives
\[
 \|\cal{A}'\xi\|^2 \leq \int_{\R}h^\theta(u)|\kappa_\theta(u)|^2\big\|\pi'\big(\gamma(J_b(u))\big)\xi(u)\big\|^2\d u \leq \frac{s_\theta^2k^2}{4}\|\xi\|^2 .
\]
Hence $\|\cal{A}\| \leq \tfrac k2$ and $\|\cal{A}'\| \leq \tfrac{s_\theta k}{2}$.

\emph{Step 3: the numerical radius of $T_0$.} For $\xi \in \cal{K}_0^3$ we have
\[
 2\|S\xi\|\|S^{-1}\xi\| \leq \|S\xi\|^2+\|S^{-1}\xi\|^2 = \sum_{m \in I_0}2\cosh\Big(\frac{mk}{2}\Big)\|\xi_m\|^2 \leq 2\cosh\Big(\frac k2\Big)\|\xi\|^2 .
\]
Since $S$ and $S^{-1}$ are selfadjoint,
\begin{align*}
 |\la T_0\xi,\xi\ra|
 &\leq \frac{1}{|d_{ab}|}\big(|\la\cal{A}S^{-1}\xi,S\xi\ra|+|\la\cal{A}'S\xi,S^{-1}\xi\ra|\big)\\
 &\leq \frac{1}{2k|b-a|}\Big(\frac k2+\frac{s_\theta k}{2}\Big)\|S\xi\|\|S^{-1}\xi\|
 \leq \frac{(1+s_\theta)\cosh(\frac k2)}{4|b-a|}\|\xi\|^2 = \frac{r_{k,\theta}}{|b-a|}\|\xi\|^2 .
\end{align*}
Lemma~\ref{vn:lem-numerical-radius} applied to $\tfrac{|b-a|}{r_{k,\theta}}T_0$ gives $\|T_0^j\| \leq 2(\tfrac{r_{k,\theta}}{|b-a|})^j$ for $j \geq 1$.
\end{proof}

\subsection{Estimates of the blocks}
\label{vn:subsec-blocks}

Let $H = \lceil\tfrac k2\rceil$ and let $F_0$ be the constant of \eqref{eq:F0}. Recall that $r_k < H$ for $k \in \{2,3\}$ and $r_k > H$ for $k \geq 4$, by Lemma~\ref{lem:rk}.

\begin{prop}
\label{vn:prop-far}
Suppose that $\delta \leq 1$. Let $a \neq b$ with $|b-a| \geq H$ and let $Z$ be the triple of coefficients of $V(u)_{ab}$.
\begin{enumerate}
\item If $\theta > 0$ satisfies $r_{k,\theta} < H$, then $\|Z_l\|_\varphi \leq \tfrac{2\e^{\frac k4}G_{k,\theta}}{1-\frac{r_{k,\theta}}{H}}\sqrt\delta$ for $l \in I_0$.
\item If $k \neq 4$, then $\|Z_l\|_\varphi \leq F_0\delta^{b_k}$ for $l \in I_0$.
\end{enumerate}
\end{prop}

\begin{proof}
Let $\theta > 0$ and write $K = K^\theta_{ab}$ and $G = G^\theta_{ab}$. Iterating the first part of Lemma~\ref{vn:lem-column} gives $Z = K^NZ+\sum_{j=0}^{N-1}K^jG$ for any integer $N \geq 0$. By Lemma~\ref{vn:lem-column}, $\|K^NZ\|_{\mathrm{w}} \leq \e^{\frac k4}\|K^NZ\|_{\mathrm{col}} \leq \e^{\frac k4}(\tfrac qH)^N$, and by Lemma~\ref{vn:lem-powers}, $\|K^jG\|_{\mathrm{w}} \leq 2(\tfrac{r_{k,\theta}}{H})^jG_{k,\theta}\sqrt\delta$. Hence
\begin{equation}
\label{vn:eq-balance}
 \|Z\|_{\mathrm{w}} \leq \e^{\frac k4}\Big(\frac qH\Big)^N+2G_{k,\theta}\sqrt\delta\sum_{j=0}^{N-1}\Big(\frac{r_{k,\theta}}{H}\Big)^j \quad (N \geq 0) .
\end{equation}
Moreover $\|Z_l\|_\varphi = \e^{-\frac{lk}{4}}(\e^{\frac{lk}{2}}\|Z_l\|_\varphi^2)^{\frac12} \leq \e^{\frac k4}\|Z\|_{\mathrm{w}}$ for $l \in I_0$.

1. Since $q < 1 \leq H$ and $r_{k,\theta} < H$, letting $N \to \infty$ in \eqref{vn:eq-balance} gives $\|Z\|_{\mathrm{w}} \leq \tfrac{2G_{k,\theta}}{1-\frac{r_{k,\theta}}{H}}\sqrt\delta$, and the assertion follows.

2. Take $\theta = 1$, so that $r_{k,1} = r_k$ and $G_{k,1} \leq G_k$. If $k \in \{2,3\}$, then $r_k < H$ and $b_k = \tfrac12$, and the first part gives $\|Z_l\|_\varphi \leq \tfrac{2\e^{\frac k4}G_k}{1-\frac{r_k}{H}}\sqrt\delta \leq F_0\delta^{b_k}$. Suppose that $k \geq 5$, so that $r_k > H$. If $\delta = 0$, letting $N \to \infty$ in \eqref{vn:eq-balance} gives $Z = 0$. Let $0 < \delta \leq 1$ and put $\alpha \ov{\mathrm{def}}{=} \log(\tfrac Hq) > 0$ and $\beta \ov{\mathrm{def}}{=} \log(\tfrac{r_k}{H}) > 0$. Then $b_k = \tfrac{\alpha}{2(\alpha+\beta)}$. We choose $N \ov{\mathrm{def}}{=} \lfloor\tfrac{\log(\frac1\delta)}{2(\alpha+\beta)}\rfloor$. Since $N+1 > \tfrac{\log(\frac1\delta)}{2(\alpha+\beta)}$,
\[
 \Big(\frac qH\Big)^N = \e^\alpha\e^{-\alpha(N+1)} \leq \frac Hq\delta^{b_k} ,
\]
and since $N \leq \tfrac{\log(\frac1\delta)}{2(\alpha+\beta)}$,
\[
 \sqrt\delta\sum_{j=0}^{N-1}\Big(\frac{r_k}{H}\Big)^j \leq \frac{\sqrt\delta\e^{\beta N}}{\frac{r_k}{H}-1}
 \leq \frac{1}{\frac{r_k}{H}-1}\exp\Big(-\frac{\log(\frac1\delta)}{2}+\frac{\beta\log(\frac1\delta)}{2(\alpha+\beta)}\Big) = \frac{\delta^{b_k}}{\frac{r_k}{H}-1} .
\]
Therefore $\|Z\|_{\mathrm{w}} \leq (\tfrac{\e^{\frac k4}H}{q}+\tfrac{2G_k}{|1-\frac{r_k}{H}|})\delta^{b_k} = \e^{-\frac k4}F_0\delta^{b_k}$.
\end{proof}

\begin{cor}
\label{vn:cor-outer}
Let $F \geq 0$ be such that $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$ for all $1 \leq a,b \leq k$ with $|b-a| \geq H$. Then $\|V_a^+\|_\varphi \leq (k-1)F$ and $\|V_b^-\|_\varphi \leq (k-1)F$ for all $1 \leq a,b \leq k$.
\end{cor}

\begin{proof}
Let $1 \leq a \leq k$. If $k = 2H$ is even, then $a \leq H$ gives $k-a \geq H$ and $a \geq H+1$ gives $a-1 \geq H$. If $k = 2H-1$ is odd, then $a \leq H-1$ gives $k-a \geq H$ and $a \geq H+1$ gives $a-1 \geq H$. Hence, except for $a = H$ when $k$ is odd, there is $b \in \{1,k\}$ with $|b-a| \geq H$, and $\|V_a^+\|_\varphi \leq F$. If $k$ is odd, the third part of Lemma~\ref{vn:lem-modes} gives $V_H^+ = -\sum_{a \neq H}V_a^+$, hence $\|V_H^+\|_\varphi \leq (k-1)F$. The argument for $V_b^-$ is the same, with pairs $(a,b)$ such that $a \in \{1,k\}$ and $|b-a| \geq H$, and with the relation $\sum_{b=1}^kV_b^- = 0$.
\end{proof}

\begin{prop}
\label{vn:prop-blocks}
Let $F \geq 0$ and let $a \neq b$ with $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$. Then for any $u \in \R$ we have $\|V(u)_{ab}\|_\varphi \leq \cal{D}(F)$, where
\[
 \cal{D}(F) = 2F+\frac{L(0)\sqrt\delta+\frac k2\big(2+s(y+y^{-1})\big)F}{\frac{k(3-s)}{2}}
\]
is the quantity of Proposition~\ref{prop:blocks}.
\end{prop}

\begin{proof}
We use $\theta = 1$ and write $J_{j,l}$ for $J^1_{j,l}$. The equation \eqref{vn:eq-fourier} for $l = 0$ reads
\begin{align*}
 d_{ab}V_{ab}^0 = \Delta^1_{ab,0}&-\big(V_{ab}^0J_{b,0}-\pi_0(J_{a,0})V_{ab}^0\big)-\big(V_a^+J_{b,-1}-\pi_0(J_{a,-1})V_a^+\big)\\
 &-\big(V_b^-J_{b,1}-\pi_0(J_{a,1})V_b^-\big) .
\end{align*}
By \eqref{vn:eq-contour}, the norms $\|\cdot\|_\varphi$ of the three brackets are at most $(s+1)\tfrac k2\|V_{ab}^0\|_\varphi$, $(sy+1)\tfrac k2F$ and $(sy^{-1}+1)\tfrac k2F$ respectively. Since $|d_{ab}| \geq 2k$ and $\|\Delta^1_{ab,0}\|_\varphi \leq L_1(0)\sqrt\delta \leq L(0)\sqrt\delta$,
\[
 \Big(2k-\frac{(1+s)k}{2}\Big)\|V_{ab}^0\|_\varphi \leq L(0)\sqrt\delta+\frac k2\big(2+s(y+y^{-1})\big)F .
\]
Here $2k-\tfrac{(1+s)k}{2} = \tfrac{k(3-s)}{2} > 0$, since $s < \tfrac87$. We conclude with $\|V(u)_{ab}\|_\varphi \leq \|V_a^+\|_\varphi+\|V_{ab}^0\|_\varphi+\|V_b^-\|_\varphi$, which follows from \eqref{vn:eq-Vu-blocks}.
\end{proof}

\subsection{From the blocks to the channel}
\label{vn:subsec-reconstruction}

Let $u_0 = \tfrac{\pi}{2k}$ and let $N_k = \sqrt{k(k-1)+16k^3}$ be the constant of \eqref{eq:Nk}.

\begin{lemma}
\label{vn:lem-rotations}
Let $\epsi \geq 0$ be such that $\|V(u)_{ab}\|_\varphi \leq \epsi$ for all $a \neq b$ and $u \in \{0,u_0\}$. Put $W \ov{\mathrm{def}}{=} V(u_0)_{11} \in \cal{I}$, a contraction, and $W_0 \ov{\mathrm{def}}{=} 1 \ot W \in \M_k(\cal{I})$. Then $\|V-W_0\|_{\Tr \ot \varphi} \leq N_k\epsi$.
\end{lemma}

\begin{proof}
Let $U \ov{\mathrm{def}}{=} U_{u_0} = Q+\i P = 1+(\i-1)P$, with entries $U_{al} = \delta_{al}+\tfrac{\i-1}{k}$. Thus $|U_{al}| = \tfrac{\sqrt2}{k}$ for $a \neq l$ and $|U_{aa}| = \tfrac{\sqrt{(k-1)^2+1}}{k} \in [\tfrac{\sqrt2}{k},1]$, since $k \geq 2$. The relation $V(u_0) = U^*VU$ gives $VU = UV(u_0)$, whose $(a,1)$ block is $\sum_{l=1}^kV_{al}U_{l1} = \sum_{l=1}^kU_{al}V(u_0)_{l1}$. Separating the term $l = a$ on the left and the term $l = 1$ on the right we obtain
\[
 U_{a1}(V_{aa}-W) = \sum_{l \neq 1}U_{al}V(u_0)_{l1}-\sum_{l \neq a}U_{l1}V_{al} ,
\]
where only off-diagonal blocks occur on the right. If $a \neq 1$, each sum contains one coefficient of modulus at most one, namely $U_{aa}$ and $U_{11}$ respectively, and $k-2$ coefficients of modulus $\tfrac{\sqrt2}{k}$. Since $|U_{a1}| = \tfrac{\sqrt2}{k}$,
\[
 \|V_{aa}-W\|_\varphi \leq \frac{k}{\sqrt2} \cdot 2\Big(1+\frac{(k-2)\sqrt2}{k}\Big)\epsi = (\sqrt2k+2k-4)\epsi \leq 4k\epsi .
\]
If $a = 1$, the $2(k-1)$ coefficients on the right have modulus $\tfrac{\sqrt2}{k}$ and $|U_{11}| \geq \tfrac{\sqrt2}{k}$, so that $\|V_{11}-W\|_\varphi \leq 2(k-1)\epsi \leq 4k\epsi$. By the third part of Lemma~\ref{vn:lem-intertwiners},
\[
 \|V-W_0\|_{\Tr \ot \varphi}^2 = \sum_{a \neq b}\|V(0)_{ab}\|_\varphi^2+\sum_{a=1}^k\|V_{aa}-W\|_\varphi^2 \leq k(k-1)\epsi^2+16k^3\epsi^2 = N_k^2\epsi^2 .
\]
\end{proof}

\begin{lemma}
\label{vn:lem-compare}
Let $W \in \cal{I}$ be a contraction, let $W_0 = 1 \ot W$, and suppose that $\|V-W_0\|_{\Tr \ot \varphi} \leq \eta'$ with $\eta' \geq 0$. The map $T_W \co \cal{M} \to \cal{M}$, $T_W(x) \ov{\mathrm{def}}{=} W^*\pi_0(x)W$, is normal and completely positive with $T_W(1) \leq 1$. Let $R_W \co \cal{M}_* \to \cal{M}_*$, $R_W(\zeta) \ov{\mathrm{def}}{=} \zeta \circ T_W$, be its preadjoint and let $\Id \ot R_W$ be the preadjoint of $\Id_{\M_k} \ot T_W$. Then, for any $\mu' \geq 0$ and any $\nu \in \cal{L}_*$ with $0 \leq \nu \leq \mu'D$,
\begin{equation}
\label{vn:eq-compare}
 \|R(\nu)-(\Id \ot R_W)(\nu)\| \leq 2\mu'\eta' .
\end{equation}
\end{lemma}

\begin{proof}
For $x \in \cal{M}$ the operators $\pi_0(x)W$ and $W$ belong to $\cal{I}$, hence $T_W(x) \in \cal{M}$ by the second part of Lemma~\ref{vn:lem-intertwiners}. The map $T_W$ is normal and completely positive because $\pi_0$ is a normal $*$-representation, and $T_W(1) = W^*W \leq 1$. For $A = e_{ab} \ot x$ we have $W_0^*\pi(A)W_0 = e_{ab} \ot W^*\pi_0(x)W$, hence $(\Id_{\M_k} \ot T_W)(A) = W_0^*\pi(A)W_0$ for any $A \in \cal{L}$.

Let $\nu$ be as in the statement. By the second part of Lemma~\ref{vn:lem-intertwiners}, the formula $\la X_1,X_2\ra_\nu \ov{\mathrm{def}}{=} \nu(X_2^*X_1)$ defines a positive semidefinite sesquilinear form on $\M_k(\cal{I})$. Let $\|\cdot\|_\nu$ be the associated seminorm. Since $\nu \leq \mu'D$ and by \eqref{vn:eq-D-bounds},
\[
 \|V-W_0\|_\nu \leq \sqrt{\mu'}\|V-W_0\|_D \leq \sqrt{\mu'}\|V-W_0\|_{\Tr \ot \varphi} \leq \sqrt{\mu'}\eta' .
\]
Let $A \in \cal{L}$ with $\|A\| \leq 1$ and let $X \in \{V,W_0\}$. Since $X$ is a contraction, $X^*\pi(A^*A)X \leq 1$ and $X^*\pi(AA^*)X \leq 1$, so that $\|\pi(A)X\|_\nu \leq \nu(1)^{\frac12} \leq \sqrt{\mu'}$ and $\|\pi(A^*)X\|_\nu \leq \sqrt{\mu'}$. Using
\[
 V^*\pi(A)V-W_0^*\pi(A)W_0 = (V-W_0)^*\pi(A)V+(\pi(A^*)W_0)^*(V-W_0)
\]
and the Cauchy--Schwarz inequality for $\la\cdot,\cdot\ra_\nu$ we obtain
\begin{align*}
 |R(\nu)(A)-(\Id \ot R_W)(\nu)(A)|
 &\ov{\eqref{vn:eq-dilation}}{=} \big|\la\pi(A)V,V-W_0\ra_\nu+\la V-W_0,\pi(A^*)W_0\ra_\nu\big|\\
 &\leq \|V-W_0\|_\nu\big(\|\pi(A)V\|_\nu+\|\pi(A^*)W_0\|_\nu\big) \leq 2\mu'\eta' .
\end{align*}
Taking the supremum over $A$ gives \eqref{vn:eq-compare}.
\end{proof}

\begin{prop}
\label{vn:prop-reconstruction}
Let $\epsi \geq 0$ be such that $\|V(u)_{ab}\|_\varphi \leq \epsi$ for all $a \neq b$ and $u \in \{0,u_0\}$. Then
\begin{equation}
\label{vn:eq-reconstruction}
 E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\epsi .
\end{equation}
\end{prop}

\begin{proof}
Let $W$ be as in Lemma~\ref{vn:lem-rotations} and apply Lemma~\ref{vn:lem-compare} with $\eta' = N_k\epsi$. For $\alpha \in \M_k$ and $\zeta \in \cal{M}_*$ we have $(\Id \ot R_W)(\alpha \ot \zeta) = \alpha \ot R_W(\zeta)$. Moreover
\begin{equation}
\label{vn:eq-tau-norm}
 \|\tau \ot \zeta\| = \|\zeta\| \quad (\zeta \in \cal{M}_*) ,
\end{equation}
since $\|\tau \ot \zeta\| \leq \Tr(\tau)\|\zeta\| = \|\zeta\|$ by Remark~\ref{rem:binary-general} and $(\tau \ot \zeta)(1 \ot x) = \zeta(x)$ for $x \in \cal{M}$.

\emph{Step 1: the mean.} We apply \eqref{vn:eq-compare} to $\nu = D$ and $\mu' = 1$. Since $(\Id \ot R_W)(D) = \tau \ot R_W(\varphi)$,
\[
 \|R_W(\varphi)-\varphi\| \ov{\eqref{vn:eq-tau-norm}}{=} \|\tau \ot R_W(\varphi)-D\| \leq \|(\Id \ot R_W)(D)-R(D)\|+\|R(D)-D\| \leq 2N_k\epsi+\delta .
\]

\emph{Step 2: the slices of $C$.} By \eqref{eq:binary-domination}, $0 \leq C \leq MD$. Hence \eqref{vn:eq-compare} with $\mu' = M$ and $\|R(C)-C\| = c\|R(B)-B\| \leq c\delta$ give $\|(\Id \ot R_W)(C)-C\| \leq 2MN_k\epsi+c\delta$. For $1 \leq j \leq k$ put $g_j \ov{\mathrm{def}}{=} \tau^{-\frac12}e_{jj}\tau^{-\frac12} \in \M_k$ and let $\Sigma_j \co \cal{L}_* \to \cal{M}_*$ be the slice map $\Sigma_j(\nu)(x) \ov{\mathrm{def}}{=} \nu(g_j \ot x)$, $x \in \cal{M}$. Since $g_j$ has rank one, $\|g_j\| = \|\tau^{-\frac12}e_j\|^2 = \la\tau^{-1}e_j,e_j\ra \leq \|\tau^{-1}\| = \lambda$, hence $\|\Sigma_j(\nu)\| \leq \lambda\|\nu\|$. Moreover $\Sigma_j(\alpha \ot \zeta) = \Tr(\alpha g_j)\zeta$ and $\Tr(\tau^{\frac12}e_{ll}\tau^{\frac12}g_j) = \Tr(e_{ll}e_{jj}) = \mathbf{1}_{\{j = l\}}$, so that $\Sigma_j(C) = 2kj\varphi+\rho_j$ and
\[
 \Sigma_j\big((\Id \ot R_W)(C)-C\big) = 2kj\big(R_W(\varphi)-\varphi\big)+R_W(\rho_j)-\rho_j .
\]
Using Step 1 we get
\[
 \|R_W(\rho_j)-\rho_j\| \leq \lambda(c\delta+2MN_k\epsi)+2kj\|R_W(\varphi)-\varphi\| \leq \lambda(c\delta+2MN_k\epsi)+2kj(\delta+2N_k\epsi) .
\]

\emph{Step 3: the coded states.} We have $0 \leq \sigma_j \leq kD$ and $(\Id \ot R_W)(\sigma_j) = \tau \ot R_W(\rho_j)$. By \eqref{vn:eq-compare} with $\mu' = k$ and \eqref{vn:eq-tau-norm}, and since $j \leq k$,
\begin{align*}
 \|R(\sigma_j)-\sigma_j\|
 &\leq \|R(\sigma_j)-\tau \ot R_W(\rho_j)\|+\|R_W(\rho_j)-\rho_j\|\\
 &\leq 2kN_k\epsi+\lambda(c\delta+2MN_k\epsi)+2k^2(\delta+2N_k\epsi) ,
\end{align*}
which is \eqref{vn:eq-reconstruction}.
\end{proof}

\subsection{Proof of Theorem~\ref{vn:thm-main}}
\label{vn:subsec-proof}

\begin{proof}[of Theorem~\ref{vn:thm-main}]
Suppose first that $\varphi$ is faithful and that $\delta \leq 1$.

\emph{The case $k \neq 4$.} The second part of Proposition~\ref{vn:prop-far} and Corollary~\ref{vn:cor-outer} give $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$ for all $1 \leq a,b \leq k$, with $F \ov{\mathrm{def}}{=} (k-1)F_0\delta^{b_k}$. By Proposition~\ref{vn:prop-blocks}, the hypothesis of Proposition~\ref{vn:prop-reconstruction} holds with $\epsi = \cal{D}(F)$. Since $b_k \leq \tfrac12$ and $\delta \leq 1$ we have $\sqrt\delta \leq \delta^{b_k}$ and $\delta \leq \delta^{b_k}$, hence $\cal{D}(F) \leq A_k\delta^{b_k}$ with $A_k$ from \eqref{eq:Ck}, and
\[
 E \leq \big(c\lambda+2k^2+2N_k(k+\lambda M+2k^2)A_k\big)\delta^{b_k} \leq C_k\delta^{b_k} .
\]

\emph{The case $k = 4$.} Here $H = 2$ and $b_4 = \tfrac12$. We use $\theta = 2$ for the outer coefficients. Since $\e^{\frac1{16}} \leq \tfrac{16}{15}$ and $\cosh(2) = \tfrac12(\e^2+\e^{-2}) < \tfrac12(7.3892+\tfrac17) < \tfrac{19}{5}$, we have
\[
 r_{4,2} = \frac{(1+\e^{\frac1{16}})\cosh(2)}{4} \leq \frac{31}{15} \cdot \frac{19}{5} \cdot \frac14 = \frac{589}{300} < 2 = H .
\]
In \eqref{vn:eq-Ltheta} with $k = 4$, $\theta = 2$ and $l = 1$ we have $\tfrac{\pi^2}{4}+\pi^2 = \tfrac{5\pi^2}{4}$ and $\tfrac{1}{\sqrt{4\pi}} \leq 1$, so that $L_2(1) \leq 32M\sqrt\lambda\exp(\tfrac{5\pi^2}{4}+\tfrac1{16}+4)$ and
\[
 G_{4,2} \ov{\eqref{vn:eq-Gr}}{=} \frac{\sqrt3\e L_2(1)}{8} \leq \frac{16\sqrt3M\sqrt\lambda\e}{4}\exp\Big(\frac{5\pi^2}{4}+\frac1{16}+4\Big) = G_4^{(2)} ,
\]
where $G_4^{(2)}$ is the constant of the proof of Proposition~\ref{prop:k4}, in which $r^{(2)} = r_{4,2}$. By the first part of Proposition~\ref{vn:prop-far}, for $|b-a| \geq 2$ we get $\|Z_l\|_\varphi \leq \tfrac{2\e G_4^{(2)}}{1-\frac{r^{(2)}}{2}}\sqrt\delta = F_0^{(2)}\sqrt\delta$ for $l \in I_0$. The coefficients $V_a^+$ and $V_b^-$ do not depend on $\theta$, and Corollary~\ref{vn:cor-outer} gives $\|V_a^+\|_\varphi,\|V_b^-\|_\varphi \leq F$ for all $1 \leq a,b \leq 4$, with $F \ov{\mathrm{def}}{=} 3F_0^{(2)}\sqrt\delta$. We now return to $\theta = 1$ and apply Propositions~\ref{vn:prop-blocks} and \ref{vn:prop-reconstruction} with $\epsi = \cal{D}(F)$. Using $\delta \leq \sqrt\delta$, we obtain
\[
 E \leq \bigg(c\lambda+2k^2+2N_k(k+M\lambda+2k^2)\Big(6F_0^{(2)}+\frac{L(0)+\frac k2(2+s(y+y^{-1}))3F_0^{(2)}}{\frac{k(3-s)}{2}}\Big)\bigg)\sqrt\delta ,
\]
with $k = 4$ on the right-hand side, and this is at most $C'_4\sqrt\delta$.

If $\varphi$ is faithful and $\delta > 1$, then $E \leq 2 \leq C_k \leq C_k\delta^{b_k}$, since $R(\sigma_j)$ and $\sigma_j$ are states. Thus $E \leq \Psi(\delta)$ holds for all data with faithful mean, where $\Psi(t) \ov{\mathrm{def}}{=} C_kt^{b_k}$ for $t \geq 0$ and $C_4 = C'_4$. The function $\Psi$ is continuous on $[0,\infty)$, and Proposition~\ref{vn:prop-corner} removes the assumption on $\varphi$.
\end{proof}

For $\delta = 0$ the theorem gives $E = 0$. This is a second proof of Theorem~\ref{thm:rigidity}, which does not use the ergodic theorem of Lemma~\ref{lem:ergodic}. We also record the consequence for compression, which extends Proposition~\ref{prop:transfer} to arbitrary experiments.

\begin{cor}
\label{vn:cor-transfer}
Let $k \geq 2$, let $\mathcal{E} = (\cal{M},(\rho_j)_{j=1}^k)$ be an experiment on an arbitrary von Neumann algebra, let $\mathcal{E}_{\mathrm{bin}} = (\M_k \otvn \cal{M},(D,B))$ be its binary coding and let $\cal{B}$ be a memory algebra. Then
\[
 e(\mathcal{E},\cal{B}) \leq C_ke(\mathcal{E}_{\mathrm{bin}},\cal{B})^{b_k}
 \quad\text{and}\quad
 e_m(\mathcal{E}) \leq C_ke_m(\mathcal{E}_{\mathrm{bin}})^{b_k} \quad (m \geq 1) .
\]
\end{cor}

\begin{proof}
Let $(\Gamma,\Psi)$ be a code for $\mathcal{E}_{\mathrm{bin}}$ through $\cal{B}$ with error $t$. The channel $R \ov{\mathrm{def}}{=} \Psi\Gamma$ on $(\M_k \otvn \cal{M})_*$ satisfies $\delta = t$. By Lemma~\ref{lem:binary-transfer} and Theorem~\ref{vn:thm-main} there is a code for $\mathcal{E}$ through $\cal{B}$ with error at most $\max_{1 \leq j \leq k}\|R(\sigma_j)-\sigma_j\| \leq C_kt^{b_k}$. Since $t \mapsto C_kt^{b_k}$ is continuous and nondecreasing on $[0,\infty)$, taking the infimum over the codes gives the first inequality, and taking then the infimum over the memory algebras with blocks of size at most $m$ gives the second one.
\end{proof}

\subsection{A commuting label and the padded coding}
\label{vn:subsec-padded}

The equations of this section also give the exponent $\tfrac12$ of Subsections~\ref{subsec:commuting} and \ref{subsec:padding} over an arbitrary von Neumann algebra. The hypothesis that a label commutes with the mean is replaced by the invariance of this label under the modular group of the mean. We use the constants $B_0$ of \eqref{eq:B0} and $C_k^{\mathrm{com}}$ of Proposition~\ref{prop:commuting}.

\begin{prop}
\label{vn:prop-commuting}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be as in Theorem~\ref{vn:thm-main}, with the numbers $\delta$ and $E$. Let $e$ be the support of the mean $\varphi$ and let $(\sigma_t^\varphi)_{t \in \R}$ be the modular group of the faithful normal state $\varphi|_{e\cal{M}e}$ on $e\cal{M}e$. Suppose that there is an index $1 \leq j_0 \leq k$ such that
\begin{equation}
\label{vn:eq-invariant-label}
 \rho_{j_0}(\sigma_t^\varphi(x)) = \rho_{j_0}(x) \quad (x \in e\cal{M}e,\ t \in \R) .
\end{equation}
Then $E \leq C_k^{\mathrm{com}}\sqrt\delta$.
\end{prop}

The hypothesis is satisfied if $\rho_{j_0} = \varphi$. If $\cal{M} = \M_n$, then $\sigma_t^\varphi(x) = \varphi^{\i t}x\varphi^{-\i t}$ on $e\M_ne$, and \eqref{vn:eq-invariant-label} means that $\varphi^{-\i t}\rho_{j_0}\varphi^{\i t} = \rho_{j_0}$ for any $t \in \R$, that is, that $\rho_{j_0}$ commutes with $\varphi$. Thus Proposition~\ref{vn:prop-commuting} contains the second assertion of Proposition~\ref{prop:commuting}.

\begin{proof}
If $\delta > 1$, then $E \leq 2 \leq C_k^{\mathrm{com}}\sqrt\delta$. We suppose that $\delta \leq 1$.

\emph{Step 1: reduction to a faithful mean.} We use the notation of the proof of Proposition~\ref{vn:prop-corner}. Since $\varphi \leq 2\psi$ we have $e \leq p$, and the data $(p\cal{M}p,(\rho_{j,p})_{j=1}^k,R_{\mathbf{q}})$ have the same numbers $\delta$ and $E$ as the initial data. Moreover $\rho_j \leq k\varphi$, so that $\varphi_p$ and the states $\rho_{j,p}$ are carried by $e$. If $e = p$, then $\varphi_p$ is faithful and we keep these data. Suppose that $e \neq p$. Since $\psi_p$ is faithful, $\psi(p-e) > 0$, and
\[
 \psi'(x) \ov{\mathrm{def}}{=} \frac{\psi((p-e)x(p-e))}{\psi(p-e)} \quad (x \in p\cal{M}p)
\]
defines a normal state $\psi'$ on $p\cal{M}p$, which is carried by $p-e$ and faithful on $(p-e)\cal{M}(p-e)$. For $0 < \epsilon < 1$ and $1 \leq j \leq k$ we put $\rho_j^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\rho_{j,p}+\epsilon\psi'$. The mean of these states is $\varphi^\epsilon = (1-\epsilon)\varphi_p+\epsilon\psi'$. It is faithful. Indeed, if $x \geq 0$ and $\varphi^\epsilon(x) = 0$, then $\varphi(exe) = 0$ and $\psi((p-e)x(p-e)) = 0$, hence $exe = 0$ and $(p-e)x(p-e) = 0$, so that $x^{\frac12}e = 0$, $x^{\frac12}(p-e) = 0$ and $x = 0$.

We show that $\rho_{j_0}^\epsilon$ is invariant under the modular group of $\varphi^\epsilon$. Let $x \in p\cal{M}p$. Since $\varphi_p$ is carried by $e$ and $\psi'$ by $p-e$, we have $\varphi_p(ex) = \varphi_p(exe) = \varphi_p(xe)$ and $\psi'(ex) = 0 = \psi'(xe)$, hence $\varphi^\epsilon(ex) = \varphi^\epsilon(xe)$. By \cite[Theorem VIII.2.6 p.~101]{Tak2}, $\sigma_t^{\varphi^\epsilon}(e) = e$ for any $t \in \R$, and the same holds for $p-e$. Thus $\sigma^{\varphi^\epsilon}$ restricts to groups of automorphisms of $e\cal{M}e$ and of $(p-e)\cal{M}(p-e)$. These restrictions satisfy the modular condition for the restrictions of $\varphi^\epsilon$, which are the faithful functionals $(1-\epsilon)\varphi|_{e\cal{M}e}$ and $\epsilon\psi'|_{(p-e)\cal{M}(p-e)}$. By uniqueness of the modular group \cite[Theorem VIII.1.2 p.~92]{Tak2}, which does not change if the functional is multiplied by a positive number, the first restriction is $\sigma^\varphi$ and the second one is the modular group of $\psi'|_{(p-e)\cal{M}(p-e)}$. It follows that
\begin{align*}
 \rho_{j_0}^\epsilon(\sigma_t^{\varphi^\epsilon}(x))
 &= (1-\epsilon)\rho_{j_0}\big(\sigma_t^{\varphi^\epsilon}(exe)\big)+\epsilon\psi'\big(\sigma_t^{\varphi^\epsilon}((p-e)x(p-e))\big)\\
 &\ov{\eqref{vn:eq-invariant-label}}{=} (1-\epsilon)\rho_{j_0}(exe)+\epsilon\psi'((p-e)x(p-e))
 = \rho_{j_0}^\epsilon(x) \quad (x \in p\cal{M}p,\ t \in \R) .
\end{align*}
Finally $\|\rho_j^\epsilon-\rho_{j,p}\| \leq 2\epsilon$ for $1 \leq j \leq k$, and the estimates of Step 3 of the proof of Proposition~\ref{vn:prop-corner}, which use only these inequalities, give $|\delta^\epsilon-\delta| \leq 4\epsilon$ and $|E^\epsilon-E| \leq 4\epsilon$ for the data $(p\cal{M}p,(\rho_j^\epsilon)_{j=1}^k,R_{\mathbf{q}})$. If the estimate is proved for these data, we obtain $E-4\epsilon \leq C_k^{\mathrm{com}}\sqrt{\delta+4\epsilon}$, and we let $\epsilon \to 0^+$.

From now on we suppose that $\varphi$ is faithful, that is $e = 1$, and that $\delta \leq 1$. We use the density $h = h^1$ and we write $J_{j,l}$ and $\widetilde J_{j,l}$ for $J^1_{j,l}$ and $\widetilde J^1_{j,l}$.

\emph{Step 2: the relative density.} Let $t \in \R$ and $x \in \cal{M}$. Since $\Delta_\varphi^{\i t}$ fixes $\Omega$ and commutes with $J_\varphi$,
\[
 \rho_{j_0}(x) \ov{\eqref{vn:eq-invariant-label}}{=} \rho_{j_0}(\sigma_{-t}^\varphi(x))
 = \la\Delta_\varphi^{-\i t}x\Delta_\varphi^{\i t}J_\varphi X_{j_0}J_\varphi\Omega,\Omega\ra
 = \la xJ_\varphi\sigma_t^\varphi(X_{j_0})J_\varphi\Omega,\Omega\ra .
\]
Since $0 \leq \sigma_t^\varphi(X_{j_0}) \leq k$, the uniqueness in Lemma~\ref{lem:binary-standard}, part 1, gives $\sigma_t^\varphi(X_{j_0}) = X_{j_0}$. Put $X_\circ \ov{\mathrm{def}}{=} X_{j_0}-\tfrac k2$, a selfadjoint element of $\cal{M}$ with $\|X_\circ\| \leq \tfrac k2$. Then $J_{j_0}(u) = X_\circ$ for any $u \in \R$, and \eqref{vn:eq-orth} gives $J_{j_0,l} = \mathbf{1}_{\{l = 0\}}X_\circ$ for any $l \in \Z$. Moreover $\Delta_\varphi^{\i t}X_\circ\Omega = \sigma_t^\varphi(X_\circ)\Omega = X_\circ\Omega$ for any $t \in \R$, so that $\Delta_\varphi^{\frac12}X_\circ\Omega = X_\circ\Omega$ and $\gamma(X_\circ)\Omega = X_\circ\Omega$ by \eqref{vn:eq-gamma}. For any $W \in \cal{I}$ we deduce
\begin{equation}
\label{vn:eq-invariant-right}
 WX_\circ\Omega = W\gamma(X_\circ)\Omega = \pi'(\gamma(X_\circ))W\Omega .
\end{equation}

\emph{Step 3: the pairs $(a,j_0)$ with $a \neq j_0$.} Let $Z$ be the triple of coefficients of $V(u)_{aj_0}$, put $\xi_l \ov{\mathrm{def}}{=} Z_l\Omega \in \cal{K}_0$ for $l \in I_0$, and let $\cal{A}$ be the operator on $\cal{K}_0^3$ of the proof of Lemma~\ref{vn:lem-powers} with $\theta = 1$. Applying \eqref{vn:eq-fourier} to $\Omega$ and using \eqref{vn:eq-invariant-right} we obtain
\[
 \Delta^1_{aj_0,l}\Omega = d_{aj_0}\xi_l+\pi'(\gamma(X_\circ))\xi_l-(\cal{A}\xi)_l \quad (l \in I_0) .
\]
We have $|d_{aj_0}| \geq 2k$, $\|\pi'(\gamma(X_\circ))\| \leq \tfrac k2$, $\|\cal{A}\| \leq \tfrac k2$ and $L_1(l) \leq L(l) \leq L(1)$ for $l \in I_0$. The triangle inequality in $\cal{K}_0^3$ and Proposition~\ref{vn:prop-fourier} give
\[
 k\Big(\sum_{l \in I_0}\|\xi_l\|^2\Big)^{\frac12}
 = \Big(2k-\frac k2-\frac k2\Big)\Big(\sum_{l \in I_0}\|\xi_l\|^2\Big)^{\frac12}
 \leq \Big(\sum_{l \in I_0}\|\Delta^1_{aj_0,l}\|_\varphi^2\Big)^{\frac12} \leq \sqrt3L(1)\sqrt\delta .
\]
Hence $\|Z_l\|_\varphi = \|\xi_l\| \leq \tfrac{\sqrt3L(1)}{k}\sqrt\delta \leq B_0\sqrt\delta$ for $l \in I_0$, since $\tfrac{k(3-s)}{2} \leq k \leq ky^2$.

\emph{Step 4: the pairs $(j_0,b)$ with $b \neq j_0$.} Let $Z$ be the triple of coefficients of $V(u)_{j_0b}$ and put $\xi_l \ov{\mathrm{def}}{=} y^lZ_l\Omega$ for $l \in I_0$. For $l,m \in I_0$ we have
\[
 y^lZ_mJ_{b,l-m}\Omega \ov{\eqref{vn:eq-shift}}{=} y^ly^{m-l}\pi'\big(\gamma(\widetilde J_{b,l-m})\big)Z_m\Omega = \pi'\big(\gamma(\widetilde J_{b,l-m})\big)\xi_m .
\]
With the operator $\cal{A}'$ of the proof of Lemma~\ref{vn:lem-powers} for $\theta = 1$, \eqref{vn:eq-fourier} applied to $\Omega$ and multiplied by $y^l$ gives
\[
 y^l\Delta^1_{j_0b,l}\Omega = d_{j_0b}\xi_l-\pi_0(X_\circ)\xi_l+(\cal{A}'\xi)_l \quad (l \in I_0) .
\]
Since $\|\pi_0(X_\circ)\| \leq \tfrac k2$, $\|\cal{A}'\| \leq \tfrac{sk}{2}$, $y \geq 1$ and $L_1(l) \leq L(1)$ for $l \in I_0$,
\[
 \frac{k(3-s)}{2}\Big(\sum_{l \in I_0}\|\xi_l\|^2\Big)^{\frac12}
 = \Big(2k-\frac k2-\frac{sk}{2}\Big)\Big(\sum_{l \in I_0}\|\xi_l\|^2\Big)^{\frac12}
 \leq \Big(\sum_{l \in I_0}y^{2l}L(1)^2\delta\Big)^{\frac12} \leq \sqrt3yL(1)\sqrt\delta .
\]
Therefore $\|Z_l\|_\varphi = y^{-l}\|\xi_l\| \leq y\|\xi_l\| \leq y \cdot \tfrac{\sqrt3yL(1)}{\frac{k(3-s)}{2}}\sqrt\delta \ov{\eqref{eq:B0}}{=} B_0\sqrt\delta$ for $l \in I_0$.

\emph{Step 5: conclusion.} The pairs of Step 3 give $V_a^+$ for $a \neq j_0$ and $V_{j_0}^-$, and the pairs of Step 4 give $V_{j_0}^+$ and $V_b^-$ for $b \neq j_0$. Thus $\|V_a^+\|_\varphi \leq B_0\sqrt\delta$ and $\|V_b^-\|_\varphi \leq B_0\sqrt\delta$ for $1 \leq a,b \leq k$. Propositions~\ref{vn:prop-blocks} and \ref{vn:prop-reconstruction} give $E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\cal{D}(B_0\sqrt\delta)$. Since $\cal{D}(F)$ is a sum of a multiple of $F$ and of a multiple of $\sqrt\delta$, we have $\cal{D}(B_0\sqrt\delta) = \cal{D}(B_0)|_{\delta=1}\sqrt\delta$. As $\delta \leq \sqrt\delta$, we conclude that $E \leq C_k^{\mathrm{com}}\sqrt\delta$.
\end{proof}

Let $\rho_1,\ldots,\rho_k$ be normal states on a von Neumann algebra $\cal{M}$ with mean $\varphi$, and let $D^{\mathrm{pad}}$ and $B^{\mathrm{pad}}$ be the two states on $\M_{k+1} \otvn \cal{M}$ given by the coding of Remark~\ref{rem:binary-general} for the $k+1$ states $\rho_1,\ldots,\rho_k,\varphi$. We denote by $\tau_{k+1}$ the density $\tau$ of Definition~\ref{def:binary-coding} for $k+1$ labels, so that $D^{\mathrm{pad}} = \tau_{k+1} \ot \varphi$. For $\cal{M} = \M_n$ this is Definition~\ref{def:padded}.

\begin{cor}
\label{vn:cor-padded}
Let $k \geq 2$, let $\mathcal{E} = (\cal{M},(\rho_j)_{j=1}^k)$ be an experiment on an arbitrary von Neumann algebra and put $\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}} \ov{\mathrm{def}}{=} (\M_{k+1} \otvn \cal{M},(D^{\mathrm{pad}},B^{\mathrm{pad}}))$. For any channel $R$ on $(\M_{k+1} \otvn \cal{M})_*$,
\[
 \max_{1 \leq j \leq k}\|R(\tau_{k+1} \ot \rho_j)-\tau_{k+1} \ot \rho_j\|
 \leq C_{k+1}^{\mathrm{com}}\Big(\max_{x \in \{D^{\mathrm{pad}},B^{\mathrm{pad}}\}}\|R(x)-x\|\Big)^{\frac12} .
\]
Consequently $e_m(\mathcal{E}) \leq C_{k+1}^{\mathrm{com}}e_m(\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}})^{\frac12}$ for any $m \geq 1$.
\end{cor}

\begin{proof}
The mean of the $k+1$ states $\rho_1,\ldots,\rho_k,\varphi$ is $\varphi$. We apply Proposition~\ref{vn:prop-commuting} with $k+1$ labels and $j_0 = k+1$. For the second assertion, let $(\Gamma,\Psi)$ be a code for $\mathcal{E}^{\mathrm{pad}}_{\mathrm{bin}}$ through a memory algebra $\cal{B}$ with error $t$. The channels $\psi \mapsto \Gamma(\tau_{k+1} \ot \psi)$ and $\chi \mapsto \Tr_1(\Psi(\chi))$ form a code for $\mathcal{E}$ through $\cal{B}$. Since $\Tr_1$ is contractive and $\Tr_1(\tau_{k+1} \ot \rho_j) = \rho_j$, its error is at most $\max_{1 \leq j \leq k}\|\Psi\Gamma(\tau_{k+1} \ot \rho_j)-\tau_{k+1} \ot \rho_j\| \leq C_{k+1}^{\mathrm{com}}t^{\frac12}$. We take the infimum over the codes and over the memory algebras with blocks of size at most $m$, and we use the continuity and the monotonicity of $t \mapsto t^{\frac12}$.
\end{proof}

As in Remark~\ref{rem:padding-compression}, this result concerns other test states and an auxiliary space of dimension $k+1$. It gives no information on the function $\eta_k$ of the imposed coding.

\subsection{A missing harmonic and a spectral gap at an endpoint}
\label{vn:subsec-end}

We now extend Theorem~\ref{thm:end} and Corollary~\ref{cor:gap} to normal states on an arbitrary von Neumann algebra. The modular frequencies of a relative density are replaced by its spectrum with respect to the modular group of the mean. Both results follow from one estimate (Lemma~\ref{vn:lem-end}), in which the products of the coefficients of the dilation with the harmonics of order $\pm1$ of an endpoint label are small instead of zero.

Let $\cal{N}$ be a von Neumann algebra with a faithful normal state $\varphi$, acting on $\cal{H}_\varphi = \L^2(\cal{N},\varphi)$ with the cyclic and separating vector $\Omega$, and let $\mathsf{e}$ be the spectral measure of the selfadjoint operator $\log\Delta_\varphi$. For $x \in \cal{N}$ we denote by $\Sp_\varphi(x)$ the support of the finite Borel measure $\cal{S} \mapsto \|\mathsf{e}(\cal{S})x\Omega\|^2$ on $\R$, that is the complement of the largest open set of measure zero. Since the topology of $\R$ has a countable basis, this open set exists, and we have $\mathsf{e}(\R \setminus \Sp_\varphi(x))x\Omega = 0$.

\begin{lemma}
\label{vn:lem-spectrum}
Let $\varphi$ be a faithful normal state on $\cal{N}$ and let $x \in \cal{N}$. Let $w \co \R \to \Cbb$ be continuous and integrable, put $\widehat w(\zeta) \ov{\mathrm{def}}{=} \int_{\R}w(u)\e^{\i\zeta u}\d u$ for $\zeta \in \R$ and let $x_w \ov{\mathrm{def}}{=} \int_{\R}w(u)\sigma_u^\varphi(x)\d u \in \cal{N}$, an integral in the sense of Lemma~\ref{vn:lem-integral} on $\cal{H}_\varphi$.
\begin{enumerate}
\item We have $x_w\Omega = \widehat w(\log\Delta_\varphi)x\Omega$. If $m \geq 0$ satisfies $|\widehat w(\zeta)| \leq m$ for any $\zeta \in \Sp_\varphi(x)$, then $\|x_w\Omega\| \leq m\|x\Omega\|$.
\item We have $x_w = 0$ if and only if $\widehat w(\zeta) = 0$ for any $\zeta \in \Sp_\varphi(x)$.
\item For any $\alpha \in \Cbb$ we have $\Sp_\varphi(x+\alpha) \subset \Sp_\varphi(x) \cup \{0\}$.
\item Suppose that $\cal{N} = \M_n$ and let $\varphi = \sum_id_i\pi_i$ be the spectral decomposition of the density of $\varphi$, with distinct eigenvalues $d_i > 0$. Then $\Sp_\varphi(x)$ is the set of the numbers $\log d_i-\log d_{i'}$ with $\pi_ix\pi_{i'} \neq 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The function $u \mapsto \sigma_u^\varphi(x) = \Delta_\varphi^{\i u}x\Delta_\varphi^{-\i u}$ is bounded and strongly continuous, and $\sigma_u^\varphi(x)\Omega = \Delta_\varphi^{\i u}x\Omega$ since $\Delta_\varphi^{-\i u}\Omega = \Omega$. For $\eta \in \cal{H}_\varphi$ the complex measure $\nu_\eta(\cdot) \ov{\mathrm{def}}{=} \la\mathsf{e}(\cdot)x\Omega,\eta\ra$ has finite total variation. Since $w$ is integrable, Fubini's theorem gives
\[
 \la x_w\Omega,\eta\ra = \int_{\R}w(u)\Big(\int_{\R}\e^{\i u\zeta}\d\nu_\eta(\zeta)\Big)\d u = \int_{\R}\widehat w(\zeta)\d\nu_\eta(\zeta) = \la\widehat w(\log\Delta_\varphi)x\Omega,\eta\ra ,
\]
where $\widehat w$ is bounded and continuous. This is the first assertion. Moreover
\begin{equation}
\label{vn:eq-spectral-norm}
 \|x_w\Omega\|^2 = \int_{\R}|\widehat w(\zeta)|^2\d\nu(\zeta) ,\qquad \nu(\cdot) \ov{\mathrm{def}}{=} \|\mathsf{e}(\cdot)x\Omega\|^2 .
\end{equation}
Since $\nu(\R \setminus \Sp_\varphi(x)) = 0$ and $\nu(\R) = \|x\Omega\|^2$, the estimate follows.

2. Since $\Omega$ is separating, $x_w = 0$ if and only if $x_w\Omega = 0$, that is, by \eqref{vn:eq-spectral-norm}, if and only if the open set $\{\zeta \in \R : \widehat w(\zeta) \neq 0\}$ has measure zero for $\nu$. By definition of the support, this means that this open set does not meet $\Sp_\varphi(x)$.

3. Let $\cal{S} \ov{\mathrm{def}}{=} \R \setminus (\Sp_\varphi(x) \cup \{0\})$, an open set. Since $\Delta_\varphi^{\i u}\Omega = \Omega$ for any $u \in \R$, we have $\mathsf{e}(\{0\})\Omega = \Omega$, hence $\mathsf{e}(\cal{S})\Omega = 0$ and $\mathsf{e}(\cal{S})(x+\alpha)\Omega = \mathsf{e}(\cal{S})x\Omega = 0$.

4. As in the proof of Lemma~\ref{lem:binary-standard}, we realize $\L^2(\M_n,\varphi)$ as $\M_n$ with the Hilbert--Schmidt inner product, with $\Omega = \varphi^{\frac12}$ and $\Delta_\varphi^{\i u}(a) = \varphi^{\i u}a\varphi^{-\i u}$. Then $x\Omega$ is the sum of the mutually orthogonal vectors $\pi_ix\pi_{i'}\varphi^{\frac12} = d_{i'}^{\frac12}\pi_ix\pi_{i'}$, and such a vector belongs to the range of $\mathsf{e}(\{\log d_i-\log d_{i'}\})$. Hence the measure $\nu$ is a finite sum of point masses, and its mass at $\omega \in \R$ is the sum of the numbers $d_{i'}\|\pi_ix\pi_{i'}\|_2^2$ over the pairs $(i,i')$ with $\log d_i-\log d_{i'} = \omega$.
\end{proof}

By the second part of the lemma, a number $\omega \in \R$ belongs to $\Sp_\varphi(x)$ if and only if $\widehat w(\omega) = 0$ for any continuous integrable function $w$ with $x_w = 0$. Indeed, if $\omega \notin \Sp_\varphi(x)$ there is a Schwartz function $w$ such that $\widehat w$ vanishes on $\Sp_\varphi(x)$ and $\widehat w(\omega) \neq 0$. Thus $\Sp_\varphi(x)$ depends only on $x$ and on the modular group of $\varphi$. It is the Arveson spectrum of $x$ for this group.

Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be as in Theorem~\ref{vn:thm-main} and let $e$ be the support of the mean $\varphi$. Since $\rho_j \leq k\varphi$, the states $\rho_j$ are carried by $e$ by Lemma~\ref{vn:lem-carried}, so that their restrictions to $e\cal{M}e$ are normal states, whose mean $\varphi|_{e\cal{M}e}$ is faithful. As in Proposition~\ref{vn:prop-commuting} we denote by $(\sigma_t^\varphi)_{t \in \R}$ the modular group of $\varphi|_{e\cal{M}e}$. Let $X_1,\ldots,X_k \in e\cal{M}e$ be the elements given by the first part of Lemma~\ref{lem:binary-standard} for the states $\rho_1|_{e\cal{M}e},\ldots,\rho_k|_{e\cal{M}e}$. We write $\Sp_\varphi(X_j)$ for the spectrum of $X_j$ with respect to $\varphi|_{e\cal{M}e}$. If $\varphi$ is faithful, then $e = 1$ and the $X_j$ are the elements used in the preceding subsections. For $1 \leq j \leq k$ we have
\begin{equation}
\label{vn:eq-zero-frequency}
 \varphi(X_j) = 1 \quad\text{and}\quad 0 \in \Sp_\varphi(X_j) .
\end{equation}
Indeed, with the vector $\Omega$ and the conjugation $J_\varphi$ of $\L^2(e\cal{M}e,\varphi|_{e\cal{M}e})$ we have $1 = \rho_j(e) = \la J_\varphi X_jJ_\varphi\Omega,\Omega\ra = \la J_\varphi X_j\Omega,J_\varphi\Omega\ra = \la\Omega,X_j\Omega\ra = \varphi(X_j)$, since $X_j$ is selfadjoint. As $\mathsf{e}(\{0\})\Omega = \Omega$, this gives $\la\mathsf{e}(\{0\})X_j\Omega,\Omega\ra = 1$, hence $\mathsf{e}(\{0\})X_j\Omega \neq 0$.

\begin{thm}
\label{vn:thm-end}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be as in Theorem~\ref{vn:thm-main}, with the numbers $\delta$ and $E$. Suppose that for at least one endpoint $b \in \{1,k\}$ we have
\begin{equation}
\label{vn:eq-missing-harmonic}
 \int_{\R}h(u)\e^{-\i ku}\sigma_u^\varphi(X_b)\d u = 0 .
\end{equation}
Then $E \leq C_k^{\mathrm{end}}\sqrt\delta$, where $C_k^{\mathrm{end}}$ is the constant of Theorem~\ref{thm:end}. The condition \eqref{vn:eq-missing-harmonic} holds if and only if $\Sp_\varphi(X_b) \subset k\Z \setminus \{-k,k\}$.
\end{thm}

\begin{cor}
\label{vn:cor-gap}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be as in Theorem~\ref{vn:thm-main}, with the numbers $\delta$ and $E$, let $b \in \{1,k\}$ and let $\gamma_0 > 0$. Suppose that
\begin{equation}
\label{vn:eq-gap}
 \big||\omega|-k\big| \geq \gamma_0 \quad\text{for any}\quad \omega \in \Sp_\varphi(X_b) .
\end{equation}
Then $\gamma_0 \leq k$ and $E \leq C_k^{\mathrm{gap}}\delta^{\alpha_{\gamma_0}}$ with $\alpha_{\gamma_0} \ov{\mathrm{def}}{=} \tfrac{\gamma_0^2}{2(\pi^2+\gamma_0^2)}$, where the constant $C_k^{\mathrm{gap}}$ depends only on $k$. One may take $C_k^{\mathrm{gap}} = C_k$ for $k \leq 4$, with $C_4 = C'_4$, and the number defined in \eqref{vn:eq-gap-constant} for $k \geq 5$. The proof of Corollary~\ref{cor:gap} leads to the same constants.
\end{cor}

Let $\cal{M} = \M_n$. Then $e\cal{M}e$ is a matrix algebra and $X_j$ is the matrix $\varphi^{-\frac12}\rho_j\varphi^{-\frac12}$ computed on the support of $\varphi$. By \eqref{vn:eq-orth} the left-hand side of \eqref{vn:eq-missing-harmonic} is the matrix $J_{b,1}$, and by the fourth part of Lemma~\ref{vn:lem-spectrum} the set $\Sp_\varphi(X_b)$ is the set of the modular frequencies of $X_b$. Thus the hypotheses of the two statements are those of Theorem~\ref{thm:end} and of Corollary~\ref{cor:gap}.

We first reduce both statements to a faithful mean. The regularisation of Proposition~\ref{vn:prop-corner} uses the state $\psi_p$, whose modular group is not related to that of $\varphi$. We use the regularisation of the proof of Proposition~\ref{vn:prop-commuting} instead.

\begin{lemma}
\label{vn:lem-spectral-corner}
Let $1 \leq b \leq k$, let $\cal{S} \subset \R$ be a closed set and let $\Psi \co [0,\infty) \to [0,\infty)$ be a continuous function. Suppose that $E \leq \Psi(\delta)$ holds for all data with a faithful mean and with $\Sp_\varphi(X_b) \subset \cal{S}$. Then it holds for all data with $\Sp_\varphi(X_b) \subset \cal{S}$.
\end{lemma}

\begin{proof}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be data with $\Sp_\varphi(X_b) \subset \cal{S}$. We use the notation of Step 1 of the proof of Proposition~\ref{vn:prop-commuting}. The following assertions are proved there, and their proofs do not use the hypothesis \eqref{vn:eq-invariant-label}. We have $e \leq p$, the data $(p\cal{M}p,(\rho_{j,p})_{j=1}^k,R_{\mathbf{q}})$ have the same numbers $\delta$ and $E$ as the initial data, and $\varphi_p$ and the $\rho_{j,p}$ are carried by $e$. If $e = p$, then $\varphi_p$ is faithful, the elements $X_j$ are the same for the two data, and the assumption gives $E \leq \Psi(\delta)$. Suppose that $e \neq p$, and for $0 < \epsilon < 1$ let $\rho_j^\epsilon = (1-\epsilon)\rho_{j,p}+\epsilon\psi'$, where the normal state $\psi'$ is carried by $p-e$. The mean $\varphi^\epsilon = (1-\epsilon)\varphi_p+\epsilon\psi'$ is faithful on $p\cal{M}p$. For $x \in p\cal{M}p$ and $t \in \R$ we have
\begin{equation}
\label{vn:eq-centralizer}
 \varphi^\epsilon(ex) = \varphi^\epsilon(xe) ,\qquad \sigma_t^{\varphi^\epsilon}(e) = e ,\qquad \sigma_t^{\varphi^\epsilon}(y) = \sigma_t^\varphi(y) \quad (y \in e\cal{M}e) .
\end{equation}
Finally the numbers $\delta^\epsilon$ and $E^\epsilon$ of the data $(p\cal{M}p,(\rho_j^\epsilon)_{j=1}^k,R_{\mathbf{q}})$ satisfy $|\delta^\epsilon-\delta| \leq 4\epsilon$ and $|E^\epsilon-E| \leq 4\epsilon$. It remains to compute the relative densities of the states $\rho_j^\epsilon$ and the spectrum of the density with the label $b$.

Let $\Omega$, $J_\varphi$, $\Delta_\varphi$ and $\mathsf{e}$ be the vector, the modular objects and the spectral measure of $\log\Delta_\varphi$ on $\cal{H}_\varphi = \L^2(e\cal{M}e,\varphi|_{e\cal{M}e})$, and let $\Omega_\epsilon$, $J_\epsilon$, $\Delta_\epsilon$ and $\mathsf{e}_\epsilon$ be the analogous objects for $\varphi^\epsilon$ on $\L^2(p\cal{M}p,\varphi^\epsilon)$.

\emph{Step 1: an isometry.} For $y \in e\cal{M}e$ we have $\varphi^\epsilon(y^*y) = (1-\epsilon)\varphi(y^*y)$, since $\psi'$ is carried by $p-e$. Hence there is an isometry $\iota_\epsilon \co \cal{H}_\varphi \to \L^2(p\cal{M}p,\varphi^\epsilon)$ with $\iota_\epsilon(y\Omega) = (1-\epsilon)^{-\frac12}y\Omega_\epsilon$ for $y \in e\cal{M}e$. By \eqref{vn:eq-centralizer}, for $t \in \R$ and $y \in e\cal{M}e$,
\[
 \iota_\epsilon\Delta_\varphi^{\i t}y\Omega = \iota_\epsilon\sigma_t^\varphi(y)\Omega = (1-\epsilon)^{-\frac12}\sigma_t^{\varphi^\epsilon}(y)\Omega_\epsilon = \Delta_\epsilon^{\i t}\iota_\epsilon y\Omega .
\]
Hence $\iota_\epsilon\Delta_\varphi^{\i t} = \Delta_\epsilon^{\i t}\iota_\epsilon$ for any $t \in \R$, so that $\iota_\epsilon\mathsf{e}(\cdot) = \mathsf{e}_\epsilon(\cdot)\iota_\epsilon$. In particular, if $\xi \in \dom\Delta_\varphi^{\frac12}$, then $\iota_\epsilon\xi \in \dom\Delta_\epsilon^{\frac12}$ and $\Delta_\epsilon^{\frac12}\iota_\epsilon\xi = \iota_\epsilon\Delta_\varphi^{\frac12}\xi$. Moreover, for $\xi \in \cal{H}_\varphi$ and $x \in p\cal{M}p$,
\begin{equation}
\label{vn:eq-iota}
 \la\iota_\epsilon\xi,x\Omega_\epsilon\ra = \la\iota_\epsilon\xi,exe\Omega_\epsilon\ra = (1-\epsilon)^{\frac12}\la\xi,exe\Omega\ra .
\end{equation}
Indeed, by density it suffices to consider $\xi = y\Omega$ with $y \in e\cal{M}e$. Since $y = eye$, the first relation of \eqref{vn:eq-centralizer} gives $\varphi^\epsilon(x^*y) = \varphi^\epsilon((x^*y)e) = \varphi^\epsilon(ex^*y) = \varphi^\epsilon((exe)^*y)$, which is the first equality, and the second one follows from the definition of $\iota_\epsilon$.

\emph{Step 2: the relative densities.} Put $X_j^\epsilon \ov{\mathrm{def}}{=} X_j+(p-e) \in p\cal{M}p$ for $1 \leq j \leq k$. Since $0 \leq X_j \leq ke$ and $k \geq 1$, we have $0 \leq X_j^\epsilon \leq kp$. We claim that $X_j^\epsilon$ is the element given by Lemma~\ref{lem:binary-standard} for the state $\rho_j^\epsilon$, that is
\[
 \rho_j^\epsilon(x) = \la xJ_\epsilon X_j^\epsilon J_\epsilon\Omega_\epsilon,\Omega_\epsilon\ra \quad (x \in p\cal{M}p) .
\]
If $X$ is a selfadjoint element of $p\cal{M}p$, then $J_\epsilon XJ_\epsilon\Omega_\epsilon = J_\epsilon X\Omega_\epsilon = \Delta_\epsilon^{\frac12}X\Omega_\epsilon$, since $X\Omega_\epsilon = X^*\Omega_\epsilon = J_\epsilon\Delta_\epsilon^{\frac12}X\Omega_\epsilon$ and $J_\epsilon^2 = 1$. In the same way $J_\varphi X_jJ_\varphi\Omega = \Delta_\varphi^{\frac12}X_j\Omega$. Since $X_j\Omega_\epsilon = (1-\epsilon)^{\frac12}\iota_\epsilon X_j\Omega$, we obtain $J_\epsilon X_jJ_\epsilon\Omega_\epsilon = (1-\epsilon)^{\frac12}\iota_\epsilon\Delta_\varphi^{\frac12}X_j\Omega = (1-\epsilon)^{\frac12}\iota_\epsilon J_\varphi X_jJ_\varphi\Omega$ by Step 1, and for $x \in p\cal{M}p$
\begin{align*}
 \la xJ_\epsilon X_jJ_\epsilon\Omega_\epsilon,\Omega_\epsilon\ra
 &= (1-\epsilon)^{\frac12}\la\iota_\epsilon J_\varphi X_jJ_\varphi\Omega,x^*\Omega_\epsilon\ra
 \ov{\eqref{vn:eq-iota}}{=} (1-\epsilon)\la J_\varphi X_jJ_\varphi\Omega,ex^*e\Omega\ra\\
 &= (1-\epsilon)\la exeJ_\varphi X_jJ_\varphi\Omega,\Omega\ra = (1-\epsilon)\rho_j(exe) = (1-\epsilon)\rho_{j,p}(x) .
\end{align*}
By \eqref{vn:eq-centralizer} the projection $p-e$ is fixed by the modular group of $\varphi^\epsilon$. Hence $\Delta_\epsilon^{\i t}(p-e)\Omega_\epsilon = (p-e)\Omega_\epsilon$ for any $t \in \R$, so that $J_\epsilon(p-e)J_\epsilon\Omega_\epsilon = \Delta_\epsilon^{\frac12}(p-e)\Omega_\epsilon = (p-e)\Omega_\epsilon$ and
\[
 \la xJ_\epsilon(p-e)J_\epsilon\Omega_\epsilon,\Omega_\epsilon\ra = \varphi^\epsilon(x(p-e)) = \varphi^\epsilon((p-e)x(p-e)) = \epsilon\psi'(x) ,
\]
where the second equality follows from the first relation of \eqref{vn:eq-centralizer}, and the last one holds since $\varphi_p$ is carried by $e$ and $\psi'$ by $p-e$. The sum of the two relations is the claim, and the uniqueness in Lemma~\ref{lem:binary-standard} applies.

\emph{Step 3: the spectrum.} By the first two steps, $X_b^\epsilon\Omega_\epsilon = (1-\epsilon)^{\frac12}\iota_\epsilon X_b\Omega+(p-e)\Omega_\epsilon$, and the last vector belongs to the range of $\mathsf{e}_\epsilon(\{0\})$. Let $\cal{S}' \ov{\mathrm{def}}{=} \R \setminus \Sp_\varphi(X_b)$. By \eqref{vn:eq-zero-frequency} we have $0 \notin \cal{S}'$, hence
\[
 \mathsf{e}_\epsilon(\cal{S}')X_b^\epsilon\Omega_\epsilon = (1-\epsilon)^{\frac12}\iota_\epsilon\mathsf{e}(\cal{S}')X_b\Omega = 0 .
\]
Since $\cal{S}'$ is open, this means that $\Sp_{\varphi^\epsilon}(X_b^\epsilon) \subset \Sp_\varphi(X_b) \subset \cal{S}$. The mean $\varphi^\epsilon$ is faithful, so that the assumption gives $E^\epsilon \leq \Psi(\delta^\epsilon)$. Letting $\epsilon \to 0^+$ and using the continuity of $\Psi$ we obtain $E \leq \Psi(\delta)$.
\end{proof}

From now on and until the end of the proof of Corollary~\ref{vn:cor-gap}, the notation $V_a^+$, $V_{ab}^0$, $V_b^-$, $J^\theta_{j,l}$ and $\Delta^\theta_{ab,l}$ of the preceding subsections is used for data with a faithful mean. We put
\begin{equation}
\label{vn:eq-kappa}
 \kappa_k \ov{\mathrm{def}}{=} \frac{y\big(1+4(1+s)y(k-1)\big)}{3-2s} .
\end{equation}
Since $1 < s < \tfrac87$, we have $\tfrac57 < 3-2s < 1$. As $y \geq 1$, it follows that $\kappa_k \geq 4(k-1)$.

\begin{lemma}
\label{vn:lem-end}
Suppose that $\varphi$ is faithful and that $k \geq 5$. Let $b \in \{1,k\}$, $\theta \geq 1$ and $P_\circ \geq 0$ be such that
\begin{equation}
\label{vn:eq-end-products}
 \|WJ^\theta_{b,l}\|_\varphi \leq P_\circ \quad\text{and}\quad \|\pi_0(J^\theta_{b,l})W\|_\varphi \leq P_\circ \quad (l \in \{-1,1\})
\end{equation}
for any element $W$ of $\cal{I}$ among the $V_a^+$, $V_{aj}^0$ and $V_j^-$ with $1 \leq a,j \leq k$. Let $t \geq 0$ be such that
\begin{equation}
\label{vn:eq-end-t}
 L_\theta(1)\sqrt\delta+2P_\circ \leq \frac{kt}{2} .
\end{equation}
Then $\|V_a^+\|_\varphi \leq \kappa_kt$ and $\|V_j^-\|_\varphi \leq \kappa_kt$ for all $1 \leq a,j \leq k$.
\end{lemma}

\begin{proof}
We write $J_{j,l}$, $\widetilde J_{j,l}$ and $\Delta_{aj,l}$ for $J^\theta_{j,l}$, $\widetilde J^\theta_{j,l}$ and $\Delta^\theta_{aj,l}$, and we put
\[
 W_\circ \ov{\mathrm{def}}{=} \max_{a \neq b}\|V_a^+\|_\varphi ,\qquad
 U_\circ \ov{\mathrm{def}}{=} \max_{a \neq b}\|V_{ab}^0\|_\varphi ,\qquad
 V_\circ \ov{\mathrm{def}}{=} \|V_b^-\|_\varphi .
\]
We use the following facts. Since $\theta \geq 1$, we have $s_\theta \leq s < \tfrac87$, so that by \eqref{vn:eq-contour}, for $1 \leq j \leq k$, $l \in \Z$ and $W \in \cal{I}$,
\begin{equation}
\label{vn:eq-end-contour}
 \|\pi_0(J_{j,l})W\|_\varphi \leq \frac k2\|W\|_\varphi ,\qquad \|WJ_{j,l}\|_\varphi \leq \frac{sk}{2}y^{-l}\|W\|_\varphi .
\end{equation}
By Proposition~\ref{vn:prop-fourier} we have $\|\Delta_{aj,l}\|_\varphi \leq L_\theta(l)\sqrt\delta \leq L_\theta(1)\sqrt\delta$ for all $1 \leq a,j \leq k$, including $a = j$, and for $l \in I_0$. We have $|d_{aj}| \geq 2k$ for $a \neq j$. Finally
\begin{equation}
\label{vn:eq-sum-J}
 \sum_{a=1}^kX_a = k ,\qquad \sum_{a=1}^kJ_{a,0} = k\Big(1-\frac k2\Big) .
\end{equation}
Indeed, the element $T \ov{\mathrm{def}}{=} \sum_{a=1}^kJ_\varphi X_aJ_\varphi-k$ of $\cal{M}'$ satisfies $\la xT\Omega,\Omega\ra = \sum_{a=1}^k\rho_a(x)-k\varphi(x) = 0$ for any $x \in \cal{M}$. Since $\Omega$ is cyclic for $\cal{M}$, we get $T\Omega = 0$, and $T = 0$ since $\Omega$ is separating for $\cal{M}'$. This is the first relation. It gives $\sum_{a=1}^kJ_a(u) = k-\tfrac{k^2}{2}$ for any $u \in \R$ by \eqref{vn:eq-J}, and the second relation follows since $\int_{\R}h^\theta = 1$.

\emph{Step 1: the column $b$.} Let $a \neq b$. The coefficients of $V(u)_{ab}$ are $Z_1 = V_a^+$, $Z_0 = V_{ab}^0$ and $Z_{-1} = V_b^-$. For $l = 0$, \eqref{vn:eq-fourier} reads
\begin{align*}
 d_{ab}V_{ab}^0 = \Delta_{ab,0}&-V_{ab}^0J_{b,0}+\pi_0(J_{a,0})V_{ab}^0+\pi_0(J_{a,-1})V_a^++\pi_0(J_{a,1})V_b^-\\
 &-V_a^+J_{b,-1}-V_b^-J_{b,1} .
\end{align*}
Each of the last two terms has norm $\|\cdot\|_\varphi$ at most $P_\circ$ by \eqref{vn:eq-end-products}. By \eqref{vn:eq-end-contour},
\[
 2k\|V_{ab}^0\|_\varphi \leq L_\theta(1)\sqrt\delta+2P_\circ+(1+s)\frac k2\|V_{ab}^0\|_\varphi+\frac k2W_\circ+\frac k2V_\circ .
\]
Dividing by $\tfrac k2$, using \eqref{vn:eq-end-t} and taking the maximum over $a \neq b$ we obtain
\begin{equation}
\label{vn:eq-end-1}
 (3-s)U_\circ \leq t+W_\circ+V_\circ .
\end{equation}
For $l = 1$, \eqref{vn:eq-fourier} reads
\begin{align*}
 d_{ab}V_a^+ = \Delta_{ab,1}&-V_a^+J_{b,0}+\pi_0(J_{a,0})V_a^++\pi_0(J_{a,1})V_{ab}^0-V_b^-J_{b,2}+\pi_0(J_{a,2})V_b^-\\
 &-V_{ab}^0J_{b,1} .
\end{align*}
The last term has norm at most $P_\circ$, and $\|V_b^-J_{b,2}\|_\varphi \leq \tfrac{sk}{2}y^{-2}V_\circ = \tfrac{sk}{2}\e^{-k}V_\circ$ by \eqref{vn:eq-end-contour}. As before we obtain
\begin{equation}
\label{vn:eq-end-2}
 (3-s)W_\circ \leq t+U_\circ+(1+s\e^{-k})V_\circ .
\end{equation}
Since $k \geq 5$, we have $s\e^{-k} \leq \tfrac87\e^{-5} < 0.01$. With $m_\circ \ov{\mathrm{def}}{=} \max(U_\circ,W_\circ)$, \eqref{vn:eq-end-1} and \eqref{vn:eq-end-2} give $(3-s)m_\circ \leq t+m_\circ+1.01V_\circ$. Since $2-s > \tfrac67$,
\begin{equation}
\label{vn:eq-end-column}
 \max(U_\circ,W_\circ) \leq \frac{t+1.01V_\circ}{2-s} \leq \frac76(t+1.01V_\circ) \leq 1.2(t+V_\circ) .
\end{equation}

\emph{Step 2: the averaged equation.} For any $1 \leq a \leq k$, including $a = b$, \eqref{vn:eq-fourier} for the pair $(a,b)$ and $l = -1$ reads
\begin{align*}
 \Delta_{ab,-1} = d_{ab}V_b^-&+\big(V_a^+J_{b,-2}-\pi_0(J_{a,-2})V_a^+\big)+\big(V_{ab}^0J_{b,-1}-\pi_0(J_{a,-1})V_{ab}^0\big)\\
 &+\big(V_b^-J_{b,0}-\pi_0(J_{a,0})V_b^-\big) .
\end{align*}
We sum over $a = 1,\ldots,k$. We have $\sum_{a=1}^kd_{ab} = 2k(kb-\tfrac{k(k+1)}{2}) = kg_b$ with $g_b \ov{\mathrm{def}}{=} 2k(b-\tfrac{k+1}{2})$. By the third part of Lemma~\ref{vn:lem-modes}, $\sum_{a=1}^kV_a^+J_{b,-2} = 0$. By \eqref{vn:eq-sum-J} and the linearity of $\pi_0$, $\sum_{a=1}^k\pi_0(J_{a,0})V_b^- = k(1-\tfrac k2)V_b^-$. Dividing by $k$ we obtain
\begin{equation}
\label{vn:eq-end-average}
 \beta_bV_b^-+V_b^-J_{b,0} = \frac1k\sum_{a=1}^k\big(\Delta_{ab,-1}+\pi_0(J_{a,-2})V_a^++\pi_0(J_{a,-1})V_{ab}^0-V_{ab}^0J_{b,-1}\big)
\end{equation}
with $\beta_b \ov{\mathrm{def}}{=} g_b+\tfrac k2-1$. Since $b$ is an endpoint, $|g_b| = k(k-1)$. Explicitly $\beta_k = k^2-\tfrac k2-1$ and $\beta_1 = -(k^2-\tfrac{3k}{2}+1)$, and the difference of the absolute values is $k-2 \geq 0$. In both cases $|\beta_b| \geq k^2-\tfrac{3k}{2}+1$. By \eqref{vn:eq-end-contour} the left-hand side of \eqref{vn:eq-end-average} has norm $\|\cdot\|_\varphi$ at least $(|\beta_b|-\tfrac{sk}{2})V_\circ$.

We estimate the right-hand side. The average of the defects contributes at most $L_\theta(1)\sqrt\delta$. By the third part of Lemma~\ref{vn:lem-modes}, $V_b^+ = -\sum_{a \neq b}V_a^+$, hence
\begin{equation}
\label{vn:eq-end-Vb}
 \|V_b^+\|_\varphi \leq (k-1)W_\circ
\end{equation}
and $\sum_{a=1}^k\|\pi_0(J_{a,-2})V_a^+\|_\varphi \leq \tfrac k2 \cdot 2(k-1)W_\circ$. In the third sum the terms with $a \neq b$ contribute at most $\tfrac k2(k-1)U_\circ$. The term $\pi_0(J_{b,-1})V_{bb}^0$ contains the diagonal coefficient $V_{bb}^0$, on which we have no other information, and it is at most $P_\circ$ by \eqref{vn:eq-end-products}. The last sum is at most $kP_\circ$ by \eqref{vn:eq-end-products}. Hence
\[
 \Big(|\beta_b|-\frac{sk}{2}\Big)V_\circ \leq L_\theta(1)\sqrt\delta+(k-1)W_\circ+\frac{k-1}{2}U_\circ+\Big(1+\frac1k\Big)P_\circ .
\]
We have $1+\tfrac1k \leq 2$. Dividing by $\tfrac k2$ and using \eqref{vn:eq-end-t}, $\tfrac{2|\beta_b|}{k} \geq 2k-3+\tfrac2k$, $\tfrac{k-1}{k} \leq 1$ and \eqref{vn:eq-end-column}, we get
\[
 \Big(2k-3+\frac2k-s\Big)V_\circ \leq t+2W_\circ+U_\circ \leq t+3.6(t+V_\circ) = 4.6t+3.6V_\circ .
\]
Since $k \geq 5$, we have $2k-3+\tfrac2k-s > 10-3+0.4-\tfrac87 > 6$. Hence $2.4V_\circ \leq 4.6t$ and $V_\circ \leq 2t$. By \eqref{vn:eq-end-column}, $\max(U_\circ,W_\circ) \leq 3.6t \leq 4t$, and \eqref{vn:eq-end-Vb} gives $\|V_b^+\|_\varphi \leq 4(k-1)t$.

\emph{Step 3: the row $b$.} Let $j \neq b$. The coefficients of $V(u)_{bj}$ are $Z_1 = V_b^+$, $Z_0 = V_{bj}^0$ and $Z_{-1} = V_j^-$. Put $\xi_l \ov{\mathrm{def}}{=} y^lZ_l\Omega \in \cal{K}_0$ for $l \in I_0$. For $l,m \in I_0$, \eqref{vn:eq-shift} gives
\[
 y^lZ_mJ_{j,l-m}\Omega = y^ly^{m-l}\pi'\big(\gamma(\widetilde J_{j,l-m})\big)Z_m\Omega = \pi'\big(\gamma(\widetilde J_{j,l-m})\big)\xi_m ,
\]
and $y^l\pi_0(J_{b,l-m})Z_m\Omega = y^{l-m}\pi_0(J_{b,l-m})\xi_m$. Applying \eqref{vn:eq-fourier} for the pair $(b,j)$ to $\Omega$ and multiplying by $y^l$ we obtain, for $l \in \{-1,0\}$,
\[
 y^l\Delta_{bj,l}\Omega = d_{bj}\xi_l+\sum_{m \in I_0}\pi'\big(\gamma(\widetilde J_{j,l-m})\big)\xi_m-\sum_{m \in I_0}y^{l-m}\pi_0(J_{b,l-m})\xi_m .
\]
By the first part of Lemma~\ref{vn:lem-shift}, and since $\gamma$ is isometric and $\pi'$ is contractive, the terms of the first sum have norm at most $\tfrac{s_\theta k}{2}\|\xi_m\| \leq \tfrac{sk}{2}\|\xi_m\|$. We consider the second sum. The term $m = l$ is $\pi_0(J_{b,0})\xi_l$, with norm at most $\tfrac k2\|\xi_l\|$. The term $m = 1$ has norm at most $\tfrac k2y^{l-1}\|\xi_1\| \leq \tfrac k2\|\xi_1\|$. The remaining term is $y^{-1}\pi_0(J_{b,-1})\xi_0 = y^{-1}\pi_0(J_{b,-1})V_{bj}^0\Omega$ for $l = -1$, $m = 0$, and $y\pi_0(J_{b,1})\xi_{-1} = \pi_0(J_{b,1})V_j^-\Omega$ for $l = 0$, $m = -1$. By \eqref{vn:eq-end-products} and $y \geq 1$ its norm is at most $P_\circ$ in both cases. Moreover $y^l\|\Delta_{bj,l}\Omega\| = y^l\|\Delta_{bj,l}\|_\varphi \leq L_\theta(1)\sqrt\delta$, since $l \leq 0$. With $\Xi \ov{\mathrm{def}}{=} \max(\|\xi_{-1}\|,\|\xi_0\|)$ we have $\sum_{m \in I_0}\|\xi_m\| \leq 2\Xi+\|\xi_1\|$. Since $|d_{bj}| \geq 2k$, taking the maximum over $l \in \{-1,0\}$ we obtain
\[
 2k\Xi \leq L_\theta(1)\sqrt\delta+P_\circ+sk\Xi+\frac{sk}{2}\|\xi_1\|+\frac k2\Xi+\frac k2\|\xi_1\| .
\]
Dividing by $\tfrac k2$ and using \eqref{vn:eq-end-t}, $\|\xi_1\| = y\|V_b^+\|_\varphi$ and the bound of Step 2,
\[
 (3-2s)\Xi \leq t+(1+s)\|\xi_1\| \leq t+(1+s)y \cdot 4(k-1)t .
\]
Since $3-2s > 0$ and $\|V_j^-\|_\varphi = y\|\xi_{-1}\| \leq y\Xi$, we get $\|V_j^-\|_\varphi \leq \kappa_kt$ for any $j \neq b$.

By Step 2 the other outer coefficients satisfy $\|V_a^+\|_\varphi \leq 4t$ for $a \neq b$, $\|V_b^+\|_\varphi \leq 4(k-1)t$ and $\|V_b^-\|_\varphi \leq 2t$. These bounds are at most $\kappa_kt$, since $\kappa_k \geq 4(k-1) \geq 4$.
\end{proof}

\begin{proof}[of Theorem~\ref{vn:thm-end}]
\emph{Step 1: the frequency condition.} We apply Lemma~\ref{vn:lem-spectrum} to the state $\varphi|_{e\cal{M}e}$, to $x = X_b$ and to $w(u) = h(u)\e^{-\i ku}$, for which $\widehat w(\zeta) = \widehat h(\zeta-k)$. By Lemma~\ref{lem:h}, $\widehat h(\zeta-k) = 0$ if and only if $\zeta-k \in k\Z \setminus \{0\}$. Hence \eqref{vn:eq-missing-harmonic} is equivalent to $\Sp_\varphi(X_b) \subset k\Z \setminus \{k\}$. In the same way $\int_{\R}h(u)\e^{\i ku}\sigma_u^\varphi(X_b)\d u = 0$ is equivalent to $\Sp_\varphi(X_b) \subset k\Z \setminus \{-k\}$. Since $X_b$ is selfadjoint and $h$ is real, the two integrals are adjoint to each other. Hence each of these conditions is equivalent to $\Sp_\varphi(X_b) \subset k\Z \setminus \{-k,k\}$.

\emph{Step 2: reductions.} If $k \leq 4$, then $b_k = \tfrac12$ and Theorem~\ref{vn:thm-main} gives $E \leq C_k\sqrt\delta$ without any condition on $X_b$, with $C_4 = C'_4$. These are the values of $C_k^{\mathrm{end}}$ in the proof of Theorem~\ref{thm:end}. Let $k \geq 5$. The set $k\Z \setminus \{-k,k\}$ is closed and the function $r \mapsto C_k^{\mathrm{end}}\sqrt r$ is continuous on $[0,\infty)$. By Step 1 and Lemma~\ref{vn:lem-spectral-corner} we may suppose that $\varphi$ is faithful. If $\delta > 1$, then $E \leq 2 \leq C_k^{\mathrm{end}} \leq C_k^{\mathrm{end}}\sqrt\delta$, since the $R(\sigma_j)$ and the $\sigma_j$ are states. We suppose that $\delta \leq 1$.

\emph{Step 3: the outer coefficients.} By \eqref{vn:eq-orth} we have $\int_{\R}h(u)\e^{\pm\i ku}\d u = 0$, so that the constant $\tfrac k2$ in \eqref{vn:eq-J} does not contribute to $J^1_{b,1}$ and $J^1_{b,-1}$. By Step 1 these two elements vanish, and \eqref{vn:eq-end-products} holds with $\theta = 1$ and $P_\circ = 0$. Since $L_1(1) \leq L(1)$, \eqref{vn:eq-end-t} holds with $t \ov{\mathrm{def}}{=} \tfrac{2L(1)}{k}\sqrt\delta$. Lemma~\ref{vn:lem-end} gives $\|V_a^+\|_\varphi \leq F_1\sqrt\delta$ and $\|V_j^-\|_\varphi \leq F_1\sqrt\delta$ for all $1 \leq a,j \leq k$, with
\[
 F_1 \ov{\mathrm{def}}{=} \frac{2L(1)\kappa_k}{k} = \frac{2yL(1)\big(1+4(1+s)y(k-1)\big)}{k(3-2s)} ,
\]
which is the number $F_1$ of the proof of Theorem~\ref{thm:end}.

\emph{Step 4: conclusion.} By Proposition~\ref{vn:prop-blocks} the hypothesis of Proposition~\ref{vn:prop-reconstruction} holds with $\epsi = \cal{D}(F_1\sqrt\delta)$. Since $\cal{D}(F)$ is the sum of a multiple of $F$ and of a multiple of $\sqrt\delta$, we have $\cal{D}(F_1\sqrt\delta) = \cal{D}(F_1)|_{\delta=1}\sqrt\delta$. As $\delta \leq \sqrt\delta$, \eqref{vn:eq-reconstruction} gives
\[
 E \leq \big(c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(F_1)|_{\delta=1}\big)\sqrt\delta \leq C_k^{\mathrm{end}}\sqrt\delta ,
\]
since $C_k^{\mathrm{end}} = 2+c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(F_1)|_{\delta=1}$ for $k \geq 5$.
\end{proof}

\begin{proof}[of Corollary~\ref{vn:cor-gap}]
By \eqref{vn:eq-zero-frequency} we may take $\omega = 0$ in \eqref{vn:eq-gap}, which gives $\gamma_0 \leq k$. Note that $0 < \alpha_{\gamma_0} < \tfrac12$. If $k \leq 4$, then $b_k = \tfrac12$ and Theorem~\ref{vn:thm-main} gives $E \leq C_k\delta^{\frac12} \leq C_k\delta^{\alpha_{\gamma_0}}$ for $\delta \leq 1$ and $E \leq 2 \leq C_k\delta^{\alpha_{\gamma_0}}$ for $\delta > 1$. Let $k \geq 5$ and put
\begin{equation}
\label{vn:eq-gap-constant}
\begin{aligned}
 L^\sharp &\ov{\mathrm{def}}{=} 32M\sqrt\lambda\exp\Big(\frac{\pi^2}{2}+\frac18+k\Big) ,\\
 c'_k &\ov{\mathrm{def}}{=} c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\\
 &\qquad \times \bigg(\frac{2L(0)}{k(3-s)}+\Big(2+\frac{2+s(y+y^{-1})}{3-s}\Big)\frac{2\kappa_k}{k}\big(L^\sharp+2k\sqrt\lambda\big)\bigg) ,\\
 C_k^{\mathrm{gap}} &\ov{\mathrm{def}}{=} c'_k\big(\e^{\frac{\pi^2}{2}}+1\big) .
\end{aligned}
\end{equation}
The set $\{\omega \in \R : ||\omega|-k| \geq \gamma_0\}$ is closed and the function $r \mapsto C_k^{\mathrm{gap}}r^{\alpha_{\gamma_0}}$ is continuous on $[0,\infty)$. By Lemma~\ref{vn:lem-spectral-corner} we may suppose that $\varphi$ is faithful. If $\delta > 1$, then $E \leq 2 \leq 2k^2 \leq C_k^{\mathrm{gap}}\delta^{\alpha_{\gamma_0}}$. If $\delta = 0$, then $E = 0$ by Theorem~\ref{vn:thm-main}. We suppose that $0 < \delta \leq 1$. Let $\theta \geq 1$.

\emph{Step 1: the near-resonant harmonics are small.} Let $l \in \{-1,1\}$ and $J \ov{\mathrm{def}}{=} J^\theta_{b,l}$. We have $\|J\| \leq \tfrac k2$. By \eqref{vn:eq-J} and the first part of Lemma~\ref{vn:lem-spectrum}, applied to $x = X_b-\tfrac k2$ and to $w(u) = h^\theta(u)\e^{-\i lku}$, we have $J\Omega = \widehat w(\log\Delta_\varphi)(X_b-\tfrac k2)\Omega$ with $\widehat w(\zeta) = \widehat{h^\theta}(\zeta-lk)$. Let $\zeta \in \Sp_\varphi(X_b-\tfrac k2)$. By the third part of the same lemma, $\zeta \in \Sp_\varphi(X_b)$ or $\zeta = 0$. In the first case $|\zeta-lk| \geq ||\zeta|-k| \geq \gamma_0$ by \eqref{vn:eq-gap}, and in the second case $|\zeta-lk| = k \geq \gamma_0$. By Lemma~\ref{lem:h}, $|\widehat w(\zeta)| \leq \e^{-\frac{\theta(\zeta-lk)^2}{2}} \leq \e^{-\frac{\theta\gamma_0^2}{2}}$. Since $\|X_b-\tfrac k2\| \leq \tfrac k2$, the first part of Lemma~\ref{vn:lem-spectrum} gives
\begin{equation}
\label{vn:eq-gap-harmonic}
 \|J\Omega\| \leq \e^{-\frac{\theta\gamma_0^2}{2}}\Big\|\Big(X_b-\frac k2\Big)\Omega\Big\| \leq \frac k2\e^{-\frac{\theta\gamma_0^2}{2}} .
\end{equation}

\emph{Step 2: products with these harmonics.} Let $1 \leq a,j \leq k$, with $a = j$ allowed, and let $Z_m$, $m \in I_0$, be the coefficients of $V(u)_{aj}$. By the fourth part of Lemma~\ref{vn:lem-modes} they are contractions, so that $\|Z_mJ\|_\varphi = \|Z_mJ\Omega\| \leq \|J\Omega\| \leq \tfrac k2\e^{-\frac{\theta\gamma_0^2}{2}}$. For the left products put $O \ov{\mathrm{def}}{=} e_{aa} \ot J^*J$, a positive element of $\cal{L}$, and let $u \in \R$. By Lemma~\ref{vn:lem-intertwiners} the positive operator $V(u)^*\pi(O)V(u)$ belongs to $\cal{L}$, and its $(j,j)$ block is $V(u)_{aj}^*\pi_0(J^*J)V(u)_{aj}$. By \eqref{vn:eq-D-bounds} we have $e_{jj} \ot \varphi \leq \Tr \ot \varphi \leq \lambda D$, hence
\[
 \|\pi_0(J)V(u)_{aj}\|_\varphi^2 = (e_{jj} \ot \varphi)\big(V(u)^*\pi(O)V(u)\big) \leq \lambda D\big(V(u)^*\pi(O)V(u)\big) .
\]
Since $V(u) = U_u^*VU_u$ and $\pi(U_u \ot 1) = U_u \ot 1$, \eqref{vn:eq-dilation} gives
\[
 V(u)^*\pi(O)V(u) = U_u^*V^*\pi(U_uOU_u^*)VU_u = U_u^*R^\dagger(U_uOU_u^*)U_u .
\]
As $U_u$ commutes with $\tau$, we have $D(U_u^*AU_u) = D(A)$ and $D(U_uAU_u^*) = D(A)$ for any $A \in \cal{L}$. Therefore
\begin{align*}
 \|\pi_0(J)V(u)_{aj}\|_\varphi^2
 &\leq \lambda D\big(R^\dagger(U_uOU_u^*)\big) = \lambda R(D)(U_uOU_u^*)\\
 &\leq \lambda\big(D(U_uOU_u^*)+\delta\|O\|\big) = \lambda\big(D(O)+\delta\|O\|\big) .
\end{align*}
We have $D(O) = \tau_{aa}\varphi(J^*J) = \tfrac1k\|J\Omega\|^2$ and $\|O\| = \|J\|^2 \leq \tfrac{k^2}{4}$. By \eqref{vn:eq-gap-harmonic},
\[
 \|\pi_0(J)V(u)_{aj}\|_\varphi \leq \sqrt\lambda\Big(\frac{k^2}{4k}\e^{-\theta\gamma_0^2}+\frac{k^2}{4}\delta\Big)^{\frac12}
 \leq P_\theta \ov{\mathrm{def}}{=} \frac k2\sqrt\lambda\Big(\e^{-\frac{\theta\gamma_0^2}{2}}+\sqrt\delta\Big) .
\]
For $m \in I_0$ we have $\cal{F}^\theta_m(V(\cdot)_{aj}) = Z_m$, and the first part of Lemma~\ref{vn:lem-integral} gives
\[
 \pi_0(J)Z_m = \int_{\R}h^\theta(u)\e^{-\i mku}\pi_0(J)V(u)_{aj}\d u .
\]
The second part of that lemma, applied to the vector $\Omega$, and $\int_{\R}h^\theta = 1$ give $\|\pi_0(J)Z_m\|_\varphi \leq P_\theta$. Since $\lambda \geq 1$, we also have $\|Z_mJ\|_\varphi \leq P_\theta$. As $a$ and $j$ are arbitrary, \eqref{vn:eq-end-products} holds with $P_\circ = P_\theta$.

\emph{Step 3: the estimate for a fixed $\theta$.} Since $\theta \geq 1$ and $k \geq 2$, \eqref{vn:eq-Ltheta} gives $L_\theta(1) \leq L^\sharp\e^{\frac{\theta\pi^2}{2}}$. Put
\[
 t_\theta \ov{\mathrm{def}}{=} \frac2k\Big(L^\sharp\e^{\frac{\theta\pi^2}{2}}\sqrt\delta+4P_\theta\Big) ,\qquad
 S_\theta \ov{\mathrm{def}}{=} \e^{\frac{\theta\pi^2}{2}}\sqrt\delta+\e^{-\frac{\theta\gamma_0^2}{2}} .
\]
Then \eqref{vn:eq-end-t} holds with $t = t_\theta$ and $P_\circ = P_\theta$, and Lemma~\ref{vn:lem-end} shows that the outer coefficients have norm $\|\cdot\|_\varphi$ at most $F_\theta \ov{\mathrm{def}}{=} \kappa_kt_\theta$. These coefficients are blocks of $QVP$ and $PVQ$, which do not depend on $\theta$. Hence Proposition~\ref{vn:prop-blocks}, which is stated with the density $h = h^1$, and Proposition~\ref{vn:prop-reconstruction} give
\[
 E \leq (c\lambda+2k^2)\delta+2N_k(k+\lambda M+2k^2)\cal{D}(F_\theta) ,
\]
where
\[
 \cal{D}(F_\theta) = \frac{2L(0)}{k(3-s)}\sqrt\delta+\Big(2+\frac{2+s(y+y^{-1})}{3-s}\Big)\kappa_kt_\theta .
\]
Since $\sqrt\delta \leq \e^{\frac{\theta\pi^2}{2}}\sqrt\delta$, we have
\[
 t_\theta = \frac2k\Big(L^\sharp\e^{\frac{\theta\pi^2}{2}}\sqrt\delta+2k\sqrt\lambda\sqrt\delta+2k\sqrt\lambda\e^{-\frac{\theta\gamma_0^2}{2}}\Big) \leq \frac2k\big(L^\sharp+2k\sqrt\lambda\big)S_\theta .
\]
As $\delta \leq \sqrt\delta \leq S_\theta$, we obtain $E \leq c'_kS_\theta$ with the constant $c'_k$ of \eqref{vn:eq-gap-constant}, which depends neither on $\theta$ nor on $\gamma_0$. The numbers $P_\theta$, $t_\theta$ and $F_\theta$ are those of the proof of Corollary~\ref{cor:gap}, so that the bound for $E$ is the one of the matrix case.

\emph{Step 4: the choice of $\theta$.} Put $\theta \ov{\mathrm{def}}{=} \max\{1,\tfrac{\log(1/\delta)}{\pi^2+\gamma_0^2}\}$. If $\theta = \tfrac{\log(1/\delta)}{\pi^2+\gamma_0^2}$, then
\[
 \e^{\frac{\theta\pi^2}{2}}\sqrt\delta = \delta^{\frac12-\frac{\pi^2}{2(\pi^2+\gamma_0^2)}} = \delta^{\alpha_{\gamma_0}}
 \quad\text{and}\quad
 \e^{-\frac{\theta\gamma_0^2}{2}} = \delta^{\frac{\gamma_0^2}{2(\pi^2+\gamma_0^2)}} = \delta^{\alpha_{\gamma_0}} ,
\]
so that $S_\theta = 2\delta^{\alpha_{\gamma_0}}$. Otherwise $\theta = 1$ and $\log(1/\delta) < \pi^2+\gamma_0^2$. Then $\e^{\frac{\pi^2}{2}}\sqrt\delta \leq \e^{\frac{\pi^2}{2}}\delta^{\alpha_{\gamma_0}}$, since $\alpha_{\gamma_0} < \tfrac12$ and $\delta \leq 1$, and $\delta^{\alpha_{\gamma_0}} \geq \e^{-\alpha_{\gamma_0}(\pi^2+\gamma_0^2)} = \e^{-\frac{\gamma_0^2}{2}}$, so that $S_1 \leq (\e^{\frac{\pi^2}{2}}+1)\delta^{\alpha_{\gamma_0}}$. In both cases $E \leq c'_k(\e^{\frac{\pi^2}{2}}+1)\delta^{\alpha_{\gamma_0}} = C_k^{\mathrm{gap}}\delta^{\alpha_{\gamma_0}}$.
\end{proof}

\begin{remark}
\label{vn:rem-end}
\normalfont
1. Suppose that $\varphi$ is faithful and that $\sigma^\varphi_{\pi/k} = \Id_{\cal{M}}$. Then $\Delta_\varphi^{\i\frac{\pi}{k}}x\Omega = x\Omega$ for any $x \in \cal{M}$, so that the spectral measure of $\log\Delta_\varphi$ is carried by $2k\Z$ and $\Sp_\varphi(x) \subset 2k\Z$ for any $x \in \cal{M}$. Hence Theorem~\ref{vn:thm-end} applies to any family of $k$ normal states with mean $\varphi$. For instance, let $g \ov{\mathrm{def}}{=} \tfrac{1}{1+\e^{-2k}}\diag(1,\e^{-2k})$ and let $\varphi$ be the product state on the Powers factor $\cal{M}$ generated by an infinite sequence of commuting copies of $\M_2$, each with the state of density $g$. We realize $\cal{M}$ by left multiplications on the infinite tensor product of copies of the Hilbert space $\M_2$, equipped with the Hilbert--Schmidt inner product, with respect to the unit vectors $g^{\frac12}$, and $\varphi$ is the vector state of $\Omega = g^{\frac12} \ot g^{\frac12} \ot \cdots$. Since $g$ is invertible, $\Omega$ is cyclic for the left multiplications and for the right multiplications in finitely many factors. The latter commute with $\cal{M}$, so that $\Omega$ is separating and $\varphi$ is faithful. Let $x$ be a tensor product of matrix units in the first $n$ factors and let $g_n = g \ot \cdots \ot g$ with $n$ factors. Then $g_nxg_n^{-1} = \mu x$ with $\mu \in \{\e^{2kr} : r \in \Z\}$. If $z = a \ot b$, where $a$ belongs to the algebra generated by the first $n$ copies and $b$ to the one generated by the other copies, then
\[
 \varphi(xz) = \Tr(g_nxa)\varphi(b) = \mu\Tr(xg_na)\varphi(b) = \mu\Tr(g_nax)\varphi(b) = \mu\varphi(zx) .
\]
By linearity and normality $\varphi(xz) = \mu\varphi(zx)$ for any $z \in \cal{M}$. Since $z\Omega = J_\varphi\Delta_\varphi^{\frac12}z^*\Omega$ and $x^*\Omega = J_\varphi\Delta_\varphi^{\frac12}x\Omega$, this means that
\[
 \la\Delta_\varphi^{\frac12}x\Omega,\Delta_\varphi^{\frac12}z^*\Omega\ra = \la z\Omega,x^*\Omega\ra = \varphi(xz) = \mu\varphi(zx) = \mu\la x\Omega,z^*\Omega\ra \quad (z \in \cal{M}) .
\]
As $\cal{M}\Omega$ is a core of $\Delta_\varphi^{\frac12}$, the vector $x\Omega$ belongs to the domain of $\Delta_\varphi$ and $\Delta_\varphi x\Omega = \mu x\Omega$. The linear span of the vectors $x\Omega$ obtained in this way is dense. Hence the spectrum of $\log\Delta_\varphi$ is contained in $2k\Z$, so that $\Delta_\varphi^{\i\frac\pi k} = \Id$ and $\sigma^\varphi_{\pi/k} = \Id_{\cal{M}}$.

2. The hypothesis that $b$ is an endpoint is used in the proof of Lemma~\ref{vn:lem-end} only through the bound $\tfrac{2|\beta_b|}{k} \geq 2k-3+\tfrac2k$. Let $k \geq 5$ and let $b$ be a label with $|b-\tfrac{k+1}{2}| \geq \tfrac32$. By the first part of Remark~\ref{rem:end-scope} we have $\tfrac{2|\beta_b|}{k} \geq 5+\tfrac2k$, and the last inequality of Step 2 becomes $(5+\tfrac2k-s)V_\circ \leq 4.6t+3.6V_\circ$. Hence $V_\circ \leq 18t$, then $\max(U_\circ,W_\circ) \leq 23t$ by \eqref{vn:eq-end-column}, $\|V_b^+\|_\varphi \leq 23(k-1)t$, and Step 3 gives the conclusion of the lemma with $23$ in place of $4$ in \eqref{vn:eq-kappa}. Lemma~\ref{vn:lem-spectral-corner} holds for any label. Hence Theorem~\ref{vn:thm-end} and Corollary~\ref{vn:cor-gap} hold for these labels, with the same exponents and with constants depending only on $k$, as in the matrix case.
\end{remark}

\subsection{A regular label}
\label{vn:subsec-regular}

We extend Theorem~\ref{thm:regular} to arbitrary von Neumann algebras. The condition on $\rho_{j_0}\varphi^\dagger$ is replaced by the existence of a bounded one-sided derivative of the state $\rho_{j_0}$ with respect to $\varphi$. We keep the notation of Subsection~\ref{subsec:regular} for the weights $w_p$, the functions $\Theta_N$, the polynomials $p_1,p_2,p_3$, the numbers $\|p_3\|_\Upsilon$ and the integer $m_\star$, and for the constants $\beta_{k,\Lambda}$, $C^{\mathrm{inv}}_{k,\Lambda}$ and $C_{k,\Lambda}$ of the proof of Theorem~\ref{thm:regular}.

\begin{thm}
\label{vn:thm-regular}
Let $(\cal{M},(\rho_j)_{j=1}^k,R)$ be as in Theorem~\ref{vn:thm-main}, with the numbers $\delta$ and $E$, and let $\Lambda \geq 0$. Suppose that there are an index $1 \leq j_0 \leq k$ and an element $x_0 \in \cal{M}$ such that
\begin{equation}
\label{vn:eq-regular-label}
 \|x_0\| \leq \Lambda \qquad\text{and}\qquad \rho_{j_0}(x) = \varphi(xx_0) \quad (x \in \cal{M}) .
\end{equation}
Then $E \leq C^{\mathrm{inv}}_{k,\Lambda}\sqrt\delta \leq C_{k,\Lambda}\sqrt\delta$, where $C_{k,\Lambda}$ is the constant of Theorem~\ref{thm:regular}. No assumption is made on the other labels, and $\varphi$ need not be faithful.
\end{thm}

If $\cal{M} = \M_n$, then \eqref{vn:eq-regular-label} is the hypothesis of Theorem~\ref{thm:regular}. Indeed the second relation means that $\rho_{j_0} = x_0\varphi$. If $\|\rho_{j_0}\varphi^\dagger\| \leq \Lambda$, we take $x_0 = \rho_{j_0}\varphi^\dagger$, since $\rho_{j_0} = \rho_{j_0}\varphi^\dagger\varphi$. Conversely $\rho_{j_0} = x_0\varphi$ gives $\rho_{j_0}\varphi^\dagger = x_0\varphi\varphi^\dagger$, whose norm is at most $\|x_0\|$ because $\varphi\varphi^\dagger$ is a projection.

In general, $\rho_{j_0}$ and $\varphi$ are selfadjoint functionals, hence the second relation of \eqref{vn:eq-regular-label} is equivalent to $\rho_{j_0}(x) = \varphi(x_0^*x)$ for any $x \in \cal{M}$. Thus the choice of the side does not matter. Taking $x = 1$ we get $1 = \varphi(x_0) \leq \|x_0\|$, so that \eqref{vn:eq-regular-label} implies $\Lambda \geq 1$.

\paragraph{The derivative and the modular group.} The next lemma expresses \eqref{vn:eq-regular-label} through the modular group when $\varphi$ is faithful. In this case $X_1,\ldots,X_k \in \cal{M}$ are the elements given by Lemma~\ref{lem:binary-standard}.

\begin{lemma}
\label{vn:lem-derivative}
Suppose that $\varphi$ is faithful, let $1 \leq j \leq k$ and $\Lambda \geq 0$, and put $\scr{S} \ov{\mathrm{def}}{=} \{z \in \Cbb : -\tfrac12 \leq \Im z \leq 0\}$. The following assertions are equivalent.
\begin{enumerate}
\item There is $x_0 \in \cal{M}$ with $\|x_0\| \leq \Lambda$ and $\rho_j(x) = \varphi(xx_0)$ for any $x \in \cal{M}$.
\item There is $x_0 \in \cal{M}$ with $\|x_0\| \leq \Lambda$ and $x_0\Omega = \Delta_\varphi^{\frac12}X_j\Omega$.
\item There is a bounded function $F \co \scr{S} \to \cal{M}$, continuous for the weak operator topology of $\B(\cal{H}_\varphi)$, such that $F(u) = \sigma_u^\varphi(X_j)$ for $u \in \R$, such that $z \mapsto \la F(z)\eta,\eta'\ra$ is analytic in the interior of $\scr{S}$ for all $\eta,\eta' \in \cal{H}_\varphi$, and such that $\|F(-\tfrac{\i}{2})\| \leq \Lambda$.
\end{enumerate}
The element $x_0$ is unique, it is the same in the first two assertions, and $x_0 = F(-\tfrac{\i}{2})$. Moreover
\begin{equation}
\label{vn:eq-derivative-vectors}
 x_0\Omega = \Delta_\varphi^{\frac12}X_j\Omega ,\qquad X_j\Omega = \Delta_\varphi^{\frac12}x_0^*\Omega .
\end{equation}
\end{lemma}

\begin{proof}
Since $X_j$ is selfadjoint, $J_\varphi X_j\Omega = J_\varphi S_\varphi X_j\Omega = \Delta_\varphi^{\frac12}X_j\Omega$. By Lemma~\ref{lem:binary-standard}, for any $x \in \cal{M}$,
\[
 \rho_j(x) = \la xJ_\varphi X_jJ_\varphi\Omega,\Omega\ra = \la\Delta_\varphi^{\frac12}X_j\Omega,x^*\Omega\ra ,
\]
whereas $\varphi(xx_0) = \la x_0\Omega,x^*\Omega\ra$ for $x_0 \in \cal{M}$. Since $\Omega$ is cyclic for $\cal{M}$, the first two assertions are equivalent, with the same $x_0$. The element $x_0$ is unique because $\Omega$ is separating. For such an $x_0$ we have $\Delta_\varphi^{\frac12}x_0^*\Omega = J_\varphi S_\varphi x_0^*\Omega = J_\varphi x_0\Omega = J_\varphi J_\varphi X_j\Omega = X_j\Omega$, which gives \eqref{vn:eq-derivative-vectors}.

We now define a vector-valued function on $\scr{S}$ without using any of the three assertions. Let $\nu$ be the finite measure $\la\mathsf{e}(\cdot)X_j\Omega,X_j\Omega\ra$, where $\mathsf{e}$ is the spectral measure of $\log\Delta_\varphi$. Since $X_j\Omega \in \dom\Delta_\varphi^{\frac12}$, we have $\int_{\R}\e^x\d\nu(x) < \infty$. For $z \in \scr{S}$ and $x \in \R$ we have $|\e^{\i zx}|^2 = \e^{-2x\Im z} \leq 1+\e^x$. Hence $X_j\Omega$ belongs to the domain of $\Delta_\varphi^{\i z} \ov{\mathrm{def}}{=} \e^{\i z\log\Delta_\varphi}$, and we put $v(z) \ov{\mathrm{def}}{=} \Delta_\varphi^{\i z}X_j\Omega$. For $n \geq 1$ the function $v_n(z) \ov{\mathrm{def}}{=} \Delta_\varphi^{\i z}\mathsf{e}([-n,n])X_j\Omega$ extends to an entire function with values in $\cal{H}_\varphi$, and
\[
 \sup_{z \in \scr{S}}\|v(z)-v_n(z)\|^2 \leq \int_{\{|x| > n\}}(1+\e^x)\d\nu(x) ,
\]
which tends to $0$ as $n \to \infty$. Therefore $v$ is bounded and norm continuous on $\scr{S}$, and $z \mapsto \la v(z),\eta\ra$ is analytic in the interior of $\scr{S}$ for any $\eta \in \cal{H}_\varphi$. Moreover $v(u) = \sigma_u^\varphi(X_j)\Omega$ and $v(u-\tfrac{\i}{2}) = \Delta_\varphi^{\i u}\Delta_\varphi^{\frac12}X_j\Omega$ for $u \in \R$.

\emph{The second assertion implies the third one.} Put $m_\Lambda \ov{\mathrm{def}}{=} \max(k,\Lambda)$ and let $b',c' \in \cal{M}'$. The function $g(z) \ov{\mathrm{def}}{=} \la b'v(z),c'\Omega\ra$ is bounded and continuous on $\scr{S}$ and analytic in its interior. For $u \in \R$ we have $b'v(u) = \sigma_u^\varphi(X_j)b'\Omega$ and $b'v(u-\tfrac{\i}{2}) = b'\Delta_\varphi^{\i u}x_0\Omega = \sigma_u^\varphi(x_0)b'\Omega$, so that $|g| \leq m_\Lambda\|b'\Omega\|\|c'\Omega\|$ on the boundary of $\scr{S}$. By the three lines theorem the same inequality holds on $\scr{S}$. Since $\Omega$ is cyclic for $\cal{M}'$, we obtain $\|b'v(z)\| \leq m_\Lambda\|b'\Omega\|$, and there is a unique bounded operator $F(z)$ on $\cal{H}_\varphi$ with $F(z)b'\Omega = b'v(z)$ for any $b' \in \cal{M}'$. It satisfies $\|F(z)\| \leq m_\Lambda$ and $F(z)c'b'\Omega = c'b'v(z) = c'F(z)b'\Omega$ for $b',c' \in \cal{M}'$, hence $F(z) \in \cal{M}'' = \cal{M}$. By construction $F(u) = \sigma_u^\varphi(X_j)$ for $u \in \R$ and $F(-\tfrac{\i}{2}) = x_0$. For $\eta,\eta' \in \cal{M}'\Omega$ the function $z \mapsto \la F(z)\eta,\eta'\ra$ is of the form $g$, hence continuous on $\scr{S}$ and analytic in its interior. Since $\|F(z)\| \leq m_\Lambda$ and $\cal{M}'\Omega$ is dense, for arbitrary $\eta,\eta'$ it is a uniform limit of such functions.

\emph{The third assertion implies the second one.} Let $\eta \in \cal{H}_\varphi$. The function $g(z) \ov{\mathrm{def}}{=} \la F(z)\Omega,\eta\ra-\la v(z),\eta\ra$ is continuous on $\scr{S}$, analytic in its interior and zero on $\R$. By the reflection principle, the formula $g(z) \ov{\mathrm{def}}{=} \ovl{g(\ovl z)}$ for $0 < \Im z < \tfrac12$ extends it to an analytic function on $\{|\Im z| < \tfrac12\}$ which vanishes on $\R$. Hence $g = 0$ in the interior of $\scr{S}$, and by continuity $g(-\tfrac{\i}{2}) = 0$. As $\eta$ is arbitrary, $F(-\tfrac{\i}{2})\Omega = v(-\tfrac{\i}{2}) = \Delta_\varphi^{\frac12}X_j\Omega$, and the second assertion holds with $x_0 = F(-\tfrac{\i}{2})$.
\end{proof}

If $F$ is as in the third assertion, then $z \mapsto F(\ovl z)^*$ is an extension of $u \mapsto \sigma_u^\varphi(X_j)$ to the strip $0 \leq \Im z \leq \tfrac12$ with the same properties and with the value $x_0^*$ at $\tfrac{\i}{2}$. Thus either strip may be used. If $\cal{M} = \M_n$ and $\varphi$ is invertible, then $F(z) = \varphi^{\i z}X_j\varphi^{-\i z}$, $x_0 = \varphi^{\frac12}X_j\varphi^{-\frac12} = \rho_j\varphi^{-1}$ and $x_0^* = \varphi^{-1}\rho_j$. For $u \in \R$, $\sigma_u^\varphi(x_0-\tfrac k2)$ and $\sigma_u^\varphi(x_0^*-\tfrac k2)$ are then the matrices $J_j(u-\tfrac{\i}{2})$ and $J_j(u+\tfrac{\i}{2})$ of \eqref{eq:J-shift}. The next lemma replaces \eqref{eq:contour-exact}. As in Lemma~\ref{vn:lem-shift}, only real values of the modular parameter are used in its proof. We write $J_{j,l}$ and $\widetilde J_{j,l}$ for $J^1_{j,l}$ and $\widetilde J^1_{j,l}$.

\begin{lemma}
\label{vn:lem-regular-shift}
Suppose that $\varphi$ is faithful and that \eqref{vn:eq-regular-label} holds. Put $x_\circ \ov{\mathrm{def}}{=} x_0-\tfrac k2$.
\begin{enumerate}
\item The functions $u \mapsto \pi_0(\sigma_u^\varphi(x_\circ))$ and $u \mapsto \pi'(\gamma(\sigma_u^\varphi(x_\circ^*)))$ from $\R$ to $\B(\cal{K}_0)$ are strongly continuous and bounded by $\Lambda+\tfrac k2$.
\item For any $p \in \Z$,
\begin{align}
\label{vn:eq-regular-left}
 y^p\pi_0(J_{j_0,p}) &= \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\pi_0\big(\sigma_u^\varphi(x_\circ)\big)\d u ,\\
\label{vn:eq-regular-right}
 y^{-p}\pi'\big(\gamma(\widetilde J_{j_0,p})\big) &= \int_{\R}h(u)\e^{-\i pku}\pi'\big(\gamma(\sigma_u^\varphi(x_\circ^*))\big)\d u .
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
1. We have $\|x_\circ\| \leq \Lambda+\tfrac k2$. The functions $u \mapsto \sigma_u^\varphi(x_\circ) = \Delta_\varphi^{\i u}x_\circ\Delta_\varphi^{-\i u}$ and
\[
 u \mapsto \gamma(\sigma_u^\varphi(x_\circ^*)) = J_\varphi\sigma_u^\varphi(x_\circ)J_\varphi
\]
are strongly continuous on $\cal{H}_\varphi$ and bounded by $\|x_\circ\|$. The third part of Lemma~\ref{vn:lem-integral}, applied to the normal representations $\pi_0$ of $\cal{M}$ and $\pi'$ of $\cal{M}'$, gives the assertion.

2. Fix $p \in \Z$ and put $m(x) \ov{\mathrm{def}}{=} \widehat h(x-pk)$ and $\widetilde m(x) \ov{\mathrm{def}}{=} \e^{-\frac{x-pk}{2}}\widehat h(x-pk)$ for $x \in \R$, where $\widehat h = \widehat{h^1}$. These functions are bounded by Lemma~\ref{lem:h}, part 1, and
\begin{equation}
\label{vn:eq-multipliers}
 \e^{\frac x2}\widetilde m(x) = \e^{\frac{pk}{2}}\widehat h(x-pk) = y^pm(x) \quad (x \in \R) .
\end{equation}
Let $\zeta,\eta \in \cal{H}_\varphi$ and let $\nu_{\zeta,\eta}$ be the complex measure $\la\mathsf{e}(\cdot)\zeta,\eta\ra$, where $\mathsf{e}$ is the spectral measure of $\log\Delta_\varphi$. By Fubini's theorem and Lemma~\ref{lem:h}, parts 1 and 3,
\begin{align*}
 \int_{\R}h(u)\e^{-\i pku}\la\Delta_\varphi^{\i u}\zeta,\eta\ra\d u &= \int_{\R}\Big(\int_{\R}h(u)\e^{\i(x-pk)u}\d u\Big)\d\nu_{\zeta,\eta}(x) = \int_{\R}m\d\nu_{\zeta,\eta} ,\\
 \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\la\Delta_\varphi^{\i u}\zeta,\eta\ra\d u &= \int_{\R}\Big(\int_{\R}h(u-\tfrac{\i}{2})\e^{\i(x-pk)u}\d u\Big)\d\nu_{\zeta,\eta}(x) = \int_{\R}\widetilde m\d\nu_{\zeta,\eta} .
\end{align*}
Hence
\begin{equation}
\label{vn:eq-two-multipliers}
\begin{aligned}
 \int_{\R}h(u)\e^{-\i pku}\Delta_\varphi^{\i u}\zeta\d u &= m(\log\Delta_\varphi)\zeta ,\\
 \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\Delta_\varphi^{\i u}\zeta\d u &= \widetilde m(\log\Delta_\varphi)\zeta .
\end{aligned}
\end{equation}
Put $X_\circ \ov{\mathrm{def}}{=} X_{j_0}-\tfrac k2$. Since $\Delta_\varphi^{\frac12}\Omega = \Omega$, \eqref{vn:eq-derivative-vectors} gives $x_\circ\Omega = \Delta_\varphi^{\frac12}X_\circ\Omega$ and $X_\circ\Omega = \Delta_\varphi^{\frac12}x_\circ^*\Omega$. By \eqref{vn:eq-J} and \eqref{vn:eq-two-multipliers}, $J_{j_0,p}\Omega = m(\log\Delta_\varphi)X_\circ\Omega$.

\emph{Proof of \eqref{vn:eq-regular-left}.} Let $T_p \ov{\mathrm{def}}{=} \int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\sigma_u^\varphi(x_\circ)\d u \in \cal{M}$. By \eqref{vn:eq-two-multipliers}, \eqref{vn:eq-multipliers} and the functional calculus for the vector $X_\circ\Omega \in \dom\Delta_\varphi^{\frac12}$,
\[
 T_p\Omega = \widetilde m(\log\Delta_\varphi)\Delta_\varphi^{\frac12}X_\circ\Omega = y^pm(\log\Delta_\varphi)X_\circ\Omega = y^pJ_{j_0,p}\Omega .
\]
As $\Omega$ is separating for $\cal{M}$, $T_p = y^pJ_{j_0,p}$. We apply $\pi_0$ and Lemma~\ref{vn:lem-integral}, part 3.

\emph{Proof of \eqref{vn:eq-regular-right}.} Consider the element $T'_p \ov{\mathrm{def}}{=} \int_{\R}h(u)\e^{-\i pku}\sigma_u^\varphi(x_\circ^*)\d u$ of $\cal{M}$. By \eqref{vn:eq-two-multipliers} we have $T'_p\Omega = m(\log\Delta_\varphi)x_\circ^*\Omega$. Since $m$ is bounded and $x_\circ^*\Omega \in \dom\Delta_\varphi^{\frac12}$, this vector belongs to $\dom\Delta_\varphi^{\frac12}$ and
\[
 \Delta_\varphi^{\frac12}T'_p\Omega = m(\log\Delta_\varphi)\Delta_\varphi^{\frac12}x_\circ^*\Omega = m(\log\Delta_\varphi)X_\circ\Omega = J_{j_0,p}\Omega
 \ov{\eqref{vn:eq-shift-vector}}{=} y^{-p}\Delta_\varphi^{\frac12}\widetilde J_{j_0,p}\Omega .
\]
The operator $\Delta_\varphi^{\frac12}$ is injective and $\Omega$ is separating for $\cal{M}$. Hence $T'_p = y^{-p}\widetilde J_{j_0,p}$. For $\eta,\eta' \in \cal{H}_\varphi$ we have
\[
 \la T'^*_p\eta,\eta'\ra = \ovl{\la T'_p\eta',\eta\ra} = \int_{\R}h(u)\e^{\i pku}\la\sigma_u^\varphi(x_\circ)\eta,\eta'\ra\d u ,
\]
since $h$ is real on $\R$. Therefore $T'^*_p = \int_{\R}h(u)\e^{\i pku}\sigma_u^\varphi(x_\circ)\d u$. The antilinear isometry $J_\varphi$ commutes with Bochner integrals up to the conjugation of the scalars, so that
\[
 \gamma(T'_p)\eta = J_\varphi T'^*_pJ_\varphi\eta = \int_{\R}h(u)\e^{-\i pku}J_\varphi\sigma_u^\varphi(x_\circ)J_\varphi\eta\d u = \int_{\R}h(u)\e^{-\i pku}\gamma(\sigma_u^\varphi(x_\circ^*))\eta\d u .
\]
We apply $\pi'$ and Lemma~\ref{vn:lem-integral}, part 3.
\end{proof}

\paragraph{Convolutions.} We denote by $\ell^2$ the Hilbert space $\ell^2(\Z;\cal{K}_0)$ with the norm $\|\xi\|^2 = \sum_{l \in \Z}\|\xi_l\|^2$ and by $\ell_c$ the subspace of the finitely supported sequences. For a family $T = (T_p)_{p \in \Z}$ in $\B(\cal{K}_0)$ and $\xi \in \ell_c$ we put
\[
 (T * \xi)_l \ov{\mathrm{def}}{=} \sum_{m \in \Z}T_{l-m}\xi_m \quad (l \in \Z) .
\]
Each sum is finite, but the sequence $T * \xi$ need not belong to $\ell^2$. We say that $T$ is a convolutor of norm at most $C \geq 0$ if $T * \xi \in \ell^2$ and $\|T * \xi\| \leq C\|\xi\|$ for any $\xi \in \ell_c$. We fix an integer $N \geq 1$, which will be chosen in the proof of the theorem. We define $wT \ov{\mathrm{def}}{=} (w_pT_p)_{p \in \Z}$ with $w_p = (1-\tfrac{|p|}{N})_+$, and $T^{(\nu)} \ov{\mathrm{def}}{=} (y^{\nu p}T_p)_{p \in \Z}$ for $\nu \in \{0,1\}$. For any sequence $\xi$ in $\cal{K}_0$ let $D_y\xi \ov{\mathrm{def}}{=} (y^l\xi_l)_{l \in \Z}$. Since $y^{\nu l}T_{l-m}\xi_m = y^{\nu(l-m)}T_{l-m}y^{\nu m}\xi_m$, we have
\begin{equation}
\label{vn:eq-conjugation}
 D_y^\nu(T * \xi) = T^{(\nu)} * (D_y^\nu\xi) \quad (\xi \in \ell_c,\ \nu \in \{0,1\}) .
\end{equation}
This is an identity between sequences, without any condition of boundedness.

\begin{lemma}
\label{vn:lem-convolution}
Let $G \co \R \to \B(\cal{K}_0)$ be strongly continuous with $\sup_{u \in \R}\|G(u)\| \leq m_0$, let $g \co \R \to \Cbb$ be continuous with $|g| \leq c_0h$ for some $c_0 \geq 0$, and put $T_p \ov{\mathrm{def}}{=} \int_{\R}g(u)\e^{-\i pku}G(u)\d u$ for $p \in \Z$.
\begin{enumerate}
\item The family $T$ is a convolutor of norm at most $c_0m_0$.
\item If an arbitrary family $T'$ in $\B(\cal{K}_0)$ is a convolutor of norm at most $C$, then so is $wT'$. Moreover $\xi \mapsto (wT') * \xi$ maps $\ell_c$ into $\ell_c$ and extends to a bounded operator on $\ell^2$ of norm at most $C$.
\item If $g = h$ and if $G(u)$ is selfadjoint for any $u \in \R$, then the operator on $\ell^2$ given by $wT$ is selfadjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $\xi \in \ell_c$ and put $\xi(u) \ov{\mathrm{def}}{=} \sum_{m \in \Z}\e^{\i mku}\xi_m$, a finite sum, and $f(u) \ov{\mathrm{def}}{=} \tfrac{g(u)}{h(u)}G(u)\xi(u)$ for $u \in \R$. Since $h > 0$ on $\R$, the function $f$ is norm continuous, and $\|f(u)\| \leq c_0m_0\|\xi(u)\|$ is bounded. By definition
\[
 (T * \xi)_l = \sum_{m \in \Z}\int_{\R}g(u)\e^{-\i(l-m)ku}G(u)\xi_m\d u = \int_{\R}h(u)\e^{-\i lku}f(u)\d u .
\]
Lemma~\ref{vn:lem-bessel} and \eqref{vn:eq-orth} give
\begin{align*}
 \|T * \xi\|^2 &\leq \int_{\R}h(u)\|f(u)\|^2\d u \leq c_0^2m_0^2\int_{\R}h(u)\|\xi(u)\|^2\d u\\
 &= c_0^2m_0^2\sum_{m,m' \in \Z}\la\xi_m,\xi_{m'}\ra\int_{\R}h(u)\e^{\i(m-m')ku}\d u = c_0^2m_0^2\|\xi\|^2 .
\end{align*}

2. The family $wT'$ is finitely supported, hence $(wT') * \xi \in \ell_c$ for $\xi \in \ell_c$. For $t \in \R$ let $(U_t\xi)_l \ov{\mathrm{def}}{=} \e^{\i lt}\xi_l$. We have $\Theta_N \geq 0$ and $\int_0^{2\pi}\Theta_N(t)\e^{\i pt}\d t = w_p$ for $p \in \Z$. In particular $\int_0^{2\pi}\Theta_N(t)\d t = 1$. For $\xi,\eta \in \ell_c$ all the following sums are finite, and
\begin{align*}
 \la(wT') * \xi,\eta\ra
 &= \sum_{l,m \in \Z}w_{l-m}\la T'_{l-m}\xi_m,\eta_l\ra
 = \int_0^{2\pi}\Theta_N(t)\sum_{l,m \in \Z}\e^{\i(l-m)t}\la T'_{l-m}\xi_m,\eta_l\ra\d t\\
 &= \int_0^{2\pi}\Theta_N(t)\la T' * (U_{-t}\xi),U_{-t}\eta\ra\d t .
\end{align*}
Hence $|\la(wT') * \xi,\eta\ra| \leq C\|\xi\|\|\eta\|$. Taking $\eta = (wT') * \xi$ gives the estimate on $\ell_c$, which is dense in $\ell^2$.

3. For $\eta,\eta' \in \cal{K}_0$ we have
\[
 \la T_p^*\eta,\eta'\ra = \ovl{\la T_p\eta',\eta\ra} = \int_{\R}h(u)\e^{\i pku}\la G(u)\eta,\eta'\ra\d u = \la T_{-p}\eta,\eta'\ra .
\]
Hence $(w_pT_p)^* = w_{-p}T_{-p}$, and for $\xi,\eta \in \ell_c$
\[
 \la(wT) * \xi,\eta\ra = \sum_{l,m \in \Z}\la\xi_m,(w_{l-m}T_{l-m})^*\eta_l\ra = \sum_{m \in \Z}\Big\la\xi_m,\sum_{l \in \Z}w_{m-l}T_{m-l}\eta_l\Big\ra = \la\xi,(wT) * \eta\ra .
\]
Since $\ell_c$ is dense in $\ell^2$, the bounded operator given by $wT$ is selfadjoint.
\end{proof}

\begin{proof}[of Theorem~\ref{vn:thm-regular}]
The constant $C^{\mathrm{inv}}_{k,\Lambda}$ is nondecreasing in $\Lambda$, hence $C^{\mathrm{inv}}_{k,\Lambda} \leq C^{\mathrm{inv}}_{k,\Lambda+1} \leq C_{k,\Lambda}$, and it suffices to prove the first inequality. If $\delta > 1$, then $E \leq 2 \leq 2k^2 \leq C^{\mathrm{inv}}_{k,\Lambda}\sqrt\delta$, since $R(\sigma_j)$ and $\sigma_j$ are states.

\emph{Step 1: reduction to a faithful mean.} Let $e$ be the support of $\varphi$. We use the state $\psi$, its support $p$, the projection $\mathbf{q} = 1 \ot p$, the channel $R_{\mathbf{q}}$ and the restrictions $\varphi_p$, $\psi_p$ and $\rho_{j,p}$ to $p\cal{M}p$ of the proof of Proposition~\ref{vn:prop-corner}. We have $e \leq p$ since $\varphi \leq 2\psi$, and the data $(p\cal{M}p,(\rho_{j,p})_{j=1}^k,R_{\mathbf{q}})$ have the same numbers $\delta$ and $E$ as the initial data. Since $\rho_j \leq k\varphi$, the states $\rho_j$ and $\varphi$ vanish on $1-e$. By the Cauchy--Schwarz inequality, as in Lemma~\ref{vn:lem-carried}, part 1, $\rho_j(x) = \rho_j(xe)$ and $\varphi(x) = \varphi(xe)$ for any $x \in \cal{M}$. Put $x_e \ov{\mathrm{def}}{=} ex_0e \in e\cal{M}e \subset p\cal{M}p$. For $x \in p\cal{M}p$ we obtain
\begin{equation}
\label{vn:eq-corner-derivative}
 \rho_{j_0,p}(x) = \rho_{j_0}(xe) \ov{\eqref{vn:eq-regular-label}}{=} \varphi(xex_0) = \varphi(xex_0e) = \varphi_p(xx_e) ,\qquad \|x_e\| \leq \Lambda .
\end{equation}
If $e = p$, then $\varphi_p$ is faithful, and by \eqref{vn:eq-corner-derivative} the hypothesis \eqref{vn:eq-regular-label} holds for these data with the element $x_e$.

Suppose that $e \neq p$. Since $\psi_p$ is faithful, $\psi(p-e) > 0$, and
\[
 \psi'(x) \ov{\mathrm{def}}{=} \frac{\psi((p-e)x(p-e))}{\psi(p-e)} \quad (x \in p\cal{M}p)
\]
defines a normal state on $p\cal{M}p$ with $\psi'(x) = \psi'(x(p-e))$ for any $x \in p\cal{M}p$. For $0 < \epsilon < 1$ and $1 \leq j \leq k$ put $\rho_j^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\rho_{j,p}+\epsilon\psi'$. These states have the mean $\varphi^\epsilon = (1-\epsilon)\varphi_p+\epsilon\psi'$. It is faithful. Indeed, let $x \geq 0$ in $p\cal{M}p$ with $\varphi^\epsilon(x) = 0$. Then $\varphi(exe) = 0$ and $\psi((p-e)x(p-e)) = 0$, hence $exe = 0$ and $(p-e)x(p-e) = 0$, so that $x^{\frac12}e = 0$ and $x^{\frac12}(p-e) = 0$, and $x = 0$. Put
\[
 x_0^\epsilon \ov{\mathrm{def}}{=} x_e+(p-e) \in p\cal{M}p .
\]
This element is block diagonal for $p = e+(p-e)$, hence $\|x_0^\epsilon\| = \max(\|x_e\|,1) \leq \Lambda$, since $\Lambda \geq 1$. For $x \in p\cal{M}p$ we have $\varphi_p(x(p-e)) = \varphi_p(x(p-e)e) = 0$ and $\psi'(xx_e) = \psi'(xx_e(p-e)) = 0$. With \eqref{vn:eq-corner-derivative} we get
\[
 \varphi^\epsilon(xx_0^\epsilon) = (1-\epsilon)\varphi_p(xx_e)+\epsilon\psi'(x(p-e)) = (1-\epsilon)\rho_{j_0,p}(x)+\epsilon\psi'(x) = \rho_{j_0}^\epsilon(x) .
\]
Thus \eqref{vn:eq-regular-label} holds for the states $\rho_1^\epsilon,\ldots,\rho_k^\epsilon$ with the same $\Lambda$. Let $D^\epsilon,B^\epsilon,\sigma_j^\epsilon$ be the functionals attached to these states by Remark~\ref{rem:binary-general}, and let $\delta^\epsilon,E^\epsilon$ be the numbers of the data $(p\cal{M}p,(\rho_j^\epsilon)_{j=1}^k,R_{\mathbf{q}})$. Since $\|\rho_j^\epsilon-\rho_{j,p}\| = \epsilon\|\psi'-\rho_{j,p}\| \leq 2\epsilon$, the third part of Lemma~\ref{inj:lem:slices}, whose proof uses only the first part of the same lemma, the definition of the coding and Remark~\ref{rem:binary-general}, shows for the algebra $p\cal{M}p$ that $D^\epsilon$, $B^\epsilon$ and $\sigma_j^\epsilon$ are at distance at most $2\epsilon$ from the functionals attached to $\rho_{1,p},\ldots,\rho_{k,p}$. The map $x \mapsto \|R_{\mathbf{q}}(x)-x\|$ is $2$-Lipschitz, hence $|\delta^\epsilon-\delta| \leq 4\epsilon$ and $|E^\epsilon-E| \leq 4\epsilon$. If the estimate holds for data with a faithful mean, we obtain $E-4\epsilon \leq C^{\mathrm{inv}}_{k,\Lambda}\sqrt{\delta+4\epsilon}$, and we let $\epsilon \to 0^+$.

From now on we suppose that $\varphi$ is faithful and that $\delta \leq 1$. We use the density $h = h^1$, and as in Subsection~\ref{subsec:regular} we put $\Upsilon = 1+\tfrac{s(\Lambda+\frac k2)}{2k}$.

\emph{Step 2: the convolution equation.} Fix a pair $a \neq b$ with $j_0 \in \{a,b\}$, put $d \ov{\mathrm{def}}{=} d_{ab}$, so that $|d| \geq 2k$, and let $\nu \ov{\mathrm{def}}{=} 0$ if $b = j_0$ and $\nu \ov{\mathrm{def}}{=} 1$ if $a = j_0$. Let $(Z_l)_{l \in I_0}$ be the triple of coefficients of $V(u)_{ab}$, let $Z_l = 0$ for $|l| \geq 2$, and put
\begin{align*}
 \xi_l &\ov{\mathrm{def}}{=} Z_l\Omega ,& \chi_l &\ov{\mathrm{def}}{=} \frac1d\Delta^1_{ab,l}\Omega ,\\
 S_p &\ov{\mathrm{def}}{=} \frac1d\pi_0(J_{a,p}) ,& T_p &\ov{\mathrm{def}}{=} -\frac1dy^{-p}\pi'\big(\gamma(\widetilde J_{b,p})\big)
\end{align*}
for $l,p \in \Z$. Then $\xi \in \ell_c$. By \eqref{vn:eq-shift}, $Z_mJ_{b,l-m}\Omega = y^{-(l-m)}\pi'(\gamma(\widetilde J_{b,l-m}))\xi_m$. The equations \eqref{vn:eq-fourier} for $\theta = 1$ and all $l \in \Z$, applied to $\Omega$ and divided by $d$, therefore read
\begin{equation}
\label{vn:eq-convolution-equation}
 \chi = \xi-S * \xi-T * \xi .
\end{equation}
Moreover Proposition~\ref{vn:prop-fourier} and $L_1(l) \leq L(l)$ give
\begin{equation}
\label{vn:eq-chi-bound}
 \|\chi_l\| = \frac{1}{|d|}\|\Delta^1_{ab,l}\|_\varphi \leq \frac{L(l)}{2k}\sqrt\delta \quad (l \in \Z) .
\end{equation}
Since $S_p \in \pi_0(\cal{M})$ and $T_{p'} \in \pi'(\cal{M}') \subset \pi_0(\cal{M})'$, we have $S_pT_{p'} = T_{p'}S_p$ for all $p,p' \in \Z$.

\emph{Step 3: the four convolutors.} We claim that the families $S^{(0)}$, $S^{(\nu)}$, $T^{(\nu)}$ and $T^{(1)}$ are convolutors of norm at most
\begin{equation}
\label{vn:eq-Upsilon}
 \frac14 ,\qquad \Upsilon-1 ,\qquad \Upsilon \qquad\text{and}\qquad \frac s4
\end{equation}
respectively. We apply the first part of Lemma~\ref{vn:lem-convolution} each time. By \eqref{vn:eq-J} and Lemma~\ref{vn:lem-integral}, part 3, $S_p = \tfrac1d\int_{\R}h(u)\e^{-\i pku}\pi_0(J_a(u))\d u$, and $\|J_a(u)\| \leq \tfrac k2$. Hence $S^{(0)} = S$ has norm at most $\tfrac{k}{2|d|} \leq \tfrac14$. By \eqref{vn:eq-shift-integral},
\[
 y^pT_p = -\frac1d\int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\pi'\big(\gamma(J_b(u))\big)\d u ,
\]
where $|h(u-\tfrac{\i}{2})| \leq sh(u)$ by \eqref{vn:eq-stheta} and $\|\pi'(\gamma(J_b(u)))\| \leq \tfrac k2$. Hence $T^{(1)}$ has norm at most $\tfrac{sk}{2|d|} \leq \tfrac s4$. These two bounds do not use the hypothesis on $j_0$.

Let $\nu = 0$, that is $b = j_0$. Then $S^{(0)}$ has norm at most $\tfrac14 = \tfrac{k/2}{2k} \leq \Upsilon-1$. By \eqref{vn:eq-regular-right},
\[
 T_p = -\frac1d\int_{\R}h(u)\e^{-\i pku}\pi'\big(\gamma(\sigma_u^\varphi(x_\circ^*))\big)\d u ,
\]
and by Lemma~\ref{vn:lem-regular-shift}, part 1, $T^{(0)} = T$ has norm at most $\tfrac{\Lambda+k/2}{|d|} \leq \Upsilon-1 \leq \Upsilon$.

Let $\nu = 1$, that is $a = j_0$. By \eqref{vn:eq-regular-left},
\[
 y^pS_p = \frac1d\int_{\R}h(u-\tfrac{\i}{2})\e^{-\i pku}\pi_0\big(\sigma_u^\varphi(x_\circ)\big)\d u ,
\]
and as before $S^{(1)}$ has norm at most $\tfrac{s(\Lambda+k/2)}{|d|} \leq \Upsilon-1$. Moreover $T^{(1)}$ has norm at most $\tfrac s4 < 1 \leq \Upsilon$. This proves \eqref{vn:eq-Upsilon}. If $\nu = 1$, the label $b$ is arbitrary and nothing is claimed about $T = T^{(0)}$, which need not be a convolutor.

\emph{Step 4: Fej\'er truncation.} Let
\[
 N \ov{\mathrm{def}}{=} \max\big\{2,\lceil8\sqrt3 y^2\Upsilon\|p_3\|_\Upsilon\rceil\big\} .
\]
For $\nu' \in \{0,1\}$ the families $wS^{(\nu')}$ and $wT^{(\nu')}$ have finite support. For a finitely supported family $T' = (T'_p)_{p \in \Z}$ the finite sums $\sum_{p \in \Z}T'_p\xi_{l-p}$, $l \in \Z$, make sense for any $\xi \in \ell^2$ and define a bounded operator on $\ell^2$ of norm at most $\sum_{p \in \Z}\|T'_p\|$, which extends the convolution with $T'$ from $\ell_c$. We denote by $\mathsf{S}_{\nu'}$ and $\mathsf{T}_{\nu'}$ the operators given in this way by $wS^{(\nu')}$ and $wT^{(\nu')}$. They map $\ell_c$ into $\ell_c$. By \eqref{vn:eq-Upsilon} and the second part of Lemma~\ref{vn:lem-convolution},
\begin{equation}
\label{vn:eq-truncated-bounds}
 \|\mathsf{S}_0\| \leq \frac14 ,\qquad \|\mathsf{S}_\nu\| \leq \Upsilon-1 ,\qquad \|\mathsf{T}_\nu\| \leq \Upsilon ,\qquad \|\mathsf{T}_1\| \leq \frac s4 ,
\end{equation}
and $\mathsf{S}_0$ is selfadjoint by the third part of that lemma, since $d$ is real and the operators $\pi_0(J_a(u))$ are selfadjoint. If $\nu = 1$, the operator $\mathsf{T}_0$ is bounded because $wT$ is finitely supported, but we have no uniform bound for its norm and we shall use none. If $\nu = 0$, the same holds for $\mathsf{S}_1$, which does not occur in Step 5. For $\nu' \in \{0,1\}$ the operators $\mathsf{S}_{\nu'}$ and $\mathsf{T}_{\nu'}$ commute. Indeed, for $\xi' \in \ell^2$ and $l \in \Z$,
\begin{align*}
 (\mathsf{S}_{\nu'}\mathsf{T}_{\nu'}\xi')_l
 &= \sum_{p,p' \in \Z}w_pw_{p'}y^{\nu'(p+p')}S_pT_{p'}\xi'_{l-p-p'}\\
 &= \sum_{p,p' \in \Z}w_pw_{p'}y^{\nu'(p+p')}T_{p'}S_p\xi'_{l-p-p'} = (\mathsf{T}_{\nu'}\mathsf{S}_{\nu'}\xi')_l ,
\end{align*}
where the sums are finite. By \eqref{vn:eq-conjugation}, applied to the families $wS$ and $wT$,
\begin{equation}
\label{vn:eq-truncated-conjugation}
 D_y\mathsf{S}_0\xi' = \mathsf{S}_1D_y\xi' ,\qquad D_y\mathsf{T}_0\xi' = \mathsf{T}_1D_y\xi' \quad (\xi' \in \ell_c) .
\end{equation}

Put $q_N \ov{\mathrm{def}}{=} \xi-\mathsf{S}_0\xi-\mathsf{T}_0\xi \in \ell_c$ and $(w \odot \chi)_l \ov{\mathrm{def}}{=} w_l\chi_l$. We claim that
\begin{equation}
\label{vn:eq-fejer-error}
 \|D_y^\nu(q_N-w \odot \chi)\| \leq \frac{2\sqrt3\Upsilon}{N}\|D_y^\nu\xi\| .
\end{equation}
Since $\xi_m = 0$ for $m \notin I_0$, \eqref{vn:eq-convolution-equation} gives for $l \in \Z$
\[
 (q_N-w \odot \chi)_l = (1-w_l)\xi_l+\sum_{m \in I_0}(w_l-w_{l-m})(S_{l-m}+T_{l-m})\xi_m .
\]
Let $\mathsf{I} = (\mathsf{I}_p)_{p \in \Z}$ be the family with $\mathsf{I}_0 = 1$ and $\mathsf{I}_p = 0$ for $p \neq 0$, so that $\mathsf{I} * \xi' = \xi'$ for any $\xi' \in \ell_c$. Since $w_0 = 1$, we have $(1-w_l)\xi_l = -\sum_{m \in I_0}(w_l-w_{l-m})\mathsf{I}_{l-m}\xi_m$. Multiplying by $y^{\nu l} = y^{\nu(l-m)}y^{\nu m}$ we get
\[
 \big(D_y^\nu(q_N-w \odot \chi)\big)_l = \sum_{m \in I_0}(w_l-w_{l-m})\Big(\big(S^{(\nu)}+T^{(\nu)}-\mathsf{I}\big) * (\delta_m \ot y^{\nu m}\xi_m)\Big)_l ,
\]
where $\delta_m \ot \eta \in \ell_c$ is the sequence with $\eta$ at the place $m$ and zero elsewhere. For $m \in I_0$ and $l \in \Z$ we have $|w_l-w_{l-m}| \leq \tfrac{|m|}{N} \leq \tfrac1N$. By \eqref{vn:eq-Upsilon} the family $S^{(\nu)}+T^{(\nu)}-\mathsf{I}$ is a convolutor of norm at most $(\Upsilon-1)+\Upsilon+1 = 2\Upsilon$. Hence the $m$th term of the sum is a sequence of norm at most $\tfrac{2\Upsilon}{N}\|y^{\nu m}\xi_m\|$ in $\ell^2$. Summing over the three elements $m$ of $I_0$ and using the Cauchy--Schwarz inequality we obtain \eqref{vn:eq-fejer-error}.

\emph{Step 5: inversion.} The bounded operators $\mathsf{S}_0$ and $\mathsf{T}_0$ on $\ell^2$ commute, so that \eqref{eq:poly-identity} gives
\begin{equation}
\label{vn:eq-inversion}
 \xi = p_1(\mathsf{S}_0)\xi+p_2(\mathsf{T}_0)\xi+p_3(\mathsf{S}_0,\mathsf{T}_0)q_N .
\end{equation}
All the vectors in this identity belong to $\ell_c$. Let $P_{I_0}$ be the projection of $\ell^2$ onto the sequences supported in $I_0$, so that $P_{I_0}\xi = \xi$. We estimate the three terms after applying $P_{I_0}$. For $\eta \in \ell_c$ and $\nu' \in \{0,1\}$ we have $\|P_{I_0}D_y^{-\nu'}\eta\| \leq y\|\eta\|$, and $\|D_y^{\nu'}\xi\| \leq y\|\xi\|$, since only the coordinates $l \in I_0$ occur and $y \geq 1$.

Lemma~\ref{lem:binomial} holds for operators on any Hilbert space. Since $\mathsf{S}_0$ is selfadjoint and $\|\mathsf{S}_0\| \leq \tfrac14$, it gives $\|p_1(\mathsf{S}_0)\xi\| \leq 0.99^{m_\star}\|\xi\| \leq \tfrac14\|\xi\|$. By \eqref{vn:eq-truncated-conjugation}, $p_2(\mathsf{T}_0)\xi = D_y^{-1}p_2(\mathsf{T}_1)D_y\xi$. As $\|\mathsf{T}_1\| \leq \tfrac s4$, Lemma~\ref{lem:binomial} and the choice of $m_\star$ give $\|p_2(\mathsf{T}_1)\| \leq (\tfrac23)^{m_\star} \leq \tfrac{1}{4y^2}$, hence
\[
 \|P_{I_0}p_2(\mathsf{T}_0)\xi\| \leq y \cdot \frac{1}{4y^2} \cdot \|D_y\xi\| \leq \frac14\|\xi\| .
\]
Applying \eqref{vn:eq-truncated-conjugation} to each monomial if $\nu = 1$, we have $p_3(\mathsf{S}_0,\mathsf{T}_0)q_N = D_y^{-\nu}p_3(\mathsf{S}_\nu,\mathsf{T}_\nu)D_y^\nu q_N$. The operators $\mathsf{S}_\nu$ and $\mathsf{T}_\nu$ commute and have norm at most $\Upsilon$ by \eqref{vn:eq-truncated-bounds}. Hence $\|p_3(\mathsf{S}_\nu,\mathsf{T}_\nu)\| \leq \|p_3\|_\Upsilon$, and \eqref{vn:eq-fejer-error} gives
\[
 \|P_{I_0}p_3(\mathsf{S}_0,\mathsf{T}_0)q_N\| \leq y\|p_3\|_\Upsilon\|D_y^\nu q_N\|
 \leq y\|p_3\|_\Upsilon\Big(\|D_y^\nu(w \odot \chi)\|+\frac{2\sqrt3\Upsilon y}{N}\|\xi\|\Big) .
\]
By the choice of $N$ we have $\tfrac{2\sqrt3\Upsilon y^2\|p_3\|_\Upsilon}{N} \leq \tfrac14$. Applying $P_{I_0}$ to \eqref{vn:eq-inversion} we get
\[
 \|\xi\| \leq \frac14\|\xi\|+\frac14\|\xi\|+y\|p_3\|_\Upsilon\|D_y^\nu(w \odot \chi)\|+\frac14\|\xi\| .
\]
Here $\|\xi\| < \infty$. Since $0 \leq w_l \leq 1$ and $w_l = 0$ for $|l| \geq N$, and since $L(l)$ is nondecreasing in $|l|$, \eqref{vn:eq-chi-bound} gives
\[
 \|\xi\| \leq 4y\|p_3\|_\Upsilon\Big(\sum_{|l| < N}y^{2\nu l}\|\chi_l\|^2\Big)^{\frac12}
 \leq \frac{4y\|p_3\|_\Upsilon\sqrt{2N-1}y^{N-1}L(N-1)}{2k}\sqrt\delta = \beta_{k,\Lambda}\sqrt\delta .
\]

\emph{Step 6: conclusion.} We have $\|Z_l\|_\varphi = \|\xi_l\| \leq \|\xi\| \leq \beta_{k,\Lambda}\sqrt\delta$ for $l \in I_0$. For the pairs $(a,j_0)$ with $a \neq j_0$ we have $Z_1 = V_a^+$ and $Z_{-1} = V_{j_0}^-$, and for the pairs $(j_0,b)$ with $b \neq j_0$ we have $Z_1 = V_{j_0}^+$ and $Z_{-1} = V_b^-$. Since $k \geq 2$, both kinds of pairs exist, and $\|V_a^+\|_\varphi \leq F$ and $\|V_b^-\|_\varphi \leq F$ for $1 \leq a,b \leq k$, with $F \ov{\mathrm{def}}{=} \beta_{k,\Lambda}\sqrt\delta$. By Proposition~\ref{vn:prop-blocks}, the hypothesis of Proposition~\ref{vn:prop-reconstruction} holds with $\epsi = \cal{D}(F)$. The number $\cal{D}(F)$ is the sum of a multiple of $F$ and of a multiple of $\sqrt\delta$, so that $\cal{D}(\beta_{k,\Lambda}\sqrt\delta) = \cal{D}(\beta_{k,\Lambda})|_{\delta=1}\sqrt\delta$. As $\delta \leq \sqrt\delta$, we conclude that
\[
 E \leq \Big(c\lambda+2k^2+2N_k(k+\lambda M+2k^2)\cal{D}(\beta_{k,\Lambda})|_{\delta=1}\Big)\sqrt\delta = C^{\mathrm{inv}}_{k,\Lambda}\sqrt\delta .
\]
\end{proof}

\begin{remark}
\label{vn:rem-regular}
\normalfont
1. Comparison with the matrix case. For data with a faithful mean the constant $C^{\mathrm{inv}}_{k,\Lambda}$ is the one obtained for an invertible mean in Step 5 of the proof of Theorem~\ref{thm:regular}. For a mean which is not faithful, the state $\psi'$ is carried by $p-e$, so that \eqref{vn:eq-regular-label} is preserved with the same $\Lambda$. The regularisation by $\tfrac{I_n}{n}$ in the matrix case replaces $\Lambda$ by $\Lambda+1$ and leads to $C_{k,\Lambda}$. Thus Theorem~\ref{vn:thm-regular} is more precise than Theorem~\ref{thm:regular} for singular matrices $\varphi$. The state $\psi_p$ used in the proof of Proposition~\ref{vn:prop-corner} is not suitable here, because the state $(1-\epsilon)\rho_{j_0,p}+\epsilon\psi_p$ need not have a bounded derivative with respect to $(1-\epsilon)\varphi_p+\epsilon\psi_p$. Here is an example with $k = 2$ and $j_0 = 1$. Let $\cal{M} = \B(H)$, where $H$ has an orthonormal basis $(f_i)_{i \geq 1}$. We denote a normal state and its density by the same letter. Let $\omega$ be the state with $\omega f_i = 2^{-i}f_i$ for $i \geq 1$, let $\zeta_1$ and $\zeta_2$ be the unit vectors proportional to $\sum_{i \text{ even}}\tfrac1if_i$ and to $\sum_{i \text{ odd}}\tfrac1if_i$, let $\cal{Y}$ be their span, let $\rho_j$ be the vector state of $\zeta_j$ and let $R$ be the channel $\nu \mapsto \nu(1)\tau \ot \omega$. A vector $\sum_i\alpha_if_i$ in the range of $\omega$ satisfies $\sum_i4^i|\alpha_i|^2 < \infty$, so that $\omega(H) \cap \cal{Y} = \{0\}$. We have $\rho_1 = x_0\varphi$ with $x_0 = 2\rho_1$ and $\|x_0\| = 2$. Here $\Tr_1R(D) = \omega$, $\psi = \tfrac12(\varphi+\omega)$ and $p = 1$. Let $0 < \epsilon < 1$. Put $\varphi^\epsilon \ov{\mathrm{def}}{=} (1-\epsilon)\varphi+\epsilon\psi = (1-\tfrac\epsilon2)\varphi+\tfrac\epsilon2\omega$ and suppose that $(1-\epsilon)\rho_1+\epsilon\psi = x\varphi^\epsilon$ with $x \in \cal{M}$. Then $(x-1)\varphi^\epsilon = (1-\epsilon)(\rho_1-\varphi) = \tfrac{1-\epsilon}{2}(\rho_1-\rho_2)$. Taking adjoints and applying both sides to $\zeta_1$ we get $\varphi^\epsilon\eta = \zeta_1$ with $\eta \ov{\mathrm{def}}{=} \tfrac{2}{1-\epsilon}(x-1)^*\zeta_1$. Hence $\tfrac\epsilon2\omega\eta = \zeta_1-(1-\tfrac\epsilon2)\varphi\eta$ belongs to $\omega(H) \cap \cal{Y}$, so that $\omega\eta = 0$ and $\eta = 0$, which contradicts $\varphi^\epsilon\eta = \zeta_1$. For this reason Proposition~\ref{vn:prop-corner} cannot be applied directly.

2. The other label. If $\cal{M} = \M_n$ and $\varphi$ is invertible, then all the families of the proof are convolutors, but for the pairs $(j_0,b)$ the norm of $T$ depends on $\|\varphi^{-1}\rho_b\|$. The proof above does not use this norm. The unweighted right convolution enters only through finite sums, and its polynomials are estimated after the conjugation by $D_y$ in \eqref{vn:eq-truncated-conjugation}. This is what allows a label $b$ for which $u \mapsto \sigma_u^\varphi(X_b)$ has no bounded extension to a strip. Here is an example with $k \geq 3$ in which $T$ is not a convolutor. Let $\cal{M} = \B(H)$, where $H$ has an orthonormal basis $(f_i)_{i \geq 0}$, let $\varphi$ be the state with the density $(1-\e^{-k})\diag(\e^{-ki})_{i \geq 0}$ and let $X$ be the matrix with the entries $X_{ii} = 1$ and $X_{ii'} = \tfrac{1}{4(i-i')^2}$ for $i \neq i'$. Since $\sum_{p \neq 0}\tfrac{1}{4p^2} = \tfrac{\pi^2}{12} < 1$, the matrix $X$ defines a selfadjoint element of $\cal{M}$ with $0 \leq X \leq 2$ and $\varphi(X) = 1$. Let $b \neq j_0$ and consider the states $\rho_1,\ldots,\rho_k$ with mean $\varphi$ given by $X_{j_0} = 1$, $X_b = X$ and $X_j = \tfrac{k-1-X}{k-2}$ for $j \notin \{j_0,b\}$. Then $\rho_{j_0} = \varphi$ is regular. The entry $(i,i')$ of $\sigma_u^\varphi(X)$ is $\e^{\i(i'-i)ku}X_{ii'}$, and \eqref{vn:eq-orth} shows that for $p \neq 0$ the matrix $J_{b,p}$ has the entries $\tfrac{1}{4p^2}$ at the places $(i,i')$ with $i'-i = p$ and zero elsewhere, so that $\|J_{b,p}\| = \tfrac{1}{4p^2}$. Moreover $\Delta_\varphi^{\frac12}J_{b,p}\Omega = \e^{\frac{pk}{2}}J_{b,p}\Omega = y^pJ_{b,p}\Omega$, hence $\widetilde J_{b,p} = J_{b,p}$ by \eqref{vn:eq-shift-vector}. By \eqref{vn:eq-dilation} we have $\|b'\xi\| = \|V(1 \ot b')(e_1 \ot \xi)\| = \|(1 \ot \pi'(b'))V(e_1 \ot \xi)\| \leq \|\pi'(b')\|\|\xi\|$ for $b' \in \cal{M}'$ and $\xi \in \cal{H}_\varphi$, so that $\pi'$ is isometric. Therefore, for the pair $(j_0,b)$ and $d = d_{j_0b}$, we have $\|T_p\| = \tfrac{1}{|d|}y^{-p}\tfrac{1}{4p^2}$ for $p \neq 0$, which is unbounded as $p \to -\infty$, whereas a convolutor of norm at most $C$ satisfies $\|T_p\| \leq C$ for any $p \in \Z$.

3. Invariant labels. Suppose that $\varphi$ is faithful. If $\rho_{j_0}$ satisfies \eqref{vn:eq-invariant-label}, then $\sigma_u^\varphi(X_{j_0}) = X_{j_0}$ for $u \in \R$ by Step 2 of the proof of Proposition~\ref{vn:prop-commuting}, and the constant function $F = X_{j_0}$ satisfies the third assertion of Lemma~\ref{vn:lem-derivative}. Thus \eqref{vn:eq-regular-label} holds with $x_0 = X_{j_0}$ and $\Lambda = k$. Proposition~\ref{vn:prop-commuting} gives a much smaller constant in this case.

4. Bounded modular frequencies. Suppose that $\varphi$ is faithful and that $X_{j_0}\Omega$ belongs to the range of the spectral projection of $\log\Delta_\varphi$ for an interval $(-\infty,\omega_0]$ with $\omega_0 \geq 0$. Then \eqref{vn:eq-regular-label} holds with $\Lambda = k\e^{\frac{\omega_0}{2}}$. Indeed $v(z) = \Delta_\varphi^{\i z}X_{j_0}\Omega$ is defined for $\Im z \leq 0$, with $\|v(z)\| \leq \e^{\omega_0|\Im z|}\|X_{j_0}\Omega\|$. Let $b',c' \in \cal{M}'$. The function $f(z) \ov{\mathrm{def}}{=} \e^{-\i\omega_0z}\la b'v(z),c'\Omega\ra$ is bounded and continuous on the closed lower half-plane and analytic in its interior, since it is on each strip $-r \leq \Im z \leq 0$ a uniform limit of entire functions, as in the proof of Lemma~\ref{vn:lem-derivative}. On the real line it is bounded by $k\|b'\Omega\|\|c'\Omega\|$. For $\epsilon > 0$ the maximum principle on large half-discs, applied to $\tfrac{f(z)}{1+\i\epsilon z}$, and the limit $\epsilon \to 0^+$ give the same bound on the lower half-plane. At $z = -\tfrac{\i}{2}$ this gives $|\la b'\Delta_\varphi^{\frac12}X_{j_0}\Omega,c'\Omega\ra| \leq k\e^{\frac{\omega_0}{2}}\|b'\Omega\|\|c'\Omega\|$. As in the proof of Lemma~\ref{vn:lem-derivative}, there is $x_0 \in \cal{M}$ with $\|x_0\| \leq k\e^{\frac{\omega_0}{2}}$ and $x_0\Omega = \Delta_\varphi^{\frac12}X_{j_0}\Omega$, which is the second assertion of that lemma. This is the analogue of Remark~\ref{rem:regular-examples}, part 2.

5. Existence. For any faithful normal state $\varphi$ on $\cal{M}$ there are many experiments with mean $\varphi$ and a regular label. Let $a \in \cal{M}$ with $0 \leq a \leq k$ and $\varphi(a) = 1$, let $\omega_0 > 0$, let $f \geq 0$ be a continuous integrable function on $\R$ with $\int_{\R}f = 1$ whose Fourier transform has a compact support contained in $[-\omega_0,\omega_0]$, and put $X_1 \ov{\mathrm{def}}{=} \int_{\R}f(u)\sigma_u^\varphi(a)\d u$ and $X_j \ov{\mathrm{def}}{=} \tfrac{k-X_1}{k-1}$ for $2 \leq j \leq k$. Then $0 \leq X_j \leq k$, $\varphi(X_j) = 1$ and $\sum_{j=1}^kX_j = k$, so that the functionals $\rho_j(x) \ov{\mathrm{def}}{=} \la xJ_\varphi X_jJ_\varphi\Omega,\Omega\ra$ are normal states with mean $\varphi$. The vector $X_1\Omega$ is the image of $a\Omega$ under the function of $\log\Delta_\varphi$ given by the Fourier transform of $f$, and the preceding part applies to $j_0 = 1$. If $\cal{M} \neq \Cbb$, we obtain in this way states $\rho_1 \neq \varphi$. Indeed, let $e' \in \cal{M}$ be a projection different from $0$ and $1$ and take $a \ov{\mathrm{def}}{=} 1+e'-\varphi(e')$, so that $0 \leq a \leq 2 \leq k$, $\varphi(a) = 1$ and $a \neq 1$. For $r > 0$ replace $f$ by $f_r(u) \ov{\mathrm{def}}{=} rf(ru)$, whose Fourier transform has its support in $[-r\omega_0,r\omega_0]$. Then $X_1\Omega = \int_{\R}rf(ru)\Delta_\varphi^{\i u}a\Omega\d u = \int_{\R}f(u)\Delta_\varphi^{\i\frac ur}a\Omega\d u$ tends to $a\Omega \neq \Omega$ as $r \to \infty$ by dominated convergence. Hence $X_1 \neq 1$ for $r$ large, and $\rho_1 \neq \varphi$ by the uniqueness in Lemma~\ref{lem:binary-standard}, part 1. If the centralizer of $\varphi$ is $\Cbb$, then \eqref{vn:eq-invariant-label} holds only if $\rho_{j_0} = \varphi$, whereas \eqref{vn:eq-regular-label} holds for all the states $\rho_1$ obtained in this way.
\end{remark}

\subsection{The injective case by finite approximation}
\label{inj:subsec}

For injective von Neumann algebras there is a short proof of Theorem~\ref{vn:thm-main}, which is independent of the preceding subsections and which transfers the function $\eta_k$ itself. It uses Theorem~\ref{thm:far} only through its statement, together with the approximate factorization (S3) of the identity map through matrix algebras, which characterizes injectivity. The states and their images under the channel are transported simultaneously to one matrix algebra.

Let $k \geq 2$ be an integer, let $\cal{M}$ be a von Neumann algebra and let $\omega_1,\ldots,\omega_k$ be normal states on $\cal{M}$ with average $\varphi \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{j=1}^k\omega_j$. Let $D$, $C$, $B$ and $\sigma_j = \tau \ot \omega_j$ be the normal functionals on $\M_k \ot \cal{M}$ given by \eqref{eq:binary-coding}, as in Remark~\ref{rem:binary-general}. In this subsection we call them the coding of $(\omega_j)_{j=1}^k$. For a channel $R$ on $(\M_k \ot \cal{M})_*$ we put
\begin{equation}
\label{inj:eq:defects}
\delta \ov{\mathrm{def}}{=} \max_{Y \in \{D,B\}}\|R(Y)-Y\| ,
\quad
E \ov{\mathrm{def}}{=} \max_{1 \leq j \leq k}\|R(\sigma_j)-\sigma_j\| .
\end{equation}
For $\cal{M} = \M_n$ these are the numbers of Definition~\ref{def:binary-coding}. For a normal functional $\nu$ on $\M_k \ot \cal{M}$ and $1 \leq a,b \leq k$, the slice $\nu_{ab}$ is the functional on $\cal{M}$ defined by $\nu_{ab}(x) \ov{\mathrm{def}}{=} \nu(e_{ab} \ot x)$ for any $x \in \cal{M}$. It is normal, since $x \mapsto e_{ab} \ot x$ is normal. It need not be positive or selfadjoint when $a \neq b$, even if $\nu$ is a state.

\begin{lemma}
\label{inj:lem:slices}
Let $\cal{M}$ and $\cal{N}$ be von Neumann algebras.
\begin{enumerate}
\item For any normal functional $\nu$ on $\M_k \ot \cal{M}$ we have
\begin{equation}
\label{inj:eq:slices}
\nu = \sum_{a,b=1}^ke_{ba} \ot \nu_{ab}
\quad \text{and} \quad
\max_{1 \leq a,b \leq k}\|\nu_{ab}\| \leq \|\nu\| \leq \sum_{a,b=1}^k\|\nu_{ab}\| .
\end{equation}
For any $\psi \in \cal{M}_*$ and $1 \leq a,b \leq k$ we have $\|e_{ba} \ot \psi\| = \|\psi\|$, and $\|\alpha \ot \psi\| = \|\psi\|$ for any density $\alpha \in \M_k$.
\item Let $\Phi \co \cal{M}_* \to \cal{N}_*$ be a channel, with amplification $\widetilde\Phi \ov{\mathrm{def}}{=} \Id \ot \Phi$ from $(\M_k \ot \cal{M})_*$ to $(\M_k \ot \cal{N})_*$. For any normal functional $\nu$ on $\M_k \ot \cal{M}$ and $1 \leq a,b \leq k$ we have $(\widetilde\Phi(\nu))_{ab} = \Phi(\nu_{ab})$. Moreover $\widetilde\Phi(\alpha \ot \psi) = \alpha \ot \Phi(\psi)$ for any $\alpha \in \M_k$ and $\psi \in \cal{M}_*$. The coding of the normal states $\Phi(\omega_1),\ldots,\Phi(\omega_k)$ on $\cal{N}$ consists of $\widetilde\Phi(D)$, $\widetilde\Phi(C)$, $\widetilde\Phi(B)$ and $\widetilde\Phi(\sigma_j)$ for $1 \leq j \leq k$.
\item Let $\omega'_1,\ldots,\omega'_k$ be normal states on $\cal{M}$ and let $D',C',B',\sigma'_j$ be their coding. Put $\eta \ov{\mathrm{def}}{=} \max_{1 \leq j \leq k}\|\omega_j-\omega'_j\|$. Then the three numbers $\|D-D'\|$, $\|B-B'\|$ and $\max_{1 \leq j \leq k}\|\sigma_j-\sigma'_j\|$ are at most $\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $X = \sum_{a,b=1}^ke_{ab} \ot x_{ab}$ be an element of $\M_k \ot \cal{M}$. By linearity $\nu(X) = \sum_{a,b=1}^k\nu_{ab}(x_{ab})$. For $1 \leq a,b,c,d \leq k$ we have $\Tr(e_{ba}e_{cd}) = \delta_{ac}\delta_{bd}$, hence
\begin{equation}
\label{inj:eq:block}
(e_{ba} \ot \psi)(X) = \sum_{c,d=1}^k\Tr(e_{ba}e_{cd})\psi(x_{cd}) = \psi(x_{ab}) \quad (\psi \in \cal{M}_*) .
\end{equation}
This gives the first formula of \eqref{inj:eq:slices}. Let $\cal{M}$ act on a Hilbert space $H$, let $(u_a)_{1 \leq a \leq k}$ be the canonical basis of $\Cbb^k$ and let $V_a \co H \to \Cbb^k \ot H$ be the isometry $\xi \mapsto u_a \ot \xi$. Then $x_{ab} = V_a^*XV_b$, so that $\|x_{ab}\| \leq \|X\|$. With \eqref{inj:eq:block} we obtain $\|e_{ba} \ot \psi\| \leq \|\psi\|$. Evaluating at $X = e_{ab} \ot x$, whose norm is $\|x\|$, gives the reverse inequality. The same evaluation shows that $|\nu_{ab}(x)| \leq \|\nu\|\|x\|$, and the triangle inequality applied to the first formula of \eqref{inj:eq:slices} gives the last inequality. Let $\alpha$ be a density. Then $\|\alpha \ot \psi\| \leq \|\psi\|$ by Remark~\ref{rem:binary-general}, and $(\alpha \ot \psi)(1 \ot x) = \psi(x)$ gives the reverse inequality.

2. By definition $\widetilde\Phi(\nu) = \nu \circ (\Id_{\M_k} \ot \Phi^\dagger)$. For $x \in \cal{N}$ we have
\[
(\widetilde\Phi(\nu))_{ab}(x) = \nu\big(e_{ab} \ot \Phi^\dagger(x)\big) = \nu_{ab}\big(\Phi^\dagger(x)\big) = \Phi(\nu_{ab})(x) .
\]
For $y \in \M_k$ and $x \in \cal{N}$ we have $\widetilde\Phi(\alpha \ot \psi)(y \ot x) = \Tr(\alpha y)\psi(\Phi^\dagger(x)) = (\alpha \ot \Phi(\psi))(y \ot x)$. The functionals $\Phi(\omega_j)$ are normal states, and by linearity their average is $\Phi(\varphi)$. Hence $\widetilde\Phi(D) = \tau \ot \Phi(\varphi)$, $\widetilde\Phi(\sigma_j) = \tau \ot \Phi(\omega_j)$ and
\[
\widetilde\Phi(C) = \sum_{j=1}^k\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}} \ot \big(2kj\Phi(\varphi)+\Phi(\omega_j)\big) .
\]
Dividing the last formula by $c$ gives the assertion on $B$.

3. Let $\varphi'$ be the average of the $\omega'_j$. Then $\|\varphi-\varphi'\| \leq \eta$. The first part gives $\|D-D'\| = \|\varphi-\varphi'\| \leq \eta$ and $\|\sigma_j-\sigma'_j\| = \|\omega_j-\omega'_j\| \leq \eta$. Since $\tau^{\frac{1}{2}}e_{jj}\tau^{\frac{1}{2}} \geq 0$ has trace $\tau_{jj} = \tfrac{1}{k}$, Remark~\ref{rem:binary-general} gives
\[
\|C-C'\| \leq \sum_{j=1}^k\frac{1}{k}\big\|2kj(\varphi-\varphi')+(\omega_j-\omega'_j)\big\| \leq \frac{1}{k}\sum_{j=1}^k(2kj+1)\eta = \big(k(k+1)+1\big)\eta = c\eta .
\]
Dividing by $c$ we obtain $\|B-B'\| \leq \eta$.
\end{proof}

The function $\eta_k$ of Definition~\ref{def:binary-coding} is continuous. This allows us to transfer the function $\eta_k$ itself, and not only the bound of Theorem~\ref{thm:far}.

\begin{lemma}
\label{inj:lem:modulus}
For $0 < t \leq s$ we have $\eta_k(t) \leq \eta_k(s) \leq \tfrac{s}{t}\eta_k(t)$. The function $\eta_k$ is continuous on $[0,\infty)$.
\end{lemma}

\begin{proof}
The first inequality holds since $\eta_k$ is nondecreasing. Consider densities $\rho_1,\ldots,\rho_k \in \M_n$ and a channel $R$ on $(\M_k \ot \M_n)_*$ with $\delta \leq s$. Put $\theta \ov{\mathrm{def}}{=} \tfrac{t}{s} \in (0,1]$ and $R' \ov{\mathrm{def}}{=} \theta R+(1-\theta)\Id$. This is a channel, as a convex combination of channels, and $R'(x)-x = \theta(R(x)-x)$ for any $x \in (\M_k \ot \M_n)_*$. The numbers of Definition~\ref{def:binary-coding} for $R'$ are therefore $\theta\delta \leq t$ and $\theta E$. Hence $\theta E \leq \eta_k(t)$, that is $E \leq \tfrac{s}{t}\eta_k(t)$. Taking the supremum over the data gives the second inequality.

Since $0 \leq \eta_k \leq 2$, the two inequalities give $0 \leq \eta_k(s)-\eta_k(t) \leq \tfrac{2(s-t)}{t}$ for $0 < t \leq s$, and $\eta_k$ is continuous on $(0,\infty)$. By Theorem~\ref{thm:far} we have $0 \leq \eta_k(t) \leq C_kt^{b_k}$, so that $\lim_{t \to 0^+}\eta_k(t) = 0 = \eta_k(0)$.
\end{proof}

\begin{prop}
\label{inj:prop:injective}
Let $k \geq 2$ be an integer, let $\cal{M}$ be an injective von Neumann algebra and let $\omega_1,\ldots,\omega_k$ be normal states on $\cal{M}$. For any channel $R$ on $(\M_k \ot \cal{M})_*$, the numbers of \eqref{inj:eq:defects} satisfy
\begin{equation}
\label{inj:eq:injective}
E \leq \eta_k(\delta) \leq C_k\delta^{b_k} ,
\end{equation}
where $b_k$ and $C_k$ are the exponent and the constant of Theorem~\ref{thm:far}, that is \eqref{eq:Ck} for $k \neq 4$ and the constant $C'_4$ of Proposition~\ref{prop:k4} for $k = 4$. The algebra $\cal{M}$ is not assumed to be $\sigma$-finite or to have a separable predual, and the average of the states $\omega_j$ is not assumed to be faithful.
\end{prop}

\begin{proof}
\emph{Step 1: simultaneous approximation of the slices.} Let $\epsi > 0$. Consider the list $\mathcal{S}$ of the $2k+2$ normal states
\[
D ,\quad B ,\quad \sigma_1,\ldots,\sigma_k ,\quad R(\sigma_1),\ldots,R(\sigma_k)
\]
on $\M_k \ot \cal{M}$. Their slices $\nu_{ab}$, for $\nu \in \mathcal{S}$ and $1 \leq a,b \leq k$, form a list of $2k^2(k+1)$ elements of $\cal{M}_*$. Since $\cal{M}$ is injective, it satisfies (S3). We apply Lemma~\ref{lem:convex-code} to this list, with the tolerance $\tfrac{\epsi}{k^2}$. The lemma holds for any finite list of elements of $\cal{M}_*$, and positivity of these elements is not required. We obtain an integer $d \geq 1$ and normal ucp maps $\cal{M} \to \M_d$ and $\M_d \to \cal{M}$, which we denote by $\Psi^\dagger$ and $\Gamma^\dagger$, such that
\begin{equation}
\label{inj:eq:slice-approx}
\big\|\nu_{ab} \circ \Gamma^\dagger\Psi^\dagger-\nu_{ab}\big\| < \frac{\epsi}{k^2} \quad (\nu \in \mathcal{S},\ 1 \leq a,b \leq k) .
\end{equation}
These two maps are exactly unital. Their preadjoints $\Gamma \co \cal{M}_* \to (\M_d)_*$, $\psi \mapsto \psi \circ \Gamma^\dagger$, and $\Psi \co (\M_d)_* \to \cal{M}_*$, $z \mapsto z \circ \Psi^\dagger$, are therefore channels in the sense of Definition~\ref{def:channel}, and $\Psi\Gamma(\psi) = \psi \circ \Gamma^\dagger\Psi^\dagger$ for any $\psi \in \cal{M}_*$. Let $\widetilde\Gamma \ov{\mathrm{def}}{=} \Id \ot \Gamma$ and $\widetilde\Psi \ov{\mathrm{def}}{=} \Id \ot \Psi$ be the amplifications, which are channels between $(\M_k \ot \cal{M})_*$ and $(\M_k \ot \M_d)_*$, and put $P \ov{\mathrm{def}}{=} \widetilde\Psi\widetilde\Gamma$, a channel on $(\M_k \ot \cal{M})_*$. Let $\nu \in \mathcal{S}$. By Lemma~\ref{inj:lem:slices}, the slices of $P(\nu)-\nu$ are the functionals $\Psi\Gamma(\nu_{ab})-\nu_{ab}$. If $X = \sum_{a,b=1}^ke_{ab} \ot x_{ab}$ is an element of $\M_k \ot \cal{M}$ of norm at most one, then $\|x_{ab}\| \leq 1$ and
\[
|(P(\nu)-\nu)(X)| = \bigg|\sum_{a,b=1}^k\big(\Psi\Gamma(\nu_{ab})-\nu_{ab}\big)(x_{ab})\bigg|
\leq \sum_{a,b=1}^k\|\Psi\Gamma(\nu_{ab})-\nu_{ab}\|\|x_{ab}\|
\ov{\eqref{inj:eq:slice-approx}}{\leq} k^2 \cdot \frac{\epsi}{k^2} = \epsi .
\]
Consequently
\begin{equation}
\label{inj:eq:P-approx}
\|P(\nu)-\nu\| \leq \epsi \quad (\nu \in \mathcal{S}) .
\end{equation}

\emph{Step 2: the matrix data.} Put $\rho_j \ov{\mathrm{def}}{=} \Gamma(\omega_j)$ for $1 \leq j \leq k$. These are densities in $\M_d$, since $\Gamma$ is a channel. Their average is $\Gamma(\varphi)$ and may be singular, which is allowed in Theorem~\ref{thm:far}. By the second part of Lemma~\ref{inj:lem:slices}, the coding of $(\rho_j)_{j=1}^k$ consists of $\widetilde\Gamma(D)$, $\widetilde\Gamma(B)$ and $\widetilde\Gamma(\sigma_j)$, $1 \leq j \leq k$. Define
\[
R_d \ov{\mathrm{def}}{=} \widetilde\Gamma R\widetilde\Psi \co (\M_k \ot \M_d)_* \to (\M_k \ot \M_d)_* .
\]
It is a channel, as a composition of three channels, with Heisenberg map $\widetilde\Psi^\dagger R^\dagger\widetilde\Gamma^\dagger$. For $Y \in \{D,B\}$, contractivity of channels gives
\begin{align}
\nonumber
\|R_d\widetilde\Gamma(Y)-\widetilde\Gamma(Y)\|_1
&= \|\widetilde\Gamma(RP(Y)-Y)\|_1
\leq \|RP(Y)-Y\| \\
\label{inj:eq:matrix-defect}
&\leq \|R(P(Y)-Y)\|+\|R(Y)-Y\|
\ov{\eqref{inj:eq:P-approx}}{\leq} \epsi+\delta .
\end{align}
Hence the binary defect of the matrix data $(\rho_1,\ldots,\rho_k,R_d)$ is at most $\delta+\epsi$, and the definition of $\eta_k$ gives
\begin{equation}
\label{inj:eq:matrix-displacement}
\|R_d\widetilde\Gamma(\sigma_j)-\widetilde\Gamma(\sigma_j)\|_1 \leq \eta_k(\delta+\epsi) \quad (1 \leq j \leq k) .
\end{equation}

\emph{Step 3: return to $\cal{M}$.} Fix $1 \leq j \leq k$ and write $\sigma \ov{\mathrm{def}}{=} \sigma_j$. Both $\sigma$ and $R(\sigma)$ belong to $\mathcal{S}$. First,
\begin{align*}
\|R(\sigma)-\sigma\|
&\leq \|R(\sigma)-PR(\sigma)\|+\|PR(\sigma)-P(\sigma)\|+\|P(\sigma)-\sigma\| \\
&\ov{\eqref{inj:eq:P-approx}}{\leq} 2\epsi+\big\|\widetilde\Psi\big(\widetilde\Gamma R(\sigma)-\widetilde\Gamma(\sigma)\big)\big\|
\leq 2\epsi+\|\widetilde\Gamma R(\sigma)-\widetilde\Gamma(\sigma)\|_1 .
\end{align*}
Secondly, since $R_d\widetilde\Gamma(\sigma) = \widetilde\Gamma RP(\sigma)$,
\begin{align*}
\|\widetilde\Gamma R(\sigma)-\widetilde\Gamma(\sigma)\|_1
&\leq \|\widetilde\Gamma R(\sigma-P(\sigma))\|_1+\|R_d\widetilde\Gamma(\sigma)-\widetilde\Gamma(\sigma)\|_1 \\
&\ov{\eqref{inj:eq:P-approx}}{\leq} \epsi+\|R_d\widetilde\Gamma(\sigma)-\widetilde\Gamma(\sigma)\|_1
\ov{\eqref{inj:eq:matrix-displacement}}{\leq} \epsi+\eta_k(\delta+\epsi) .
\end{align*}
Adding the two estimates and taking the maximum over $1 \leq j \leq k$, we obtain
\begin{equation}
\label{inj:eq:three-errors}
E \leq 3\epsi+\eta_k(\delta+\epsi) \leq 3\epsi+C_k(\delta+\epsi)^{b_k} .
\end{equation}

\emph{Step 4: the limit.} The integer $d$, the channels $\Gamma,\Psi$ and the matrix data depend on $\epsi$, on the states $\omega_j$ and on $R$. The numbers $E$ and $\delta$ do not depend on $\epsi$, and the function $\eta_k$ and the numbers $C_k$ and $b_k$ depend only on $k$. We let $\epsi \to 0^+$ in \eqref{inj:eq:three-errors}. By Lemma~\ref{inj:lem:modulus}, $\eta_k(\delta+\epsi) \to \eta_k(\delta)$, including when $\delta = 0$. This proves the first inequality of \eqref{inj:eq:injective}. The second one is Theorem~\ref{thm:far}. It also follows directly from the last member of \eqref{inj:eq:three-errors}, since $b_k > 0$ and $t \mapsto C_kt^{b_k}$ is continuous on $[0,\infty)$.
\end{proof}

\begin{remark}
\label{inj:rem:comments}
\normalfont
1. Sharpness of the transfer. Matrix algebras are injective. By Proposition~\ref{inj:prop:injective}, for any $t \geq 0$ the number $\eta_k(t)$ is also the supremum of $E$ over all injective von Neumann algebras $\cal{M}$, all lists of normal states $\omega_1,\ldots,\omega_k$ on $\cal{M}$ and all channels $R$ on $(\M_k \ot \cal{M})_*$ with $\delta \leq t$. Every improvement of the constant or of the exponent for matrix algebras extends to injective von Neumann algebras without change.

2. Number of functionals. The slices of $\sigma_j$, $D$ and $B$ are linear combinations of $\omega_1,\ldots,\omega_k$. If $\|\Psi\Gamma(\omega_j)-\omega_j\| \leq \epsi$ for $1 \leq j \leq k$, then the second and third parts of Lemma~\ref{inj:lem:slices}, applied to the states $\Psi\Gamma(\omega_j)$, already give $\|P(Y)-Y\| \leq \epsi$ for $Y \in \{D,B,\sigma_1,\ldots,\sigma_k\}$. Thus it suffices to approximate the $k$ states $\omega_j$ within $\epsi$ and the $k^3$ slices of the states $R(\sigma_j)$ within $\tfrac{\epsi}{k^2}$.

3. A variant without slices. Let $\cal{X} \ov{\mathrm{def}}{=} (\M_k \ot \cal{M})_*$ and let $(A_\alpha,B_\alpha)_\alpha$ be a net as in (S3). For $X = \sum_{a,b=1}^ke_{ab} \ot x_{ab}$ we have $(\Id \ot A_\alpha B_\alpha)(X) = \sum_{a,b=1}^ke_{ab} \ot A_\alpha B_\alpha(x_{ab}) \to X$ ultraweakly, since the sum is finite. Hence $(\nu \circ (\Id \ot A_\alpha B_\alpha))_{\nu \in \mathcal{S}}$ converges weakly to $(\nu)_{\nu \in \mathcal{S}}$ in the Banach space $\cal{X}^{2k+2}$ with the maximum norm. The convexity argument of Lemma~\ref{lem:convex-code}, carried out in this space, gives directly channels $\Gamma$ and $\Psi$ satisfying \eqref{inj:eq:P-approx}, with $\Id \ot (\sum_{l=1}^Lt_lA_{\alpha_l}B_{\alpha_l}) = \sum_{l=1}^Lt_l(\Id \ot A_{\alpha_l}B_{\alpha_l})$.

4. Exactly unital maps. If the approximation is available only with normal completely positive contractions $B \co \cal{M} \to \M_d$ and $A \co \M_d \to \cal{M}$, as in \cite[Theorem XV.3.1, pp.~173--174]{Tak3}, it can be made unital as follows. Put $h \ov{\mathrm{def}}{=} B(1)$, so that $0 \leq h \leq 1$, let $p$ be the support projection of $h$, assumed to be nonzero, let $h^{-\frac{1}{2}}$ be the inverse of $h^{\frac{1}{2}}$ in $p\M_dp$ and put $r \ov{\mathrm{def}}{=} 1-A(h) = 1-AB(1) \geq 0$. For $x \geq 0$ in $\cal{M}$ we have $0 \leq B(x) \leq \|x\|h$, hence $B(x) = pB(x)p$ for any $x \in \cal{M}$. The maps
\[
B'(x) \ov{\mathrm{def}}{=} h^{-\frac{1}{2}}B(x)h^{-\frac{1}{2}} \in p\M_dp \quad (x \in \cal{M}) ,
\qquad
A'(z) \ov{\mathrm{def}}{=} A(h^{\frac{1}{2}}zh^{\frac{1}{2}})+\frac{\Tr z}{\Tr p}r \quad (z \in p\M_dp)
\]
are normal and ucp, since $B'(1) = p$ and $A'(p) = A(h)+r = 1$, and $A'B'(x) = AB(x)+\tfrac{\Tr B'(x)}{\Tr p}r$. For a normal state $\psi$ on $\cal{M}$ we obtain $|\psi(A'B'(x))-\psi(AB(x))| \leq \|x\|(1-\psi(AB(1)))$. If a net of such pairs $(A,B)$ satisfies $AB(x) \to x$ ultraweakly for any $x \in \cal{M}$, then $p \neq 0$ eventually and $A'B'(x) \to x$ ultraweakly for any $x \in \cal{M}$, which is (S3).

5. The role of the images. The first line of Step 3 uses \eqref{inj:eq:P-approx} for the functionals $R(\sigma_j)$, which depend on the channel $R$. If the channels $\Gamma$ and $\Psi$ approximate only the states $\omega_j$, the argument bounds $\|\widetilde\Gamma(R(\sigma_j)-\sigma_j)\|_1$, which may be smaller than $\|R(\sigma_j)-\sigma_j\|$. The approximation concerns the ambient algebra $\cal{M}$, and it does not follow from the injectivity of the minimal sufficient algebra of the states $\omega_j$ alone, as the next example shows.
\end{remark}

\begin{example}
\label{inj:ex:failure}
\normalfont
We show that Step 1 of the proof of Proposition~\ref{inj:prop:injective} can fail when only the minimal sufficient algebra of $(\cal{M},(\omega_j)_{j=1}^k)$ is injective. Let $\cal{M} \ov{\mathrm{def}}{=} \cal{P}_2$ and let $\omega_1 = \cdots = \omega_k$ be a faithful normal state, so that the minimal sufficient algebra is $\Cbb$. Let $\mathcal{F} = (\cal{P}_2,(\mu_1,\mu_2))$ be a minimal sufficient experiment as in Corollary~\ref{cor:binary-P2}, put $\nu \ov{\mathrm{def}}{=} \tfrac12(e_{11} \ot \mu_1+e_{22} \ot \mu_2)$ and let $R$ be the replacement channel $\psi \mapsto \psi(1)\nu$ on $(\M_k \ot \cal{M})_*$. Then $R(\sigma_j) = \nu$ for $1 \leq j \leq k$. The norm of $e_{11} \ot \alpha+e_{22} \ot \beta$ is $\|\alpha\|+\|\beta\|$ for any $\alpha,\beta \in \cal{M}_*$. Let $d \geq 1$, let $\Gamma \co \cal{M}_* \to (\M_d)_*$ and $\Psi \co (\M_d)_* \to \cal{M}_*$ be any channels and let $P \ov{\mathrm{def}}{=} \Id \ot \Psi\Gamma$. Then
\[
 \|P(\nu)-\nu\| = \frac12\sum_{i=1}^2\|\Psi\Gamma(\mu_i)-\mu_i\| \geq \frac12f_d(\mathcal{F}) \geq \frac12\inf_{d' \geq 1}f_{d'}(\mathcal{F}) > 0 ,
\]
where the last inequality follows from Theorem~\ref{thm:qcomp}, since $\cal{P}_2$ is not injective by Facts~\ref{fact:explicit} and \ref{fact:main}. Thus no choice of $\Gamma$ and $\Psi$ approximates the output $R(\sigma_j)$, although the states $\omega_j$ themselves are reproduced exactly through $\Cbb$. The same obstruction occurs for channels with an arbitrarily small defect. For $0 < t \leq 1$ put $R_t \ov{\mathrm{def}}{=} (1-t)\Id+tR$, which is a channel with $\|R_t(\psi)-\psi\| = t\|R(\psi)-\psi\| \leq 2t$ for any normal state $\psi$ on $\M_k \ot \cal{M}$. Since $\sigma_j = D$, we have $R_t(\sigma_j) = (1-t)D+t\nu$ and
\[
 t\big(P(\nu)-\nu\big) = \big(P(R_t(\sigma_j))-R_t(\sigma_j)\big)-(1-t)\big(P(\sigma_j)-\sigma_j\big) .
\]
If $\|P(\sigma_j)-\sigma_j\| \leq \epsi$ and $\|P(R_t(\sigma_j))-R_t(\sigma_j)\| \leq \epsi$, then $\|P(\nu)-\nu\| \leq \tfrac{(2-t)\epsi}{t}$, which is impossible for $t$ fixed and $\epsi$ small enough. The estimate itself is trivial in these examples, since $\sigma_j = D$ for $1 \leq j \leq k$, hence $E \leq \delta$. For these algebras the estimate is given by Theorem~\ref{vn:thm-main}, whose proof does not use approximation by matrices.
\end{example}

\begin{remark}
\label{inj:rem:restricted}
\normalfont
Under the weaker hypothesis on the minimal sufficient algebra the argument gives a restricted estimate for the function $\eta_k$ itself. Let $\cal{M}$ be an arbitrary von Neumann algebra, let $\omega_1,\ldots,\omega_k$ be normal states on $\cal{M}$, let $\cal{N} \subset \cal{M}$ be an injective von Neumann subalgebra with the same unit and let $\E \co \cal{M} \to \cal{N}$ be a normal conditional expectation with $\omega_j \circ \E = \omega_j$ for $1 \leq j \leq k$. Let $\Pi \co (\M_k \ot \cal{M})_* \to (\M_k \ot \cal{N})_*$ be the restriction and put $\Pi'(\psi) \ov{\mathrm{def}}{=} \psi \circ (\Id_{\M_k} \ot \E)$ for $\psi \in (\M_k \ot \cal{N})_*$. These maps are channels, and $\Pi'\Pi$ fixes $D$, $B$ and each $\sigma_j$. For any channel $R$ on $(\M_k \ot \cal{M})_*$ and $Y \in \{D,B\}$ we have
\[
 \Pi R\Pi'(\Pi(Y))-\Pi(Y) = \Pi(R(Y)-Y) ,
\]
whose norm is at most $\delta$. By the second part of Lemma~\ref{inj:lem:slices}, $\Pi(D)$, $\Pi(B)$ and $\Pi(\sigma_j)$ are the states of the coding of the restrictions of $\omega_1,\ldots,\omega_k$ to $\cal{N}$. Hence Proposition~\ref{inj:prop:injective}, applied to $\cal{N}$ and to the channel $\Pi R\Pi'$, gives
\[
 \max_{1 \leq j \leq k}\|\Pi(R(\sigma_j)-\sigma_j)\| \leq \eta_k(\delta) .
\]
This controls the displacement on the elements of $\M_k \ot \cal{N}$ only.

A pair $(\cal{N},\E)$ as above exists as soon as the minimal sufficient algebra $\cal{N}_0$ of $(\cal{M},(\omega_j)_{j=1}^k)$ is injective. Suppose first that the average of the $\omega_j$ is faithful, and let $\Lambda \co \cal{M}_* \to (\cal{N}_0)_*$ and $\Lambda' \co (\cal{N}_0)_* \to \cal{M}_*$ be channels which exchange, label by label, the states $\omega_j$ and the states of a minimal sufficient experiment on $\cal{N}_0$. By minimal sufficiency $\Lambda'^\dagger\Lambda^\dagger = \Id_{\cal{N}_0}$. Hence $T \ov{\mathrm{def}}{=} \Lambda^\dagger\Lambda'^\dagger$ is a normal ucp map on $\cal{M}$ with $T^2 = T$ and $\omega_j \circ T = \omega_j$ for $1 \leq j \leq k$. Its range $\cal{N} \ov{\mathrm{def}}{=} \Lambda^\dagger(\cal{N}_0)$ is its fixed point set, which is a von Neumann subalgebra by Lemma~\ref{lem:ergodic}, so that $\E \ov{\mathrm{def}}{=} T$ is a normal conditional expectation onto $\cal{N}$. The ucp map $\Lambda^\dagger \co \cal{N}_0 \to \cal{N}$ has the ucp inverse $\Lambda'^\dagger|_{\cal{N}}$. For $x \in \cal{N}_0$ the Schwarz inequality for the two maps gives $x^*x \geq \Lambda'^\dagger(\Lambda^\dagger(x)^*\Lambda^\dagger(x)) \geq x^*x$, hence $\Lambda^\dagger(x^*x) = \Lambda^\dagger(x)^*\Lambda^\dagger(x)$, and Lemma~\ref{lem:multiplicative} shows that $\Lambda^\dagger$ is a $*$-isomorphism onto $\cal{N}$. Thus $\cal{N}$ is injective. In general let $p$ be the support of the average of the $\omega_j$ and suppose that $p \neq 1$. By Lemma~\ref{lem:support} the restrictions of the $\omega_j$ to $p\cal{M}p$ have the same minimal sufficient algebra, and we obtain an injective subalgebra $\cal{N}_1 \subset p\cal{M}p$ and a normal conditional expectation $\E_1$. Fix a normal state $\chi$ on $(1-p)\cal{M}(1-p)$. We take $\cal{N} \ov{\mathrm{def}}{=} \cal{N}_1 \oplus \Cbb(1-p)$ and $\E(x) \ov{\mathrm{def}}{=} \E_1(pxp)+\chi((1-p)x(1-p))(1-p)$. Then $\cal{N}$ is injective, as a direct sum of two injective von Neumann algebras, $\E$ is a normal conditional expectation onto $\cal{N}$, and $\omega_j \circ \E = \omega_j$ for $1 \leq j \leq k$ since $\omega_j(1-p) = 0$.
\end{remark}

\subsection{Comparison with the matrix proof}
\label{vn:subsec-table}

Tables~\ref{vn:tab-1} and \ref{vn:tab-2} list every step of Sections~\ref{sec:fourier-equations} and \ref{sec:power} which uses a trace, an eigenbasis or a finite dimension, with its substitute, the hypotheses under which the substitute is valid and the change in the constants. The remaining steps concern scalars or finite sums of elements of $\cal{I}$. The reduction to a faithful mean is needed only for the steps whose hypothesis is that $\varphi$ is faithful.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{3.4cm}|p{4.7cm}|p{2.9cm}|p{2.4cm}}
\raggedright Step in the matrix case & \raggedright Substitute & \raggedright Hypotheses & \raggedright Cost and verdict \tabularnewline \hline
\raggedright $X_j = \varphi^{-\frac12}\rho_j\varphi^{-\frac12}$ and $Y = D^{-\frac12}CD^{-\frac12}$ & \raggedright Elements $X_j \in \cal{M}$ and $Y \in \cal{L}$ obtained from the commutant, with $C(Z) = \la Z\Omega_D,J_DY\Omega_D\ra$, Lemma~\ref{lem:binary-standard} & \raggedright $\varphi$ faithful & \raggedright None, extends \tabularnewline \hline
\raggedright Kraus operators and $V \co \Cbb^{kn} \to \Cbb^{kn} \ot \cal{K}$ in \eqref{eq:dilation} & \raggedright Minimal dilation with $\pi = \Id_{\M_k} \ot \pi_0$, Lemma~\ref{vn:lem-dilation} & \raggedright $R^\dagger$ normal and ucp & \raggedright None, extends \tabularnewline \hline
\raggedright Operators $\Cbb^n \to \Cbb^n \ot \cal{K}$ and products $X^*Y \in \M_n$ & \raggedright Intertwiners $\cal{I}$ of $\cal{M}'$ and $\pi'$, Lemma~\ref{vn:lem-intertwiners} & \raggedright Lifting $\pi'$ of the commutant & \raggedright None, extends \tabularnewline \hline
\raggedright $\|T\|_D = \|TD^{\frac12}\|_2$ and $\|W\varphi^{\frac12}\|_2$ & \raggedright $D(X^*X)^{\frac12}$ and $\|W\Omega\|$ & \raggedright $\varphi$ faithful, for the norms to separate points & \raggedright None, extends \tabularnewline \hline
\raggedright Cyclicity of the trace in Lemma~\ref{lem:defect-energy} & \raggedright Expansion of $(\partial A)^*(\partial A)$ in $\cal{L}$, Lemma~\ref{vn:lem-energy} & \raggedright $V^*V = 1$ & \raggedright None, extends \tabularnewline \hline
\raggedright $D^{\i u}YD^{-\i u}$ & \raggedright $\sigma_u^D(Y)$ and \eqref{vn:eq-modular} & \raggedright $\varphi$ faithful & \raggedright None, extends \tabularnewline \hline
\raggedright Eigenbasis of $D$ in Lemma~\ref{lem:sylvester} & \raggedright Spectral theorem for $\log\Delta_D$, with $A_\mu\Omega_D \in \dom\Delta_D$, Lemma~\ref{vn:lem-sylvester} & \raggedright $\varphi$ faithful & \raggedright None, extends \tabularnewline \hline
\raggedright Trace duality $|\Tr(Tx)| \leq \|T\|\|x\|_1$ & \raggedright Norm of the predual $\cal{L}_*$ & \raggedright None & \raggedright None, extends \tabularnewline \hline
\raggedright Linearity of $\partial$ on a finite-dimensional space in Lemma~\ref{lem:smooth} & \raggedright Bochner integral in $\cal{L}$ and boundedness of $\partial$, Lemma~\ref{vn:lem-smooth} & \raggedright Norm continuity of $x \mapsto A_{\e^x}$ & \raggedright None, extends \tabularnewline \hline
\raggedright Integrals of functions with values in finite-dimensional spaces & \raggedright Strong integrals, Lemma~\ref{vn:lem-integral} & \raggedright Strong continuity and integrable weight, no separability & \raggedright None, extends \tabularnewline \hline
\raggedright $\Tr(X(I_k \ot \varphi)X^*) \leq \lambda\|X\|_D^2$ and compressions by $P$, $Q$ & \raggedright $\Tr \ot \varphi \leq \lambda D$ and \eqref{vn:eq-sqrtlambda} & \raggedright None & \raggedright Factor $\sqrt\lambda$, as in the matrix case \tabularnewline \hline
\raggedright Exponential polynomials and Corollary~\ref{cor:shift} & \raggedright Multipliers of $\log\Delta_\varphi$, \eqref{vn:eq-shift-vector} & \raggedright $\varphi$ faithful & \raggedright None, extends
\end{tabular}
\caption{Steps of Section~\ref{sec:fourier-equations}.}
\label{vn:tab-1}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{3.4cm}|p{4.7cm}|p{2.9cm}|p{2.4cm}}
\raggedright Step in the matrix case & \raggedright Substitute & \raggedright Hypotheses & \raggedright Cost and verdict \tabularnewline \hline
\raggedright Right multiplication by $\varphi^{-\frac12}J_{b,p}\varphi^{\frac12}$, Lemma~\ref{lem:contour} & \raggedright Left action of $\pi'(\gamma(\widetilde J^\theta_{b,p}))$, \eqref{vn:eq-shift} & \raggedright $\varphi$ faithful, normality of $\pi'$ & \raggedright Factor $s_\theta$, as in the matrix case \tabularnewline \hline
\raggedright Bessel's inequality in coordinates, \eqref{eq:bessel} & \raggedright Expansion of a square, Lemma~\ref{vn:lem-bessel} & \raggedright Continuity, any Hilbert space & \raggedright None, extends \tabularnewline \hline
\raggedright $\Tr\varphi = 1$ in Lemma~\ref{lem:column} & \raggedright $\varphi(1) = 1$ & \raggedright None & \raggedright None, extends \tabularnewline \hline
\raggedright Invertibility of $\alpha I-T$ in Lemma~\ref{lem:numerical-radius}, seen on eigenvectors in finite dimension & \raggedright Coercivity of $1-zT$ and of its adjoint, Lemma~\ref{vn:lem-numerical-radius} & \raggedright None & \raggedright Factor $2$, as in the matrix case \tabularnewline \hline
\raggedright Bijection $\Phi_\varphi$ onto $\cal{H}^3$ in Lemma~\ref{lem:powers} & \raggedright Intertwining relation \eqref{vn:eq-intertwining}, without surjectivity & \raggedright $K^\theta_{ab}(\cal{I}^3) \subset \cal{I}^3$ & \raggedright None, extends \tabularnewline \hline
\raggedright Hilbert--Schmidt norm as a sum over blocks, Lemma~\ref{lem:two-rotations} & \raggedright $\|X\|_{\Tr \ot \varphi}^2 = \sum_{a,b}\|X_{ab}\|_\varphi^2$ & \raggedright None & \raggedright None, extends \tabularnewline \hline
\raggedright $x^{\frac12}$, H\"older's inequality and partial trace in Lemma~\ref{lem:compare} & \raggedright Positive form $\la\cdot,\cdot\ra_\nu$ on $\M_k(\cal{I})$, Lemma~\ref{vn:lem-compare} & \raggedright $0 \leq \nu \leq \mu'D$ & \raggedright Factor $2\mu'$, as in the matrix case \tabularnewline \hline
\raggedright $R_W(z) = \Tr_{\cal{K}}(WzW^*)$ & \raggedright Preadjoint of $x \mapsto W^*\pi_0(x)W$ & \raggedright $W \in \cal{I}$ & \raggedright None, extends \tabularnewline \hline
\raggedright Trace duality for the slices, Proposition~\ref{prop:reconstruction} & \raggedright Evaluation on $g_j \ot x$ & \raggedright None & \raggedright Factor $\lambda$, as in the matrix case \tabularnewline \hline
\raggedright Regularisation by $\tfrac{I_n}{n}$, Corollary~\ref{cor:faithful-reduction} & \raggedright Corner of $\varphi+\Tr_1R(D)$ and regularisation by its state, Proposition~\ref{vn:prop-corner} & \raggedright $\Psi$ continuous & \raggedright None in the limit, extends
\end{tabular}
\caption{Steps of Subsections~\ref{subsec:three-frequencies} and \ref{subsec:fourier} and of Section~\ref{sec:power}.}
\label{vn:tab-2}
\end{table}

\begin{remark}
\label{vn:rem-matrix}
\normalfont
Let $\cal{M} = \M_n$ and let $\varphi$ be invertible. Then $\cal{H}_\varphi$ is the space $\M_n$ with the Hilbert--Schmidt inner product, $\Omega = \varphi^{\frac12}$, and $\cal{M}'$ is the algebra of the right multiplications. If $V_1 \co \Cbb^k \ot \Cbb^n \to \Cbb^k \ot \Cbb^n \ot \cal{K}$ is a dilation of $R$ as in \eqref{eq:dilation} with linearly independent matrices $K_1,\ldots,K_L$, then the vectors $(A \ot I_{\cal{K}})V_1\xi$ span $\Cbb^k \ot \Cbb^n \ot \cal{K}$, and, by uniqueness of the minimal dilation up to a unitary, the identification $\cal{H}_\varphi = \Cbb^n \ot \ovl{\Cbb^n}$ gives $\cal{K}_0 = \Cbb^n \ot \cal{K} \ot \ovl{\Cbb^n}$, the elements of $\cal{I}$ are the operators $w \ot 1$ with a linear map $w \co \Cbb^n \to \Cbb^n \ot \cal{K}$, and $\|w \ot 1\|_\varphi = \|w\varphi^{\frac12}\|_2$. Thus the norms and the equations of this section are those of Sections~\ref{sec:fourier-equations} and \ref{sec:power}.
\end{remark}


\paragraph{AI statement.} The author acknowledges having used a calculator.

\paragraph{Competing interests.} The author declares that he has no competing interests.

\paragraph{Data availability.} No data sets were generated or analysed during the current study. The numerical values of the constants in Subsection~\ref{subsec:constants}, in Theorem~\ref{thm:end} and in Remarks~\ref{rem:binary-G} and \ref{rem:padding-compression}, and the rational inequalities used in Lemma~\ref{lem:rk}, Proposition~\ref{prop:k4}, Lemma~\ref{lem:binomial}, the proof of Theorem~\ref{thm:end} and Lemma~\ref{lem:AB-matrices}, as well as the decimal values of Remark~\ref{rem:end-scope}, were checked with short Python scripts, which also verify the path count of Lemma~\ref{lem:paths} for $1 \leq N \leq 40$. The scripts are available from the author on request. No step of the proofs depends on floating point computations.

{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

}

\end{document}